\documentclass[11pt]{article}
\usepackage[a4paper,left=21mm,right=21mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage{needspace}
\usepackage{multicol}
\usepackage{array}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{colortbl}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}\DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\DeclareUnicodeCharacter{25A1}{\raisebox{-.08em}{\ensuremath{\square}}\hskip.06em plus .05em\relax}\DeclareUnicodeCharacter{25CB}{\raisebox{-.02em}{\ensuremath{\bigcirc}}}
\DeclareUnicodeCharacter{2070}{\textsuperscript{0}}\DeclareUnicodeCharacter{2074}{\textsuperscript{4}}\DeclareUnicodeCharacter{2075}{\textsuperscript{5}}\DeclareUnicodeCharacter{2076}{\textsuperscript{6}}\DeclareUnicodeCharacter{2078}{\textsuperscript{8}}\DeclareUnicodeCharacter{2080}{\textsubscript{0}}
\DeclareUnicodeCharacter{2153}{\ensuremath{\tfrac13}}\DeclareUnicodeCharacter{2159}{\ensuremath{\tfrac16}}\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\usepackage{tikz}
\usepackage{glyphsource}
\GlyphSourceBegin{TC}{0}{LMXIAO+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<0A0D> <3479>
<0D60> <3777>
<0EEE> <38F2>
<11C1> <3B9A>
<189C> <41FF>
<19C1> <4313>
<1C73> <4576>
<1E4B> <4734>
<24A5> <4D42>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2531> <4E08>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2545> <4E14>
<254A> <4E16>
<254D> <4E19>
<2552> <4E1E>
<255D> <4E26>
<2565> <4E2D>
<2575> <4E38>
<2578> <4E3B>
<2583> <4E43>
<2585> <4E45>
<258E> <4E4B>
<2591> <4E4E>
<259D> <4E56>
<259E> <4E57>
<25A0> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25A9> <4E5F>
<25D0> <4E7E>
<25D7> <4E82>
<25DE> <4E86>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<25F1> <4E95>
<260B> <4EA4>
<260F> <4EA6>
<2619> <4EAC>
<261B> <4EAD>
<262E> <4EB7>
<2633> <4EBA>
<2647> <4ECA>
<264C> <4ECD>
<2657> <4ED6>
<266B> <4EE4>
<266C> <4EE5>
<267D> <4EF0>
<2681> <4EF2>
<26A6> <4F0D>
<26A8> <4F0F>
<26AA> <4F11>
<26D1> <4F2F>
<26DD> <4F38>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<2704> <4F55>
<270A> <4F59>
<270E> <4F5C>
<2722> <4F69>
<2731> <4F75>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<2759> <4F8D>
<2771> <4F9D>
<278B> <4FAF>
<27A5> <4FBF>
<27D6> <4FDD>
<27DC> <4FDF>
<27EF> <4FEE>
<27F2> <4FEF>
<27F4> <4FF1>
<281A> <5009>
<2822> <500D>
<282A> <5012>
<283A> <501A>
<2843> <501F>
<2849> <5023>
<284A> <5024>
<284F> <5026>
<2886> <5047>
<28AD> <505C>
<28DD> <5076>
<291D> <5099>
<2924> <509C>
endbfchar
100 beginbfchar
<2945> <50AD>
<2951> <50B3>
<2957> <50B7>
<2974> <50C5>
<2987> <50CF>
<2991> <50D5>
<29AF> <50E6>
<29D7> <50F9>
<29E2> <5100>
<29EB> <5104>
<2A1A> <511F>
<2A5D> <5143>
<2A65> <5148>
<2A66> <5149>
<2A6C> <514C>
<2A76> <5154>
<2A92> <5165>
<2A96> <5167>
<2A99> <5169>
<2AA0> <516B>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB1> <5176>
<2AB9> <517C>
<2ABF> <5180>
<2AC5> <5185>
<2ACB> <518A>
<2ACE> <518D>
<2AFC> <51AC>
<2B04> <51B2>
<2B0A> <51B5>
<2B24> <51C6>
<2B43> <51D6>
<2B56> <51E1>
<2B78> <51FA>
<2B87> <5203>
<2B8A> <5205>
<2B8D> <5206>
<2B8F> <5207>
<2BA2> <5217>
<2BAA> <521D>
<2BB4> <5224>
<2BBC> <5229>
<2BBD> <522A>
<2BBE> <522B>
<2BC5> <5230>
<2BCE> <5236>
<2BD6> <523B>
<2BE6> <5247>
<2BEA> <524A>
<2BEE> <524D>
<2C28> <526F>
<2C2F> <5272>
<2C57> <5289>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2CB0> <52C5>
<2CC8> <52D5>
<2CCF> <52D9>
<2CD8> <52DE>
<2CE1> <52E2>
<2D07> <52FA>
<2D32> <5316>
<2D34> <5317>
<2D41> <531D>
<2D78> <5339>
<2D8C> <5340>
<2D8D> <5341>
<2D8F> <5343>
<2D93> <5347>
<2D96> <534A>
<2DA2> <5352>
<2DA4> <5354>
<2DA7> <5357>
<2DAC> <535A>
<2DBA> <5366>
<2DD5> <5377>
<2DDF> <537D>
<2DE3> <537F>
<2E04> <539A>
<2E0C> <539F>
<2E13> <53A5>
<2E3D> <53BB>
<2E46> <53C1>
<2E4A> <53C3>
<2E52> <53C8>
<2E56> <53CB>
<2E58> <53CD>
<2E64> <53D6>
<2E66> <53D7>
<2E75> <53E0>
<2E7B> <53E4>
<2E7C> <53E5>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2E95> <53F8>
<2EA3> <5404>
endbfchar
100 beginbfchar
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EAF> <540F>
<2EB1> <5411>
<2EBF> <541B>
<2ED0> <5426>
<2EFA> <543E>
<2F03> <5442>
<2F0F> <544A>
<2F39> <5468>
<2F57> <547D>
<2F6A> <548C>
<2FAB> <54B8>
<2FB9> <54C1>
<2FBA> <54C2>
<2FC1> <54C9>
<3029> <5510>
<3053> <552F>
<3080> <5546>
<308C> <554F>
<30D9> <5584>
<3105> <559C>
<3129> <55AE>
<313F> <55BB>
<31CC> <5609>
<3271> <5668>
<3327> <56CA>
<3342> <56DB>
<334A> <56E0>
<3351> <56E4>
<336E> <56F7>
<3373> <56FA>
<3390> <570B>
<3396> <570D>
<339F> <5713>
<33A3> <5716>
<33AC> <571C>
<33B2> <571F>
<33BC> <5728>
<33C2> <572D>
<33C6> <5730>
<33E5> <5747>
<33F1> <574E>
<33F6> <5751>
<340E> <5764>
<343D> <5782>
<3468> <57A3>
<349C> <57CB>
<34A0> <57CE>
<34BB> <57DF>
<34FD> <5805>
<352C> <5822>
<3544> <582F>
<3549> <5831>
<3585> <5857>
<3592> <585E>
<35F3> <5897>
<35FD> <589E>
<3601> <589F>
<3637> <58C1>
<364C> <58CD>
<365A> <58D4>
<3670> <58DE>
<367C> <58E4>
<3686> <58EB>
<3697> <58F9>
<369D> <58FD>
<36BF> <590F>
<36CD> <5915>
<36CF> <5916>
<36D3> <591A>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<36F2> <592E>
<36F5> <5931>
<3706> <593E>
<3712> <5947>
<3716> <5949>
<3723> <5951>
<3754> <596A>
<3766> <5973>
<3781> <597D>
<378D> <5982>
<3793> <5984>
<37C4> <5999>
<37EA> <59A8>
<3841> <59CB>
<3850> <59D1>
<3859> <59D4>
<3AB7> <5ACC>
<3BB1> <5B34>
<3BEC> <5B50>
<3BF0> <5B54>
<3BF5> <5B57>
<3BF7> <5B58>
<3BFD> <5B5D>
<3C08> <5B64>
endbfchar
100 beginbfchar
<3C1E> <5B70>
<3C2B> <5B78>
<3C4D> <5B88>
<3C50> <5B89>
<3C54> <5B8B>
<3C56> <5B8C>
<3C5E> <5B90>
<3C6D> <5B97>
<3C6F> <5B98>
<3C73> <5B9A>
<3C75> <5B9B>
<3C77> <5B9C>
<3C80> <5BA2>
<3C82> <5BA3>
<3CA2> <5BB3>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CC9> <5BC6>
<3D03> <5BE1>
<3D0E> <5BE6>
<3D10> <5BE7>
<3D17> <5BE9>
<3D1B> <5BEB>
<3D35> <5BF6>
<3D37> <5BF8>
<3D44> <5C01>
<3D48> <5C04>
<3D4F> <5C07>
<3D50> <5C08>
<3D52> <5C09>
<3D59> <5C0D>
<3D5C> <5C0E>
<3D5D> <5C0F>
<3D62> <5C11>
<3D6B> <5C19>
<3D6C> <5C1A>
<3D7D> <5C24>
<3D94> <5C31>
<3DA5> <5C3A>
<3DB5> <5C45>
<3DBE> <5C4B>
<3DD0> <5C55>
<3DFB> <5C6C>
<3E04> <5C71>
<3E9D> <5CB8>
<3F07> <5CEF>
<3F18> <5CF6>
<411B> <5DE5>
<411C> <5DE6>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<412E> <5DF3>
<413B> <5DFD>
<4143> <5E03>
<4168> <5E1D>
<417E> <5E2B>
<4193> <5E38>
<419E> <5E42>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<41F5> <5E77>
<41FE> <5E7C>
<4200> <5E7D>
<4203> <5E7E>
<4222> <5E8F>
<422B> <5E95>
<422D> <5E96>
<4241> <5EA3>
<4248> <5EA6>
<4251> <5EAB>
<4268> <5EB6>
<426F> <5EB8>
<428E> <5EC9>
<42CA> <5EE2>
<42CD> <5EE3>
<42DB> <5EE9>
<42F6> <5EF6>
<42FF> <5EFA>
<4305> <5EFD>
<430F> <5F03>
<432B> <5F13>
<432F> <5F15>
<4353> <5F26>
<4356> <5F27>
<4373> <5F35>
<43A2> <5F4C>
<43CD> <5F62>
<43D5> <5F66>
<43E7> <5F71>
<43F6> <5F79>
<43F9> <5F7C>
<4402> <5F80>
<4409> <5F85>
<4410> <5F8B>
<4413> <5F8C>
<441A> <5F91>
<441B> <5F92>
<4422> <5F97>
endbfchar
50 beginbfchar
<442D> <5F9E>
<4433> <5FA1>
<443B> <5FA7>
<443E> <5FA9>
<4441> <5FAA>
<444D> <5FAE>
<4458> <5FB5>
<445B> <5FB7>
<4467> <5FBD>
<446F> <5FC3>
<4471> <5FC5>
<4489> <5FD7>
<448C> <5FD8>
<44CC> <5FFD>
<44F8> <601D>
<453A> <604A>
<4543> <6050>
<4562> <6062>
<4578> <606F>
<459F> <6089>
<45C3> <609F>
<4607> <60C5>
<4633> <60DF>
<4636> <60E1>
<4680> <610F>
<4696> <611B>
<47E4> <61C9>
<4846> <61FC>
<4860> <620A>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<488E> <622A>
<4897> <6230>
<489F> <6234>
<48A4> <6238>
<48B4> <6240>
<48D3> <624D>
<E5DF> <5351>
<E5E3> <58A8>
<F18C> <5835>
<F236> <504F>
<F243> <5168>
<F246> <5177>
<F263> <5305>
<F273> <53CA>
<F27B> <5448>
<F283> <5553>
<F64C> <3001>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{300C}{0587}{1000}%
\GC{300D}{0588}{1000}\GC{3479}{0A0D}{1000}\GC{3777}{0D60}{1000}\GC{38F2}{0EEE}{1000}\GC{3B9A}{11C1}{1000}%
\GC{41FF}{189C}{1000}\GC{4313}{19C1}{1000}\GC{4576}{1C73}{1000}\GC{4734}{1E4B}{1000}\GC{4D42}{24A5}{1000}%
\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}\GC{4E08}{2531}{1000}\GC{4E09}{2532}{1000}%
\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{254A}{1000}%
\GC{4E19}{254D}{1000}\GC{4E1E}{2552}{1000}\GC{4E26}{255D}{1000}\GC{4E2D}{2565}{1000}\GC{4E38}{2575}{1000}%
\GC{4E3B}{2578}{1000}\GC{4E43}{2583}{1000}\GC{4E45}{2585}{1000}\GC{4E4B}{258E}{1000}\GC{4E4E}{2591}{1000}%
\GC{4E56}{259D}{1000}\GC{4E57}{259E}{1000}\GC{4E58}{25A0}{1000}\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}%
\GC{4E5F}{25A9}{1000}\GC{4E7E}{25D0}{1000}\GC{4E82}{25D7}{1000}\GC{4E86}{25DE}{1000}\GC{4E8B}{25E4}{1000}%
\GC{4E8C}{25E5}{1000}\GC{4E8E}{25E7}{1000}\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}%
\GC{4E95}{25F1}{1000}\GC{4EA4}{260B}{1000}\GC{4EA6}{260F}{1000}\GC{4EAC}{2619}{1000}\GC{4EAD}{261B}{1000}%
\GC{4EB7}{262E}{1000}\GC{4EBA}{2633}{1000}\GC{4ECA}{2647}{1000}\GC{4ECD}{264C}{1000}\GC{4ED6}{2657}{1000}%
\GC{4EE4}{266B}{1000}\GC{4EE5}{266C}{1000}\GC{4EF0}{267D}{1000}\GC{4EF2}{2681}{1000}\GC{4F0D}{26A6}{1000}%
\GC{4F0F}{26A8}{1000}\GC{4F11}{26AA}{1000}\GC{4F2F}{26D1}{1000}\GC{4F38}{26DD}{1000}\GC{4F3C}{26E2}{1000}%
\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}\GC{4F5C}{270E}{1000}%
\GC{4F69}{2722}{1000}\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}%
\GC{4F8D}{2759}{1000}\GC{4F9D}{2771}{1000}\GC{4FAF}{278B}{1000}\GC{4FBF}{27A5}{1000}\GC{4FDD}{27D6}{1000}%
\GC{4FDF}{27DC}{1000}\GC{4FEE}{27EF}{1000}\GC{4FEF}{27F2}{1000}\GC{4FF1}{27F4}{1000}\GC{5009}{281A}{1000}%
\GC{500D}{2822}{1000}\GC{5012}{282A}{1000}\GC{501A}{283A}{1000}\GC{501F}{2843}{1000}\GC{5023}{2849}{1000}%
\GC{5024}{284A}{1000}\GC{5026}{284F}{1000}\GC{5047}{2886}{1000}\GC{504F}{F236}{1000}\GC{505C}{28AD}{1000}%
\GC{5076}{28DD}{1000}\GC{5099}{291D}{1000}\GC{509C}{2924}{1000}\GC{50AD}{2945}{1000}\GC{50B3}{2951}{1000}%
\GC{50B7}{2957}{1000}\GC{50C5}{2974}{1000}\GC{50CF}{2987}{1000}\GC{50D5}{2991}{1000}\GC{50E6}{29AF}{1000}%
\GC{50F9}{29D7}{1000}\GC{5100}{29E2}{1000}\GC{5104}{29EB}{1000}\GC{511F}{2A1A}{1000}\GC{5143}{2A5D}{1000}%
\GC{5148}{2A65}{1000}\GC{5149}{2A66}{1000}\GC{514C}{2A6C}{1000}\GC{5154}{2A76}{1000}\GC{5165}{2A92}{1000}%
\GC{5167}{2A96}{1000}\GC{5168}{F243}{1000}\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}\GC{516C}{2AA3}{1000}%
\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5176}{2AB1}{1000}\GC{5177}{F246}{1000}\GC{517C}{2AB9}{1000}%
\GC{5180}{2ABF}{1000}\GC{5185}{2AC5}{1000}\GC{518A}{2ACB}{1000}\GC{518D}{2ACE}{1000}\GC{51AC}{2AFC}{1000}%
\GC{51B2}{2B04}{1000}\GC{51B5}{2B0A}{1000}\GC{51C6}{2B24}{1000}\GC{51D6}{2B43}{1000}\GC{51E1}{2B56}{1000}%
\GC{51FA}{2B78}{1000}\GC{5203}{2B87}{1000}\GC{5205}{2B8A}{1000}\GC{5206}{2B8D}{1000}\GC{5207}{2B8F}{1000}%
\GC{5217}{2BA2}{1000}\GC{521D}{2BAA}{1000}\GC{5224}{2BB4}{1000}\GC{5229}{2BBC}{1000}\GC{522A}{2BBD}{1000}%
\GC{522B}{2BBE}{1000}\GC{5230}{2BC5}{1000}\GC{5236}{2BCE}{1000}\GC{523B}{2BD6}{1000}\GC{5247}{2BE6}{1000}%
\GC{524A}{2BEA}{1000}\GC{524D}{2BEE}{1000}\GC{526F}{2C28}{1000}\GC{5272}{2C2F}{1000}\GC{5289}{2C57}{1000}%
\GC{529B}{2C78}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}\GC{52C5}{2CB0}{1000}\GC{52D5}{2CC8}{1000}%
\GC{52D9}{2CCF}{1000}\GC{52DE}{2CD8}{1000}\GC{52E2}{2CE1}{1000}\GC{52FA}{2D07}{1000}\GC{5305}{F263}{1000}%
\GC{5316}{2D32}{1000}\GC{5317}{2D34}{1000}\GC{531D}{2D41}{1000}\GC{5339}{2D78}{1000}\GC{5340}{2D8C}{1000}%
\GC{5341}{2D8D}{1000}\GC{5343}{2D8F}{1000}\GC{5347}{2D93}{1000}\GC{534A}{2D96}{1000}\GC{5351}{E5DF}{1000}%
\GC{5352}{2DA2}{1000}\GC{5354}{2DA4}{1000}\GC{5357}{2DA7}{1000}\GC{535A}{2DAC}{1000}\GC{5366}{2DBA}{1000}%
\GC{5377}{2DD5}{1000}\GC{537D}{2DDF}{1000}\GC{537F}{2DE3}{1000}\GC{539A}{2E04}{1000}\GC{539F}{2E0C}{1000}%
\GC{53A5}{2E13}{1000}\GC{53BB}{2E3D}{1000}\GC{53C1}{2E46}{1000}\GC{53C3}{2E4A}{1000}\GC{53C8}{2E52}{1000}%
\GC{53CA}{F273}{1000}\GC{53CB}{2E56}{1000}\GC{53CD}{2E58}{1000}\GC{53D6}{2E64}{1000}\GC{53D7}{2E66}{1000}%
\GC{53E0}{2E75}{1000}\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}%
\GC{53F3}{2E8E}{1000}\GC{53F8}{2E95}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}%
\GC{540D}{2EAC}{1000}\GC{540F}{2EAF}{1000}\GC{5411}{2EB1}{1000}\GC{541B}{2EBF}{1000}\GC{5426}{2ED0}{1000}%
\GC{543E}{2EFA}{1000}\GC{5442}{2F03}{1000}\GC{5448}{F27B}{1000}\GC{544A}{2F0F}{1000}\GC{5468}{2F39}{1000}%
\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{54B8}{2FAB}{1000}\GC{54C1}{2FB9}{1000}\GC{54C2}{2FBA}{1000}%
\GC{54C9}{2FC1}{1000}\GC{5510}{3029}{1000}\GC{552F}{3053}{1000}\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}%
\GC{5553}{F283}{1000}\GC{5584}{30D9}{1000}\GC{559C}{3105}{1000}\GC{55AE}{3129}{1000}\GC{55BB}{313F}{1000}%
\GC{5609}{31CC}{1000}\GC{5668}{3271}{1000}\GC{56CA}{3327}{1000}\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}%
\GC{56E4}{3351}{1000}\GC{56F7}{336E}{1000}\GC{56FA}{3373}{1000}\GC{570B}{3390}{1000}\GC{570D}{3396}{1000}%
\GC{5713}{339F}{1000}\GC{5716}{33A3}{1000}\GC{571C}{33AC}{1000}\GC{571F}{33B2}{1000}\GC{5728}{33BC}{1000}%
\GC{572D}{33C2}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{574E}{33F1}{1000}\GC{5751}{33F6}{1000}%
\GC{5764}{340E}{1000}\GC{5782}{343D}{1000}\GC{57A3}{3468}{1000}\GC{57CB}{349C}{1000}\GC{57CE}{34A0}{1000}%
\GC{57DF}{34BB}{1000}\GC{5805}{34FD}{1000}\GC{5822}{352C}{1000}\GC{582F}{3544}{1000}\GC{5831}{3549}{1000}%
\GC{5835}{F18C}{1000}\GC{5857}{3585}{1000}\GC{585E}{3592}{1000}\GC{5897}{35F3}{1000}\GC{589E}{35FD}{1000}%
\GC{589F}{3601}{1000}\GC{58A8}{E5E3}{1000}\GC{58C1}{3637}{1000}\GC{58CD}{364C}{1000}\GC{58D4}{365A}{1000}%
\GC{58DE}{3670}{1000}\GC{58E4}{367C}{1000}\GC{58EB}{3686}{1000}\GC{58F9}{3697}{1000}\GC{58FD}{369D}{1000}%
\GC{590F}{36BF}{1000}\GC{5915}{36CD}{1000}\GC{5916}{36CF}{1000}\GC{591A}{36D3}{1000}\GC{5927}{36E6}{1000}%
\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}\GC{592E}{36F2}{1000}\GC{5931}{36F5}{1000}%
\GC{593E}{3706}{1000}\GC{5947}{3712}{1000}\GC{5949}{3716}{1000}\GC{5951}{3723}{1000}\GC{596A}{3754}{1000}%
\GC{5973}{3766}{1000}\GC{597D}{3781}{1000}\GC{5982}{378D}{1000}\GC{5984}{3793}{1000}\GC{5999}{37C4}{1000}%
\GC{59A8}{37EA}{1000}\GC{59CB}{3841}{1000}\GC{59D1}{3850}{1000}\GC{59D4}{3859}{1000}\GC{5ACC}{3AB7}{1000}%
\GC{5B34}{3BB1}{1000}\GC{5B50}{3BEC}{1000}\GC{5B54}{3BF0}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}%
\GC{5B5D}{3BFD}{1000}\GC{5B64}{3C08}{1000}\GC{5B70}{3C1E}{1000}\GC{5B78}{3C2B}{1000}\GC{5B88}{3C4D}{1000}%
\GC{5B89}{3C50}{1000}\GC{5B8B}{3C54}{1000}\GC{5B8C}{3C56}{1000}\GC{5B90}{3C5E}{1000}\GC{5B97}{3C6D}{1000}%
\GC{5B98}{3C6F}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9B}{3C75}{1000}\GC{5B9C}{3C77}{1000}\GC{5BA2}{3C80}{1000}%
\GC{5BA3}{3C82}{1000}\GC{5BB3}{3CA2}{1000}\GC{5BB6}{3CAB}{1000}\GC{5BB9}{3CB2}{1000}\GC{5BC6}{3CC9}{1000}%
\GC{5BE1}{3D03}{1000}\GC{5BE6}{3D0E}{1000}\GC{5BE7}{3D10}{1000}\GC{5BE9}{3D17}{1000}\GC{5BEB}{3D1B}{1000}%
\GC{5BF6}{3D35}{1000}\GC{5BF8}{3D37}{1000}\GC{5C01}{3D44}{1000}\GC{5C04}{3D48}{1000}\GC{5C07}{3D4F}{1000}%
\GC{5C08}{3D50}{1000}\GC{5C09}{3D52}{1000}\GC{5C0D}{3D59}{1000}\GC{5C0E}{3D5C}{1000}\GC{5C0F}{3D5D}{1000}%
\GC{5C11}{3D62}{1000}\GC{5C19}{3D6B}{1000}\GC{5C1A}{3D6C}{1000}\GC{5C24}{3D7D}{1000}\GC{5C31}{3D94}{1000}%
\GC{5C3A}{3DA5}{1000}\GC{5C45}{3DB5}{1000}\GC{5C4B}{3DBE}{1000}\GC{5C55}{3DD0}{1000}\GC{5C6C}{3DFB}{1000}%
\GC{5C71}{3E04}{1000}\GC{5CB8}{3E9D}{1000}\GC{5CEF}{3F07}{1000}\GC{5CF6}{3F18}{1000}\GC{5DE5}{411B}{1000}%
\GC{5DE6}{411C}{1000}\GC{5DEE}{4127}{1000}\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5DF3}{412E}{1000}%
\GC{5DFD}{413B}{1000}\GC{5E03}{4143}{1000}\GC{5E1D}{4168}{1000}\GC{5E2B}{417E}{1000}\GC{5E38}{4193}{1000}%
\GC{5E42}{419E}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}\GC{5E77}{41F5}{1000}%
\GC{5E7C}{41FE}{1000}\GC{5E7D}{4200}{1000}\GC{5E7E}{4203}{1000}\GC{5E8F}{4222}{1000}\GC{5E95}{422B}{1000}%
\GC{5E96}{422D}{1000}\GC{5EA3}{4241}{1000}\GC{5EA6}{4248}{1000}\GC{5EAB}{4251}{1000}\GC{5EB6}{4268}{1000}%
\GC{5EB8}{426F}{1000}\GC{5EC9}{428E}{1000}\GC{5EE2}{42CA}{1000}\GC{5EE3}{42CD}{1000}\GC{5EE9}{42DB}{1000}%
\GC{5EF6}{42F6}{1000}\GC{5EFA}{42FF}{1000}\GC{5EFD}{4305}{1000}\GC{5F03}{430F}{1000}\GC{5F13}{432B}{1000}%
\GC{5F15}{432F}{1000}\GC{5F26}{4353}{1000}\GC{5F27}{4356}{1000}\GC{5F35}{4373}{1000}\GC{5F4C}{43A2}{1000}%
\GC{5F62}{43CD}{1000}\GC{5F66}{43D5}{1000}\GC{5F71}{43E7}{1000}\GC{5F79}{43F6}{1000}\GC{5F7C}{43F9}{1000}%
\GC{5F80}{4402}{1000}\GC{5F85}{4409}{1000}\GC{5F8B}{4410}{1000}\GC{5F8C}{4413}{1000}\GC{5F91}{441A}{1000}%
\GC{5F92}{441B}{1000}\GC{5F97}{4422}{1000}\GC{5F9E}{442D}{1000}\GC{5FA1}{4433}{1000}\GC{5FA7}{443B}{1000}%
\GC{5FA9}{443E}{1000}\GC{5FAA}{4441}{1000}\GC{5FAE}{444D}{1000}\GC{5FB5}{4458}{1000}\GC{5FB7}{445B}{1000}%
\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}\GC{5FC5}{4471}{1000}\GC{5FD7}{4489}{1000}\GC{5FD8}{448C}{1000}%
\GC{5FFD}{44CC}{1000}\GC{601D}{44F8}{1000}\GC{604A}{453A}{1000}\GC{6050}{4543}{1000}\GC{6062}{4562}{1000}%
\GC{606F}{4578}{1000}\GC{6089}{459F}{1000}\GC{609F}{45C3}{1000}\GC{60C5}{4607}{1000}\GC{60DF}{4633}{1000}%
\GC{60E1}{4636}{1000}\GC{610F}{4680}{1000}\GC{611B}{4696}{1000}\GC{61C9}{47E4}{1000}\GC{61FC}{4846}{1000}%
\GC{620A}{4860}{1000}\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}\GC{6216}{4870}{1000}\GC{622A}{488E}{1000}%
\GC{6230}{4897}{1000}\GC{6234}{489F}{1000}\GC{6238}{48A4}{1000}\GC{6240}{48B4}{1000}\GC{624D}{48D3}{1000}%
\GlyphSourceBegin{TC}{1}{GOJKUZ+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<4913> <6279>
<491D> <627F>
<4938> <6291>
<4942> <6298>
<4966> <62B5>
<499B> <62D9>
<49B3> <62EC>
<49CF> <6301>
<49D7> <6307>
<49DD> <6309>
<4A42> <634C>
<4A9F> <6388>
<4AAE> <6392>
<4ACA> <63A2>
<4AD0> <63A5>
<4AD4> <63A7>
<4AD6> <63A8>
<4AD8> <63A9>
<4AD9> <63AA>
<4B57> <63F4>
<4B7C> <640D>
<4C2F> <646D>
<4CA5> <64B0>
<4CC0> <64BF>
<4CC3> <64C1>
<4CD1> <64C7>
<4CF7> <64DA>
<4D5F> <6508>
<4D99> <6522>
<4DBB> <6536>
<4DBE> <6538>
<4DC0> <6539>
<4DC6> <653D>
<4DC8> <653E>
<4DD0> <6545>
<4DD4> <6548>
<4DDE> <654F>
<4DEC> <6559>
<4DF7> <6562>
<4DFA> <6563>
<4E1B> <6578>
<4E35> <6587>
<4E51> <6597>
<4E56> <659B>
<4E58> <659C>
<4E65> <65A4>
<4E6E> <65AC>
<4E72> <65AF>
<4E75> <65B0>
<4E84> <65B7>
<4E88> <65B9>
<4E8C> <65BC>
<4E90> <65BD>
<4E97> <65C1>
<4EA0> <65C5>
<4ED7> <65E0>
<4EDD> <65E2>
<4EE1> <65E3>
<4EE3> <65E5>
<4EEB> <65EC>
<4F1D> <660C>
<4F20> <660E>
<4F2A> <6613>
<4F2B> <6614>
<4F46> <6625>
<4F48> <6627>
<4F50> <662D>
<4F52> <662F>
<4F6C> <6642>
<4F75> <6649>
<4F9E> <6666>
<4FAD> <666F>
<4FAE> <6670>
<4FCD> <6685>
<4FD0> <6687>
<501A> <66B4>
<5040> <66C9>
<5085> <66F0>
<5087> <66F2>
<5089> <66F4>
<5091> <66F8>
<509A> <66FE>
<509D> <66FF>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50BF> <6712>
<50C1> <6713>
<50D3> <671B>
<50D7> <671D>
<50EE> <6728>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F9> <6731>
<5121> <674E>
<5123> <6750>
<514C> <6771>
<5163> <677F>
endbfchar
100 beginbfchar
<517F> <6790>
<518B> <6797>
<518F> <679A>
<5192> <679D>
<520F> <67F1>
<5255> <6821>
<5263> <682A>
<527B> <6839>
<5286> <6840>
<5293> <6848>
<52D8> <6876>
<5317> <689D>
<535B> <68C4>
<5365> <68CA>
<5384> <68DA>
<53E3> <6909>
<549E> <6975>
<54D4> <6996>
<5573> <69E9>
<55D8> <6A1E>
<55ED> <6A2A>
<5652> <6A62>
<5663> <6A6B>
<5784> <6B0A>
<57B1> <6B21>
<57CB> <6B32>
<57DD> <6B3B>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5832> <6B66>
<5837> <6B69>
<5847> <6B72>
<584F> <6B77>
<5850> <6B78>
<5869> <6B8A>
<587E> <6B98>
<58B6> <6BBA>
<58E0> <6BCD>
<58E2> <6BCE>
<58E4> <6BCF>
<58F1> <6BD4>
<5916> <6BEB>
<594A> <6C0A>
<5954> <6C0F>
<5959> <6C11>
<5976> <6C23>
<598F> <6C34>
<599E> <6C42>
<59CA> <6C5F>
<59CC> <6C60>
<59E3> <6C72>
<59F3> <6C7A>
<5A1E> <6C96>
<5A24> <6C99>
<5A47> <6CB3>
<5A50> <6CB9>
<5A53> <6CBB>
<5A5B> <6CC1>
<5A77> <6CD5>
<5A97> <6CE8>
<5AA5> <6CF0>
<5AD9> <6D1B>
<5B0A> <6D3D>
<5B12> <6D41>
<5B5A> <6D77>
<5B6F> <6D88>
<5BB3> <6DB5>
<5C24> <6DF1>
<5C29> <6DF3>
<5C31> <6DF7>
<5C32> <6DF8>
<5C61> <6E1B>
<5C6B> <6E20>
<5C80> <6E2C>
<5C97> <6E38>
<5CA1> <6E3E>
<5D22> <6E90>
<5D38> <6E9D>
<5D8E> <6ECB>
<5DB9> <6EE1>
<5DD1> <6EEF>
<5DEF> <6EFF>
<5DFA> <6F06>
<5E17> <6F14>
<5E31> <6F22>
<5E42> <6F2B>
<5E57> <6F38>
<5F0D> <6FA4>
<5F4A> <6FC3>
<5F98> <6FF0>
<6125> <70BA>
<61B3> <7109>
<61D4> <711A>
<61E5> <7121>
<620F> <7136>
<623C> <714E>
<627B> <7169>
<62EB> <719F>
endbfchar
100 beginbfchar
<6367> <71D5>
<642D> <7232>
<6431> <7235>
<643B> <723B>
<643E> <723E>
<6453> <7248>
<6482> <725B>
<6485> <725D>
<6488> <725F>
<648B> <7261>
<6496> <7269>
<64AC> <7279>
<64F7> <72A7>
<64FF> <72AC>
<6568> <72F9>
<65CD> <7336>
<6628> <7368>
<663F> <7375>
<6647> <7378>
<6665> <7387>
<6668> <7389>
<666A> <738B>
<6677> <7396>
<6712> <7406>
<67A9> <745F>
<6823> <74A1>
<6836> <74AA>
<6840> <74B0>
<6890> <74DC>
<689B> <74E0>
<68AA> <74E6>
<68CE> <74F4>
<690A> <750D>
<690D> <750E>
<691C> <7513>
<692C> <751A>
<6933> <751F>
<693F> <7528>
<694D> <7530>
<694E> <7531>
<694F> <7532>
<6950> <7533>
<6975> <754C>
<6980> <7554>
<6987> <7559>
<698E> <755D>
<6998> <7562>
<699D> <7565>
<699F> <7567>
<69A5> <756B>
<69AE> <7570>
<69B6> <7576>
<69CE> <7587>
<69D2> <758A>
<69D6> <758E>
<69D9> <758F>
<69DC> <7591>
<6A29> <75BE>
<6A37> <75C5>
<6BAE> <7678>
<6BB1> <767B>
<6BB3> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6BC0> <7686>
<6C23> <76C8>
<6C27> <76CA>
<6C4A> <76E1>
<6C4E> <76E3>
<6C51> <76E4>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C81> <7700>
<6C83> <7701>
<6CA9> <771E>
<6CAB> <771F>
<6DEB> <77E2>
<6DEE> <77E3>
<6DF1> <77E5>
<6DFD> <77ED>
<6E01> <77EF>
<6E0B> <77F3>
<6E6A> <7834>
<6F81> <78E8>
<6FF3> <792B>
<7042> <7955>
<7044> <7956>
<7054> <795E>
<7090> <797F>
<7092> <7980>
<70F2> <79AE>
<7111> <79BE>
<7124> <79C9>
<7127> <79CB>
<712F> <79D1>
<7131> <79D2>
<713C> <79D8>
<7152> <79E6>
<7171> <79FB>
endbfchar
100 beginbfchar
<7182> <7A05>
<71B1> <7A1F>
<71CB> <7A2E>
<71D3> <7A31>
<71E7> <7A3B>
<71EB> <7A3D>
<720A> <7A4D>
<7256> <7A76>
<725D> <7A79>
<7260> <7A7A>
<726D> <7A7F>
<7273> <7A81>
<72DE> <7AAE>
<731C> <7AC4>
<732F> <7ACA>
<7331> <7ACB>
<7353> <7ADD>
<7358> <7AE0>
<7364> <7AE5>
<7376> <7AED>
<737A> <7AEF>
<738B> <7AF9>
<7396> <7AFF>
<73EF> <7B2C>
<741E> <7B46>
<7422> <7B48>
<7424> <7B49>
<743F> <7B54>
<7465> <7B69>
<749F> <7B87>
<74A8> <7B8B>
<74C2> <7B95>
<74C6> <7B97>
<74DA> <7BA0>
<74DD> <7BA1>
<7515> <7BC0>
<751B> <7BC4>
<7520> <7BC6>
<7523> <7BC7>
<7527> <7BC9>
<75A9> <7C03>
<75EC> <7C21>
<7601> <7C2A>
<7612> <7C33>
<7648> <7C4C>
<764A> <7C4D>
<7678> <7C60>
<76A5> <7C73>
<76FB> <7C9F>
<7732> <7CBA>
<773E> <7CBE>
<774A> <7CC5>
<77B4> <7CF2>
<77B6> <7CF3>
<77BD> <7CF5>
<77D3> <7D00>
<77DB> <7D04>
<77FE> <7D14>
<780D> <7D1A>
<7810> <7D1B>
<781B> <7D20>
<781F> <7D22>
<782D> <7D2B>
<7835> <7D2F>
<7837> <7D30>
<7859> <7D42>
<7875> <7D50>
<787E> <7D55>
<7898> <7D61>
<78B7> <7D72>
<78E0> <7D86>
<78F9> <7D93>
<790D> <7D9C>
<7933> <7DAD>
<793C> <7DB1>
<793F> <7DB2>
<7943> <7DB4>
<7976> <7DCB>
<7995> <7DDA>
<79A8> <7DE3>
<79CF> <7DF4>
<7A07> <7E11>
<7A2E> <7E23>
<7A6A> <7E3D>
<7A72> <7E41>
<7A9A> <7E54>
<7AB3> <7E5E>
<7ACF> <7E6B>
<7AF2> <7E7C>
<7B24> <7E92>
<7B2E> <7E96>
<7B3B> <7E9B>
<7BE7> <7F3A>
<7C47> <7F6E>
<7C6E> <7F83>
<7C71> <7F85>
<7C7A> <7F8A>
<7C82> <7F8E>
<7CA5> <7FA3>
<7CAE> <7FA8>
endbfchar
50 beginbfchar
<7CAF> <7FA9>
<7CDB> <7FBD>
<7CF8> <7FCA>
<7D0B> <7FD2>
<7D4D> <7FED>
<7D7B> <8001>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7DBE> <8026>
<7DD6> <8030>
<7DDC> <8033>
<7DF7> <803F>
<7E0C> <804A>
<7E20> <8056>
<7E29> <805A>
<7E32> <805E>
<7E69> <8077>
<7EA9> <8098>
<7EBB> <80A1>
<7ED9> <80AF>
<7F11> <80CC>
<7F48> <80E5>
<7F7B> <80FD>
<7FD4> <8129>
<7FD9> <812B>
<80D4> <81A0>
<8121> <81C2>
<8147> <81D1>
<8172> <81E3>
<817C> <81E8>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<81AD> <8202>
<81B5> <8207>
<81B6> <8208>
<81B9> <8209>
<81BC> <820A>
<81C0> <820D>
<81DB> <821B>
<81DE> <821C>
<82AD> <826E>
<F352> <66C1>
<F3A9> <6DFB>
<F402> <77E9>
<F414> <7A0B>
<F46C> <8015>
<F46D> <8017>
<F48F> <820C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{6279}{4913}{1000}\GC{627F}{491D}{1000}\GC{6291}{4938}{1000}\GC{6298}{4942}{1000}\GC{62B5}{4966}{1000}%
\GC{62D9}{499B}{1000}\GC{62EC}{49B3}{1000}\GC{6301}{49CF}{1000}\GC{6307}{49D7}{1000}\GC{6309}{49DD}{1000}%
\GC{634C}{4A42}{1000}\GC{6388}{4A9F}{1000}\GC{6392}{4AAE}{1000}\GC{63A2}{4ACA}{1000}\GC{63A5}{4AD0}{1000}%
\GC{63A7}{4AD4}{1000}\GC{63A8}{4AD6}{1000}\GC{63A9}{4AD8}{1000}\GC{63AA}{4AD9}{1000}\GC{63F4}{4B57}{1000}%
\GC{640D}{4B7C}{1000}\GC{646D}{4C2F}{1000}\GC{64B0}{4CA5}{1000}\GC{64BF}{4CC0}{1000}\GC{64C1}{4CC3}{1000}%
\GC{64C7}{4CD1}{1000}\GC{64DA}{4CF7}{1000}\GC{6508}{4D5F}{1000}\GC{6522}{4D99}{1000}\GC{6536}{4DBB}{1000}%
\GC{6538}{4DBE}{1000}\GC{6539}{4DC0}{1000}\GC{653D}{4DC6}{1000}\GC{653E}{4DC8}{1000}\GC{6545}{4DD0}{1000}%
\GC{6548}{4DD4}{1000}\GC{654F}{4DDE}{1000}\GC{6559}{4DEC}{1000}\GC{6562}{4DF7}{1000}\GC{6563}{4DFA}{1000}%
\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}\GC{6597}{4E51}{1000}\GC{659B}{4E56}{1000}\GC{659C}{4E58}{1000}%
\GC{65A4}{4E65}{1000}\GC{65AC}{4E6E}{1000}\GC{65AF}{4E72}{1000}\GC{65B0}{4E75}{1000}\GC{65B7}{4E84}{1000}%
\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65BD}{4E90}{1000}\GC{65C1}{4E97}{1000}\GC{65C5}{4EA0}{1000}%
\GC{65E0}{4ED7}{1000}\GC{65E2}{4EDD}{1000}\GC{65E3}{4EE1}{1000}\GC{65E5}{4EE3}{1000}\GC{65EC}{4EEB}{1000}%
\GC{660C}{4F1D}{1000}\GC{660E}{4F20}{1000}\GC{6613}{4F2A}{1000}\GC{6614}{4F2B}{1000}\GC{6625}{4F46}{1000}%
\GC{6627}{4F48}{1000}\GC{662D}{4F50}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}\GC{6649}{4F75}{1000}%
\GC{6666}{4F9E}{1000}\GC{666F}{4FAD}{1000}\GC{6670}{4FAE}{1000}\GC{6685}{4FCD}{1000}\GC{6687}{4FD0}{1000}%
\GC{66B4}{501A}{1000}\GC{66C1}{F352}{1000}\GC{66C9}{5040}{1000}\GC{66F0}{5085}{1000}\GC{66F2}{5087}{1000}%
\GC{66F4}{5089}{1000}\GC{66F8}{5091}{1000}\GC{66FE}{509A}{1000}\GC{66FF}{509D}{1000}\GC{6700}{50A1}{1000}%
\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}\GC{6712}{50BF}{1000}\GC{6713}{50C1}{1000}%
\GC{671B}{50D3}{1000}\GC{671D}{50D7}{1000}\GC{6728}{50EE}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}%
\GC{672C}{50F3}{1000}\GC{6731}{50F9}{1000}\GC{674E}{5121}{1000}\GC{6750}{5123}{1000}\GC{6771}{514C}{1000}%
\GC{677F}{5163}{1000}\GC{6790}{517F}{1000}\GC{6797}{518B}{1000}\GC{679A}{518F}{1000}\GC{679D}{5192}{1000}%
\GC{67F1}{520F}{1000}\GC{6821}{5255}{1000}\GC{682A}{5263}{1000}\GC{6839}{527B}{1000}\GC{6840}{5286}{1000}%
\GC{6848}{5293}{1000}\GC{6876}{52D8}{1000}\GC{689D}{5317}{1000}\GC{68C4}{535B}{1000}\GC{68CA}{5365}{1000}%
\GC{68DA}{5384}{1000}\GC{6909}{53E3}{1000}\GC{6975}{549E}{1000}\GC{6996}{54D4}{1000}\GC{69E9}{5573}{1000}%
\GC{6A1E}{55D8}{1000}\GC{6A2A}{55ED}{1000}\GC{6A62}{5652}{1000}\GC{6A6B}{5663}{1000}\GC{6B0A}{5784}{1000}%
\GC{6B21}{57B1}{1000}\GC{6B32}{57CB}{1000}\GC{6B3B}{57DD}{1000}\GC{6B62}{582C}{1000}\GC{6B63}{582D}{1000}%
\GC{6B64}{582F}{1000}\GC{6B65}{5831}{1000}\GC{6B66}{5832}{1000}\GC{6B69}{5837}{1000}\GC{6B72}{5847}{1000}%
\GC{6B77}{584F}{1000}\GC{6B78}{5850}{1000}\GC{6B8A}{5869}{1000}\GC{6B98}{587E}{1000}\GC{6BBA}{58B6}{1000}%
\GC{6BCD}{58E0}{1000}\GC{6BCE}{58E2}{1000}\GC{6BCF}{58E4}{1000}\GC{6BD4}{58F1}{1000}\GC{6BEB}{5916}{1000}%
\GC{6C0A}{594A}{1000}\GC{6C0F}{5954}{1000}\GC{6C11}{5959}{1000}\GC{6C23}{5976}{1000}\GC{6C34}{598F}{1000}%
\GC{6C42}{599E}{1000}\GC{6C5F}{59CA}{1000}\GC{6C60}{59CC}{1000}\GC{6C72}{59E3}{1000}\GC{6C7A}{59F3}{1000}%
\GC{6C96}{5A1E}{1000}\GC{6C99}{5A24}{1000}\GC{6CB3}{5A47}{1000}\GC{6CB9}{5A50}{1000}\GC{6CBB}{5A53}{1000}%
\GC{6CC1}{5A5B}{1000}\GC{6CD5}{5A77}{1000}\GC{6CE8}{5A97}{1000}\GC{6CF0}{5AA5}{1000}\GC{6D1B}{5AD9}{1000}%
\GC{6D3D}{5B0A}{1000}\GC{6D41}{5B12}{1000}\GC{6D77}{5B5A}{1000}\GC{6D88}{5B6F}{1000}\GC{6DB5}{5BB3}{1000}%
\GC{6DF1}{5C24}{1000}\GC{6DF3}{5C29}{1000}\GC{6DF7}{5C31}{1000}\GC{6DF8}{5C32}{1000}\GC{6DFB}{F3A9}{1000}%
\GC{6E1B}{5C61}{1000}\GC{6E20}{5C6B}{1000}\GC{6E2C}{5C80}{1000}\GC{6E38}{5C97}{1000}\GC{6E3E}{5CA1}{1000}%
\GC{6E90}{5D22}{1000}\GC{6E9D}{5D38}{1000}\GC{6ECB}{5D8E}{1000}\GC{6EE1}{5DB9}{1000}\GC{6EEF}{5DD1}{1000}%
\GC{6EFF}{5DEF}{1000}\GC{6F06}{5DFA}{1000}\GC{6F14}{5E17}{1000}\GC{6F22}{5E31}{1000}\GC{6F2B}{5E42}{1000}%
\GC{6F38}{5E57}{1000}\GC{6FA4}{5F0D}{1000}\GC{6FC3}{5F4A}{1000}\GC{6FF0}{5F98}{1000}\GC{70BA}{6125}{1000}%
\GC{7109}{61B3}{1000}\GC{711A}{61D4}{1000}\GC{7121}{61E5}{1000}\GC{7136}{620F}{1000}\GC{714E}{623C}{1000}%
\GC{7169}{627B}{1000}\GC{719F}{62EB}{1000}\GC{71D5}{6367}{1000}\GC{7232}{642D}{1000}\GC{7235}{6431}{1000}%
\GC{723B}{643B}{1000}\GC{723E}{643E}{1000}\GC{7248}{6453}{1000}\GC{725B}{6482}{1000}\GC{725D}{6485}{1000}%
\GC{725F}{6488}{1000}\GC{7261}{648B}{1000}\GC{7269}{6496}{1000}\GC{7279}{64AC}{1000}\GC{72A7}{64F7}{1000}%
\GC{72AC}{64FF}{1000}\GC{72F9}{6568}{1000}\GC{7336}{65CD}{1000}\GC{7368}{6628}{1000}\GC{7375}{663F}{1000}%
\GC{7378}{6647}{1000}\GC{7387}{6665}{1000}\GC{7389}{6668}{1000}\GC{738B}{666A}{1000}\GC{7396}{6677}{1000}%
\GC{7406}{6712}{1000}\GC{745F}{67A9}{1000}\GC{74A1}{6823}{1000}\GC{74AA}{6836}{1000}\GC{74B0}{6840}{1000}%
\GC{74DC}{6890}{1000}\GC{74E0}{689B}{1000}\GC{74E6}{68AA}{1000}\GC{74F4}{68CE}{1000}\GC{750D}{690A}{1000}%
\GC{750E}{690D}{1000}\GC{7513}{691C}{1000}\GC{751A}{692C}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}%
\GC{7530}{694D}{1000}\GC{7531}{694E}{1000}\GC{7532}{694F}{1000}\GC{7533}{6950}{1000}\GC{754C}{6975}{1000}%
\GC{7554}{6980}{1000}\GC{7559}{6987}{1000}\GC{755D}{698E}{1000}\GC{7562}{6998}{1000}\GC{7565}{699D}{1000}%
\GC{7567}{699F}{1000}\GC{756B}{69A5}{1000}\GC{7570}{69AE}{1000}\GC{7576}{69B6}{1000}\GC{7587}{69CE}{1000}%
\GC{758A}{69D2}{1000}\GC{758E}{69D6}{1000}\GC{758F}{69D9}{1000}\GC{7591}{69DC}{1000}\GC{75BE}{6A29}{1000}%
\GC{75C5}{6A37}{1000}\GC{7678}{6BAE}{1000}\GC{767B}{6BB1}{1000}\GC{767C}{6BB3}{1000}\GC{767D}{6BB4}{1000}%
\GC{767E}{6BB5}{1000}\GC{7686}{6BC0}{1000}\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}\GC{76E1}{6C4A}{1000}%
\GC{76E3}{6C4E}{1000}\GC{76E4}{6C51}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}%
\GC{7700}{6C81}{1000}\GC{7701}{6C83}{1000}\GC{771E}{6CA9}{1000}\GC{771F}{6CAB}{1000}\GC{77E2}{6DEB}{1000}%
\GC{77E3}{6DEE}{1000}\GC{77E5}{6DF1}{1000}\GC{77E9}{F402}{1000}\GC{77ED}{6DFD}{1000}\GC{77EF}{6E01}{1000}%
\GC{77F3}{6E0B}{1000}\GC{7834}{6E6A}{1000}\GC{78E8}{6F81}{1000}\GC{792B}{6FF3}{1000}\GC{7955}{7042}{1000}%
\GC{7956}{7044}{1000}\GC{795E}{7054}{1000}\GC{797F}{7090}{1000}\GC{7980}{7092}{1000}\GC{79AE}{70F2}{1000}%
\GC{79BE}{7111}{1000}\GC{79C9}{7124}{1000}\GC{79CB}{7127}{1000}\GC{79D1}{712F}{1000}\GC{79D2}{7131}{1000}%
\GC{79D8}{713C}{1000}\GC{79E6}{7152}{1000}\GC{79FB}{7171}{1000}\GC{7A05}{7182}{1000}\GC{7A0B}{F414}{1000}%
\GC{7A1F}{71B1}{1000}\GC{7A2E}{71CB}{1000}\GC{7A31}{71D3}{1000}\GC{7A3B}{71E7}{1000}\GC{7A3D}{71EB}{1000}%
\GC{7A4D}{720A}{1000}\GC{7A76}{7256}{1000}\GC{7A79}{725D}{1000}\GC{7A7A}{7260}{1000}\GC{7A7F}{726D}{1000}%
\GC{7A81}{7273}{1000}\GC{7AAE}{72DE}{1000}\GC{7AC4}{731C}{1000}\GC{7ACA}{732F}{1000}\GC{7ACB}{7331}{1000}%
\GC{7ADD}{7353}{1000}\GC{7AE0}{7358}{1000}\GC{7AE5}{7364}{1000}\GC{7AED}{7376}{1000}\GC{7AEF}{737A}{1000}%
\GC{7AF9}{738B}{1000}\GC{7AFF}{7396}{1000}\GC{7B2C}{73EF}{1000}\GC{7B46}{741E}{1000}\GC{7B48}{7422}{1000}%
\GC{7B49}{7424}{1000}\GC{7B54}{743F}{1000}\GC{7B69}{7465}{1000}\GC{7B87}{749F}{1000}\GC{7B8B}{74A8}{1000}%
\GC{7B95}{74C2}{1000}\GC{7B97}{74C6}{1000}\GC{7BA0}{74DA}{1000}\GC{7BA1}{74DD}{1000}\GC{7BC0}{7515}{1000}%
\GC{7BC4}{751B}{1000}\GC{7BC6}{7520}{1000}\GC{7BC7}{7523}{1000}\GC{7BC9}{7527}{1000}\GC{7C03}{75A9}{1000}%
\GC{7C21}{75EC}{1000}\GC{7C2A}{7601}{1000}\GC{7C33}{7612}{1000}\GC{7C4C}{7648}{1000}\GC{7C4D}{764A}{1000}%
\GC{7C60}{7678}{1000}\GC{7C73}{76A5}{1000}\GC{7C9F}{76FB}{1000}\GC{7CBA}{7732}{1000}\GC{7CBE}{773E}{1000}%
\GC{7CC5}{774A}{1000}\GC{7CF2}{77B4}{1000}\GC{7CF3}{77B6}{1000}\GC{7CF5}{77BD}{1000}\GC{7D00}{77D3}{1000}%
\GC{7D04}{77DB}{1000}\GC{7D14}{77FE}{1000}\GC{7D1A}{780D}{1000}\GC{7D1B}{7810}{1000}\GC{7D20}{781B}{1000}%
\GC{7D22}{781F}{1000}\GC{7D2B}{782D}{1000}\GC{7D2F}{7835}{1000}\GC{7D30}{7837}{1000}\GC{7D42}{7859}{1000}%
\GC{7D50}{7875}{1000}\GC{7D55}{787E}{1000}\GC{7D61}{7898}{1000}\GC{7D72}{78B7}{1000}\GC{7D86}{78E0}{1000}%
\GC{7D93}{78F9}{1000}\GC{7D9C}{790D}{1000}\GC{7DAD}{7933}{1000}\GC{7DB1}{793C}{1000}\GC{7DB2}{793F}{1000}%
\GC{7DB4}{7943}{1000}\GC{7DCB}{7976}{1000}\GC{7DDA}{7995}{1000}\GC{7DE3}{79A8}{1000}\GC{7DF4}{79CF}{1000}%
\GC{7E11}{7A07}{1000}\GC{7E23}{7A2E}{1000}\GC{7E3D}{7A6A}{1000}\GC{7E41}{7A72}{1000}\GC{7E54}{7A9A}{1000}%
\GC{7E5E}{7AB3}{1000}\GC{7E6B}{7ACF}{1000}\GC{7E7C}{7AF2}{1000}\GC{7E92}{7B24}{1000}\GC{7E96}{7B2E}{1000}%
\GC{7E9B}{7B3B}{1000}\GC{7F3A}{7BE7}{1000}\GC{7F6E}{7C47}{1000}\GC{7F83}{7C6E}{1000}\GC{7F85}{7C71}{1000}%
\GC{7F8A}{7C7A}{1000}\GC{7F8E}{7C82}{1000}\GC{7FA3}{7CA5}{1000}\GC{7FA8}{7CAE}{1000}\GC{7FA9}{7CAF}{1000}%
\GC{7FBD}{7CDB}{1000}\GC{7FCA}{7CF8}{1000}\GC{7FD2}{7D0B}{1000}\GC{7FED}{7D4D}{1000}\GC{8001}{7D7B}{1000}%
\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8015}{F46C}{1000}\GC{8017}{F46D}{1000}%
\GC{8026}{7DBE}{1000}\GC{8030}{7DD6}{1000}\GC{8033}{7DDC}{1000}\GC{803F}{7DF7}{1000}\GC{804A}{7E0C}{1000}%
\GC{8056}{7E20}{1000}\GC{805A}{7E29}{1000}\GC{805E}{7E32}{1000}\GC{8077}{7E69}{1000}\GC{8098}{7EA9}{1000}%
\GC{80A1}{7EBB}{1000}\GC{80AF}{7ED9}{1000}\GC{80CC}{7F11}{1000}\GC{80E5}{7F48}{1000}\GC{80FD}{7F7B}{1000}%
\GC{8129}{7FD4}{1000}\GC{812B}{7FD9}{1000}\GC{81A0}{80D4}{1000}\GC{81C2}{8121}{1000}\GC{81D1}{8147}{1000}%
\GC{81E3}{8172}{1000}\GC{81E8}{817C}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}\GC{81F4}{8192}{1000}%
\GC{8202}{81AD}{1000}\GC{8207}{81B5}{1000}\GC{8208}{81B6}{1000}\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}%
\GC{820C}{F48F}{1000}\GC{820D}{81C0}{1000}\GC{821B}{81DB}{1000}\GC{821C}{81DE}{1000}\GC{826E}{82AD}{1000}%
\GlyphSourceBegin{TC}{2}{WVKOGC+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<82AF> <826F>
<834D> <82BB>
<8381> <82D7>
<8390> <82DF>
<83A1> <82E5>
<8430> <8328>
<8476> <8345>
<847D> <8349>
<8524> <839E>
<8542> <83AB>
<855A> <83BD>
<85F2> <83FD>
<864E> <842C>
<8695> <8449>
<86B5> <8457>
<86BF> <845B>
<86D0> <8462>
<86ED> <846D>
<878D> <84B2>
<87A4> <84BC>
<87D1> <84CB>
<887E> <8513>
<8993> <8584>
<8A74> <85DD>
<8B9C> <8655>
<8BA3> <865A>
<8BA5> <865B>
<8BB0> <865F>
<8BDB> <8675>
<8CA0> <8700>
<8D95> <878D>
<8F04> <884C>
<8F05> <884D>
<8F0F> <8853>
<8F23> <8861>
<8F27> <8863>
<8F2E> <8868>
<8F40> <8870>
<8F54> <887A>
<8F76> <888B>
<8FA6> <88A4>
<8FB2> <88AB>
<8FDC> <88C1>
<8FDE> <88C2>
<8FF7> <88CF>
<9019> <88DC>
<90D9> <892D>
<919B> <897F>
<919F> <8981>
<91A8> <8986>
<91AD> <8988>
<91B2> <898B>
<91B6> <898F>
<91C2> <8996>
<91FD> <89BA>
<9202> <89BD>
<9209> <89C0>
<921B> <89D2>
<922F> <89DA>
<9242> <89E3>
<926D> <89F8>
<9279> <89FD>
<9280> <8A00>
<9284> <8A02>
<928F> <8A08>
<92AC> <8A16>
<92B1> <8A18>
<92B6> <8A1B>
<92DE> <8A2D>
<9356> <8A66>
<935D> <8A69>
<9365> <8A6D>
<9370> <8A72>
<9372> <8A73>
<93CA> <8A9E>
<93CE> <8AA0>
<93D7> <8AA4>
<93E6> <8AAA>
<93F7> <8AB2>
<9412> <8ABF>
<942E> <8ACB>
<9448> <8AD6>
<946E> <8AE7>
<947A> <8AED>
<9496> <8AF8>
<94B1> <8B02>
<951C> <8B2C>
<953A> <8B39>
<9585> <8B58>
<95B3> <8B6C>
<95BC> <8B70>
<95EB> <8B83>
<95FA> <8B8A>
<96C3> <8C37>
<96E4> <8C46>
<96E7> <8C48>
<96F4> <8C50>
<96FC> <8C55>
<9713> <8C61>
<9727> <8C6B>
endbfchar
100 beginbfchar
<977A> <8CA0>
<978D> <8CAB>
<978E> <8CAC>
<9797> <8CB3>
<9798> <8CB4>
<979C> <8CB7>
<979D> <8CB8>
<97A1> <8CBB>
<97A4> <8CBD>
<97B7> <8CC8>
<97C8> <8CD3>
<97D5> <8CDC>
<97E0> <8CE2>
<97E1> <8CE3>
<97E2> <8CE4>
<97E5> <8CE6>
<97EC> <8CEA>
<9801> <8CF8>
<988B> <8D64>
<98A5> <8D70>
<98AC> <8D74>
<98C3> <8D85>
<98CA> <8D8A>
<98E5> <8D99>
<98FA> <8DA3>
<991D> <8DB3>
<9972> <8DEF>
<99B9> <8E1F>
<99DD> <8E35>
<9A25> <8E59>
<9A4F> <8E70>
<9AC3> <8EAB>
<9B04> <8ECA>
<9B07> <8ECD>
<9B37> <8EF0>
<9B4F> <8F03>
<9B57> <8F09>
<9B65> <8F12>
<9B68> <8F15>
<9BB0> <8F38>
<9BB9> <8F3E>
<9BD1> <8F49>
<9C5B> <8FA8>
<9C61> <8FAD>
<9C65> <8FAF>
<9C68> <8FB0>
<9C6E> <8FB2>
<9C97> <8FC2>
<9CB5> <8FCE>
<9CBD> <8FD1>
<9CC7> <8FD4>
<9D2E> <8FFD>
<9D37> <9000>
<9D61> <9010>
<9D7D> <901A>
<9D8C> <901F>
<9D90> <9020>
<9D99> <9022>
<9D9C> <9023>
<9DB4> <902E>
<9DC0> <9032>
<9DD4> <9039>
<9DDF> <903E>
<9DEA> <9042>
<9DF7> <9047>
<9E01> <904B>
<9E0B> <904E>
<9E12> <9050>
<9E1B> <9053>
<9E1E> <9054>
<9E22> <9055>
<9E3B> <905E>
<9E3F> <9060>
<9E49> <9063>
<9E59> <9069>
<9E70> <9072>
<9E8A> <907A>
<9EA9> <9084>
<9EB4> <9088>
<9EB9> <908A>
<9ECC> <9091>
<9EF0> <90AA>
<9F23> <90CE>
<9F3B> <90DE>
<9F3F> <90E1>
<9F44> <90E4>
<9F49> <90E8>
<9F6B> <90FD>
<9F80> <9109>
<9FC4> <912D>
<A00C> <914D>
<A016> <9152>
<A089> <9187>
<A128> <91C7>
<A12E> <91CB>
<A12F> <91CC>
<A130> <91CD>
<A132> <91CF>
<A134> <91D0>
<A135> <91D1>
endbfchar
100 beginbfchar
<A140> <91DC>
<A1A5> <921E>
<A22E> <9280>
<A236> <9285>
<A250> <9296>
<A252> <9298>
<A2DF> <92ED>
<A2F0> <92F8>
<A307> <9304>
<A319> <9310>
<A33C> <9322>
<A34A> <932B>
<A34B> <932C>
<A350> <932F>
<A353> <9332>
<A3D8> <937E>
<A49E> <93E4>
<A53D> <943B>
<A6BC> <9577>
<A6C8> <9580>
<A6D4> <958B>
<A6DF> <9592>
<A6E1> <9593>
<A6FB> <95A3>
<A707> <95AB>
<A739> <95C7>
<A73F> <95CA>
<A754> <95D5>
<A75D> <95DC>
<A767> <95E1>
<A7AD> <9621>
<A7B8> <962A>
<A7BB> <962C>
<A7C3> <9632>
<A7DB> <9644>
<A7E3> <964B>
<A7E7> <964D>
<A7EC> <9650>
<A809> <9664>
<A81D> <9670>
<A836> <967D>
<A843> <9684>
<A845> <9685>
<A847> <9686>
<A881> <96A7>
<A884> <96A8>
<A897> <96B1>
<A8A6> <96B8>
<A8B5> <96C0>
<A8C0> <96C5>
<A8C3> <96C6>
<A8E0> <96D5>
<A8E3> <96D6>
<A8F3> <96DC>
<A8F8> <96DE>
<A901> <96E2>
<A903> <96E3>
<A909> <96E8>
<A921> <96F2>
<A929> <96F6>
<A92C> <96F7>
<A955> <9707>
<A9C0> <9732>
<AA0B> <9751>
<AA0D> <9752>
<AA26> <975E>
<AA31> <9761>
<AA33> <9762>
<AA34> <9763>
<AAF5> <97D3>
<AB33> <97F3>
<AB53> <9803>
<AB57> <9806>
<AB59> <9808>
<AB63> <9810>
<AB65> <9811>
<AB6E> <9817>
<AB93> <982D>
<ABC5> <984C>
<ABD6> <9858>
<ABDB> <985B>
<ABE2> <985E>
<ABF4> <9867>
<AC01> <986F>
<AC44> <98A8>
<ACA7> <98DB>
<ACAD> <98DF>
<ACD8> <98EF>
<ACDE> <98F1>
<AD1B> <990A>
<AD3F> <9918>
<AE42> <9996>
<AE74> <99AC>
<AE76> <99AE>
<AEA7> <99D1>
<AF09> <9A0E>
<AF95> <9A57>
<AFFD> <9AA8>
<B044> <9AC0>
<B07C> <9AD4>
endbfchar
33 beginbfchar
<B089> <9AD8>
<B150> <9B34>
<B194> <9B4F>
<B1B0> <9B5A>
<B1D0> <9B6F>
<B401> <9CE5>
<B409> <9CEC>
<B42F> <9D08>
<B565> <9DC4>
<B678> <9E7D>
<B67C> <9E7F>
<B68C> <9E84>
<B6EC> <9EA4>
<B6EE> <9EA5>
<B72B> <9EBB>
<B741> <9EC3>
<B742> <9EC4>
<B760> <9ED1>
<B7B0> <9EF7>
<B7DB> <9F08>
<B808> <9F20>
<B868> <9F4A>
<B86C> <9F4B>
<B931> <9FA0>
<E65F> <FF01>
<E678> <FF1A>
<E679> <FF1B>
<E67D> <FF1F>
<E850> <D840DFC9>
<F4D0> <8846>
<F512> <8D77>
<F614> <9F3B>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{826F}{82AF}{1000}\GC{82BB}{834D}{1000}\GC{82D7}{8381}{1000}\GC{82DF}{8390}{1000}\GC{82E5}{83A1}{1000}%
\GC{8328}{8430}{1000}\GC{8345}{8476}{1000}\GC{8349}{847D}{1000}\GC{839E}{8524}{1000}\GC{83AB}{8542}{1000}%
\GC{83BD}{855A}{1000}\GC{83FD}{85F2}{1000}\GC{842C}{864E}{1000}\GC{8449}{8695}{1000}\GC{8457}{86B5}{1000}%
\GC{845B}{86BF}{1000}\GC{8462}{86D0}{1000}\GC{846D}{86ED}{1000}\GC{84B2}{878D}{1000}\GC{84BC}{87A4}{1000}%
\GC{84CB}{87D1}{1000}\GC{8513}{887E}{1000}\GC{8584}{8993}{1000}\GC{85DD}{8A74}{1000}\GC{8655}{8B9C}{1000}%
\GC{865A}{8BA3}{1000}\GC{865B}{8BA5}{1000}\GC{865F}{8BB0}{1000}\GC{8675}{8BDB}{1000}\GC{8700}{8CA0}{1000}%
\GC{878D}{8D95}{1000}\GC{8846}{F4D0}{1000}\GC{884C}{8F04}{1000}\GC{884D}{8F05}{1000}\GC{8853}{8F0F}{1000}%
\GC{8861}{8F23}{1000}\GC{8863}{8F27}{1000}\GC{8868}{8F2E}{1000}\GC{8870}{8F40}{1000}\GC{887A}{8F54}{1000}%
\GC{888B}{8F76}{1000}\GC{88A4}{8FA6}{1000}\GC{88AB}{8FB2}{1000}\GC{88C1}{8FDC}{1000}\GC{88C2}{8FDE}{1000}%
\GC{88CF}{8FF7}{1000}\GC{88DC}{9019}{1000}\GC{892D}{90D9}{1000}\GC{897F}{919B}{1000}\GC{8981}{919F}{1000}%
\GC{8986}{91A8}{1000}\GC{8988}{91AD}{1000}\GC{898B}{91B2}{1000}\GC{898F}{91B6}{1000}\GC{8996}{91C2}{1000}%
\GC{89BA}{91FD}{1000}\GC{89BD}{9202}{1000}\GC{89C0}{9209}{1000}\GC{89D2}{921B}{1000}\GC{89DA}{922F}{1000}%
\GC{89E3}{9242}{1000}\GC{89F8}{926D}{1000}\GC{89FD}{9279}{1000}\GC{8A00}{9280}{1000}\GC{8A02}{9284}{1000}%
\GC{8A08}{928F}{1000}\GC{8A16}{92AC}{1000}\GC{8A18}{92B1}{1000}\GC{8A1B}{92B6}{1000}\GC{8A2D}{92DE}{1000}%
\GC{8A66}{9356}{1000}\GC{8A69}{935D}{1000}\GC{8A6D}{9365}{1000}\GC{8A72}{9370}{1000}\GC{8A73}{9372}{1000}%
\GC{8A9E}{93CA}{1000}\GC{8AA0}{93CE}{1000}\GC{8AA4}{93D7}{1000}\GC{8AAA}{93E6}{1000}\GC{8AB2}{93F7}{1000}%
\GC{8ABF}{9412}{1000}\GC{8ACB}{942E}{1000}\GC{8AD6}{9448}{1000}\GC{8AE7}{946E}{1000}\GC{8AED}{947A}{1000}%
\GC{8AF8}{9496}{1000}\GC{8B02}{94B1}{1000}\GC{8B2C}{951C}{1000}\GC{8B39}{953A}{1000}\GC{8B58}{9585}{1000}%
\GC{8B6C}{95B3}{1000}\GC{8B70}{95BC}{1000}\GC{8B83}{95EB}{1000}\GC{8B8A}{95FA}{1000}\GC{8C37}{96C3}{1000}%
\GC{8C46}{96E4}{1000}\GC{8C48}{96E7}{1000}\GC{8C50}{96F4}{1000}\GC{8C55}{96FC}{1000}\GC{8C61}{9713}{1000}%
\GC{8C6B}{9727}{1000}\GC{8CA0}{977A}{1000}\GC{8CAB}{978D}{1000}\GC{8CAC}{978E}{1000}\GC{8CB3}{9797}{1000}%
\GC{8CB4}{9798}{1000}\GC{8CB7}{979C}{1000}\GC{8CB8}{979D}{1000}\GC{8CBB}{97A1}{1000}\GC{8CBD}{97A4}{1000}%
\GC{8CC8}{97B7}{1000}\GC{8CD3}{97C8}{1000}\GC{8CDC}{97D5}{1000}\GC{8CE2}{97E0}{1000}\GC{8CE3}{97E1}{1000}%
\GC{8CE4}{97E2}{1000}\GC{8CE6}{97E5}{1000}\GC{8CEA}{97EC}{1000}\GC{8CF8}{9801}{1000}\GC{8D64}{988B}{1000}%
\GC{8D70}{98A5}{1000}\GC{8D74}{98AC}{1000}\GC{8D77}{F512}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}%
\GC{8D99}{98E5}{1000}\GC{8DA3}{98FA}{1000}\GC{8DB3}{991D}{1000}\GC{8DEF}{9972}{1000}\GC{8E1F}{99B9}{1000}%
\GC{8E35}{99DD}{1000}\GC{8E59}{9A25}{1000}\GC{8E70}{9A4F}{1000}\GC{8EAB}{9AC3}{1000}\GC{8ECA}{9B04}{1000}%
\GC{8ECD}{9B07}{1000}\GC{8EF0}{9B37}{1000}\GC{8F03}{9B4F}{1000}\GC{8F09}{9B57}{1000}\GC{8F12}{9B65}{1000}%
\GC{8F15}{9B68}{1000}\GC{8F38}{9BB0}{1000}\GC{8F3E}{9BB9}{1000}\GC{8F49}{9BD1}{1000}\GC{8FA8}{9C5B}{1000}%
\GC{8FAD}{9C61}{1000}\GC{8FAF}{9C65}{1000}\GC{8FB0}{9C68}{1000}\GC{8FB2}{9C6E}{1000}\GC{8FC2}{9C97}{1000}%
\GC{8FCE}{9CB5}{1000}\GC{8FD1}{9CBD}{1000}\GC{8FD4}{9CC7}{1000}\GC{8FFD}{9D2E}{1000}\GC{9000}{9D37}{1000}%
\GC{9010}{9D61}{1000}\GC{901A}{9D7D}{1000}\GC{901F}{9D8C}{1000}\GC{9020}{9D90}{1000}\GC{9022}{9D99}{1000}%
\GC{9023}{9D9C}{1000}\GC{902E}{9DB4}{1000}\GC{9032}{9DC0}{1000}\GC{9039}{9DD4}{1000}\GC{903E}{9DDF}{1000}%
\GC{9042}{9DEA}{1000}\GC{9047}{9DF7}{1000}\GC{904B}{9E01}{1000}\GC{904E}{9E0B}{1000}\GC{9050}{9E12}{1000}%
\GC{9053}{9E1B}{1000}\GC{9054}{9E1E}{1000}\GC{9055}{9E22}{1000}\GC{905E}{9E3B}{1000}\GC{9060}{9E3F}{1000}%
\GC{9063}{9E49}{1000}\GC{9069}{9E59}{1000}\GC{9072}{9E70}{1000}\GC{907A}{9E8A}{1000}\GC{9084}{9EA9}{1000}%
\GC{9088}{9EB4}{1000}\GC{908A}{9EB9}{1000}\GC{9091}{9ECC}{1000}\GC{90AA}{9EF0}{1000}\GC{90CE}{9F23}{1000}%
\GC{90DE}{9F3B}{1000}\GC{90E1}{9F3F}{1000}\GC{90E4}{9F44}{1000}\GC{90E8}{9F49}{1000}\GC{90FD}{9F6B}{1000}%
\GC{9109}{9F80}{1000}\GC{912D}{9FC4}{1000}\GC{914D}{A00C}{1000}\GC{9152}{A016}{1000}\GC{9187}{A089}{1000}%
\GC{91C7}{A128}{1000}\GC{91CB}{A12E}{1000}\GC{91CC}{A12F}{1000}\GC{91CD}{A130}{1000}\GC{91CF}{A132}{1000}%
\GC{91D0}{A134}{1000}\GC{91D1}{A135}{1000}\GC{91DC}{A140}{1000}\GC{921E}{A1A5}{1000}\GC{9280}{A22E}{1000}%
\GC{9285}{A236}{1000}\GC{9296}{A250}{1000}\GC{9298}{A252}{1000}\GC{92ED}{A2DF}{1000}\GC{92F8}{A2F0}{1000}%
\GC{9304}{A307}{1000}\GC{9310}{A319}{1000}\GC{9322}{A33C}{1000}\GC{932B}{A34A}{1000}\GC{932C}{A34B}{1000}%
\GC{932F}{A350}{1000}\GC{9332}{A353}{1000}\GC{937E}{A3D8}{1000}\GC{93E4}{A49E}{1000}\GC{943B}{A53D}{1000}%
\GC{9577}{A6BC}{1000}\GC{9580}{A6C8}{1000}\GC{958B}{A6D4}{1000}\GC{9592}{A6DF}{1000}\GC{9593}{A6E1}{1000}%
\GC{95A3}{A6FB}{1000}\GC{95AB}{A707}{1000}\GC{95C7}{A739}{1000}\GC{95CA}{A73F}{1000}\GC{95D5}{A754}{1000}%
\GC{95DC}{A75D}{1000}\GC{95E1}{A767}{1000}\GC{9621}{A7AD}{1000}\GC{962A}{A7B8}{1000}\GC{962C}{A7BB}{1000}%
\GC{9632}{A7C3}{1000}\GC{9644}{A7DB}{1000}\GC{964B}{A7E3}{1000}\GC{964D}{A7E7}{1000}\GC{9650}{A7EC}{1000}%
\GC{9664}{A809}{1000}\GC{9670}{A81D}{1000}\GC{967D}{A836}{1000}\GC{9684}{A843}{1000}\GC{9685}{A845}{1000}%
\GC{9686}{A847}{1000}\GC{96A7}{A881}{1000}\GC{96A8}{A884}{1000}\GC{96B1}{A897}{1000}\GC{96B8}{A8A6}{1000}%
\GC{96C0}{A8B5}{1000}\GC{96C5}{A8C0}{1000}\GC{96C6}{A8C3}{1000}\GC{96D5}{A8E0}{1000}\GC{96D6}{A8E3}{1000}%
\GC{96DC}{A8F3}{1000}\GC{96DE}{A8F8}{1000}\GC{96E2}{A901}{1000}\GC{96E3}{A903}{1000}\GC{96E8}{A909}{1000}%
\GC{96F2}{A921}{1000}\GC{96F6}{A929}{1000}\GC{96F7}{A92C}{1000}\GC{9707}{A955}{1000}\GC{9732}{A9C0}{1000}%
\GC{9751}{AA0B}{1000}\GC{9752}{AA0D}{1000}\GC{975E}{AA26}{1000}\GC{9761}{AA31}{1000}\GC{9762}{AA33}{1000}%
\GC{9763}{AA34}{1000}\GC{97D3}{AAF5}{1000}\GC{97F3}{AB33}{1000}\GC{9803}{AB53}{1000}\GC{9806}{AB57}{1000}%
\GC{9808}{AB59}{1000}\GC{9810}{AB63}{1000}\GC{9811}{AB65}{1000}\GC{9817}{AB6E}{1000}\GC{982D}{AB93}{1000}%
\GC{984C}{ABC5}{1000}\GC{9858}{ABD6}{1000}\GC{985B}{ABDB}{1000}\GC{985E}{ABE2}{1000}\GC{9867}{ABF4}{1000}%
\GC{986F}{AC01}{1000}\GC{98A8}{AC44}{1000}\GC{98DB}{ACA7}{1000}\GC{98DF}{ACAD}{1000}\GC{98EF}{ACD8}{1000}%
\GC{98F1}{ACDE}{1000}\GC{990A}{AD1B}{1000}\GC{9918}{AD3F}{1000}\GC{9996}{AE42}{1000}\GC{99AC}{AE74}{1000}%
\GC{99AE}{AE76}{1000}\GC{99D1}{AEA7}{1000}\GC{9A0E}{AF09}{1000}\GC{9A57}{AF95}{1000}\GC{9AA8}{AFFD}{1000}%
\GC{9AC0}{B044}{1000}\GC{9AD4}{B07C}{1000}\GC{9AD8}{B089}{1000}\GC{9B34}{B150}{1000}\GC{9B4F}{B194}{1000}%
\GC{9B5A}{B1B0}{1000}\GC{9B6F}{B1D0}{1000}\GC{9CE5}{B401}{1000}\GC{9CEC}{B409}{1000}\GC{9D08}{B42F}{1000}%
\GC{9DC4}{B565}{1000}\GC{9E7D}{B678}{1000}\GC{9E7F}{B67C}{1000}\GC{9E84}{B68C}{1000}\GC{9EA4}{B6EC}{1000}%
\GC{9EA5}{B6EE}{1000}\GC{9EBB}{B72B}{1000}\GC{9EC3}{B741}{1000}\GC{9EC4}{B742}{1000}\GC{9ED1}{B760}{1000}%
\GC{9EF7}{B7B0}{1000}\GC{9F08}{B7DB}{1000}\GC{9F20}{B808}{1000}\GC{9F3B}{F614}{1000}\GC{9F4A}{B868}{1000}%
\GC{9F4B}{B86C}{1000}\GC{9FA0}{B931}{1000}\GC{FF01}{E65F}{1000}\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}%
\GC{FF1B}{E679}{1000}\GC{FF1F}{E67D}{1000}\GC{203C9}{E850}{1000}%
\GlyphSourceBegin{TC}{3}{PWDYWK+Jigmo2}{0 -120 1000 880}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
8 beginbfchar
<0001> <D846DE0B>
<0002> <D857DCD1>
<0003> <D857DFC4>
<0004> <D85ADCF1>
<0005> <D865DD16>
<0006> <D86CDF87>
<0007> <D871DD82>
<0008> <D87ADF90>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{21A0B}{0001}{1000}%
\GC{25CD1}{0002}{1000}%
\GC{25FC4}{0003}{1000}%
\GC{268F1}{0004}{1000}%
\GC{29516}{0005}{1000}%
\GC{2B387}{0006}{1000}%
\GC{2C582}{0007}{1000}%
\GC{2EB90}{0008}{1000}%

\GlyphSourceBegin{TCB}{0}{JPYHDE+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<2527> <4E00>
<252C> <4E03>
<2532> <4E09>
<2536> <4E0D>
<2575> <4E38>
<25A0> <4E58>
<25A6> <4E5D>
<25E5> <4E8C>
<25EE> <4E92>
<25F0> <4E94>
<261B> <4EAD>
<2633> <4EBA>
<2647> <4ECA>
<266B> <4EE4>
<2843> <501F>
<2886> <5047>
<2945> <50AD>
<29AF> <50E6>
<2A99> <5169>
<2AA0> <516B>
<2AA5> <516D>
<2B8D> <5206>
<2BA2> <5217>
<2C28> <526F>
<2C57> <5289>
<2C7C> <529F>
<2D8D> <5341>
<2D96> <534A>
<2DD5> <5377>
<2E0C> <539F>
<2E7C> <53E5>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2F39> <5468>
<3342> <56DB>
<339F> <5713>
<33A3> <5716>
<33C2> <572D>
<33C6> <5730>
<33E5> <5747>
<3468> <57A3>
<34A0> <57CE>
<34FD> <5805>
<352C> <5822>
<3601> <589F>
<364C> <58CD>
<365A> <58D4>
<367C> <58E4>
<36EC> <592A>
<378D> <5982>
<3BEC> <5B50>
<3C73> <5B9A>
<3C75> <5B9B>
<3CB2> <5BB9>
<3CC9> <5BC6>
<3D0E> <5BE6>
<3D62> <5C11>
<419E> <5E42>
<41EE> <5E73>
<41F3> <5E76>
<4222> <5E8F>
<428E> <5EC9>
<42CD> <5EE3>
<4353> <5F26>
<4356> <5F27>
<441A> <5F91>
<442D> <5F9E>
<4433> <5FA1>
<443B> <5FA7>
<4467> <5FBD>
<4578> <606F>
<48B4> <6240>
<4B7C> <640D>
<4E1B> <6578>
<4E88> <65B9>
<5085> <66F0>
<5087> <66F2>
<50B3> <6709>
<50F9> <6731>
<5365> <68CA>
<582D> <6B63>
<58E0> <6BCD>
<599E> <6C42>
<59CC> <6C60>
<5A77> <6CD5>
<5A97> <6CE8>
<5C24> <6DF1>
<5C61> <6E1B>
<5C6B> <6E20>
<5D38> <6E9D>
<6488> <725F>
<6665> <7387>
<6840> <74B0>
<690A> <750D>
<694D> <7530>
<69AE> <7570>
<6C23> <76C8>
endbfchar
77 beginbfchar
<6C27> <76CA>
<6C51> <76E4>
<6C62> <76EE>
<6C6C> <76F4>
<6DEB> <77E2>
<7111> <79BE>
<7124> <79C9>
<7182> <7A05>
<720A> <7A4D>
<726D> <7A7F>
<7331> <7ACB>
<7358> <7AE0>
<7364> <7AE5>
<73EF> <7B2C>
<7424> <7B49>
<74C2> <7B95>
<74C6> <7B97>
<76A5> <7C73>
<76FB> <7C9F>
<7732> <7CBA>
<77B4> <7CF2>
<77B6> <7CF3>
<77DB> <7D04>
<781B> <7D20>
<7859> <7D42>
<78B7> <7D72>
<78F9> <7D93>
<7933> <7DAD>
<7A07> <7E11>
<7C47> <7F6E>
<7C6E> <7F83>
<7CAE> <7FA8>
<7CAF> <7FA9>
<7EBB> <80A1>
<8147> <81D1>
<834D> <82BB>
<8476> <8345>
<85F2> <83FD>
<87D1> <84CB>
<8F04> <884C>
<8F0F> <8853>
<8F2E> <8868>
<8F40> <8870>
<8FA6> <88A4>
<922F> <89DA>
<93F7> <8AB2>
<95BC> <8B70>
<977A> <8CA0>
<991D> <8DB3>
<9BB0> <8F38>
<9CC7> <8FD4>
<9D7D> <901A>
<9E59> <9069>
<9ECC> <9091>
<9EF0> <90AA>
<A319> <9310>
<A33C> <9322>
<A353> <9332>
<A6D4> <958B>
<A809> <9664>
<A836> <967D>
<A843> <9684>
<A845> <9685>
<AA0B> <9751>
<AB33> <97F3>
<ACD8> <98EF>
<AE74> <99AC>
<B089> <9AD8>
<B6EE> <9EA5>
<B72B> <9EBB>
<B741> <9EC3>
<B7DB> <9F08>
<B868> <9F4A>
<F18C> <5835>
<F402> <77E9>
<F414> <7A0B>
<F46D> <8017>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{4E00}{2527}{1000}\GC{4E03}{252C}{1000}\GC{4E09}{2532}{1000}%
\GC{4E0D}{2536}{1000}\GC{4E38}{2575}{1000}\GC{4E58}{25A0}{1000}\GC{4E5D}{25A6}{1000}\GC{4E8C}{25E5}{1000}%
\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4EAD}{261B}{1000}\GC{4EBA}{2633}{1000}\GC{4ECA}{2647}{1000}%
\GC{4EE4}{266B}{1000}\GC{501F}{2843}{1000}\GC{5047}{2886}{1000}\GC{50AD}{2945}{1000}\GC{50E6}{29AF}{1000}%
\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}\GC{516D}{2AA5}{1000}\GC{5206}{2B8D}{1000}\GC{5217}{2BA2}{1000}%
\GC{526F}{2C28}{1000}\GC{5289}{2C57}{1000}\GC{529F}{2C7C}{1000}\GC{5341}{2D8D}{1000}\GC{534A}{2D96}{1000}%
\GC{5377}{2DD5}{1000}\GC{539F}{2E0C}{1000}\GC{53E5}{2E7C}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}%
\GC{540D}{2EAC}{1000}\GC{5468}{2F39}{1000}\GC{56DB}{3342}{1000}\GC{5713}{339F}{1000}\GC{5716}{33A3}{1000}%
\GC{572D}{33C2}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{57A3}{3468}{1000}\GC{57CE}{34A0}{1000}%
\GC{5805}{34FD}{1000}\GC{5822}{352C}{1000}\GC{5835}{F18C}{1000}\GC{589F}{3601}{1000}\GC{58CD}{364C}{1000}%
\GC{58D4}{365A}{1000}\GC{58E4}{367C}{1000}\GC{592A}{36EC}{1000}\GC{5982}{378D}{1000}\GC{5B50}{3BEC}{1000}%
\GC{5B9A}{3C73}{1000}\GC{5B9B}{3C75}{1000}\GC{5BB9}{3CB2}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BE6}{3D0E}{1000}%
\GC{5C11}{3D62}{1000}\GC{5E42}{419E}{1000}\GC{5E73}{41EE}{1000}\GC{5E76}{41F3}{1000}\GC{5E8F}{4222}{1000}%
\GC{5EC9}{428E}{1000}\GC{5EE3}{42CD}{1000}\GC{5F26}{4353}{1000}\GC{5F27}{4356}{1000}\GC{5F91}{441A}{1000}%
\GC{5F9E}{442D}{1000}\GC{5FA1}{4433}{1000}\GC{5FA7}{443B}{1000}\GC{5FBD}{4467}{1000}\GC{606F}{4578}{1000}%
\GC{6240}{48B4}{1000}\GC{640D}{4B7C}{1000}\GC{6578}{4E1B}{1000}\GC{65B9}{4E88}{1000}\GC{66F0}{5085}{1000}%
\GC{66F2}{5087}{1000}\GC{6709}{50B3}{1000}\GC{6731}{50F9}{1000}\GC{68CA}{5365}{1000}\GC{6B63}{582D}{1000}%
\GC{6BCD}{58E0}{1000}\GC{6C42}{599E}{1000}\GC{6C60}{59CC}{1000}\GC{6CD5}{5A77}{1000}\GC{6CE8}{5A97}{1000}%
\GC{6DF1}{5C24}{1000}\GC{6E1B}{5C61}{1000}\GC{6E20}{5C6B}{1000}\GC{6E9D}{5D38}{1000}\GC{725F}{6488}{1000}%
\GC{7387}{6665}{1000}\GC{74B0}{6840}{1000}\GC{750D}{690A}{1000}\GC{7530}{694D}{1000}\GC{7570}{69AE}{1000}%
\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}\GC{76E4}{6C51}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}%
\GC{77E2}{6DEB}{1000}\GC{77E9}{F402}{1000}\GC{79BE}{7111}{1000}\GC{79C9}{7124}{1000}\GC{7A05}{7182}{1000}%
\GC{7A0B}{F414}{1000}\GC{7A4D}{720A}{1000}\GC{7A7F}{726D}{1000}\GC{7ACB}{7331}{1000}\GC{7AE0}{7358}{1000}%
\GC{7AE5}{7364}{1000}\GC{7B2C}{73EF}{1000}\GC{7B49}{7424}{1000}\GC{7B95}{74C2}{1000}\GC{7B97}{74C6}{1000}%
\GC{7C73}{76A5}{1000}\GC{7C9F}{76FB}{1000}\GC{7CBA}{7732}{1000}\GC{7CF2}{77B4}{1000}\GC{7CF3}{77B6}{1000}%
\GC{7D04}{77DB}{1000}\GC{7D20}{781B}{1000}\GC{7D42}{7859}{1000}\GC{7D72}{78B7}{1000}\GC{7D93}{78F9}{1000}%
\GC{7DAD}{7933}{1000}\GC{7E11}{7A07}{1000}\GC{7F6E}{7C47}{1000}\GC{7F83}{7C6E}{1000}\GC{7FA8}{7CAE}{1000}%
\GC{7FA9}{7CAF}{1000}\GC{8017}{F46D}{1000}\GC{80A1}{7EBB}{1000}\GC{81D1}{8147}{1000}\GC{82BB}{834D}{1000}%
\GC{8345}{8476}{1000}\GC{83FD}{85F2}{1000}\GC{84CB}{87D1}{1000}\GC{884C}{8F04}{1000}\GC{8853}{8F0F}{1000}%
\GC{8868}{8F2E}{1000}\GC{8870}{8F40}{1000}\GC{88A4}{8FA6}{1000}\GC{89DA}{922F}{1000}\GC{8AB2}{93F7}{1000}%
\GC{8B70}{95BC}{1000}\GC{8CA0}{977A}{1000}\GC{8DB3}{991D}{1000}\GC{8F38}{9BB0}{1000}\GC{8FD4}{9CC7}{1000}%
\GC{901A}{9D7D}{1000}\GC{9069}{9E59}{1000}\GC{9091}{9ECC}{1000}\GC{90AA}{9EF0}{1000}\GC{9310}{A319}{1000}%
\GC{9322}{A33C}{1000}\GC{9332}{A353}{1000}\GC{958B}{A6D4}{1000}\GC{9664}{A809}{1000}\GC{967D}{A836}{1000}%
\GC{9684}{A843}{1000}\GC{9685}{A845}{1000}\GC{9751}{AA0B}{1000}\GC{97F3}{AB33}{1000}\GC{98EF}{ACD8}{1000}%
\GC{99AC}{AE74}{1000}\GC{9AD8}{B089}{1000}\GC{9EA5}{B6EE}{1000}\GC{9EBB}{B72B}{1000}\GC{9EC3}{B741}{1000}%
\GC{9F08}{B7DB}{1000}\GC{9F4A}{B868}{1000}%

\usepackage{bookmark}
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={The Nine Chapters on the Mathematical Art (Jiuzhang suanshu). Chinese text and English AI translation},pdfsubject={九章算術. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Anonymous, with the commentary of Liu Hui and the annotations of Li Chunfeng and others},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\BookName}{jiuzhang-zh-en-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}PART\hfill PAGE}\par\vskip 6pt\Rule}
\newcommand{\TFill}{\vfil}
\newcommand{\TRow}[3]{\par\TFill\noindent\hbox to\linewidth{\parbox[t]{.2\linewidth}{\raggedright\Go{ch-#1}{\large\strut #2}}\parbox[t]{.68\linewidth}{\raggedright\Go{ch-#1}{\large\strut #3\strut}}\hfill{\sffamily\bfseries\Go{ch-#1}{\PageFor{ch-#1}}}}\par\TFill\Rule}
\newcommand{\ARow}[2]{\par\TFill\noindent\hbox to\linewidth{\hskip .2\linewidth\Go{#1}{#2}\hfil{\sffamily\bfseries\Go{#1}{\PageFor{#1}}}}\par\TFill\Rule}
\newcommand{\PRow}[3]{\par\vskip 2.2pt\noindent\hbox to\linewidth{\hskip.2\linewidth\parbox[t]{.17\linewidth}{\raggedright\Go{pr-#1}{\strut#2}}\parbox[t]{.55\linewidth}{\raggedright\Go{pr-#1}{\strut#3\strut}}\hfill{\sffamily\small\Go{pr-#1}{\PageFor{pr-#1}}}}\par}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\thepage}\par}
\newmarks\PlaceMarks \newmarks\ChapterMarks
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries The Nine Chapters}\quad\firstmarks\ChapterMarks\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}}\kern4pt\Rule}\endgroup}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries The Nine Chapters}\quad\textcolor{Ink}{Editorial appendix}\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\ZhSize}{\fontsize{12}{19.5}\selectfont}
\newcommand{\zhsmall}{\fontsize{10.3}{19.5}\selectfont\color{black!75}\NoteGroup}
\newcommand{\EnSize}{\fontsize{10.4}{13.6}\selectfont}
\newcommand{\UnitNo}[2]{\leavevmode\AtKey{u-#1}\llap{\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 8pt}}
\newcommand{\Chapter}[5]{\clearpage\marks\ChapterMarks{\unexpanded{#5}}{\noindent\Drop{ch-#1}{1}{#4}{\fontsize{21}{27}\selectfont\color{Ink}\textbf{#2}\par}\nobreak\vskip 3pt\noindent{\LARGE\color{Ink}\raggedright #3\par}}\nobreak\vskip 7pt\Rule\nobreak\vskip 9pt\relax}
\newcommand{\UnitMark}[2]{}
\newcommand{\Unit}[4]{\par\addvspace{15pt plus 4pt minus 2pt}\Needspace{5\baselineskip}\noindent\UnitNo{#1}{#2}{\ZhSize\ignorespaces #3\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #4\par}}
\newcommand{\UnitHead}[4]{\par\addvspace{20pt plus 4pt minus 2pt}\Needspace{8\baselineskip}\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}
\newcommand{\UnitEnd}[4]{\par\nobreak\vskip 16pt plus 4pt minus 4pt\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}

\newcommand{\ProblemMark}{}
\newcommand{\Diagram}[2]{\par\nobreak\vskip 9pt plus 2pt\noindent\hbox to\linewidth{\hfil #1\hfil}\par\nobreak\vskip 5pt{\centering\small\interlinepenalty10000\leavevmode\color{Ink}#2\par}\vskip 4pt plus 2pt}
\newcommand{\Pinyin}[2]{\mbox{\pdfliteral direct{/Span<</ActualText<#1>>>BDC}#2\pdfliteral direct{EMC}}}
\newcommand{\GlossHead}[1]{\par\addvspace{15pt}\Needspace{8\baselineskip}\noindent{\large\color{Ink}#1}\par\nobreak\vskip 5pt\Rule\nobreak\vskip 5pt}
\newcommand{\GlossSep}{\hskip .5em plus .1em}
\newcommand{\TermRow}[7]{\par\Needspace{3\baselineskip}\noindent\hbox to\linewidth{%
 \parbox[t]{.27\linewidth}{\raggedright\strut{\fontsize{12.6}{17.5}\selectfont\color{Ink}\textbf{#2}}\par\vskip 1pt{\small\itshape #3}\strut}\hfil
 \parbox[t]{.42\linewidth}{\raggedright\strut #4\ifx\relax#5\relax\else\par\vskip 1pt{\small\color{black!75}#5}\fi\strut}\hfil
 \parbox[t]{.27\linewidth}{\raggedright\strut{\small #6}\par\vskip 1pt{\footnotesize\color{black!75}#7}\strut}}\par\nobreak\vskip 3pt\Rule\vskip 4pt}
\newcommand{\SlipLine}[4]{\par\vskip1.2pt\noindent\hbox to\linewidth{\parbox[t]{.075\linewidth}{\raggedright\strut #1}\hfil\parbox[t]{.255\linewidth}{\raggedright\strut #2\strut}\hfil\parbox[t]{.235\linewidth}{\raggedright\strut #3\strut}\hfil\parbox[t]{.405\linewidth}{\raggedright\strut #4\strut}}}

\newcount\RodPlace \newdimen\RodU \RodU=.21em
\newcommand{\RodStroke}[4]{\hbox to 0pt{\kern#1\vrule width #3 height\dimexpr#2+#4\relax depth-#2\hss}}
\newcommand{\RodUp}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodA1\or\RodA2\or\RodA3\or\RodA4\or\RodA5\or\RodB1\or\RodB2\or\RodB3\or\RodB4\fi\hss}}
\newcommand{\RodA}[1]{\hbox to\dimexpr#1\RodU-.6\RodU\relax{\RodLoop{#1}{0}{0pt}{5.4\RodU}}}
\newcommand{\RodB}[1]{\hbox to 3.6\RodU{\RodStroke{0pt}{4.95\RodU}{3.6\RodU}{.45\RodU}\kern\dimexpr1.8\RodU-.5\dimexpr#1\RodU-.6\RodU\relax\relax\RodLoop{#1}{0}{0pt}{4.95\RodU}}}
\newcommand{\RodLoop}[4]{\ifnum#2<#1\relax\RodStroke{\dimexpr#2\RodU\relax}{#3}{.42\RodU}{#4}\expandafter\RodLoop\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}{#3}{#4}\fi}
\newcommand{\RodFlat}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodC1\or\RodC2\or\RodC3\or\RodC4\or\RodC5\or\RodD1\or\RodD2\or\RodD3\or\RodD4\fi\hss}}
\newcommand{\RodC}[1]{\hbox to 5\RodU{\RodPile{#1}{0}}}
\newcommand{\RodD}[1]{\hbox to 5\RodU{\RodStroke{2.29\RodU}{\dimexpr#1\RodU-.58\RodU\relax}{.42\RodU}{\dimexpr5.98\RodU-#1\RodU\relax}\RodPile{#1}{0}}}
\newcommand{\RodPile}[2]{\ifnum#2<#1\relax\RodStroke{0pt}{\dimexpr#2\RodU\relax}{5\RodU}{.42\RodU}\expandafter\RodPile\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}\fi}
\makeatletter
\newcommand{\Rods}[1]{\mbox{\RodPlace=0\relax\@tfor\Rod@d:=#1\do{\advance\RodPlace1\relax}\@tfor\Rod@d:=#1\do{\advance\RodPlace-1\relax\ifodd\RodPlace\RodFlat{\Rod@d}\else\RodUp{\Rod@d}\fi}}}
\makeatother
\GlyphFace{TC}
\begin{document}
\Drop{cover}{0}{The Nine Chapters on the Mathematical Art}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}Commentary of 263}\par
\vspace*{15mm}
\noindent{\Large\color{Ink}\raggedright Anonymous, with the commentary of Liu Hui and the annotations of Li Chunfeng and others\par}
\vskip 7mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright\hyphenpenalty=10000 The Nine Chapters on the Mathematical Art\par}
\vskip 6mm
\noindent{\fontsize{27}{34}\selectfont\color{Ink}\textbf{九章算術}\quad{\Large\itshape Jiuzhang suanshu}\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large\raggedright Areas, proportions, roots, volumes, too much and not enough, systems of linear equations with positive and negative numbers, and right triangles.\par}
\vskip 14mm
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule\vskip 13pt
\noindent\Go{ch-1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont Chinese text and English translation}\kern 5pt\hbox{\large\color{Ink}The whole work, passage by passage}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{ch-1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule
\vskip 14mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt\large\raggedright\Go{list}{All parts of the work}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt\large\raggedright
\Go{glossary}{Chinese--English Glossary}\par\smallskip
\Go{measures}{Measures and Numbers}\par\smallskip
\Go{voice}{Older English and Ours}\par\smallskip
\Go{edition}{Text, Sources, and Credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.93\linewidth}\raggedright\small The Chinese is set in traditional characters with modern punctuation; the old commentaries are in smaller print. The translation gives them in square brackets with their author. The numbers in the margin are those of the edition's data files.\par\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list}{0}{Contents}
\Banner{CONTENTS}{The Nine Chapters on the Mathematical Art}
\THead
\TRow{1}{序}{Liu Hui's Preface}
\TRow{2}{目録}{Table of Contents}
\TRow{3}{卷第一}{Volume 1. Rectangular Fields (\emph{fangtian})}
\TRow{4}{卷第二}{Volume 2. Millet and Hulled Grain (\emph{sumi})}
\TRow{5}{卷第三}{Volume 3. Sharing by Grades (\emph{cuifen})}
\TRow{6}{卷第四}{Volume 4. Small Width (\emph{shaoguang})}
\TRow{7}{卷第五}{Volume 5. Assessing Labor (\emph{shanggong})}
\TRow{8}{卷第六}{Volume 6. Fair Transport (\emph{junshu})}
\TRow{9}{卷第七}{Volume 7. Too Much and Not Enough (\emph{ying buzu})}
\TRow{10}{卷第八}{Volume 8. Measures Side by Side (\emph{fangcheng})}
\TRow{11}{卷第九}{Volume 9. Base and Altitude (\emph{gougu})}
\ARow{glossary}{Chinese--English Glossary}
\ARow{measures}{Measures and Numbers}
\ARow{voice}{Older English and Ours}
\ARow{edition}{Text, Sources, and Credits}
\ContentsFoot\clearpage

\pagestyle{reading}
\Chapter{1}{序}{Liu Hui's Preface}{Liu Hui’s Preface}{Liu Hui's Preface}
\UnitHead{jiuzhang-001.1}{1.1}{劉徽《九章算術注》原序}{Original Preface to Liu Hui's Commentary on the Nine Chapters on the Mathematical Art}
\Unit{jiuzhang-001.2}{1.2}{昔在包犧氏始畫八卦，以通神明之德，以𩔖萬物之情，作九九之術，以合六爻之變。曁於黃帝神而化之，引而伸之，於是建歷紀，協律呂，用稽道原，然後兩儀四象精微之氣可得而效焉。記稱隸首作數，其詳未之聞也。按周公制禮而有九數，九數之流，則《九章》是矣。往者暴秦焚書，經術散壞。自時厥後，漢北平侯張蒼、大司農中丞耿壽昌皆以善算命世。蒼等因舊文之遺殘，各稱刪補。故校其目則與古或異，而所論者多近語也。}{Long ago Baoxi first drew the eight trigrams to get through to the bright and unseen powers at work in all things, and to sort the ten thousand things by what they are really like. He made the method of the nine nines to match the changes of the six lines of the hexagram. Then the Yellow Emperor transformed it with wondrous skill, drawing it out and extending it. He established the calendrical cycles and brought the pitch pipes into harmony, using them to trace the Way to its source. Only then could the qi of the two modes and the four images, fine and subtle as it is, be caught in a likeness. The records say that Li Shou invented numbers, but I have not heard the particulars. I note that when the Duke of Zhou established the rites, there were the nine kinds of calculation. The \emph{Nine Chapters} is what has come down from those nine kinds of calculation. In former times the brutal Qin burned the books, and classical learning was scattered and fell into ruin. After that, under the Han, Zhang Cang, Marquis of Beiping, and Geng Shouchang, Deputy to the Grand Minister of Agriculture, both made a name in their age for their skill in calculation. Cang and the others worked from what remained of the old text, and each said that he had made cuts and additions. So when we compare the headings, some differ from the old ones, and much of the discussion is in more recent language.}
\Unit{jiuzhang-001.3}{1.3}{徽幼習《九章》，長再詳覽。觀陰陽之割裂，總算術之根源，探𦣱之暇，遂悟其意。是以敢竭頑魯，采其所見，爲之作注。事類相推，各有攸歸，故枝條雖分而同本𠏉者，知發其一端而已。又所析理以辭，解體用圖，庶亦約而能周，通而不黷，覽之者思過半矣。}{I studied the \emph{Nine Chapters} as a child. When I grew up, I went over it carefully again. I looked at how yin and yang are cut apart, gathered together the roots of the methods of calculation, and in my spare time, probing what lay hidden, came at last to see what it meant. So I have dared to use my dull wits to the full, gather what I found, and write a commentary on it. Cases of the same kind can be worked out from one another, and each has its place. So where the branches diverge but share the same root and trunk, I know to bring out just one starting point. I also use words to disentangle the reasoning and diagrams to take the figures apart. I hope to be brief yet thorough, clear without belaboring the matter, so that those who read it will have more than half the thinking done for them.}
\Unit{jiuzhang-001.4}{1.4}{且算在六藝，古者以賓興賢能，教習國子。雖曰九數，其能窮纖入微，探測無方。至於以法相傳，亦猶規矩度量可得而共，非特難爲也。當今好之者寡，故世雖多通才逹學，而未必能綜於此耳。}{Calculation, moreover, is one of the six arts. In ancient times it was used to honor and advance the worthy and able and to teach the sons of the nobility. Though we speak of nine kinds of calculation, they can follow the finest details to the end, penetrate what is subtle, and probe and measure without limit. As for handing calculation on by rules, they can be shared just like compasses and gnomons and measures of length and capacity. It is not particularly hard to do. Few people care for it today. So for all the people of wide talent and broad learning in the world, it does not follow that they have a command of this.}
\Unit{jiuzhang-001.5}{1.5}{《周官》大司徒職：夏至日中立八尺之表，其景尺有五寸，謂之地中。說云：「南戴日下萬五千里。」夫云爾者，以術推之。按《九章》立四表望遠及因木望山之術，皆端旁互見，無有超邈若斯之類。然則蒼等爲術，猶未足以博盡羣數也。}{In the \emph{Offices of Zhou}, under the duties of the Grand Minister of Education: at noon on the summer solstice, set up a gnomon of 8 chi. Where its shadow is 1 chi 5 cun, that is called the center of the earth. The explanation says, ``Directly beneath the sun to the south is 15,000 li away.'' Now, when they say this, they work it out by a method. I look at the methods in the \emph{Nine Chapters} for setting up four poles to sight into the distance and for using a tree to sight a mountain. All of them have front and side in view of each other, and there is nothing of this vastly remote sort. So the methods Cang and the others made were still not enough to cover and exhaust all the kinds of numbers.}
\Unit{jiuzhang-001.6}{1.6}{徽㝷九數有重差之名，原其指趣，乃所以施於此也。凡望極高、測絕深而兼知其遠者，必用重差、句股，則必以重差爲率，故曰重差也。}{I, Hui, traced the name double difference in the nine kinds of calculation and went back to what it was meant for. This is just where it applies. In every case where you sight extreme heights or measure unfathomable depths while also finding their distance, you must use double difference and base-and-altitude, and you must take the double difference as the rate. That is why it is called double difference.}
\Unit{jiuzhang-001.7}{1.7}{立兩表於洛陽之城，令高八尺，南北各盡平地，同日度其正中之時。以景差爲法，表高乘表閒爲實，實如法而一，所得加表高，卽日去地也。以南表之景乘表閒爲實，實如法而一，卽爲從南表至南戴日下也。以南戴日下及日去地爲句股，爲之求弦，卽日去人也。以徑寸之筩南望日，日滿筩空，則定筩之長短以爲股率，以筩徑爲句率，日去人之數爲大股，大股之句卽日徑也。}{Set up two gnomons at the city of Luoyang, making them 8 chi high, stretching south and north each as far as the level ground goes, and measure them on the same day at exact noon. Take the difference of the shadows as the divisor, and multiply the gnomon height by the distance between the gnomons as the dividend. Divide the dividend by the divisor, and add the gnomon height to what you get. That is the distance from the sun to the earth. Multiply the shadow of the southern gnomon by the distance between the gnomons as the dividend, and divide the dividend by the divisor. That is the distance from the southern gnomon to the place directly beneath the sun to the south. Take the distance to the place directly beneath the sun to the south and the distance from the sun to the earth as base and altitude, and find their hypotenuse. That is the distance from the sun to the person. Sight the sun to the south through a bamboo tube of diameter 1 cun. When the sun fills the opening of the tube, fix the length of the tube as the altitude rate, take the diameter of the tube as the base rate, and take the number for the distance from the sun to the person as the large altitude. The base of the large altitude is the diameter of the sun.}
\Unit{jiuzhang-001.8}{1.8}{雖天圓穹之象猶曰可度，又况泰山之高與江海之廣哉！徽以爲今之史籍且畧舉天地之物，考論厥數，載之於志，以闡世術之美。輒造重差，并爲注解，以究古人之意，綴於句股之下。度高者重表，測深者累矩，孤離者三望，離而又旁求者四望。觸類而長之，則雖幽遐詭伏，靡所不入。博物君子，詳而覽焉。}{Even the shape of heaven's round vault, we can say, can be measured; how much more so the height of Mount Tai and the breadth of rivers and seas! I think the histories of our day should at least give a brief account of things in heaven and on earth, examine and discuss their numbers, and set them down in the treatises to bring out the beauty of the methods of our age. I have ventured to devise double differences and to write a commentary explaining them, to get to the bottom of what the ancients meant. I append them below Base and Altitude. To measure heights, use paired poles; to measure depths, use gnomons one above the other; for something isolated at a distance, take 3 sightings; for something at a distance that one must also locate to the side, take 4 sightings. Extend the methods as you come upon similar cases, and then, however hidden and remote, strange and concealed a thing may be, there is nowhere they cannot reach. Gentlemen of wide learning, read this closely.}
\Chapter{2}{目録}{Table of Contents}{Table of Contents}{Table of Contents}
\Unit{jiuzhang-002.2}{2.2}{目錄{\zhsmall 附}}{Contents [Contents note: Appended]}
\Unit{jiuzhang-002.3}{2.3}{方田第一{\zhsmall 凡三十八問，補圖二}}{Rectangular Fields, First [Contents note: 38 problems in all, 2 supplied diagrams]}
\Unit{jiuzhang-002.4}{2.4}{粟米第二{\zhsmall 凡四十六問}}{Millet and Hulled Grain, Second [Contents note: 46 problems in all]}
\Unit{jiuzhang-002.5}{2.5}{衰分第三{\zhsmall 凡二十問}}{Sharing by Grades, Third [Contents note: 20 problems in all]}
\Unit{jiuzhang-002.6}{2.6}{少廣第四{\zhsmall 凡二十四問，補圖一}}{Small Width, Fourth [Contents note: 24 problems in all, 1 supplied diagram]}
\Unit{jiuzhang-002.7}{2.7}{商功第五{\zhsmall 凡二十八問}}{Assessing Labor, Fifth [Contents note: 28 problems in all]}
\Unit{jiuzhang-002.8}{2.8}{均輸第六{\zhsmall 凡二十八問}}{Fair Transport, Sixth [Contents note: 28 problems in all]}
\Unit{jiuzhang-002.9}{2.9}{盈不足第七{\zhsmall 凡二十問}}{Too Much and Not Enough, Seventh [Contents note: 20 problems in all]}
\Unit{jiuzhang-002.10}{2.10}{方程第八{\zhsmall 凡十八問}}{Measures Side by Side, Eighth [Contents note: 18 problems in all]}
\Unit{jiuzhang-002.11}{2.11}{句股第九{\zhsmall 凡二十四問，補圖十}}{Base and Altitude, Ninth [Contents note: 24 problems in all, 10 supplied diagrams]}
\UnitEnd{jiuzhang-002.12}{2.12}{音義第十}{Pronunciations and Meanings, Tenth}
\Chapter{3}{卷第一}{Volume 1. Rectangular Fields (\emph{fangtian})}{Volume 1. Rectangular Fields (fangtian)}{Volume 1. Rectangular Fields (\emph{fangtian})}
\Unit{jiuzhang-003.1}{3.1}{九章算術卷第一{\zhsmall 算經十書之二} 魏劉徽注 唐朝議大夫行太史令上輕車都尉臣李淳風等奉勅注釋}{The Nine Chapters on the Mathematical Art, Scroll 1 [Series note: Second of the \emph{Ten Mathematical Classics}] With commentary by Liu Hui of Wei. Commented and explained by imperial command by Your servant Li Chunfeng of Tang, Grand Master for Court Discussion, Acting Grand Astrologer, and Supreme Commandant of Light Chariots, and his colleagues}
\Unit{jiuzhang-003.2}{3.2}{方田{\zhsmall 以御田疇界域}}{Rectangular Fields [Liu Hui: To manage fields and plots, boundaries and tracts]}
\Unit{jiuzhang-003.3}{3.3}{今有田廣十五步，從十六步。問：爲田幾何？荅曰：一畝。}{Suppose there is a field of breadth 15 bu and length 16 bu. Question: How large a field does it make? Answer: 1 mu.}
\Unit{jiuzhang-003.4}{3.4}{又有田廣十二步，從十四步。問：爲田幾何？荅曰：一百六十八步。{\zhsmall 圖：從十四，廣十二。}}{Again, there is a field of breadth 12 bu and length 14 bu. Question: How large a field does it make? Answer: 168 bu. [Liu Hui: Diagram: length 14, breadth 12.]}
\Unit{jiuzhang-003.5}{3.5}{方田 術曰：廣從步數相乘得積步。{\zhsmall 此積謂田羃。凡廣從相乘謂之羃。 臣淳風等謹按：經云「廣從相乘得積步」，注云「廣從相乘謂之羃」。觀斯注意，積羃義同。以理推之，固當不爾。何則？羃是方靣單布之名，積乃衆數聚居之稱。循名責實，二者全殊；雖欲同之，竊恐不可。今以凡言羃者，據廣從之一方；其言積者，舉衆步之都數。經云「相乘得積步」，卽是都數之明文；注云「謂之爲羃」，全乖積步之本意。此注前云「積謂田羃」，於理得通；復云「謂之爲羃」，䌓而不當。今者注釋，存善去非，略爲科𥳑，遺諸後學。}}{Rectangular Fields. Method: Multiply the numbers of bu in breadth and length together to get the product in bu. [Liu Hui: This product means the area of the field. In every case, multiplying breadth and length together is called area. Your servant Chunfeng and his colleagues respectfully note: The classic says, ``Multiply breadth and length together to get the product in bu,'' and the commentary says, ``Multiplying breadth and length together is called area.'' To judge by what this commentary means, product and area have the same sense. If we reason it out, that surely cannot be so. Why? Area is the name for a rectangular surface laid out as a single sheet, while product is the term for many numbers gathered together. Hold each name to what it actually is, and the two are completely different. Even if someone wanted to equate them, we humbly fear it cannot be done. Now, whenever we speak of area, it rests on the single rectangle of breadth and length. When we speak of product, it gives the total count of all the bu. The classic says, ``Multiply together to get the product in bu,'' and that explicitly states the total count. The commentary says, ``is called area,'' and that goes completely against the original meaning of product in bu. Earlier this commentary said, ``The product means the area of the field,'' and that makes sense in principle. Saying again, ``is called area,'' is wordy and out of place. In our commentary and explanation today, we keep what is good and drop what is wrong, sifting the text briefly to leave it for later scholars.]}
\Unit{jiuzhang-003.6}{3.6}{以畝法二百四十步除之，卽畝數。百畝爲一頃。{\zhsmall 臣淳風等謹按：此爲篇端，故特舉頃、畝二法。餘術不復言者，從此可知。一畝之田，廣十五步，從而疏之，令爲十五行，卽每行廣一步而從十六步；又横而截之，令爲十六行，卽毎行廣一步而從十五步。此卽從疏横截之步，各自爲方，凡有二百四十步，爲一畝之地，步數正同。以此言之，卽廣從相乘得積步，驗矣。二百四十步者，畝法也；百畝者，頃法也。故以除之，卽得。}}{Divide by the mu divisor of 240 bu, and that is the number of mu. 100 mu make 1 qing. [Your servant Chunfeng and his colleagues respectfully note: This is the start of the chapter, so it specifically gives the two divisors for qing and mu. The rest of the methods do not mention them again because they can be known from here. Take a field of 1 mu, with breadth 15 bu. Split it lengthwise into 15 strips, and each strip has breadth 1 bu and length 16 bu. Cut it crosswise as well into 16 strips, and each strip has breadth 1 bu and length 15 bu. These bu, split lengthwise and cut crosswise, each make a square. There are 240 bu in all, making 1 mu of land, with the exact same number of bu. From this, multiplying breadth and length together to get the product in bu is verified. 240 bu is the mu divisor, and 100 mu is the qing divisor. So dividing by them gives the answer.]}
\Unit{jiuzhang-003.7}{3.7}{今有田廣一里，從一里。問：爲田幾何？荅曰：三頃七十五畝。}{Suppose there is a field of breadth 1 li and length 1 li. Question: How large a field does it make? Answer: 3 qing 75 mu.}
\Unit{jiuzhang-003.8}{3.8}{又有田廣二里，從三里。問：爲田幾何？荅曰：二十二頃五十畝。}{Again, there is a field of breadth 2 li and length 3 li. Question: How large a field does it make? Answer: 22 qing 50 mu.}
\Unit{jiuzhang-003.9}{3.9}{里田 術曰：廣從里數相乘得積里，以三百七十五乘之，卽畝數。{\zhsmall 按：此術廣從里數相乘得積里。故方里之中有三頃七十五畝，故以乘之，卽得畝數也。}}{Fields in Li. Method: Multiply the numbers of li in breadth and length together to get the product in li. Multiply this by 375, and that is the number of mu. [Liu Hui: I note: In this method, multiplying the numbers of li in breadth and length together gives the product in li. Indeed, in a square li there are 3 qing 75 mu, so multiplying by that gives the number of mu.]}
\Unit{jiuzhang-003.10}{3.10}{今有十八分之十二。問：約之得幾何？荅曰：三分之二。}{Suppose there is \(\tfrac{12}{18}\). Question: Reducing it, what do you get? Answer: \(\tfrac{2}{3}\).}
\Unit{jiuzhang-003.11}{3.11}{又有九十一分之四十九。問：約之得幾何？荅曰：十三分之七。}{Again, there is \(\tfrac{49}{91}\). Question: Reducing it, what do you get? Answer: \(\tfrac{7}{13}\).}
\Unit{jiuzhang-003.12}{3.12}{約分{\zhsmall 按：約分者，物之數量，不可悉全，必以分言之；分之爲數，䌓則難用。設有四分之二者，繁而言之，亦可爲八分之四；約而言之，則二分之一也。雖則異辭，至於爲數，亦同歸爾。法實相推，動有參差，故爲術者先治諸分。}術曰：可半者半之；不可半者，副置分母、子之數，以少減多，更相減損，求其等也。以等數約之。{\zhsmall 等數約之，卽除也。其所以相減者，皆等數之重疊，故以等數約之。}}{Reducing Fractions [Liu Hui: I note: In reducing fractions, the quantities of things cannot all be whole, so we must express them in parts. As numbers, when parts get cumbersome, they are hard to use. Suppose there is \(\tfrac{2}{4}\). Say it at length and it can also be \(\tfrac{4}{8}\). Say it briefly and it is \(\tfrac{1}{2}\). Though the words are different, as numbers they come to the same thing. When divisor and dividend are worked against one another, uneven parts keep turning up, so those who make methods put fractions in order first.] Method: If they can be halved, halve them. If they cannot be halved, set out the numbers of the denominator and numerator on the side, subtract the smaller from the larger, and subtract them from one another by turns to find where they become equal. Reduce them by the common measure. [Liu Hui: Reducing by the common measure just means dividing by it. The numbers subtracted from one another are all stacked multiples of the common measure, so we reduce them by the common measure.]}
\Unit{jiuzhang-003.13}{3.13}{今有三分之一、五分之二。問：合之得幾何？荅曰：十五分之十一。}{Suppose there are \(\tfrac{1}{3}\) and \(\tfrac{2}{5}\). Question: Combining them, what do you get? Answer: \(\tfrac{11}{15}\).}
\Unit{jiuzhang-003.14}{3.14}{又有三分之二、七分之四、九分之五。問：合之得幾何？荅曰：得一、六十三分之五十。}{Again, there are \(\tfrac{2}{3}\), \(\tfrac{4}{7}\), and \(\tfrac{5}{9}\). Question: Combining them, what do you get? Answer: You get \(1\tfrac{50}{63}\).}
\Unit{jiuzhang-003.15}{3.15}{又有二分之一、三分之二、四分之三、五分之四。問：合之得幾何？荅曰：得二、六十分之四十三。}{Again, there are \(\tfrac{1}{2}\), \(\tfrac{2}{3}\), \(\tfrac{3}{4}\), and \(\tfrac{4}{5}\). Question: Combining them, what do you get? Answer: You get \(2\tfrac{43}{60}\).}
\Unit{jiuzhang-003.16}{3.16}{合分{\zhsmall 臣淳風等謹按：合分者，數非一端，分無定凖，諸分子雜互，羣母參差，麄細既殊，理難從一，故齊其衆分，同其羣母，令可相并，故曰合分。}術曰：母互乘子，并以爲實；母相乘爲法。{\zhsmall 母互乘子：約而言之者其分麄，繁而言之者其分細；雖則麄細有殊，然其實一也。衆分錯雜，非細不㑹。乗而散之，所以通之；通之則可并也。凡母互乘子謂之齊，羣母相乘謂之同。同者，相與通同共一母也；齊者，子與母齊，勢不可失本數也。方以類聚，物以羣分。數同類者無遠，數異類者無近。遠而通體者，雖異位而相從也；近而殊形者，雖同列而相違也。然則齊同之術要矣。錯綜度數，動之則諧，其猶佩觽解結，無往而不理焉。乘以散之，約以聚之，齊同以通之，此其算之綱紀乎！其一術者，可令母除爲率，率乘子爲齊。}實如法而一。不滿法者，以法命之。{\zhsmall 今欲求其實，故齊其子，又同其母，令如母而一。其餘以等數約之，卽得。所謂同法爲母，實餘爲子，皆從此例。}其母同者，直相從之。}{Combining Fractions [Your servant Chunfeng and his colleagues respectfully note: In combining fractions, numbers come in more than one sort, and there is no fixed standard for a part. The numerators are all mixed up, and the denominators do not match. Since coarse and fine differ, in principle they can hardly be brought into one. So we bring all their parts into step and make all their denominators the same so that they can be added together. That is why it is called combining fractions.] Method: Cross-multiply the denominators with the numerators and add them as the dividend. Multiply the denominators together as the divisor. [Liu Hui: Cross-multiply the denominators with the numerators: say it briefly and its parts are coarse. Say it at length and its parts are fine. Coarse and fine may differ, but the amount is one and the same. When many fractions are jumbled together, they will not meet unless their parts are made fine. Multiplying breaks them up, and that is what lets them pass into one another. Once they pass into one another, they can be added. In every case, cross-multiplying the denominators with the numerators is called bringing into step, and multiplying all the denominators together is called making the same. Making the same means letting them pass into one another and become alike so that they share one denominator. Bringing into step means each numerator keeps step with its denominator, so by the nature of it, the original number cannot be lost. Ways gather by kind, and things divide by group. Numbers of the same kind are never far apart, and numbers of different kinds are never close. Those that are far apart yet share one body go together, even when they stand in different positions. Those that are close yet differ in form clash, even when they stand in the same row. So the method of bringing into step and making the same is vital indeed. Tangled as measures and numbers may be, set it in motion and they fall into harmony. It is like wearing a knot-untier at the belt to undo knots: wherever it goes, nothing fails to fall into order. Multiply to break them up, reduce to gather them in, bring into step and make the same to let them pass into one another: are these not the main cords of calculation! One of the methods: You may divide by each denominator to make a rate, and multiply the numerator by the rate to bring it into step.] Divide the dividend by the divisor. For what is less than the divisor, name it by the divisor. [Liu Hui: Now we want to find its actual value, so we bring the numerators into step, make the denominators the same, and divide by the denominator. Reduce the remainder by the common measure, and you get the answer. What is called taking the shared divisor as the denominator and the remainder of the dividend as the numerator always follows this pattern.] When their denominators are the same, simply add them directly.}
\Unit{jiuzhang-003.17}{3.17}{今有九分之八，減其五分之一。問：餘幾何？荅曰：四十五分之三十一。}{Suppose there is \(\tfrac{8}{9}\). Subtract \(\tfrac{1}{5}\) from it. Question: How much remains? Answer: \(\tfrac{31}{45}\).}
\Unit{jiuzhang-003.18}{3.18}{又有四分之三，減其三分之一。問：餘幾何？荅曰：十二分之五。}{Again, there is \(\tfrac{3}{4}\). Subtract \(\tfrac{1}{3}\) from it. Question: How much remains? Answer: \(\tfrac{5}{12}\).}
\Unit{jiuzhang-003.19}{3.19}{減分{\zhsmall 臣淳風等謹按：諸分子母數各不同，以少減多，欲知餘幾，減餘爲實，故曰減分。}術曰：母互乘子，以少減多，餘爲實；母相乘爲法；實如法而一。{\zhsmall 母互乘子者，知以齊其子也；以少減多者，齊故可相減也；母相乘爲法者，同其母也。母同子齊，故如母而一，卽得。}}{Subtracting Fractions [Your servant Chunfeng and his colleagues respectfully note: The numerators and denominators each have different numbers. We subtract the smaller from the larger to find how much is left, and take what is left from subtraction as the dividend. That is why it is called subtracting fractions.] Method: Cross-multiply the denominators with the numerators, subtract the smaller from the larger, and take the remainder as the dividend. Multiply the denominators together as the divisor. Divide the dividend by the divisor. [Liu Hui: Cross-multiplying the denominators with the numerators is how you bring their numerators into step. Subtracting the smaller from the larger works because they have been brought into step and can be subtracted from one another. Multiplying the denominators together as the divisor makes their denominators the same. Once the denominators are the same and the numerators are in step, divide by the denominator and you get the answer.]}
\Unit{jiuzhang-003.20}{3.20}{今有八分之五、二十五分之十六。問：孰多？多幾何？荅曰：二十五分之十六多，多二百分之三。}{Suppose there are \(\tfrac{5}{8}\) and \(\tfrac{16}{25}\). Question: Which is larger? By how much? Answer: \(\tfrac{16}{25}\) is larger, larger by \(\tfrac{3}{200}\).}
\Unit{jiuzhang-003.21}{3.21}{又有九分之八、七分之六。問：孰多？多幾何？荅曰：九分之八多，多六十三分之二。}{Again, there are \(\tfrac{8}{9}\) and \(\tfrac{6}{7}\). Question: Which is larger? By how much? Answer: \(\tfrac{8}{9}\) is larger, larger by \(\tfrac{2}{63}\).}
\Unit{jiuzhang-003.22}{3.22}{又有二十一分之八、五十分之十七。問：孰多？多幾何？荅曰：二十一分之八多，多一千五十分之四十三。}{Again, there are \(\tfrac{8}{21}\) and \(\tfrac{17}{50}\). Question: Which is larger? By how much? Answer: \(\tfrac{8}{21}\) is larger, larger by \(\tfrac{43}{1{,}050}\).}
\Unit{jiuzhang-003.23}{3.23}{課分{\zhsmall 臣淳風等謹按：分各異名，理不齊一，校其相多之數，故曰課分也。}術曰：母互乘子，以少減多，餘爲實；母相乗爲法；實如法而一，卽相多也。{\zhsmall 臣淳風等謹按：此術母互乘子，以少分減多分，多與減分義同；唯相多之數，意共減分有異：減分知求其餘數有幾，課分知以其餘數相多也。}}{Comparing Fractions [Your servant Chunfeng and his colleagues respectfully note: Each fraction has a different name, and in principle they are not even and alike. We check by how much one is larger than the other. That is why it is called comparing fractions.] Method: Cross-multiply the denominators with the numerators, subtract the smaller from the larger, and take the remainder as the dividend. Multiply the denominators together as the divisor. Divide the dividend by the divisor, and that is how much one exceeds the other. [Your servant Chunfeng and his colleagues respectfully note: In this method, cross-multiplying the denominators with the numerators and subtracting the smaller fraction from the larger agrees for the most part in meaning with subtracting fractions. Only in how much one exceeds the other does its intent differ from subtracting fractions: subtracting fractions asks how much the remainder is, while comparing fractions uses that remainder to tell how much one exceeds the other.]}
\Unit{jiuzhang-004.1}{4.1}{今有三分之一、三分之二、四分之三，問：減多益少，各幾何而平？荅曰：減四分之三者二，三分之二者一，并以益三分之一，而各平於十二分之七。}{Suppose there are \(\tfrac{1}{3}\), \(\tfrac{2}{3}\), and \(\tfrac{3}{4}\). Question: Subtracting from the larger and increasing the smaller, by how much each do they become equal? Answer: Subtract 2 from \(\tfrac{3}{4}\) and 1 from \(\tfrac{2}{3}\), combine them to increase \(\tfrac{1}{3}\), and each is equalized at \(\tfrac{7}{12}\).}
\Unit{jiuzhang-004.2}{4.2}{又有二分之一、三分之二、四分之三，問：減多益少，各幾何而平？荅曰：減三分之二者一，四分之三者四，并以益二分之一，而各平於三十六分之二十三。}{Again, there are \(\tfrac{1}{2}\), \(\tfrac{2}{3}\), and \(\tfrac{3}{4}\). Question: Subtracting from the larger and increasing the smaller, by how much each do they become equal? Answer: Subtract 1 from \(\tfrac{2}{3}\) and 4 from \(\tfrac{3}{4}\), combine them to increase \(\tfrac{1}{2}\), and each is equalized at \(\tfrac{23}{36}\).}
\Unit{jiuzhang-004.3}{4.3}{平分{\zhsmall 臣淳風等謹按：平分者，諸分參差，欲令齊等，減彼之多，增此之少，故曰平分也。}}{Equalizing Fractions [Your servant Chunfeng and his colleagues respectfully note: In equalizing fractions, the fractions do not match, and we want to make them even and equal, taking from what is more in those and adding to what is less in these. That is why it is called equalizing fractions.]}
\Unit{jiuzhang-004.4}{4.4}{術曰：母互乘子，{\zhsmall 齊其子也。}副并爲平實。{\zhsmall 臣淳風等謹按：母互乘子，副并爲平實者，定此平實，立限衆子所當損益，如限爲平。}母相乘爲法。{\zhsmall 母相乘爲法者，亦齊其子，又同其母。}以列數乘未并者，各自爲列實。亦以列數乘法。{\zhsmall 此當副并列數爲平實，若然則重有分，故反以列數乘同齊。臣淳風等謹按：問云所平之分多少不定，或三或二，列位無常。平三知置位三重，平二知置位二重。凡此之例，一凖平分，不可預定多少，故直云列數而已。}以平實減列實，餘約之爲所減。并所減以益於少。以法命平實，各得其平。}{Method: Cross-multiply the denominators with the numerators, [Liu Hui: This brings their numerators into step.] and add them on the side as the equalized dividend. [Your servant Chunfeng and his colleagues respectfully note: Cross-multiplying the denominators with the numerators and adding them on the side as the equalized dividend settles this equalized dividend, setting the mark for how much each numerator should lose or gain. Reaching the mark makes them equal.] Multiply the denominators together as the divisor. [Liu Hui: Multiplying the denominators together as the divisor also brings their numerators into step and makes their denominators the same.] Multiply those not added by the number of entries, each separately as an entry dividend. Also multiply the divisor by the number of entries. [Liu Hui: Here you should add the number of entries on the side as the equalized dividend. Done that way, there would be double fractions, so instead you multiply what was made the same and brought into step by the number of entries. Your servant Chunfeng and his colleagues respectfully note: In the problems, the number of fractions to be equalized is not fixed, sometimes three and sometimes two, so the listed positions are not constant. To equalize three, you know to set out three tiers of positions. To equalize two, you know to set out two tiers of positions. In every case of this kind, everything goes by the standard of equalizing fractions and the count cannot be fixed in advance, so it simply says the number of entries.] Subtract the equalized dividend from the entry dividends, and reduce the remainders as the amounts to be subtracted. Add the amounts to be subtracted to increase the smaller ones. Name the equalized dividend by the divisor, and each gets its equalized value.}
\Unit{jiuzhang-004.5}{4.5}{今有七人分八錢三分錢之一，問：人得幾何？荅曰：人得一錢二十一分錢之四。}{Suppose there are 7 people sharing \(8\tfrac{1}{3}\) cash. Question: How much does each person get? Answer: Each person gets \(1\tfrac{4}{21}\) cash.}
\Unit{jiuzhang-004.6}{4.6}{又有三人三分人之一，分六錢三分錢之一、四分錢之三，問：人得幾何？荅曰：人得二錢八分錢之一。}{Again, there are \(3\tfrac{1}{3}\) people sharing \(6\tfrac{1}{3}\) cash and \(\tfrac{3}{4}\) cash. Question: How much does each person get? Answer: Each person gets \(2\tfrac{1}{8}\) cash.}
\Unit{jiuzhang-004.7}{4.7}{經分{\zhsmall 臣淳風等謹按：經分者，自合分已下，皆與諸分相齊，此乃直求一人之分，以人數分所分，故曰經分也。}}{Dividing Fractions [Your servant Chunfeng and his colleagues respectfully note: In dividing fractions, from combining fractions onward, all bring the various fractions into step with one another. This one directly seeks one person's share, dividing what is to be shared by the number of people. That is why it is called dividing fractions.]}
\Unit{jiuzhang-004.8}{4.8}{術曰：以人數爲法，錢數爲實，實如法而一。有分者通之。{\zhsmall 母互乘子者，齊其子；母相乘者，同其母。以母通之者，分母乘全內子。乘散全則爲積分，積分則與分子相通，故可令相從。凡數相與者謂之率。率者，自相與通。有分則可散，分重疊則約也。等除法實，相與率也。故散分者，必令兩分母相乘法實也。}重有分者，同而通之。{\zhsmall 又以法分母乘實，實分母乘法。此謂法實俱有分，故令分母各乘全分內子，又令分母互乘上下。}}{Method: Take the number of people as the divisor and the number of cash as the dividend, and divide the dividend by the divisor. If there are fractions, let them pass into one another. [Liu Hui: Cross-multiplying the denominators with the numerators brings their numerators into step. Multiplying the denominators together makes their denominators the same. To let them pass into one another by the denominator, multiply the whole by the denominator and add in the numerator. Multiplying breaks the whole up into accumulated parts, and the accumulated parts and the numerator pass into one another, so they can be added together. In every case, numbers that stand in relation to one another are called rates. Rates pass into one another of themselves. If there are fractions, they can be broken up. If parts repeat in multiples, they are reduced. Divide divisor and dividend equally, and you have rates relative to one another. So to break up fractions, you must have the two denominators multiply the dividend and divisor.] When there are double fractions, make them the same and let them pass into one another. [Liu Hui: Also, multiply the dividend by the divisor's denominator, and multiply the divisor by the dividend's denominator. This means that both divisor and dividend have fractions, so you have each denominator multiply its whole and add in the numerator, and also have the denominators cross-multiply top and bottom.]}
\Unit{jiuzhang-004.9}{4.9}{今有田廣七分步之四，從五分步之三，問：爲田幾何？荅曰：三十五分步之十二。}{Suppose there is a field of breadth \(\tfrac{4}{7}\) bu and length \(\tfrac{3}{5}\) bu. Question: How large a field does it make? Answer: \(\tfrac{12}{35}\) bu.}
\Unit{jiuzhang-004.10}{4.10}{又有田廣九分步之七，從十一分步之九，問：爲田幾何？荅曰：十一分步之七。}{Again, there is a field of breadth \(\tfrac{7}{9}\) bu and length \(\tfrac{9}{11}\) bu. Question: How large a field does it make? Answer: \(\tfrac{7}{11}\) bu.}
\Unit{jiuzhang-004.11}{4.11}{又有田廣五分步之四，從九分步之五，問：爲田幾何？荅曰：九分步之四。}{Again, there is a field of breadth \(\tfrac{4}{5}\) bu and length \(\tfrac{5}{9}\) bu. Question: How large a field does it make? Answer: \(\tfrac{4}{9}\) bu.}
\Unit{jiuzhang-004.12}{4.12}{乘分{\zhsmall 臣淳風等謹按：乘分者，分母相乘爲法，子相乘爲實，故曰乘分。}}{Multiplying Fractions [Your servant Chunfeng and his colleagues respectfully note: In multiplying fractions, we multiply the denominators together as the divisor and multiply the numerators together as the dividend. That is why it is called multiplying fractions.]}
\Unit{jiuzhang-004.13}{4.13}{術曰：母相乘爲法，子相乘爲實，實如法而一。{\zhsmall 凡實不滿法者，乃有母子之名。若有分，以乘其實而長之，則亦滿法，乃爲全耳。又以子有所乘，故母當報除。報除者，實如法而一也。今子相乘，則母各當報除，因令分母相乘而連除也。此田有廣從，難以廣諭。設有問者曰：馬二十匹，直金十二斤，今賣馬二十匹，三十五人分之，人得幾何？荅曰：三十五分斤之十二。其爲之也，當如經分術，以十二斤金爲實，三十五人爲法。設更言馬五匹，直金三斤，今賣四匹，七人分之，人得幾何？荅曰：人得三十五分斤之十二。其爲之也，當齊其金、人之數，皆合初問，入於經分矣。然則分子相乘爲實者，猶齊其金也；母相乘爲法者，猶齊其人也。同其母爲二十馬，無事於同，但欲求齊而已。又馬五匹直金三斤，完全之率；分而言之，則爲一匹直金五分斤之三。七人賣四馬，一人賣七分馬之四。分子與人交互相生，所從言之異，而計數則三術同歸也。}}{Method: Multiply the denominators together as the divisor, multiply the numerators together as the dividend, and divide the dividend by the divisor. [Liu Hui: In every case, only when the dividend is less than the divisor do the names denominator and numerator come up. If there is a fraction, multiplying its dividend to make it larger brings it up to the divisor as well, and then it becomes a whole. Also, because something has been multiplied by the numerator, the denominator must divide in return. Dividing in return just means dividing the dividend by the divisor. Now, when the numerators are multiplied together, each denominator must divide in return, so you have the denominators multiply together and divide jointly. This field has breadth and length, which makes it hard to give a broad illustration. Suppose someone asks: 20 horses are worth 12 jin of gold. Now 20 horses are sold and 35 people share it. How much does each person get? Answer: \(\tfrac{12}{35}\) jin. To work this out, you should follow the method of dividing fractions, taking 12 jin of gold as the dividend and 35 people as the divisor. Suppose instead someone says: 5 horses are worth 3 jin of gold. Now 4 horses are sold and 7 people share it. How much does each person get? Answer: Each person gets \(\tfrac{12}{35}\) jin. To work this out, you should bring the numbers of gold and people into step so that both match the first problem, and it goes into dividing fractions. So multiplying the numerators together as the dividend is like bringing the gold into step, and multiplying the denominators together as the divisor is like bringing the people into step. Making their denominators the same gives 20 horses. We have no use for making them the same, and only want to bring them into step. Again, 5 horses worth 3 jin of gold is a rate in whole numbers. Put it in parts, and 1 horse is worth \(\tfrac{3}{5}\) jin of gold. When 7 people sell 4 horses, 1 person sells \(\tfrac{4}{7}\) of a horse. The numerators and the people mutually give rise to one another. You speak of them from different angles, yet when you reckon the numbers, the three methods come to the same result.]}
\Unit{jiuzhang-004.14}{4.14}{今有田廣三步三分步之一，從五步五分步之二，問：爲田幾何？荅曰：十八步。}{Suppose there is a field of breadth \(3\tfrac{1}{3}\) bu and length \(5\tfrac{2}{5}\) bu. Question: How large a field does it make? Answer: 18 bu.}
\Unit{jiuzhang-004.15}{4.15}{又有田廣七步四分步之三，從十五步九分步之五，問：爲田幾何？荅曰：一百二十步九分步之五。}{Again, there is a field of breadth \(7\tfrac{3}{4}\) bu and length \(15\tfrac{5}{9}\) bu. Question: How large a field does it make? Answer: \(120\tfrac{5}{9}\) bu.}
\Unit{jiuzhang-004.16}{4.16}{又有田廣十八步七分步之五，從二十三步十一分步之六，問：爲田幾何？荅曰：一畝二百步十一分步之七。}{Again, there is a field of breadth \(18\tfrac{5}{7}\) bu and length \(23\tfrac{6}{11}\) bu. Question: How large a field does it make? Answer: 1 mu \(200\tfrac{7}{11}\) bu.}
\Unit{jiuzhang-004.17}{4.17}{大廣田{\zhsmall 臣淳風等謹按：大廣田者，初術直有全步而無餘分，次術空有餘分而無全步，此術先見全步，復有餘分，可以廣兼三術，故曰大廣。}}{Greatly Broad Fields [Your servant Chunfeng and his colleagues respectfully note: In greatly broad fields, the first method has only whole bu and no remaining parts, and the next method has only remaining parts and no whole bu, while this method first shows whole bu and has remaining parts as well, so it can broadly cover all three methods. That is why it is called greatly broad.]}
\Unit{jiuzhang-004.18}{4.18}{術曰：分母各乘其全，分子從之，{\zhsmall 分母各乘其全，分子從之者，通全步內分子。如此則母子皆爲實矣。}相乘爲實。分母相乘爲法，{\zhsmall 猶乘分也。}實如法而一。{\zhsmall 今爲術，廣從俱有分，當各自通其分。命母入者，還須出之，故令分母相乘爲法而連除之。}}{Method: Have each denominator multiply its whole, with the numerator joining it, [Liu Hui: Having each denominator multiply its whole, with the numerator joining it, means converting the whole bu into parts and adding in the numerator. Done this way, denominator and numerator both become the dividend.] and multiply them together as the dividend. Multiply the denominators together as the divisor, [Liu Hui: Just as in multiplying fractions.] and divide the dividend by the divisor. [Liu Hui: Now, in working this method, both breadth and length have fractions, so each must separately convert its parts. Since we had the denominators come in, we must send them back out again, so we have the denominators multiply together as the divisor and divide jointly.]}
\Unit{jiuzhang-004.19}{4.19}{今有圭田廣十二步，正從二十一步，問：爲田幾何？荅曰：一百二十六步。}{Suppose there is a jade-tablet field of breadth 12 bu and perpendicular length 21 bu. Question: How large a field does it make? Answer: 126 bu.}
\Unit{jiuzhang-004.20}{4.20}{又有圭田廣五步二分步之一，從八步三分步之二，問：爲田幾何？荅曰：二十三步六分步之五。}{Again, there is a jade-tablet field of breadth \(5\tfrac{1}{2}\) bu and length \(8\tfrac{2}{3}\) bu. Question: How large a field does it make? Answer: \(23\tfrac{5}{6}\) bu.}
\Unit{jiuzhang-004.21}{4.21}{術曰：半廣以乘正從。{\zhsmall 半廣者，以盈補虚爲直田也。亦可半正從以乘廣。按：半廣乘從，以取中平之數，故廣從相乘爲積步，畝法除之，卽得也。}}{Method: Halve the breadth to multiply the perpendicular length. [Liu Hui: Halving the breadth uses the excess to fill the void, making a straight rectangular field. You may also halve the perpendicular length to multiply the breadth. I note: Halving the breadth to multiply the length takes the mean even number, so multiplying breadth and length together makes the product in bu, and dividing by the mu divisor gives the answer.]}
\Unit{jiuzhang-005.1}{5.1}{今有邪田，一頭廣三十步，一頭廣四十二步，正從六十四步。問爲田幾何？荅曰：九畝一百四十四步。}{Suppose there is a slanted field with one end of breadth 30 bu, the other end of breadth 42 bu, and perpendicular length 64 bu. Question: How large a field does it make? Answer: 9 mu 144 bu.}
\Unit{jiuzhang-005.2}{5.2}{又有邪田，正廣六十五步，一畔從一百步，一畔從七十二步。問爲田幾何？荅曰：二十三畝七十步。}{Again, there is a slanted field with perpendicular breadth 65 bu, one side of length 100 bu, and the other side of length 72 bu. Question: How large a field does it make? Answer: 23 mu 70 bu.}
\Unit{jiuzhang-005.3}{5.3}{術曰：并兩邪而半之，以乘正從若廣；又可半正從若廣，以乘并；畝法而一。{\zhsmall 并而半之者，以盈補虚也。}}{Method: Add the two slanted sides and halve the sum to multiply the perpendicular length or breadth. You may also halve the perpendicular length or breadth to multiply the sum. Divide by the mu divisor. [Liu Hui: Adding and halving them uses the excess to fill the void.]}
\Unit{jiuzhang-005.4}{5.4}{今有箕田，舌廣二十步，踵廣五步，正從三十步。問爲田幾何？荅曰：一畝一百三十五步。}{Suppose there is a dustpan field with tongue breadth 20 bu, heel breadth 5 bu, and perpendicular length 30 bu. Question: How large a field does it make? Answer: 1 mu 135 bu.}
\Unit{jiuzhang-005.5}{5.5}{又有箕田，舌廣一百一十七步，踵廣五十步，正從一百三十五步。問爲田幾何？荅曰：四十六畝二百三十二步半。}{Again, there is a dustpan field with tongue breadth 117 bu, heel breadth 50 bu, and perpendicular length 135 bu. Question: How large a field does it make? Answer: 46 mu \(232\tfrac{1}{2}\) bu.}
\Unit{jiuzhang-005.6}{5.6}{術曰：并踵舌而半之，以乘正從，畝法而一。{\zhsmall 中分箕田則爲兩邪田，故其術相似。又可并踵舌，半正從，以乘之。}}{Method: Add the heel and tongue and halve the sum to multiply the perpendicular length. Divide by the mu divisor. [Liu Hui: Splitting a dustpan field down the middle makes two slanted fields, so their methods are similar. You may also add the heel and tongue, halve the perpendicular length, and multiply them.]}
\Unit{jiuzhang-005.7}{5.7}{今有圓田，周三十步，徑十步。{\zhsmall 臣淳風等謹按：術意以周三徑一爲率，周三十步合徑十步；今依密率，合徑九步十一分步之六。}問爲田幾何？荅曰：七十五步。{\zhsmall 此於徽術，當爲田七十一步一百五十七分步之一百三。臣淳風等謹依密率，爲田七十一步二十二分步之一十三。}}{Suppose there is a circular field of circumference 30 bu and diameter 10 bu. [Your servant Chunfeng and his colleagues respectfully note: The intent of the method takes circumference 3 to diameter 1 as the rate, so a circumference of 30 bu matches a diameter of 10 bu. Now, following the precise rate, it should have diameter \(9\tfrac{6}{11}\) bu.] Question: How large a field does it make? Answer: 75 bu. [Liu Hui: By Hui's method, this should make a field of \(71\tfrac{103}{157}\) bu. Your servant Chunfeng and his colleagues, respectfully following the precise rate, make it a field of \(71\tfrac{13}{22}\) bu.]}
\Unit{jiuzhang-005.8}{5.8}{又有圓田，周一百八十一步，徑六十步三分步之一。{\zhsmall 臣淳風等謹按：周三徑一，周一百八十一步，徑六十步三分步之一；依密率，徑五十七步二十二分步之一十三。}問爲田幾何？荅曰：十一畝九十步十二分步之一。{\zhsmall 此於徽術，當爲田十畝二百八步三百一十四分步之一百一十三。臣淳風等謹依密率，當爲田十畝二百五步八十八分步之八十七。}}{Again, there is a circular field of circumference 181 bu and diameter \(60\tfrac{1}{3}\) bu. [Your servant Chunfeng and his colleagues respectfully note: With circumference 3 to diameter 1, a circumference of 181 bu gives a diameter of \(60\tfrac{1}{3}\) bu. Following the precise rate, the diameter is \(57\tfrac{13}{22}\) bu.] Question: How large a field does it make? Answer: 11 mu \(90\tfrac{1}{12}\) bu. [Liu Hui: By Hui's method, this should make a field of 10 mu \(208\tfrac{113}{314}\) bu. Your servant Chunfeng and his colleagues, respectfully following the precise rate: it should make a field of 10 mu \(205\tfrac{87}{88}\) bu.]}
\Unit{jiuzhang-005.9}{5.9}{術曰：半周半徑相乘得積步。{\zhsmall 按：半周爲從，半徑爲廣，故廣從相乘爲積步也。假令圓徑二尺，圓中容六觚之一靣，與圓徑之半，其數均等。合徑率一而外周率三也。又按：爲圖，以六觚之一靣乘半徑，二因而六之，得十二觚之羃。若又割之，次以十二觚之一靣乘一觚之半徑，四因而六之，則得二十四觚之羃。割之彌細，所失彌少。割之又割，以至於不可割，則與圓周合體而無所失矣。觚靣之外，又有餘徑，以靣乘徑，則羃出觚表。若夫觚之細者，與圓合體，則表無餘徑。表無餘徑，則羃不外出矣。以一靣乘半徑，觚而裁之，每輒自倍。故以半周乘半徑而爲圓羃。此以周、徑謂至然之數，非周三徑一之率也。周三者，從其六觚之環耳。以推圓規多少之較，乃弓之與弦也。然世傳此法，莫肯精覈；學者踵古，習其謬失。不有明據，辯之斯難。凡物類形象，不圓則方。方圓之率，誠著於近，則雖遠可知也。由此言之，其用博矣。謹按圓驗，更造密率。恐空設法，數昧而難譬，故置諸撿括，謹詳其記注焉。}}{Method: Multiply half the circumference and the radius together to get the product in bu. [Liu Hui: I note: Half the circumference is the length, and the radius is the breadth, so multiplying breadth and length together makes the product in bu. Suppose the diameter of a circle is 2 chi. One side of a hexagon that fits inside the circle is equal in number to half the diameter of the circle. That matches a rate of 1 for the diameter and 3 for the outer perimeter. I note further: Draw the diagram. Multiply one side of the hexagon by the radius, multiply by 2 and then by 6 {\zhsmall [this edition: the calculation gives 3 times]}, to get the area of the 12-gon. If we cut it again, next multiply one side of the 12-gon by the radius of one corner, multiply by 4 and then by 6 {\zhsmall [this edition: the calculation gives 6 times]}, to get the area of the 24-gon. The finer we cut it, the less we lose. Cut it and cut it again until it can no longer be cut, and then it becomes one body with the circumference of the circle and nothing is lost. Outside the side of the polygon there is still a bit of radius left over. Multiply the side by that radius, and the area reaches out past the polygon's outer boundary. But when the polygon is fine enough to become one body with the circle, there is no radius left over outside its boundary. With no radius left over outside its boundary, the area does not reach outside. Multiply one side by the radius, and cut the polygon up corner by corner: each time it doubles itself. So multiplying half the circumference by the radius makes the area of the circle. Here circumference and diameter mean the ultimate true numbers, not the rate of circumference 3 to diameter 1. Circumference 3 only follows the ring of its hexagon. Hold it against the circle drawn with compasses to see how much they differ, and it is the bow against its bowstring. Yet the world hands down this rule, and nobody is willing to check it closely. Scholars follow in the footsteps of antiquity and grow used to its mistakes. Without clear proof, it is hard to argue the case. In every case, the shapes and forms of all kinds of things are either round or square. If the rates of the square and circle are truly made plain in what is near, then even what is far can be known. Seen this way, their use is broad indeed. Carefully testing it against the circle, I have worked out a new precise rate. I am afraid that if I only set out the rule in thin air, the numbers will be obscure and hard to explain, so I have laid them out in step-by-step checks and written out the full record and notes here.]}
\Unit{jiuzhang-005.10}{5.10}{{\zhsmall 割六觚以爲十二觚術曰：置圓徑二尺，半之爲一尺，卽圓裏六觚之靣也。令半徑一尺爲弦，半靣五寸爲句，爲之求股。以句羃二十五寸減弦羃，餘七十五寸，開方除之，下至秒忽。又一退法，求其微數。微數無名者以爲分子，以下爲分母，約作五分忽之二。故得股八寸六分六釐二秒五忽五分忽之二。以減半徑，餘一寸三分三釐九毫九秒四忽五分忽之三，謂之小句。觚之半靣又謂之小股。爲之求弦，其羃二千六百七十九億四千九百一十九萬三千四百四十五忽，餘分弃之。開方除之，卽十二觚之一靣也。割十二觚以爲二十四觚術曰：亦令半徑爲弦，半靣爲句，爲之求股。置上小弦羃，四而一，得六百六十九億八千七百二十九萬八千三百六十一忽，餘分棄之，卽句羃也。以減弦羃，其餘開方除之，得股九寸六分五釐九毫二秒五忽五分忽之四。以減半徑，餘三分四釐七秒四忽五分忽之一，謂之小句。觚之半靣又謂之小股。爲之求小弦，其羃六百八十一億四千八百三十四萬九千四百六十六忽，餘分棄之。開方除之，卽二十四觚之一靣也。}}{[Liu Hui: Method for cutting the hexagon to make the 12-gon: Set out the diameter of the circle, 2 chi, and halve it to make 1 chi. That is a side of the hexagon inside the circle. Let the radius of 1 chi be the hypotenuse and the half-side of 5 cun be the base, and find the altitude for them. Subtract the area on the base, 25 cun, from the area on the hypotenuse, and 75 cun is left. Extract its square root down to miao and hu. Step the divisor back one more place to find its minute numbers. Take the unnamed minute number as the numerator and what is below as the denominator, and reduce it to \(\tfrac{2}{5}\) hu. So you get an altitude of 8 cun 6 fen 6 li 2 miao \(5\tfrac{2}{5}\) hu. Subtract this from the radius, and 1 cun 3 fen 3 li 9 hao 9 miao {\zhsmall [this edition: 7 miao in the Siku quanshu, as the calculation needs]} \(4\tfrac{3}{5}\) hu is left. This is called the small base. The half-side of the polygon is also called the small altitude. Find the hypotenuse for them: its area is 267,949,193,445 hu, discarding the remaining fraction. Extract its square root, and that is one side of the 12-gon. Method for cutting the 12-gon to make the 24-gon: Again let the radius be the hypotenuse and the half-side be the base, and find the altitude for them. Set out the area on the small hypotenuse above and divide by 4 to get 66,987,298,361 hu, discarding the remaining fraction. That is the area on the base. Subtract it from the area on the hypotenuse and extract the square root of the remainder to get an altitude of 9 cun 6 fen 5 li 9 hao 2 miao \(5\tfrac{4}{5}\) hu. Subtract this from the radius, and 3 fen 4 li 7 miao \(4\tfrac{1}{5}\) hu is left. This is called the small base. The half-side of the polygon is also called the small altitude. Find the small hypotenuse for them: its area is 68,148,349,466 hu, discarding the remaining fraction. Extract its square root, and that is one side of the 24-gon.]}
\Unit{jiuzhang-005.11}{5.11}{{\zhsmall 割二十四觚以爲四十八觚術曰：亦令半徑爲弦，半靣爲句，爲之求股。置上小弦羃，四而一，得一百七十億三千七百八萬七千三百六十六忽，餘分棄之，卽句羃也。以減弦羃，其餘開方除之，得股九寸九分一釐四毫四秒四忽五分忽之四。以減半徑，餘八釐五毫五秒五忽五分忽之一，謂之小句。觚之半靣又謂之小股。爲之求小弦，其羃一百七十一億一十二十七萬八千八百一十三忽，餘分棄之。開方除之，得小弦一寸三分八毫六忽，餘分棄之，卽四十八觚之一靣。以半徑一尺乘之，又以二十四乘之，得羃三萬一千三百九十三億四千四百萬忽。以百億除之，得羃三百一十三寸六百二十五分寸之五百八十四，卽九十六觚之羃也。}}{[Liu Hui: Method for cutting the 24-gon to make the 48-gon: Again let the radius be the hypotenuse and the half-side be the base, and find the altitude for them. Set out the area on the small hypotenuse above and divide by 4 to get 17,037,087,366 hu, discarding the remaining fraction. That is the area on the base. Subtract it from the area on the hypotenuse and extract the square root of the remainder to get an altitude of 9 cun 9 fen 1 li 4 hao 4 miao \(4\tfrac{4}{5}\) hu. Subtract this from the radius, and 8 li 5 hao 5 miao \(5\tfrac{1}{5}\) hu is left. This is called the small base. The half-side of the polygon is also called the small altitude. Find the small hypotenuse for them: its area is 17,110,278,813 hu {\zhsmall [this edition: by the calculation, for the 一十二十七萬 of the print; 一千二十七萬 in the Siku quanshu]}, discarding the remaining fraction. Extract its square root to get a small hypotenuse of 1 cun 3 fen 8 hao 6 hu, discarding the remaining fraction. That is one side of the 48-gon. Multiply it by the radius of 1 chi and then by 24 to get an area of 3,139,344,000,000 hu. Divide by 10,000,000,000 to get an area of \(313\tfrac{584}{625}\) cun. That is the area of the 96-gon.]}
\Unit{jiuzhang-005.12}{5.12}{{\zhsmall 割四十八觚以爲九十六觚術曰：亦令半徑爲弦，半靣爲句，爲之求股。置次上弦羃，四而一，得四十二億七千七百五十六萬九千七百三忽，餘分棄之，則句羃也。以減弦羃，其餘開方除之，得股九寸九分七釐八毫五秒八忽十分忽之九。以減半徑，餘二釐一毫四秒一忽十分忽之一，謂之小句。觚之半靣又謂之小股。爲之求小弦，其羃四十二億八千二百一十五萬四千一十二忽，餘分棄之。開方除之，得小弦六分五釐四毫三秒八忽，餘分棄之，卽九十六觚之一靣。以半徑一尺乘之，又以四十八乗之，得羃三萬一千四百一十億二千四百萬忽。以百億除之，得羃三百一十四寸六百二十五分寸之六十四，卽一百九十二觚之羃也。}}{[Liu Hui: Method for cutting the 48-gon to make the 96-gon: Again let the radius be the hypotenuse and the half-side be the base, and find the altitude for them. Set out the area on the hypotenuse next above and divide by 4 to get 4,277,569,703 hu, discarding the remaining fraction. That is the area on the base. Subtract it from the area on the hypotenuse and extract the square root of the remainder to get an altitude of 9 cun 9 fen 7 li 8 hao 5 miao \(8\tfrac{9}{10}\) hu. Subtract this from the radius, and 2 li 1 hao 4 miao \(1\tfrac{1}{10}\) hu is left. This is called the small base. The half-side of the polygon is also called the small altitude. Find the small hypotenuse for them: its area is 4,282,154,012 hu, discarding the remaining fraction. Extract its square root to get a small hypotenuse of 6 fen 5 li 4 hao 3 miao 8 hu, discarding the remaining fraction. That is one side of the 96-gon. Multiply it by the radius of 1 chi and then by 48 to get an area of 3,141,024,000,000 hu. Divide by 10,000,000,000 to get an area of \(314\tfrac{64}{625}\) cun. That is the area of the 192-gon.]}
\Unit{jiuzhang-005.13}{5.13}{{\zhsmall 以九十六觚之羃減之，餘六百二十五分寸之一百五，謂之差羃。倍之，爲分寸之二百一十，卽九十六觚之外弧田九十六所，謂以弦乘矢之凡羃也。加此羃於九十六觚之羃，得三百一十四寸六百二十五分寸之一百六十九，則出於圓之表矣。故還就一百九十二觚之全羃三百一十四寸以爲圓羃之定率，而棄其餘分。以半徑一尺除圓羃，倍之，得六尺二寸八分，卽周數。令徑自乘爲方羃四百寸，與圓羃相折，圓羃得一百五十七爲率，方羃得二百爲率。方羃二百，其中容圓羃一百五十七也。圓率猶爲微少。按弧田圖，令方中容圓，圓中容方，内方合外方之半。然則圓羃一百五十七，其中容方羃一百也。又令徑二尺與周六尺二寸八分相約，周得一百五十七，徑得五十，則其相與之率也。周率猶爲微少也。}}{[Liu Hui: Subtract the area of the 96-gon from it, and \(\tfrac{105}{625}\) cun is left. This is called the difference area. Double it to make 210 of these parts of a cun. For the 96 arc fields outside the 96-gon, that is what is called the total area from multiplying chord by arrow. Add this area to the area of the 96-gon to get \(314\tfrac{169}{625}\) cun, and that goes past the boundary of the circle. So we go back to the whole area of the 192-gon, 314 cun, as the fixed rate for the area of the circle, and discard its remaining fraction. Divide the area of the circle by the radius of 1 chi and double it to get 6 chi 2 cun 8 fen, which is the circumference. Have the diameter multiply itself to make a square area of 400 cun, and reduce it proportionally against the circular area: the circular area gets 157 as its rate, and the square area gets 200 as its rate. A square area of 200 holds inside it a circular area of 157. The rate of the circle is still slightly too small. Look at the arc-field diagram: put a circle inside a square and a square inside the circle, and the inner square equals half the outer square. So a circular area of 157 holds inside it a square area of 100. Again, reduce the diameter of 2 chi and the circumference of 6 chi 2 cun 8 fen against one another: the circumference gets 157 and the diameter gets 50. These are their rates relative to one another. The rate of the circumference is still slightly too small.]}
\Unit{jiuzhang-005.14}{5.14}{{\zhsmall 晉武庫中漢時王莽作銅斛，其銘曰：「律嘉量斛，內方尺而圓其外，庣旁九釐五毫，羃一百六十二寸，深一尺，積一千六百二十寸，容十斗。」以此術求之，得羃一百六十一寸有奇，其數相近矣。此術微少。而斛差羃六百二十五分寸之一百五，以十二觚之羃爲率消息，當取此分寸之三十六，以增於一百九十二觚之羃，以爲圓羃三百一十四寸二十五分寸之四。置徑自乘之方羃四百寸，令與圓羃通相約，圓羃三千九百二十七，方羃得五千，是爲率。方羃五千中容圓羃三千九百二十七；圓羃三千九百二十七中容方羃二千五百也。以半徑一尺除圓羃三百一十四寸二十五分寸之四，倍之，得六尺二寸八分二十五分寸之八，卽周數也。全徑二尺與周數通相約，徑得一千二百五十，周得三千九百二十七，卽其相與之率。若此者，蓋盡其纖微矣。舉而用之，上法仍約耳。當求一千五百三十六觚之一靣，得三千七十二觚之羃，而裁其微分，數亦宜然，重其驗耳。}}{[Liu Hui: In the Jin Imperial Armory there is a bronze hu measure made by Wang Mang in Han times. Its inscription reads, ``Standard Fine-Measure Hu: square inside with side 1 chi and circular outside, with a side clearance of 9 li 5 hao, area 162 cun, depth 1 chi, volume 1,620 cun, capacity 10 dou.'' Work it out by this method, and you get an area of 161 cun and a bit. The numbers are close. This method comes out slightly too small. Now, the hu's difference area is \(\tfrac{105}{625}\) cun. Taking the area of the 12-gon as the rate to gauge the adjustment, you should take 36 of these parts of a cun and add them to the area of the 192-gon to make a circular area of \(314\tfrac{4}{25}\) cun. Set out the square area of 400 cun from multiplying the diameter by itself, let it and the circular area pass into one another, and reduce them together: the circular area gets 3,927 and the square area gets 5,000. These are the rates. A square area of 5,000 holds a circular area of 3,927. A circular area of 3,927 holds a square area of 2,500. Divide the circular area of \(314\tfrac{4}{25}\) cun by the radius of 1 chi and double it to get 6 chi 2 cun 8 fen \(\tfrac{8}{25}\) cun {\zhsmall [this edition: \(\tfrac{8}{25}\) fen]}, which is the circumference. Let the full diameter of 2 chi and the circumference pass into one another and reduce them together: the diameter gets 1,250 and the circumference gets 3,927. These are their rates relative to one another. Done like this, it practically exhausts the finest details. Still, when you put it to use, the rule above is more concise. You should find one side of the 1,536-gon to get the area of the 3,072-gon, and trim its minute fractions. The number should come out the same as well, just to double-check it.]}
\Unit{jiuzhang-005.15}{5.15}{{\zhsmall 臣淳風等謹按：舊術求圓，皆以周三徑一爲率。若用之求圓周之數，則周少徑多；用之求其六觚之田，乃與此率合會耳。何則？假令六觚之田，觚閒各一尺爲靣，自然從角至角，其徑二尺可知。此則周六徑二，與周三徑一已合。恐此猶以難曉，今更引物爲喻。設令刻物作圭形者六枚，枚别三靣，皆長一尺。攢此六物，悉使鋭頭向裏，則成六觚之周，角徑亦皆一尺。更從觚角外畔圍繞爲規，則六觚之徑盡達規矣。當靣徑短，不至外規。若以六觚言之，則爲周六尺，徑二尺，靣皆一尺。靣徑股不至外畔，定無二尺可知。故周三徑一之率，於圓周乃是徑多周少。徑一周三，理非精密。蓋術從𥳑要，舉大綱略而言之。劉徽特以爲疎，遂乃改張其率。但周徑相乘，數難契合。徽雖出斯一法，終不能究其纖毫也。祖沖之以其不精，就中更推其數。今者修撰，攈摭諸家，考其是非，冲之爲密，故顯之於徽術之下，冀學者之所裁焉。}}{[Your servant Chunfeng and his colleagues respectfully note: The old methods for finding the circle all take circumference 3 to diameter 1 as the rate. If you use it to find the circumference of a circle, the circumference comes out too small and the diameter too large. Only if you use it to find a hexagonal field does it tally with this rate. Why? Suppose there is a hexagonal field where between each pair of corners there is 1 chi as a side. Naturally, from corner to corner, you can see its diameter is 2 chi. That gives circumference 6 and diameter 2, which already agrees with circumference 3 and diameter 1. Afraid this may still be hard to grasp, we now bring in a physical object to show it. Suppose you carve 6 pieces of material in the shape of jade tablets, each piece with 3 sides all 1 chi long. Put these 6 pieces together with all their pointed tips facing inward, and they make the circumference of a hexagon, and the corner diameters are also all 1 chi. Then draw a circle with compasses around the outer edge of the hexagon's corners, and all the hexagon's diameters reach the compass-circle. Opposite the sides, the diameter is short and does not reach the outer compass-circle. If we speak in terms of the hexagon, it has circumference 6 chi, diameter 2 chi, and sides all 1 chi. The altitude along the side-diameter does not reach the outer rim, so we know for certain it is not 2 chi. So the rate of circumference 3 to diameter 1, applied to the circumference of a circle, makes the diameter too large and the circumference too small. Diameter 1 to circumference 3 is in principle not precise. Rather, the method aims to be brief and simple, stating only the broad outline. Liu Hui in particular thought it coarse, and so revised and reshaped its rate. Yet when circumference and diameter are multiplied together, the numbers are hard to make tally exactly. Although Hui brought out this one method, in the end he could not get to the bottom of its finest hairs. Zu Chongzhi thought it imprecise and worked the numbers out further within it. In compiling and editing today, we have gathered from the various masters and examined what is right and wrong among them. Chongzhi's is the most precise, so we set it out beneath Hui's method, hoping that scholars may judge for themselves.]}
\Unit{jiuzhang-006.2}{6.2}{又術曰：周徑相乘，四而一。{\zhsmall 此周與上觚同耳。周徑相乘，各當以半，而今周徑兩全，故兩母相乘爲四，以報除之。於徽術，以五十乘周，一百五十七而一，卽徑也；以一百五十七乘徑，五十而一，卽周也。新術徑率猶當微少。據周以求徑，則失之長；據徑以求周，則失之短。諸據見徑以求羃者，皆失之於微少；據周以求羃者，皆失之於微多。}{\zhsmall 臣淳風等謹依密率，以七乘周，二十二而一，卽徑；以二十二乘徑，七而一，卽周。依術求之，卽得。}}{Another method: Multiply the circumference and diameter together and divide by 4. [Liu Hui: This circumference is just the same as that of the polygon above. When multiplying circumference and diameter together, each should be halved. Now both circumference and diameter are whole, so the two denominators multiply together to make 4, to divide in return. By Hui's method, multiply the circumference by 50 and divide by 157, and that is the diameter. Multiply the diameter by 157 and divide by 50, and that is the circumference. In the new method, the rate of the diameter is still slightly too small. Using the circumference to find the diameter makes it too long. Using the diameter to find the circumference makes it too short. In all cases where you use a given diameter to find the area, every one comes out slightly too small. Where you use the circumference to find the area, every one comes out slightly too large.] [Your servant Chunfeng and his colleagues, respectfully following the precise rate: multiply the circumference by 7 and divide by 22, and that is the diameter. Multiply the diameter by 22 and divide by 7, and that is the circumference. Find it according to the method, and you get the answer.]}
\Unit{jiuzhang-006.3}{6.3}{又術曰：徑自相乘，三之，四而一。{\zhsmall 按圓徑自乘爲外方，三之，四而一者，是爲圓居外方四分之三也。若令六觚之一靣乘半徑，其羃卽外方四分之一也。因而三之，卽亦居外方四分之三也。是爲圓裏十二觚之羃耳。取以爲圓，失之於微少。於徽新術，當徑自乘，又以一百五十七乘之，二百而一。}{\zhsmall 臣淳風等謹按密率：令徑自乘，以十一乘之，十四而一，卽圓羃也。}}{Another method: Multiply the diameter by itself, multiply by 3, and divide by 4. [Liu Hui: I note: Multiply the diameter of the circle by itself, and you get the outer square. Multiplying by 3 and dividing by 4 means that the circle takes up \(\tfrac{3}{4}\) of the outer square. If you multiply one side of the hexagon by half the diameter, its area is \(\tfrac{1}{4}\) of the outer square. Multiply that by 3, and it too takes up \(\tfrac{3}{4}\) of the outer square. That is only the area of the 12-gon inside the circle. Take it for the circle, and it comes out slightly too small. By Hui's new method, you should multiply the diameter by itself, multiply by 157 as well, and divide by 200.] [Your servant Chunfeng and his colleagues respectfully note: By the precise rate, multiply the diameter by itself, multiply by 11, and divide by 14. That is the area of the circle.]}
\Unit{jiuzhang-006.4}{6.4}{又術曰：周自相乘，十二而一。{\zhsmall 六觚之周，其於圓徑，三與一也。故六觚之周自相乘爲羃，若圓徑自乘者九方。九方凡爲十二觚者十有二，故曰十二而一，卽十二觚之羃也。今此令周自乘，非但若爲圓徑自乘者九方而已。然則十二而一，所得又非十二觚之類也。若欲以爲圓羃，失之於多矣。以六觚之周，十二而一可也。於徽新術，直令圓周自乘，又以二十五乘之，三百一十四而一，得圓羃。其率三百一十四者，周自乘之羃也。置周數六尺二寸八分，令自乘，得羃三十九萬四千三百八十四分；又置圓羃三萬一千四百分。皆以一千二百五十六約之，得此率。}{\zhsmall 臣淳風等謹按：方靣自乘，卽得其積。圓周求其羃，股率乃通。但此術所求，用三一爲率。圓田正法，半周及半徑以相乘。今乃用全周自乘，故須以十二爲母。何者？據全周而求半周，則須以二爲法；就全周而求半徑，復假六以除之。是二六相乘，除周自乘之數。依密率，以七乘之，八十八而一。}}{Another method: Multiply the circumference by itself, and divide by 12. [Liu Hui: The perimeter of the hexagon stands to the diameter of the circle as 3 to 1. So when you multiply the perimeter of the hexagon by itself to make an area, it is like 9 squares made by multiplying the diameter of the circle by itself. In all, 9 squares make 12 of the 12-gon. That is why it says to divide by 12, and you get the area of the 12-gon. Here, though, multiplying the circumference by itself is not merely like 9 squares made by multiplying the diameter of the circle by itself. So what you get by dividing by 12 is not even the same sort of thing as the 12-gon. If you want to take it for the area of the circle, it comes out too big. With the perimeter of the hexagon, dividing by 12 will do. By Hui's new method, just multiply the circumference of the circle by itself, multiply by 25 as well, and divide by 314, and you get the area of the circle. In this rate, 314 is the area made by multiplying the circumference by itself. Set out the circumference, 6 chi 2 cun 8 fen, and multiply it by itself to get an area of 394,384 fen. Also set out the area of the circle, 31,400 fen. Reduce both by 1,256, and you get this rate.] [Your servant Chunfeng and his colleagues respectfully note: Multiply the side of a square by itself, and you immediately get its area. To find the area from the circumference of a circle, it only works out with the altitude rate {\zhsmall [this edition: \mbox{假率,} the assumed rate, in the Siku quanshu]}. But for what it seeks, this method uses 3 and 1 as the rate. The proper rule for a circular field is to multiply half the circumference by half the diameter. Here, though, it multiplies the whole circumference by itself, so it has to take 12 as the denominator. Why? To find half the circumference from the whole circumference, you must use 2 as the divisor. To find half the diameter from the whole circumference, you must also rely on 6 as a divisor. So you multiply 2 and 6 together to divide the number made by multiplying the circumference by itself. By the precise rate, multiply by 7 and divide by 88.]}
\Unit{jiuzhang-006.5}{6.5}{今有宛田，下周三十步，徑十六步。問：爲田幾何？荅曰：一百二十步。}{Suppose there is a domed field with a lower circumference of 30 bu and a diameter of 16 bu. Question: How large is the field? Answer: 120 bu.}
\Unit{jiuzhang-006.6}{6.6}{又有宛田，下周九十九步，徑五十一步。問：爲田幾何？荅曰：五畝六十二步四分步之一。}{Again, there is a domed field with a lower circumference of 99 bu and a diameter of 51 bu. Question: How large is the field? Answer: 5 mu \(62\tfrac{1}{4}\) bu.}
\Unit{jiuzhang-006.7}{6.7}{術曰：以徑乘周，四而一。{\zhsmall 此術不驗，故推方錐以見其形。假令方錐下方六尺，高四尺。四尺爲股，下方之半三尺爲句，正靣邪爲弦，弦五尺也。令句弦相乘，四因之，得六十尺，卽方錐四靣見者之羃。若令其中容圓錐，圓錐見羃與方錐見羃，其率猶方羃之與圓羃也。按方錐下六尺，則方周二十四尺，以五尺乘而半之，則亦方錐之見羃。故求圓錐之數，折徑以乘下周之半，卽圓錐之羃也。今宛田上徑圓穹，而與圓錐同術，則羃失之於少矣。然其術難用，故略舉大較，施之大廣田也。求圓錐之羃，猶求圓田之羃也。今用兩全相乘，故以四爲法除之，亦如圓田矣。開立圓術說圓方諸率甚備，可以驗此。}}{Method: Multiply the diameter by the circumference, and divide by 4. [Liu Hui: This method does not check out, so I work through a square pyramid to show its shape. Suppose a square pyramid has a lower side of 6 chi and a height of 4 chi. Take 4 chi as the altitude, half the lower side, 3 chi, as the base, and the slant of the upright face as the hypotenuse. The hypotenuse is 5 chi. Multiply the base and hypotenuse together and multiply by 4 to get 60 chi. That is the exposed area of the four faces of the square pyramid. If you fit a circular cone inside it, the exposed area of the circular cone and the exposed area of the square pyramid stand in the same rate as the square's area to the circle's area {\zhsmall [this edition: the other way round, the circle's to the square's]}. I note: Since the square pyramid is 6 chi at the bottom, its square perimeter is 24 chi. Multiply that by 5 chi and halve it, and you also get the exposed area of the square pyramid. So to find the number for the circular cone, halve the diameter and multiply by half the lower circumference. That is the area of the circular cone. Now a domed field arches in a round vault across its upper diameter, yet it uses the same method as a circular cone, so the area comes out too small. Still, its method is hard to use, so the text gives only a rough estimate and applies it to large broad fields. Finding the area of a circular cone is just like finding the area of a circular field. Here we multiply the two wholes together, so we take 4 as the divisor and divide by it, just as with a circular field. The method for extracting the sphere explains the various rates of circle and square very thoroughly. You can check this against it.]}
\Unit{jiuzhang-006.8}{6.8}{今有弧田，弦三十步，矢十五步。問：爲田幾何？荅曰：一畝九十七步半。}{Suppose there is an arc field with a chord of 30 bu and an arrow of 15 bu. Question: How large is the field? Answer: 1 mu \(97\tfrac{1}{2}\) bu.}
\Unit{jiuzhang-006.9}{6.9}{又有弧田，弦七十八步二分步之一，矢十三步九分步之七。問：爲田幾何？荅曰：二畝一百五十五步八十一分步之五十六。}{Again, there is an arc field with a chord of \(78\tfrac{1}{2}\) bu and an arrow of \(13\tfrac{7}{9}\) bu. Question: How large is the field? Answer: 2 mu \(155\tfrac{56}{81}\) bu.}
\Unit{jiuzhang-006.10}{6.10}{術曰：以弦乘矢，矢又自乘，并之，二而一。{\zhsmall 方中之圓，圓裏十二觚之羃，合外方之羃四分之三也。方中合外方之半，則朱實合外方四分之一也。弧田，半圓之羃也，故依半圓之體而爲之術。以弦乘矢而半之，則爲黄羃；矢自乘而半之，爲二青羃。青黃相連爲弧體。弧體法當應規，令觚靣不至外畔，失之於少矣。圓田舊術以周三徑一爲率，俱得十二觚之羃，亦失之於少也。與此相似，指驗半圓之弧耳。若不滿半圓者，益復疎闊。宜依句股鋸圓材之術，以弧弦爲鋸道長，以矢爲句深，而求其徑。旣知圓徑，則弧可割分也。割之者，半弧田之弦以爲股，其矢爲句，爲之求弦，卽小弧之弦也。以半小弧之弦爲句，半圓徑爲弧，爲之求股，以減半徑，其餘卽小弦之矢也。割之又割，使至極細。但舉弦矢相乘之數，則必近密率矣。然於算數差繁，必欲有所㝷究也。若但度田，取其大數，舊術爲約耳。}}{Method: Multiply the chord by the arrow, also multiply the arrow by itself, add them, and divide by 2. [Liu Hui: Take a circle inside a square. The area of the 12-gon inside the circle makes \(\tfrac{3}{4}\) of the area of the outer square. The square inside makes half of the outer square, so the vermilion region makes \(\tfrac{1}{4}\) of the outer square. An arc field is the area of a semicircle, so the method is built on the body of a semicircle. Multiply the chord by the arrow and halve it, and you get the yellow area. Multiply the arrow by itself and halve it, and you get the two blue-green areas. Join the blue-green and the yellow together, and they make the body of the arc. By rule the body of an arc should match the compasses. But here the sides of the polygon stay short of the outer edge, and so it comes out too small. The old methods for the circular field use circumference 3 and diameter 1 as the rate. All of them give the area of the 12-gon, and they come out too small as well. This is like that, and only checks out for a semicircular arc. If it is less than a semicircle, it becomes rougher still. You should follow the base-and-altitude method for sawing a round timber. Take the chord of the arc as the length of the saw-track and the arrow as the base depth, and find its diameter. Once you know the diameter of the circle, you can cut and divide the arc. To cut it, take half the chord of the arc field as the altitude and its arrow as the base, and find the hypotenuse for them. That is the chord of the small arc. Take half the chord of the small arc as the base and half the circle's diameter as the arc {\zhsmall [this edition: as the hypotenuse, 弦 in the Siku quanshu, as the calculation needs]}, find the altitude for them, and subtract it from half the diameter. The remainder is the arrow of the small chord. Cut it and cut it again until it gets extremely fine. Just take the numbers from multiplying chord and arrow together, and you are bound to come close to the precise rate. Still, in calculation that is somewhat laborious, only for when you really want to get to the bottom of things. If you are only measuring a field and taking its rough figure, the old method is simpler.]}
\Unit{jiuzhang-007.1}{7.1}{今有環田，中周九十二步，外周一百二十二步，徑五步。{\zhsmall 此欲令與周三徑一之率相應，故言徑五步也。據中外周，以徽術言之，當徑四步一百五十七分步之一百二十二也。臣淳風等謹按：依密率，合徑四步二十二分步之十七。}問爲田幾何？荅曰：二畝五十五步。{\zhsmall 於徽術，當爲田二畝三十一步一百五十七分步之二十三。臣淳風等謹依密率，爲田二畝三十步二十二分步之十五。}}{Suppose there is an annular field with an inner circumference of 92 bu, an outer circumference of 122 bu, and a diameter of 5 bu. [Liu Hui: Here the problem wants to match the rate of circumference 3 to diameter 1, so it states a diameter of 5 bu. Going by the inner and outer circumferences, according to Hui's method the diameter should be \(4\tfrac{122}{157}\) bu. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the diameter should be \(4\tfrac{17}{22}\) bu.] Question: How large is the field? Answer: 2 mu 55 bu. [Liu Hui: By Hui's method, the field should be 2 mu \(31\tfrac{23}{157}\) bu. Your servant Chunfeng and his colleagues, respectfully following the precise rate, get a field of 2 mu \(30\tfrac{15}{22}\) bu.]}
\Unit{jiuzhang-007.2}{7.2}{又有環田，中周六十二步四分步之三，外周一百一十三步二分步之一，徑十二步三分步之二。{\zhsmall 此田環而不通匝，故徑十二步三分步之二。若據上周求徑者，此徑失之於多，過周三徑一之率，蓋爲疎矣。於徽術，當徑八步六百二十八分步之五十一。臣淳風等謹按：依周三徑一考之，合徑八步二十四分步之一十一；依密率，合徑八步一百七十六分步之一十三。}問爲田幾何？荅曰：四畝一百五十六步四分步之一。{\zhsmall 於徽術，當爲田二畝二百三十二步五千二十四分步之七百八十七也。依周三徑一，爲田三畝二十五步六十四分步之二十五。臣淳風等謹按：密率，爲田二畝二百三十一步一千四百八分步之七百一十七也。}}{Again, there is an annular field with an inner circumference of \(62\tfrac{3}{4}\) bu, an outer circumference of \(113\tfrac{1}{2}\) bu, and a diameter of \(12\tfrac{2}{3}\) bu. [Liu Hui: This field curves around without completing a full circuit, so its diameter is \(12\tfrac{2}{3}\) bu. If you find the diameter from the circumferences above, this diameter comes out too big. It goes past the rate of circumference 3 to diameter 1, and that is quite rough. By Hui's method, the diameter should be \(8\tfrac{51}{628}\) bu. Your servant Chunfeng and his colleagues respectfully note: If you check it by circumference 3 to diameter 1, the diameter should be \(8\tfrac{11}{24}\) bu. By the precise rate, the diameter should be \(8\tfrac{13}{176}\) bu.] Question: How large is the field? Answer: 4 mu \(156\tfrac{1}{4}\) bu. [Liu Hui: By Hui's method, the field should be 2 mu \(232\tfrac{787}{5{,}024}\) bu. By circumference 3 to diameter 1, the field is 3 mu \(25\tfrac{25}{64}\) bu. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the field is 2 mu \(231\tfrac{717}{1{,}408}\) bu.]}
\Unit{jiuzhang-007.3}{7.3}{術曰：并中外周而半之，以徑乘之，爲積步。{\zhsmall 此田截齊中外之周，周則爲長；并而半之者，亦以盈補虚也。此可令中外周各自爲圓田，以中圓減外圓，餘則環實也。按此術：置中外周步數於上，分母子於下。母乘子者，爲中外周俱有餘分，故以互乘齊其子，母相乘同其母。子齊母同，故通全步，內分子。并而半之者，以盈補虚，得中平之周。周則爲從，徑則爲廣，故廣從相乘而得其積。旣合分母，還須分母出之，故令周徑分母相乘而連除之，卽得積步。不盡，以等數除之而命分。以畝法除積步，得畝數也。}}{Method: Add the inner and outer circumferences and halve the sum, then multiply by the diameter. That gives the area in bu. [Liu Hui: In this field, you cut and even out the inner and outer circumferences, and the circumference becomes the length. Adding and halving them is also filling the void with the excess. Here you can also let the inner and outer circumferences each form a circular field of its own, and subtract the inner circle from the outer circle. The remainder is the area of the annulus. I note: In this method, set out the numbers of bu of the inner and outer circumferences above, and the denominators and numerators below. Why multiply denominator by numerator? Because both the inner and outer circumferences have leftover parts, so we cross-multiply to bring their numerators into step and multiply the denominators together to make their denominators the same. Once the numerators are brought into step and the denominators made the same, convert the whole bu into parts and add in the numerators. Adding and halving them fills the void with the excess and gives the mean circumference. The circumference is the length and the diameter is the breadth, so multiplying breadth and length together gives the area. Since we combined the denominators, we still have to take them back out. So multiply the denominators of the circumference and the diameter together and divide jointly by them, and you get the area in bu. If it does not divide evenly, divide by the common measure and name the fraction. Divide the area in bu by the mu divisor, and you get the number of mu.]}
\Unit{jiuzhang-007.4}{7.4}{密率術曰：置中外周步數，分母子各居其下，母互乘子，分母相乘，通全步，內分子，并而半之。又可以中周減外周，餘半之，以益中周。徑亦通分內子，以乘周爲實，分母相乘爲法，除之爲積步。餘積步之分，等數約之。以畝法除之，卽畝數也。}{Precise-rate method: Set out the numbers of bu of the inner and outer circumferences, with the denominator and numerator of each placed underneath it. Cross-multiply the denominators and numerators, multiply the denominators together, convert the whole bu into parts, add in the numerators, then add them and halve the sum. You may also subtract the inner circumference from the outer circumference, halve the remainder, and increase the inner circumference by it. For the diameter too, convert into parts and add in the numerator, and multiply it by the circumference as the dividend. Multiply the denominators together as the divisor, and divide to get the area in bu. For any leftover fraction of the area in bu, reduce it by the common measure. Divide by the mu divisor, and that is the number of mu.}
\UnitHead{jiuzhang-007.5}{7.5}{九章算術卷一}{Nine Chapters on the Mathematical Art, Chapter 1}
\Unit{jiuzhang-007.6}{7.6}{九章算術卷一訂訛補圖{\zhsmall 算經十書之二} 休寧戴震東原}{Nine Chapters on the Mathematical Art, Chapter 1: Corrections of Errors and Supplemented Diagrams [Series note: Second of the \emph{Ten Mathematical Classics}] Dai Zhen, styled Dongyuan, of Xiuning}
\Unit{jiuzhang-007.7}{7.7}{臣淳風等謹按：母互乘子，副并爲平實者，定此平實立限，衆子所當損益，如限爲平。{\zhsmall 據首問：第二數母三、第三數母四互乘第一數子一，得十二；第一數母三、第三數母四互乘第二數子二，得二十四；第一、第二數母各三互乘第三數子三，得二十七；并之，共六十三，爲平實。母三三相乘，又與四乘，得三十六，爲法。列數凡三，卽以三乘十二，得三十六；乘二十四，得七十二；乘二十七，得八十一，爲列實。亦以三乘法三十六，得一百八。平實六十三減列實三十六，少二十七；減七十二，餘九；減八十一，餘十八。約之，九爲一，則十八爲二，而二十七爲三，平實六十三爲七，法一百八爲十二，命爲十二分之七。設以十二作三數，三分之一則四也，三分之二則八也，四分之三則九也。定平實七立限，八減一、九減二皆七，所減之一、二益於四亦七，損多益少，適如其限，故云「定此平實立限」，又云「如限爲平」。原本「立」訛作「主」，「如」訛作「知」，遂不可通。}}{[Your servant Chunfeng and his colleagues respectfully note: As for cross-multiplying the denominators and numerators and adding them on the side as the leveling dividend, fixing this leveling dividend sets up a limit, and the various numerators are to be diminished or increased so as to match the limit and become level.] [Dai Zhen: Take the first problem. Cross-multiply the first number's numerator 1 by the second number's denominator 3 and the third number's denominator 4 to get 12. Cross-multiply the second number's numerator 2 by the first number's denominator 3 and the third number's denominator 4 to get 24. Cross-multiply the third number's numerator 3 by the first and second numbers' denominators, each 3, to get 27. Add them for a total of 63 as the leveling dividend. Multiply the denominators 3 and 3 together, then multiply by 4 to get 36 as the divisor. There are 3 listed numbers in all, so multiply 12 by 3 to get 36, multiply 24 by 3 to get 72, and multiply 27 by 3 to get 81 as the listed dividends. Also multiply the divisor 36 by 3 to get 108. Subtract the leveling dividend 63 from the listed dividend 36, and it falls short by 27. Subtract it from 72, and 9 is left. Subtract it from 81, and 18 is left. Reduce them: 9 becomes 1, so 18 becomes 2 and 27 becomes 3, the leveling dividend 63 becomes 7, and the divisor 108 becomes 12, named as \(\tfrac{7}{12}\). Suppose we make three numbers from 12: \(\tfrac{1}{3}\) is 4, \(\tfrac{2}{3}\) is 8, and \(\tfrac{3}{4}\) is 9. Fix the leveling dividend 7 to set up a limit. 8 minus 1 and 9 minus 2 are both 7, and adding the subtracted 1 and 2 to 4 also gives 7. Diminishing the larger and increasing the smaller brings them right to the limit. That is why it says ``fixing this leveling dividend sets up a limit,'' and again ``match the limit and become level.'' In the original edition, ``sets up'' was corrupted to ``governs,'' and ``match'' was corrupted to ``know,'' so that it became unintelligible.]}
\Unit{jiuzhang-007.8}{7.8}{按：半周爲從，半徑爲廣，故廣從相乘爲積步也。}{[Liu Hui: I note: Half the circumference is the length and half the diameter is the breadth, so multiplying breadth and length together gives the area in bu.]}
\Unit{jiuzhang-007.9}{7.9}{假令圓徑二尺，圓中容六觚之一面{\zhsmall 「六觚」原本訛作「六弧」。考六角形，其平面亦有六；八角形，其平面亦有八；古人謂之六觚、八觚。若截圓形爲六，古人謂之弧背，其弧卽圓周，不得云「圓中容六弧之一面」。後或言「弧」，或言「觚」，義各不同。原本「觚」皆訛作「弧」，遂𫎇混不可通。}}{[Liu Hui: Suppose the circle's diameter is 2 chi, and the circle contains one side of a hexagon] [Dai Zhen: In the original edition, ``hexagon'' was corrupted to ``six-arc.'' Look at a six-cornered figure: it also has 6 straight sides. An eight-cornered figure also has 8 straight sides. The ancients called them a hexagon and an octagon. If you cut a circular figure into 6 parts, the ancients called them arc-backs. Their arc is the circle's circumference itself, so you cannot say ``the circle contains one side of a six-arc.'' Later the text sometimes speaks of an ``arc'' and sometimes of a ``corner,'' and the meaning of each is different. In the original edition, ``corner'' was everywhere corrupted to ``arc,'' so that they became muddled together and unintelligible.]}
\Unit{jiuzhang-007.10}{7.10}{圓內容六觚之圖 {\zhsmall 劉徽以圓田用周三徑一之率，周三者，從其六觚之環耳，以推圓規多少之較，乃弓之與弦也。六觚之一面與圓徑之半，其數均等，叠兩圓觀之，疎密顯然矣。}}{Diagram of a Hexagon Inscribed in a Circle [Dai Zhen: Liu Hui holds that when the circular field uses the rate of circumference 3 to diameter 1, the circumference of 3 simply follows the ring of the hexagon. Use this to gauge how much more or less the compass-drawn circle is, and it is like the bow and the chord. One side of the hexagon and half the diameter of the circle are equal in number. Lay the two circles one over the other and look at them, and you can see plainly how rough and how precise they are.]}
\Diagram{\begin{tikzpicture}[x=23mm,y=23mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6}{6}\selectfont}]
\draw[line width=.3pt] (0,0) circle [radius=1];
\draw[line width=.3pt] (0,-1) circle [radius=1];
\draw[line width=.3pt] (0.866,0.5) -- (0,1) -- (-0.866,0.5) -- (-0.866,-0.5) -- (0,-1) -- (0.866,-0.5) -- cycle;
\draw[line width=.3pt] (0,1) -- (0,-2);
\draw[line width=.3pt] (0.866,0.5) -- (-0.866,-0.5);
\draw[line width=.3pt] (-0.866,0.5) -- (0.866,-0.5);
\draw[line width=.3pt] (0,-1) -- (-0.866,-1.5);
\draw[line width=.3pt] (0,-1) -- (0.866,-1.5);
\node[rotate=-60] at (-0.066,-0.107) {六};
\node[rotate=-60] at (-0.15,-0.1555) {觚};
\node[rotate=-60] at (-0.234,-0.204) {之};
\node[rotate=-60] at (-0.318,-0.2525) {一};
\node[rotate=-60] at (-0.402,-0.301) {面};
\node[rotate=-60] at (-0.486,-0.3495) {卽};
\node[rotate=-60] at (-0.57,-0.398) {圓};
\node[rotate=-60] at (-0.654,-0.4465) {半};
\node[rotate=-60] at (-0.738,-0.495) {徑};
\end{tikzpicture}}{The hexagon in the circle. The second circle has its center in a corner of the hexagon. Along the radius: ``one side of the hexagon is half the diameter of the circle''.}
\Unit{jiuzhang-007.11}{7.11}{以九十六觚之幂減之，餘六百二十五分寸之以百五，謂之差幂；倍之，爲分寸之二百一十。{\zhsmall 「爲分寸」者𫎇上省文，謂六百二十五分寸之二百一十也。}}{[Liu Hui: Subtract the area of the 96-gon from it. The remainder, \(\tfrac{105}{625}\) cun {\zhsmall [this edition: \mbox{一百五,} 105, for the 以百五 of the print]}, is called the difference area. Double it, and it makes 210 parts of a cun.] [Dai Zhen: ``Makes parts of a cun'' is an ellipsis carrying over from above, meaning \(\tfrac{210}{625}\) cun.]}
\Unit{jiuzhang-007.12}{7.12}{以此術求之，得幂一百六十一寸有奇，其數相近矣。此術微少，而斛差幂六百二十五分寸之一百五，以十二觚之幂爲率消息，當取此分寸之三十六。{\zhsmall 「取此分寸」亦𫎇上省文，謂六百二十五分寸之三十六也。}}{[Liu Hui: Find it by this method, and you get an area of 161 cun and a fraction. The numbers are close. This method is slightly too small, while the hu's difference area is \(\tfrac{105}{625}\) cun. Taking the area of the 12-gon as the rate and adjusting proportionally, you should take 36 of these parts of a cun.] [Dai Zhen: ``Take these parts of a cun'' is also an ellipsis carrying over from above, meaning \(\tfrac{36}{625}\) cun.]}
\Unit{jiuzhang-007.13}{7.13}{臣淳風等謹按：依密率，以七乘周，二十二而一，卽徑；以二十二乘徑，七而一，卽周。依術求之，卽得。{\zhsmall 「徑七周二十二」，乃祖氏之約率，非密率也。淳風等以爲密率，失其實矣。徽率與祖氏之約率相較，則徽率密於約率。} 弧田圖 {\zhsmall 據注意，取半圓驗之，黃幂令損益相補，適滿大方四分之一，則靑幂適八分之一也。合靑、黃幂爲半外方四分之三，朱實與黃幂相等。舊以十觚之幂爲圓幂，又以半圓論弧矢，立法之疎顯然。}}{[Your servant Chunfeng and his colleagues respectfully note: By the precise rate, multiply the circumference by 7 and divide by 22, and that is the diameter. Multiply the diameter by 22 and divide by 7, and that is the circumference. Find it by the method, and you get the answer.] [Dai Zhen: ``Diameter 7, circumference 22'' is Master Zu's approximate rate, not his precise rate. Chunfeng and his colleagues took it for the precise rate, missing the truth. Compare Hui's rate with Master Zu's approximate rate, and Hui's rate is more precise than the approximate rate.] Diagram of the Arc Field [Dai Zhen: Following the intent of the commentary, take a semicircle to check it. Diminish and increase the yellow area to fill itself out, and it fills exactly \(\tfrac{1}{4}\) of the large square, while the blue-green area is exactly \(\tfrac{1}{8}\). Combining the blue-green and yellow areas makes \(\tfrac{3}{4}\) of half the outer square, and the vermilion region equals the yellow area. Of old they took the area of the 10-gon {\zhsmall [this edition: the 12-gon is meant]} as the area of the circle, and also discussed the arc and arrow in terms of a semicircle. You can see plainly how rough a rule they set up.]}
\Diagram{\begin{tikzpicture}[x=30mm,y=30mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8.6}{8.6}\selectfont}]
\draw[line width=.3pt] (-1,-1) -- (1,-1) -- (1,1) -- (-1,1) -- cycle;
\draw[line width=.3pt] (0,0) circle [radius=1];
\draw[line width=.3pt] (1,0) -- (0.866,0.5) -- (0.5,0.866) -- (0,1) -- (-0.5,0.866) -- (-0.866,0.5) -- (-1,0) -- (-0.866,-0.5) -- (-0.5,-0.866) -- (0,-1) -- (0.5,-0.866) -- (0.866,-0.5) -- cycle;
\draw[line width=.3pt] (1,0) -- (-1,0);
\draw[line width=.3pt] (0.866,0.5) -- (-0.866,-0.5);
\draw[line width=.3pt] (0.5,0.866) -- (-0.5,-0.866);
\draw[line width=.3pt] (0,1) -- (0,-1);
\draw[line width=.3pt] (-0.5,0.866) -- (0.5,-0.866);
\draw[line width=.3pt] (-0.866,0.5) -- (0.866,-0.5);
\draw[line width=.3pt] (-1,0) -- (0,-1) -- (1,0);
\draw[line width=.3pt] (-0.5,0.866) -- (-0.134,0.5) -- (0,0);
\draw[line width=.3pt] (0,1) -- (0.5,0.866) -- (1,1);
\node at (0.19,0.83) {黃};
\node at (0.19,0.73) {幂};
\node at (-0.235,0.83) {黃};
\node at (-0.235,0.73) {幂};
\node at (-0.067,0.64) {損};
\node[rotate=30] at (-0.205,0.485) {損};
\node[rotate=-45] at (0.61,0.57) {黃};
\node[rotate=-45] at (0.5393,0.4993) {幂};
\node[rotate=-75] at (0.845,0.205) {黃};
\node[rotate=-75] at (0.7484,0.1791) {幂};
\node[rotate=45] at (-0.565,0.625) {靑};
\node[rotate=45] at (-0.4943,0.5543) {幂};
\node[rotate=75] at (-0.8,0.215) {靑};
\node[rotate=75] at (-0.7034,0.1891) {幂};
\node[rotate=-90] at (0.5,0.932) {益};
\node at (0.925,0.815) {益};
\node at (0.06,-0.4) {朱};
\node at (-0.06,-0.4) {實};
\end{tikzpicture}}{The arc field. 黃幂 yellow area, 靑幂 blue-green area, 朱實 vermilion area, 損 taken away, 益 added.}
\Chapter{4}{卷第二}{Volume 2. Millet and Hulled Grain (\emph{sumi})}{Volume 2. Millet and Hulled Grain (sumi)}{Volume 2. Millet and Hulled Grain (\emph{sumi})}
\Unit{jiuzhang-008.1}{8.1}{九章算術卷第二{\zhsmall 算經十書之二} 魏劉徽注 唐朝議大夫行太史令上輕車都尉臣李淳風等奉勅注釋}{Nine Chapters on the Mathematical Art, Chapter 2 [Series note: Second of the \emph{Ten Mathematical Classics}] Commentary by Liu Hui of Wei; annotated and explained by imperial decree by Your servant Li Chunfeng and his colleagues of Tang, Grand Master for Court Discussion, Acting Grand Astrologer, and Senior Commandant of Light Chariots}
\Unit{jiuzhang-008.2}{8.2}{粟米{\zhsmall 以御交質變易}}{Millet and Hulled Grain [Liu Hui: To handle trade and conversion]}
\Unit{jiuzhang-008.3}{8.3}{粟米之法{\zhsmall 凡此諸率相與大通，其特相求，各如本率。可約者約之，别術然也。}粟率五十，糲米三十，粺米二十七，糳米二十四，御米二十一，小䵂十三半，大䵂五十四，糲飯七十五，粺飯五十四，糳飯四十八，御飯四十二，菽、荅、麻、麥各四十五，稻六十，䜴六十三，飱九十，熟菽一百三半，糵一百七十五。}{Rule for Millet and Hulled Grain [Liu Hui: In every case, all these rates pass freely into one another. When you find one specifically from another, each follows its basic rate. Where they can be reduced, reduce them. That is how the individual methods work.] The rate for millet is 50, coarse hulled grain 30, fine hulled grain 27, polished hulled grain 24, imperial hulled grain 21, fine wheat meal \(13\tfrac{1}{2}\), coarse wheat meal 54, cooked coarse grain 75, cooked fine grain 54, cooked polished grain 48, cooked imperial grain 42, soybeans, small beans, hemp seed, and wheat 45 each, paddy rice 60, fermented beans 63, soaked cooked grain 90, cooked soybeans \(103\tfrac{1}{2}\), and malt 175.}
\Unit{jiuzhang-008.4}{8.4}{今有{\zhsmall 此都術也。凡九數以爲篇名，可以廣施諸率，所謂告往而知來，舉一隅而三隅反者也。誠能分詭數之紛雜，通彼此之否塞，因物成率，審辨名分，平其偏頗，齊其參差，則終無不歸於此術也。}}{Suppose There Is [Liu Hui: This is the general method. In all that the nine kinds of calculation take as chapter titles, it can be widely applied across all rates. It is what is called being told what has gone before and knowing what is to come, holding up one corner and coming back with the other three. If you can truly sort out the tangle of tricky numbers, open up the blockages between one thing and another, form rates according to the things themselves, carefully distinguish names and shares, level out what is lopsided, and bring into step what is uneven, then in the end there is nothing that does not come back to this method.]}
\Unit{jiuzhang-008.5}{8.5}{術曰：以所有數乘所求率爲實，以所有率爲法。{\zhsmall 少者多之始，一者數之母，故爲率者必等之於一。據粟率五、糲率三，是粟五而爲一，糲米三而爲一也。欲化粟爲米者，糲當先本是一。一者，謂以五約之，令五而爲一也。訖，乃以三乘之，令一而爲三。如是，則率等於一，以五爲三矣。然先除後乘，或有餘分，故術反之。又究言之，知粟五升爲糲米三升；分言之，知粟一斗爲糲米五分斗之三。以五爲母，三爲子。以粟求糲米者，以子乘，其母報除也。然則所求之率常爲母也。臣淳風等謹按：宜云「所求之率常爲子，所有之率常爲母」，今乃云「所求之率常爲母」，知脫錯也。}實如法而一。}{Method: Multiply the given number by the sought rate as the dividend, and take the given rate as the divisor. [Liu Hui: The few are the beginning of the many, and 1 is the mother of numbers. So whoever works with rates must equate them at 1. With the millet rate 5 and the coarse-grain rate 3, this means 5 of millet makes 1, and 3 of coarse hulled grain makes 1. If you want to turn millet into hulled grain, the coarse hulled grain {\zhsmall [this edition: the millet is meant: it is the 5 of millet that is made 1]} must first be based on 1. Making it 1 means reducing it by 5, turning 5 into 1. When this is done, multiply it by 3, turning 1 into 3. In this way we equate the rates at 1, turning 5 into 3. But dividing first and multiplying afterward may leave a leftover fraction, so the method reverses the order. Again, put in full, we know that 5 sheng of millet make 3 sheng of coarse hulled grain. Put in parts, we know that 1 dou of millet makes \(\tfrac{3}{5}\) dou of coarse hulled grain. Take 5 as the denominator and 3 as the numerator. To seek coarse hulled grain from millet, multiply by the numerator and divide in return by its denominator. So the sought rate is always the denominator. Your servant Chunfeng and his colleagues respectfully note: It should say ``the sought rate is always the numerator, and the given rate is always the denominator.'' Here, though, it says ``the sought rate is always the denominator,'' so we know words have been dropped and scrambled.] Divide the dividend by the divisor.}
\Unit{jiuzhang-008.6}{8.6}{今有粟一斗，欲爲糲米。問得幾何？荅曰：爲糲米六升。術曰：以粟求糲米，三之，五而一。{\zhsmall 臣淳風等謹按：都術以所求率乘有所數，以所有率爲法。此術以粟求米，故粟爲所有數；三是米率，故三爲所求率；五是粟率，故五爲所有率。粟率五十，米率三十，退位求之，故唯云三、五也。}}{Suppose there is 1 dou of millet, and you want to make it into coarse hulled grain. Question: How much do you get? Answer: It makes 6 sheng of coarse hulled grain. Method: To seek coarse hulled grain from millet, multiply by 3 and divide by 5. [Your servant Chunfeng and his colleagues respectfully note: The general method multiplies the sought rate by the given number and takes the given rate as the divisor. This method seeks hulled grain from millet, so millet is the given number. 3 is the hulled-grain rate, so 3 is the sought rate. 5 is the millet rate, so 5 is the given rate. The millet rate is 50 and the hulled-grain rate is 30. It is found by shifting back one place, so the text says only 3 and 5.]}
\Unit{jiuzhang-008.7}{8.7}{今有粟二斗一升，欲爲粺米。問得幾何？荅曰：爲粺米一斗一升五十分升之十七。術曰：以粟求粺米，二十七之，五十而一。{\zhsmall 臣淳風等謹按：粺米之率二十有七，故直以二十七之，五十而一也。}}{Suppose there is 2 dou 1 sheng of millet, and you want to make it into fine hulled grain. Question: How much do you get? Answer: It makes 1 dou \(1\tfrac{17}{50}\) sheng of fine hulled grain. Method: To seek fine hulled grain from millet, multiply by 27 and divide by 50. [Your servant Chunfeng and his colleagues respectfully note: The rate for fine hulled grain is 27, so you simply multiply by 27 and divide by 50.]}
\Unit{jiuzhang-008.8}{8.8}{今有粟四斗五升，欲爲糳米。問得幾何？荅曰：爲糳米二斗一升五分升之三。術曰：以粟求糳米，十二之，二十五而一。{\zhsmall 臣淳風等謹按：糳米之率二十有四，以爲率太䌓，故因而半之。半所求之率，以乘所有之數；所求之率旣減半，所有之率亦減半，是故十二乘之，二十五而一也。}}{Suppose there is 4 dou 5 sheng of millet, and you want to make it into polished hulled grain. Question: How much do you get? Answer: It makes 2 dou \(1\tfrac{3}{5}\) sheng of polished hulled grain. Method: To seek polished hulled grain from millet, multiply by 12 and divide by 25. [Your servant Chunfeng and his colleagues respectfully note: The rate for polished hulled grain is 24. Taking this rate as too cumbersome, you halve it. Halve the sought rate to multiply by the given number. Since the sought rate has been cut in half, the given rate is also cut in half, and that is why you multiply by 12 and divide by 25.]}
\Unit{jiuzhang-008.9}{8.9}{今有粟七斗九升，欲爲御米。問得幾何？荅曰：爲御米三斗三升五十分升之九。術曰：以粟求御米，二十一之，五十而一。}{Suppose there is 7 dou 9 sheng of millet, and you want to make it into imperial hulled grain. Question: How much do you get? Answer: It makes 3 dou \(3\tfrac{9}{50}\) sheng of imperial hulled grain. Method: To seek imperial hulled grain from millet, multiply by 21 and divide by 50.}
\Unit{jiuzhang-008.10}{8.10}{今有粟一斗，欲爲小䵂。問得幾何？荅曰：爲小䵂二升一十分升之七。術曰：以粟求小䵂，二十七之，百而一。{\zhsmall 臣淳風等謹按：小䵂之率十三有半。半者二爲母，以二通之，得二十七，爲所求率；又以母二通其粟率，得一百，爲所有率。凡本率有分者，須卽乘除也。他皆倣此。}}{Suppose there is 1 dou of millet, and you want to make it into fine wheat meal. Question: How much do you get? Answer: It makes \(2\tfrac{7}{10}\) sheng of fine wheat meal. Method: To seek fine wheat meal from millet, multiply by 27 and divide by 100. [Your servant Chunfeng and his colleagues respectfully note: The rate for fine wheat meal is \(13\tfrac{1}{2}\). For a half, 2 is the denominator. Convert it into parts with 2 to get 27 as the sought rate. Also convert the millet rate into parts with the denominator 2 to get 100 as the given rate. In every case where a basic rate has a fraction, you must immediately multiply to clear it. All other cases follow this.]}
\Unit{jiuzhang-008.11}{8.11}{今有粟九斗八升，欲爲大䵂。問得幾何？荅曰：爲大䵂一十斗五升二十五分升之二十一。術曰：以粟求大䵂，二十七之，二十五而一。{\zhsmall 臣淳風等謹按：大䵂之率五十有四，因其可半，故二十七之，亦如粟求糳米，半其二率。}}{Suppose there is 9 dou 8 sheng of millet, and you want to make it into coarse wheat meal. Question: How much do you get? Answer: It makes 10 dou \(5\tfrac{21}{25}\) sheng of coarse wheat meal. Method: To seek coarse wheat meal from millet, multiply by 27 and divide by 25. [Your servant Chunfeng and his colleagues respectfully note: The rate for coarse wheat meal is 54. Because it can be halved, you multiply by 27, halving both rates just as when seeking polished hulled grain from millet.]}
\Unit{jiuzhang-008.12}{8.12}{今有粟二斗三升，欲爲糲飯。問得幾何？荅曰：爲糲飯三斗四升半。術曰：以粟求糲飯，三之，二而一。{\zhsmall 臣淳風等謹按：糲飯之率七十有五，粟求糲飯，合以此數乘之。今以等數二十有五約其二率，所求之率得三，所有之率得二，故以三乘、二除。}}{Suppose there is 2 dou 3 sheng of millet, and you want to make it into cooked coarse grain. Question: How much do you get? Answer: It makes 3 dou \(4\tfrac{1}{2}\) sheng of cooked coarse grain. Method: To seek cooked coarse grain from millet, multiply by 3 and divide by 2. [Your servant Chunfeng and his colleagues respectfully note: The rate for cooked coarse grain is 75, and when seeking cooked coarse grain from millet you should multiply by this number. Here, reduce both rates by the common measure 25: the sought rate becomes 3 and the given rate becomes 2, so you multiply by 3 and divide by 2.]}
\Unit{jiuzhang-008.13}{8.13}{今有粟三斗六升，欲爲粺飯。問得幾何？荅曰：爲粺飯三斗八升二十五分升之二十二。術曰：以粟求粺飯，二十七之，二十五而一。{\zhsmall 臣淳風等謹按：此術與大䵂多同。}}{Suppose there is 3 dou 6 sheng of millet, and you want to make it into cooked fine grain. Question: How much do you get? Answer: It makes 3 dou \(8\tfrac{22}{25}\) sheng of cooked fine grain. Method: To seek cooked fine grain from millet, multiply by 27 and divide by 25. [Your servant Chunfeng and his colleagues respectfully note: This method is much the same as that for coarse wheat meal.]}
\Unit{jiuzhang-008.14}{8.14}{今有粟八斗六升，欲爲糳飯。問得幾何？荅曰：爲糳飯八斗二升二十五分升之一十四。術曰：以粟求糳飯，二十四之，二十五而一。{\zhsmall 臣淳風等謹按：糳飯率四十八，此亦半二率而乘除。}}{Suppose there is 8 dou 6 sheng of millet, and you want to make it into cooked polished grain. Question: How much do you get? Answer: It makes 8 dou \(2\tfrac{14}{25}\) sheng of cooked polished grain. Method: To seek cooked polished grain from millet, multiply by 24 and divide by 25. [Your servant Chunfeng and his colleagues respectfully note: The rate for cooked polished grain is 48. Here too you halve both rates and then multiply and divide.]}
\Unit{jiuzhang-008.15}{8.15}{今有粟九斗八升，欲爲御飯。問得幾何？荅曰：爲御飯八斗二升二十五分升之八。術曰：以粟求御飯，二十一之，二十五而一。{\zhsmall 臣淳風等謹按：此術半率，亦與糳飯多同。}}{Suppose there is 9 dou 8 sheng of millet, and you want to make it into cooked imperial grain. Question: How much do you get? Answer: It makes 8 dou \(2\tfrac{8}{25}\) sheng of cooked imperial grain. Method: To seek cooked imperial grain from millet, multiply by 21 and divide by 25. [Your servant Chunfeng and his colleagues respectfully note: This method halves the rates, and is also much the same as that for cooked polished grain.]}
\Unit{jiuzhang-008.16}{8.16}{今有粟三斗少半升，欲爲菽。問得幾何？荅曰：爲菽二斗七升一十分升之三。}{Suppose there is 3 dou \(\tfrac{1}{3}\) sheng of millet, and you want to make it into soybeans. Question: How much do you get? Answer: It makes 2 dou \(7\tfrac{3}{10}\) sheng of soybeans.}
\Unit{jiuzhang-008.17}{8.17}{今有粟四斗一升太半升，欲爲荅。問得幾何？荅曰：爲荅三斗七升半。}{Suppose there is 4 dou \(1\tfrac{2}{3}\) sheng of millet, and you want to make it into small beans. Question: How much do you get? Answer: It makes 3 dou \(7\tfrac{1}{2}\) sheng of small beans.}
\Unit{jiuzhang-008.18}{8.18}{今有粟五斗太半升，欲爲麻。問得幾何？荅曰：爲麻四斗五升五分升之三。}{Suppose there is 5 dou \(\tfrac{2}{3}\) sheng of millet, and you want to make it into hemp seed. Question: How much do you get? Answer: It makes 4 dou \(5\tfrac{3}{5}\) sheng of hemp seed.}
\Unit{jiuzhang-008.19}{8.19}{今有粟一十斗八升五分升之二，欲爲麥。問得幾何？荅曰：爲麥九斗七升二十五分升之一十四。}{Suppose there is 10 dou \(8\tfrac{2}{5}\) sheng of millet, and you want to make it into wheat. Question: How much do you get? Answer: It makes 9 dou \(7\tfrac{14}{25}\) sheng of wheat.}
\Unit{jiuzhang-008.20}{8.20}{術曰：以粟求菽、荅、麻、麥，皆九之，十而一。{\zhsmall 臣淳風等謹按：四術率並四十五，皆是爲粟所求，俱合以此率乘其本粟。術欲從省，先以等數五約之，所求之率得九，所有之率得十，故九乘十除，義由於此。}}{Method: To seek soybeans, small beans, hemp seed, or wheat from millet, in every case multiply by 9 and divide by 10. [Your servant Chunfeng and his colleagues respectfully note: The rates for all four methods are alike 45, and all are sought from millet, so in all of them you should multiply the original millet by this rate. Seeking simplicity, the method first reduces them by the common measure 5. The sought rate becomes 9 and the given rate becomes 10, and that is the reason for multiplying by 9 and dividing by 10.]}
\Unit{jiuzhang-009.1}{9.1}{今有粟七斗五升七分升之四，欲爲稻，問得幾何？荅曰：爲稻九斗三十五分升之二十四。}{Suppose there is 7 dou \(5\tfrac{4}{7}\) sheng of millet, and you want to make it into paddy rice. Question: How much do you get? Answer: It makes 9 dou \(\tfrac{24}{35}\) sheng of paddy rice.}
\Unit{jiuzhang-009.2}{9.2}{術曰：以粟求稻，六之，五而一。{\zhsmall 臣淳風等謹按：稻率六十，亦約二率而乘除。}}{Method: To seek paddy rice from millet, multiply by 6 and divide by 5. [Your servant Chunfeng and his colleagues respectfully note: The rate for paddy rice is 60. Here too you reduce both rates and then multiply and divide.]}
\Unit{jiuzhang-009.3}{9.3}{今有粟七斗八升，欲爲䜴，問得幾何？荅曰：爲䜴九斗八升二十五分升之七。}{Suppose there is 7 dou 8 sheng of millet, and you want to make it into fermented beans. Question: How much do you get? Answer: It makes 9 dou \(8\tfrac{7}{25}\) sheng of fermented beans.}
\Unit{jiuzhang-009.4}{9.4}{術曰：以粟求䜴，六十三之，五十而一。}{Method: To seek fermented beans from millet, multiply by 63 and divide by 50.}
\Unit{jiuzhang-009.5}{9.5}{今有粟五斗五升，欲爲飱，問得幾何？荅曰：爲飱九斗九升。}{Suppose there is 5 dou 5 sheng of millet, and you want to make it into soaked cooked grain. Question: How much do you get? Answer: It makes 9 dou 9 sheng of soaked cooked grain.}
\Unit{jiuzhang-009.6}{9.6}{術曰：以粟求飱，九之，五而一。{\zhsmall 臣淳風等謹按：飱率九十，退位與求稻多同。}}{Method: To seek soaked cooked grain from millet, multiply by 9 and divide by 5. [Your servant Chunfeng and his colleagues respectfully note: The rate for soaked cooked grain is 90. Shifting back one place is much the same as when seeking paddy rice.]}
\Unit{jiuzhang-009.7}{9.7}{今有粟四斗，欲爲熟菽，問得幾何？荅曰：爲熟菽八斗二升五分升之四。}{Suppose there is 4 dou of millet, and you want to make it into cooked soybeans. Question: How much do you get? Answer: It makes 8 dou \(2\tfrac{4}{5}\) sheng of cooked soybeans.}
\Unit{jiuzhang-009.8}{9.8}{術曰：以粟求熟菽，二百七之，百而一。{\zhsmall 臣淳風等謹按：熟菽之率一百三半。半者，其母二，故以母二通之。所求之率旣被二乘，所有之率隨而俱長，故以二百七之，百而一。}}{Method: To seek cooked soybeans from millet, multiply by 207 and divide by 100. [Your servant Chunfeng and his colleagues respectfully note: The rate for cooked soybeans is \(103\tfrac{1}{2}\). For a half, its denominator is 2, so convert it into parts with the denominator 2. Since the sought rate is multiplied by 2, the given rate grows along with it, so you multiply by 207 and divide by 100.]}
\Unit{jiuzhang-009.9}{9.9}{今有粟二斗，欲爲糵，問得幾何？荅曰：爲糵七斗。}{Suppose there is 2 dou of millet, and you want to make it into malt. Question: How much do you get? Answer: It makes 7 dou of malt.}
\Unit{jiuzhang-009.10}{9.10}{術曰：以粟求糵，七之，二而一。{\zhsmall 臣淳風等謹按：糵率一百七十有五，合以此數乘其本粟。術欲從省，先以等數二十五約之，所求之率得七，所有之率得二，故七乘二除。}}{Method: To seek malt from millet, multiply by 7 and divide by 2. [Your servant Chunfeng and his colleagues respectfully note: The rate for malt is 175, and you should multiply the original millet by this number. Seeking simplicity, the method first reduces them by the common measure 25. The sought rate becomes 7 and the given rate becomes 2, so you multiply by 7 and divide by 2.]}
\Unit{jiuzhang-009.11}{9.11}{今有糲米十五斗五升五分升之二，欲爲粟，問得幾何？荅曰：爲粟二十五斗九升。}{Suppose there is 15 dou \(5\tfrac{2}{5}\) sheng of coarse hulled grain, and you want to make it into millet. Question: How much do you get? Answer: It makes 25 dou 9 sheng of millet.}
\Unit{jiuzhang-009.12}{9.12}{術曰：以糲米求粟，五之，三而一。{\zhsmall 臣淳風等謹按：上術以粟求米，故粟爲所有數，三爲所求率，五爲所有率；今此以米求粟，故米爲所有數，五爲所求率，三爲所有率。准都術求之，各合其數。以下所有反求多同，皆准此。}}{Method: To seek millet from coarse hulled grain, multiply by 5 and divide by 3. [Your servant Chunfeng and his colleagues respectfully note: The earlier method sought hulled grain from millet, so millet was the given number, 3 was the sought rate, and 5 was the given rate. Here we seek millet from hulled grain, so hulled grain is the given number, 5 is the sought rate, and 3 is the given rate. When found according to the general method, each matches its number. All the reverse conversions that follow are much the same, and all follow this standard.]}
\Unit{jiuzhang-009.13}{9.13}{今有粺米二斗，欲爲粟，問得幾何？荅曰：爲粟三斗七升二十七分升之一。}{Suppose there is 2 dou of fine hulled grain, and you want to make it into millet. Question: How much do you get? Answer: It makes 3 dou \(7\tfrac{1}{27}\) sheng of millet.}
\Unit{jiuzhang-009.14}{9.14}{術曰：以粺米求粟，五十之，二十七而一。}{Method: To seek millet from fine hulled grain, multiply by 50 and divide by 27.}
\Unit{jiuzhang-009.15}{9.15}{今有糳米三斗少半升，欲爲粟，問得幾何？荅曰：爲粟六斗三升三十六分升之七。}{Suppose there is 3 dou \(\tfrac{1}{3}\) sheng of polished hulled grain, and you want to make it into millet. Question: How much do you get? Answer: It makes 6 dou \(3\tfrac{7}{36}\) sheng of millet.}
\Unit{jiuzhang-009.16}{9.16}{術曰：以糳米求粟，二十五之，十三而一。}{Method: To seek millet from polished hulled grain, multiply by 25 and divide by 13 {\zhsmall [this edition: 12 in the Siku quanshu, as the calculation needs]}.}
\Unit{jiuzhang-009.17}{9.17}{今有御米十四斗，欲爲粟，問得幾何？荅曰：爲粟三十三斗三升少半升。}{Suppose there is 14 dou of imperial hulled grain, and you want to make it into millet. Question: How much do you get? Answer: It makes 33 dou \(3\tfrac{1}{3}\) sheng of millet.}
\Unit{jiuzhang-009.18}{9.18}{術曰：以御米求粟，五十之，二十一而一。}{Method: To seek millet from imperial hulled grain, multiply by 50 and divide by 21.}
\Unit{jiuzhang-009.19}{9.19}{今有稻一十二斗六升一十五分升之一十四，欲爲粟，問得幾何？荅曰：爲粟一十斗五升九分升之七。}{Suppose there is 12 dou \(6\tfrac{14}{15}\) sheng of paddy rice, and you want to make it into millet. Question: How much do you get? Answer: It makes 10 dou \(5\tfrac{7}{9}\) sheng of millet.}
\Unit{jiuzhang-009.20}{9.20}{術曰：以稻求粟，五之，六而一。}{Method: To seek millet from paddy rice, multiply by 5 and divide by 6.}
\Unit{jiuzhang-009.21}{9.21}{今有糲米一十九斗二升七分升之一，欲爲粺米，問得幾何？荅曰：爲粺米一十七斗二升一十四分升之一十三。}{Suppose there is 19 dou \(2\tfrac{1}{7}\) sheng of coarse hulled grain, and you want to make it into fine hulled grain. Question: How much do you get? Answer: It makes 17 dou \(2\tfrac{13}{14}\) sheng of fine hulled grain.}
\Unit{jiuzhang-009.22}{9.22}{術曰：以糲米求粺米，九之，十而一。{\zhsmall 臣淳風等謹按：粺率二十七，合以此數乘糲米。術欲從省，先以等數三約之，所求之率得九，所有之率得十，故九乘而十除。}}{Method: To seek fine hulled grain from coarse hulled grain, multiply by 9 and divide by 10. [Your servant Chunfeng and his colleagues respectfully note: The rate for fine hulled grain is 27, and you should multiply the coarse hulled grain by this number. Seeking simplicity, the method first reduces them by the common measure 3. The sought rate becomes 9 and the given rate becomes 10, so you multiply by 9 and divide by 10.]}
\Unit{jiuzhang-009.23}{9.23}{今有糲米六斗四升五分升之三，欲爲糲飯，問得幾何？荅曰：爲糲飯一十六斗一升半。}{Suppose there is 6 dou \(4\tfrac{3}{5}\) sheng of coarse hulled grain, and you want to make it into cooked coarse grain. Question: How much do you get? Answer: It makes 16 dou \(1\tfrac{1}{2}\) sheng of cooked coarse grain.}
\Unit{jiuzhang-009.24}{9.24}{術曰：以糲米求糲飯，五之，二而一。{\zhsmall 臣淳風等謹按：糲飯之率七十有五，宜以本糲米乘此率。術欲從省，先以等數十五約之，所求之率得五，所有之率得二，故五乘二除，義由於此。}}{Method: To seek cooked coarse grain from coarse hulled grain, multiply by 5 and divide by 2. [Your servant Chunfeng and his colleagues respectfully note: The rate for cooked coarse grain is 75, and you should multiply the original coarse hulled grain by this rate. Seeking simplicity, the method first reduces them by the common measure 15. The sought rate becomes 5 and the given rate becomes 2, and that is the reason for multiplying by 5 and dividing by 2.]}
\Unit{jiuzhang-009.25}{9.25}{今有糲飯七斗六升七分升之四，欲爲飱，問得幾何？荅曰：爲飱九斗一升三十五分升之三十一。}{Suppose there is 7 dou \(6\tfrac{4}{7}\) sheng of cooked coarse grain, and you want to make it into soaked cooked grain. Question: How much do you get? Answer: It makes 9 dou \(1\tfrac{31}{35}\) sheng of soaked cooked grain.}
\Unit{jiuzhang-009.26}{9.26}{術曰：以糲飯求飱，六之，五而一。{\zhsmall 臣淳風等謹按：飱率九十，爲糲飯所求，宜以糲飯乘此率。術欲從省，先以等數十五約之，所求之率得六，所有之率得五，以此故六乘五除也。}}{Method: To seek soaked cooked grain from cooked coarse grain, multiply by 6 and divide by 5. [Your servant Chunfeng and his colleagues respectfully note: The rate for soaked cooked grain is 90. Since it is sought from cooked coarse grain, you should multiply the cooked coarse grain by this rate. Seeking simplicity, the method first reduces them by the common measure 15. The sought rate becomes 6 and the given rate becomes 5, and for this reason you multiply by 6 and divide by 5.]}
\Unit{jiuzhang-009.27}{9.27}{今有菽一斗，欲爲熟菽，問得幾何？荅曰：爲熟菽二斗三升。}{Suppose there is 1 dou of soybeans, and you want to make it into cooked soybeans. Question: How much do you get? Answer: It makes 2 dou 3 sheng of cooked soybeans.}
\Unit{jiuzhang-009.28}{9.28}{術曰：以菽求熟菽，二十三之，十而一。{\zhsmall 臣淳風等謹按：熟菽之率一百三半，因其有半，各以母二通之，宜以熟菽數乘此率。術欲從省，先以等數九約之，所求之率得一十一半，所有之率得五也。}}{Method: To seek cooked soybeans from soybeans, multiply by 23 and divide by 10. [Your servant Chunfeng and his colleagues respectfully note: The rate for cooked soybeans is \(103\tfrac{1}{2}\). Because it has a half, convert each into parts with the denominator 2, and you should multiply this rate by the quantity of cooked soybeans {\zhsmall [this edition: of raw soybeans]}. Seeking simplicity, the method first reduces them by the common measure 9, so that the sought rate becomes \(11\tfrac{1}{2}\) and the given rate becomes 5.]}
\Unit{jiuzhang-009.29}{9.29}{今有菽二斗，欲爲䜴，問得幾何？荅曰：爲䜴二斗八升。}{Suppose there is 2 dou of soybeans, and you want to make it into fermented beans. Question: How much do you get? Answer: It makes 2 dou 8 sheng of fermented beans.}
\Unit{jiuzhang-009.30}{9.30}{術曰：以菽求䜴，七之，五而一。{\zhsmall 臣淳風等謹按：䜴率六十三，爲菽所求，宜以菽乘此率。術欲從省，先以等數九約之，所求之率得七，而所有之率得五也。}}{Method: To seek fermented beans from soybeans, multiply by 7 and divide by 5. [Your servant Chunfeng and his colleagues respectfully note: The rate for fermented beans is 63. Since it is sought from soybeans, you should multiply the soybeans by this rate. Seeking simplicity, the method first reduces them by the common measure 9. The sought rate becomes 7, and the given rate becomes 5.]}
\Unit{jiuzhang-009.31}{9.31}{今有麥八斗六升七分升之三，欲爲小䵂，問得幾何？荅曰：爲小䵂二斗五升一十四分升之一十三。}{Suppose there is 8 dou \(6\tfrac{3}{7}\) sheng of wheat, and you want to make it into fine wheat meal. Question: How much do you get? Answer: It makes 2 dou \(5\tfrac{13}{14}\) sheng of fine wheat meal.}
\Unit{jiuzhang-009.32}{9.32}{術曰：以麥求小䵂，三之，十而一。{\zhsmall 臣淳風等謹按：小䵂之率十三半，宜以母二通之，以乘本麥之數。術欲從省，先以等數九約之，所求之率得三，所有之率得十也。}}{Method: To seek fine wheat meal from wheat, multiply by 3 and divide by 10. [Your servant Chunfeng and his colleagues respectfully note: The rate for fine wheat meal is \(13\tfrac{1}{2}\). You should convert it into parts with the denominator 2 and multiply by the original quantity of wheat. Seeking simplicity, the method first reduces them by the common measure 9. The sought rate becomes 3 and the given rate becomes 10.]}
\Unit{jiuzhang-009.33}{9.33}{今有麥一斗，欲爲大䵂，問得幾何？荅曰：爲大䵂一斗二升。}{Suppose there is 1 dou of wheat, and you want to make it into coarse wheat meal. Question: How much do you get? Answer: It makes 1 dou 2 sheng of coarse wheat meal.}
\Unit{jiuzhang-009.34}{9.34}{術曰：以麥求大䵂，六之，五而一。{\zhsmall 臣淳風等謹按：大䵂之率五十有四，合以大䵂數乘此率。術欲從省，先以等數九約之，所求之率得六，所有之率得五也。}}{Method: To seek coarse wheat meal from wheat, multiply by 6 and divide by 5. [Your servant Chunfeng and his colleagues respectfully note: The rate for coarse wheat meal is 54, and you should multiply this rate by the quantity of coarse wheat meal {\zhsmall [this edition: of wheat]}. Seeking simplicity, the method first reduces them by the common measure 9. The sought rate becomes 6 and the given rate becomes 5.]}
\Unit{jiuzhang-009.35}{9.35}{今有出錢一百六十，買瓴甓十八枚，{\zhsmall 瓴甓，甎也。}問枚幾何？荅曰：一枚八錢九分錢之八。}{Suppose there is 160 cash spent to buy 18 lingpi. [Liu Hui: Lingpi are bricks.] Question: How much is one piece? Answer: 1 piece is \(8\tfrac{8}{9}\) cash.}
\Unit{jiuzhang-009.36}{9.36}{今有出錢一萬三千五百，買竹二千三百五十箇，問箇幾何？荅曰：一箇五錢四十七分錢之三十五。}{Suppose there is 13,500 cash spent to buy 2,350 stalks of bamboo. Question: How much is one stalk? Answer: 1 stalk is \(5\tfrac{35}{47}\) cash.}
\Unit{jiuzhang-009.37}{9.37}{經率{\zhsmall 臣淳風等謹按：今有之義，以所求率乘所有數，合以瓴甓一枚乘錢一百六十爲實。但以一乘不長，故不復乘，是以徑將所買之率與所出之錢爲法、實也。又按：此今有之義，出錢爲所有數，一枚爲所求率，所買爲所有率，而今有之，卽得所求數。一乘不長，故不復乘，是以徑將所買之率爲法，以所出之錢爲實，實如法得一枚錢。不盡者，等數而命分。}}{Direct Rate [Your servant Chunfeng and his colleagues respectfully note: By the principle of ``Suppose There Is,'' you multiply the given number by the sought rate, so you should multiply 160 cash by 1 lingpi as the dividend. But multiplying by 1 does not increase a number, so you do not bother multiplying. That is why you directly take the rate bought and the cash spent as the divisor and dividend. Note further: By the principle of ``Suppose There Is,'' the cash spent is the given number, 1 piece is the sought rate, and what is bought is the given rate. Apply ``Suppose There Is'' to them, and you immediately get the sought number. Multiplying by 1 does not increase a number, so you do not bother multiplying. That is why you directly take the rate bought as the divisor and the cash spent as the dividend, and dividing the dividend by the divisor gives the cash for 1 piece. If it does not divide evenly, use the common measure and name the fraction.]}
\Unit{jiuzhang-009.38}{9.38}{術曰：以所買率爲法，所出錢數爲實，實如法得一。}{Method: Take the rate bought as the divisor and the amount of cash spent as the dividend. Divide the dividend by the divisor to get the amount for one.}
\Unit{jiuzhang-010.1}{10.1}{今有出錢五千七百八十五買漆一斛六斗七升太半升，欲斗率之。問斗幾何？荅曰：一斗三百四十五錢五百三分錢之一十五。}{Suppose there is 5,785 cash spent to buy 1 hu 6 dou \(7\tfrac{2}{3}\) sheng of lacquer, and you want to rate it by the dou. Question: How much is one dou? Answer: 1 dou is \(345\tfrac{15}{503}\) cash.}
\Unit{jiuzhang-010.2}{10.2}{今有出錢七百二十買縑一匹二丈一尺，欲丈率之。問丈幾何？荅曰：一丈一百一十八錢六十一分錢之二。}{Suppose there is 720 cash spent to buy 1 pi 2 zhang 1 chi of double-thread silk, and you want to rate it by the zhang. Question: How much is one zhang? Answer: 1 zhang is \(118\tfrac{2}{61}\) cash.}
\Unit{jiuzhang-010.3}{10.3}{今有出錢二千三百七十買布九匹二丈七尺，欲匹率之。問匹幾何？荅曰：一匹二百四十四錢一百二十九分錢之一百二十四。}{Suppose there is 2,370 cash spent to buy 9 pi 2 zhang 7 chi of cloth, and you want to rate it by the pi. Question: How much is one pi? Answer: 1 pi is \(244\tfrac{124}{129}\) cash.}
\Unit{jiuzhang-010.4}{10.4}{今有出錢一萬三千六百七十買絲一石二鈞一十七斤，欲石率之。問石幾何？荅曰：一石八千三百二十六錢一百九十七分錢之一百七十八。}{Suppose there is 13,670 cash spent to buy 1 dan 2 jun 17 jin of silk, and you want to rate it by the dan. Question: How much is one dan? Answer: 1 dan is \(8{,}326\tfrac{178}{197}\) cash.}
\Unit{jiuzhang-010.5}{10.5}{經率{\zhsmall 此術猶經分。臣淳風等謹按：今有之義，一斗爲所求率，出錢爲所有數，故以一斗乘錢數。有分者通之，又以分母乘之爲實。所買通分內子爲所有率，故以爲法。實如法而一，得錢數。不盡而命分者，因法爲母，實餘爲子。實見不滿，故以命之。}}{Direct rate [Liu Hui: This method is like dividing fractions. Your servant Chunfeng and his colleagues respectfully note: In the sense of ``Suppose there is,'' 1 dou is the sought rate and the cash spent is the given number, so we multiply the cash by 1 dou. When there is a fraction, let the parts pass into one another, and multiply by the denominator too as the dividend. Convert what was bought into parts and add in the numerator to get the given rate, and take that as the divisor. Divide the dividend by the divisor to get the amount of cash. When it does not come out even and we name a fraction, take the divisor as the denominator and what is left in the dividend as the numerator. The dividend left is less than the divisor, so we name it that way.]}
\Unit{jiuzhang-010.6}{10.6}{術曰：以所求率乘錢數爲實，以所買率爲法，實如法得一。}{Method: Multiply the amount of cash by the sought rate as the dividend, take the rate of what is bought as the divisor, and divide the dividend by the divisor.}
\Unit{jiuzhang-010.7}{10.7}{今有出錢五百七十六買竹七十八箇，欲其大小率之。問各幾何？荅曰：其四十八箇，箇七錢；其三十箇，箇八錢。}{Suppose there is 576 cash spent to buy 78 stalks of bamboo, and we want to rate them by large and small. Question: How many of each? Answer: 48 of them, at 7 cash a stalk; 30 of them, at 8 cash a stalk.}
\Unit{jiuzhang-010.8}{10.8}{今有出錢一千一百二十買絲一石二鈞十八斤，欲其貴賤斤率之。問各幾何？荅曰：其二鈞八斤，斤五錢；其一石一十斤，斤六錢。}{Suppose there is 1,120 cash spent to buy 1 dan 2 jun 18 jin of silk, and we want to rate it as dear and cheap by the jin. Question: How much of each? Answer: 2 jun 8 jin of it, at 5 cash per jin; 1 dan 10 jin of it, at 6 cash per jin.}
\Unit{jiuzhang-010.9}{10.9}{今有出錢一萬三千九百七十買絲一石二鈞二十八斤三兩五銖，欲其貴賤石率之。問各幾何？荅曰：其一鈞九兩一十二銖，石八千五十一錢；其一石一鈞二十七斤九兩一十七銖，石八千五十二錢。}{Suppose there is 13,970 cash spent to buy 1 dan 2 jun 28 jin 3 liang 5 zhu of silk, and we want to rate it as dear and cheap by the dan. Question: How much of each? Answer: 1 jun 9 liang 12 zhu of it, at 8,051 cash per dan; 1 dan 1 jun 27 jin 9 liang 17 zhu of it, at 8,052 cash per dan.}
\Unit{jiuzhang-010.10}{10.10}{今有出錢一萬三千九百七十買絲一石二鈞二十八斤三兩五銖，欲其貴賤鈞率之。問各幾何？荅曰：其七斤一十兩九銖，鈞二千一十二錢；其一石二鈞二十斤八兩二十銖，鈞二千一十三錢。}{Suppose there is 13,970 cash spent to buy 1 dan 2 jun 28 jin 3 liang 5 zhu of silk, and we want to rate it as dear and cheap by the jun. Question: How much of each? Answer: 7 jin 10 liang 9 zhu of it, at 2,012 cash per jun; 1 dan 2 jun 20 jin 8 liang 20 zhu of it, at 2,013 cash per jun.}
\Unit{jiuzhang-010.11}{10.11}{今有出錢一萬三千九百七十買絲一石二鈞二十八斤三兩五銖，欲其貴賤斤率之。問各幾何？荅曰：其一石二鈞七斤十兩四銖，斤六十七錢；其二十斤九兩一銖，斤六十八錢。}{Suppose there is 13,970 cash spent to buy 1 dan 2 jun 28 jin 3 liang 5 zhu of silk, and we want to rate it as dear and cheap by the jin. Question: How much of each? Answer: 1 dan 2 jun 7 jin 10 liang 4 zhu of it, at 67 cash per jin; 20 jin 9 liang 1 zhu of it, at 68 cash per jin.}
\Unit{jiuzhang-010.12}{10.12}{今有出錢一萬三千九百七十買絲一石二鈞二十八斤三兩五銖，欲其貴賤兩率之。問各幾何？荅曰：其一石一鈞一十七斤一十四兩一銖，兩四錢；其一鈞一十斤五兩四銖，兩五錢。}{Suppose there is 13,970 cash spent to buy 1 dan 2 jun 28 jin 3 liang 5 zhu of silk, and we want to rate it as dear and cheap by the liang. Question: How much of each? Answer: 1 dan 1 jun 17 jin 14 liang 1 zhu of it, at 4 cash per liang; 1 jun 10 jin 5 liang 4 zhu of it, at 5 cash per liang.}
\Unit{jiuzhang-010.13}{10.13}{其率{\zhsmall 如欲令差分。按：出錢五百七十六買竹七十八箇，以除錢，得七，實餘三十，是爲三十箇復可増一錢。然則實餘之數卽是貴者之數，故曰實貴也。本以七十八箇爲法，今以貴者減之，則其餘悉是賤者之數，故曰法賤也。其求石、鈞、斤、兩，以積銖各除法實，各得其積數，餘各爲銖者，謂石、鈞、斤、兩積銖除實，又以石、鈞、斤、兩積銖除法，餘各爲銖，卽合所問。}}{Respective rates [Liu Hui: As when we want to divide them by differences. I note: You spend 576 cash to buy 78 stalks of bamboo. Divide the cash by them, and you get 7 with 30 left in the dividend. That means 30 stalks can each take 1 cash more. So what is left in the dividend is just the number of dearer ones, and that is why it says the dividend is the dear. You started with 78 stalks as the divisor. Now subtract the dearer ones from it, and all the rest is the number of cheaper ones, and that is why it says the divisor is the cheap. As for finding the dan, jun, jin, and liang by dividing the divisor and the dividend each by the accumulated zhu to get the total count of each, with each remainder in zhu: this means you divide the dividend by the accumulated zhu of dan, jun, jin, and liang, and you also divide the divisor by the accumulated zhu of dan, jun, jin, and liang, with each remainder in zhu. That matches what was asked.]}
\Unit{jiuzhang-010.14}{10.14}{術曰：各置所買石、鈞、斤、兩以爲法，以所率乘錢數爲實，實如法而一。不滿法者，反以實減法，法賤實貴。}{Method: In each case, set out the dan, jun, jin, and liang bought as the divisor, multiply the amount of cash by the unit being rated as the dividend, and divide the dividend by the divisor. For the remainder less than the divisor, instead subtract the dividend from the divisor: the divisor is the cheap and the dividend is the dear.}
\Unit{jiuzhang-010.15}{10.15}{今有出錢一萬三千九百七十買絲一石二鈞二十八斤三兩五銖，欲其貴賤銖率之。問各幾何？荅曰：其一鈞二十斤六兩十一銖，五銖一錢；其一石一鈞七斤一十二兩一十八銖，六銖一錢。}{Suppose there is 13,970 cash spent to buy 1 dan 2 jun 28 jin 3 liang 5 zhu of silk, and we want to rate it as dear and cheap by the zhu. Question: How much of each? Answer: 1 jun 20 jin 6 liang 11 zhu of it, at 5 zhu for 1 cash; 1 dan 1 jun 7 jin 12 liang 18 zhu of it, at 6 zhu for 1 cash.}
\Unit{jiuzhang-010.16}{10.16}{今有出錢六百二十買羽二千一百翭{\zhsmall 翭，羽本也。數羽稱其本，猶數草木稱其根株。}，欲其貴賤率之。問各幾何？荅曰：其一千一百四十翭，三翭一錢；其九百六十翭，四翭一錢。}{Suppose there is 620 cash spent to buy 2,100 hou of feathers [Liu Hui: Hou is the root of a feather. Counting feathers by their roots is like counting grasses and trees by their roots and trunks], and we want to rate them as dear and cheap. Question: How many of each? Answer: 1,140 hou of them, at 3 hou for 1 cash; 960 hou of them, at 4 hou for 1 cash.}
\Unit{jiuzhang-010.17}{10.17}{今有出錢九百八十買矢簳五千八百二十枚，欲其貴賤率之。問各幾何？荅曰：其三百枚，五枚一錢；其五千五百二十枚，六枚一錢。}{Suppose there is 980 cash spent to buy 5,820 arrow shafts, and we want to rate them as dear and cheap. Question: How many of each? Answer: 300 of them, at 5 shafts for 1 cash; 5,520 of them, at 6 shafts for 1 cash.}
\Unit{jiuzhang-010.18}{10.18}{反其率{\zhsmall 臣淳風等謹按：其率者，錢多物少；反其率者，錢少物多。多少相反，故曰反其率也。其率者，以物數爲法，錢數爲實；反之者，以錢數爲法，物數爲實。不滿法，知實餘也，當以餘物化爲錢矣。法爲凡錢，而今以化錢減之，故以實減法。法少，知經分之所得，故曰法少；實多者，餘分之所益，故曰實多。乘實宜以多，乘法宜以少，故曰各以其所得多少之數乘法實，卽物數。其求石、鈞、斤、兩，以積銖各除法實，各得其數，餘各爲銖者，謂之石、鈞、斤、兩積銖除實，石、鈞、斤、兩積銖除法，餘各爲銖，卽合所問。}}{Reversed respective rates [Your servant Chunfeng and his colleagues respectfully note: In Respective rates there is more cash and fewer goods. In Reversed respective rates there is less cash and more goods. More and fewer are turned around, and that is why it is called Reversed respective rates. In Respective rates we take the count of goods as the divisor and the count of cash as the dividend. In the reverse we take the count of cash as the divisor and the count of goods as the dividend. What is less than the divisor we know is what is left in the dividend, and we must turn those leftover goods into cash. The divisor is all the cash, and now we subtract the converted cash from it, so we subtract the dividend from the divisor. The divisor is the fewer: we know that is what dividing fractions gave, so it says the divisor is the fewer. The dividend is the more: that is what the leftover part adds to, so it says the dividend is the more. We should multiply the dividend by the more and multiply the divisor by the fewer. That is why it says: multiply the divisor and the dividend each by the number we got as more or fewer, and that is the count of goods. As for finding the dan, jun, jin, and liang by dividing the divisor and the dividend each by the accumulated zhu to get the count of each, with each remainder in zhu: this means we divide the dividend by the accumulated zhu of dan, jun, jin, and liang, and divide the divisor by the accumulated zhu of dan, jun, jin, and liang, with each remainder in zhu. That matches what was asked.]}
\Unit{jiuzhang-010.19}{10.19}{術曰：以錢數爲法，所率爲實，實如法而一。不滿法者，反以實減法，法少實多。二物各以所得多少之數乘法實，卽物數。}{Method: Take the amount of cash as the divisor and what is being rated as the dividend. Divide the dividend by the divisor. For the remainder less than the divisor, instead subtract the dividend from the divisor: the divisor is the fewer and the dividend is the more. For the two kinds of goods, multiply the divisor and the dividend each by the number you got as more or fewer, and these are the amounts of goods.}
\Unit{jiuzhang-010.20}{10.20}{{\zhsmall 按：其率出錢六百二十買羽二千一百翭，反之，當二百四十錢，一錢四翭；其三百八十錢，一錢三翭。是錢有二價，物有貴賤，故以羽乘錢，反二率也。臣淳風等謹按：其率者，以物數爲法，錢爲實；反之者，以錢數爲法，物爲實。不滿法者，實餘也，當以餘物化爲錢矣。法爲凡錢，而今以化錢減之，故曰反以實減法也。法少者，知經分之所得，故曰法少；實多者，知餘分之所益，故曰實多。宜以多乘法，少乘實，故曰各以所得多少數乘法實，卽物數也。}}{[Liu Hui: I note: In Respective rates, you spend 620 cash to buy 2,100 hou of feathers. Reverse it, and there should be 240 cash, 1 cash for 4 hou, and 380 cash of it, 1 cash for 3 hou. Here the cash has two prices and the goods are dear and cheap, so you multiply the cash by the feathers to reverse the two rates. Your servant Chunfeng and his colleagues respectfully note: In Respective rates we take the count of goods as the divisor and the cash as the dividend. In the reverse we take the count of cash as the divisor and the goods as the dividend. What is less than the divisor is what is left in the dividend, and we must turn those leftover goods into cash. The divisor is all the cash, and now we subtract the converted cash from it, so it says instead subtract the dividend from the divisor. The divisor is the fewer: we know that is what dividing fractions gave, so it says the divisor is the fewer. The dividend is the more: we know that is what the leftover part adds to, so it says the dividend is the more. We should multiply the divisor by the more and the dividend by the fewer {\zhsmall [this edition: the other way round: 380 times 3 and 240 times 4 make 2,100]}. That is why it says: multiply the divisor and the dividend each by the number we got as more or fewer, and that is the count of goods.]}
\UnitHead{jiuzhang-010.21}{10.21}{九章算術卷二終}{End of Scroll 2 of the Nine Chapters on the Mathematical Art}
\Unit{jiuzhang-011.1}{11.1}{《九章算術》卷二訂訛補圖{\zhsmall 算經十書之二} 休寧戴震東原}{Nine Chapters on the Mathematical Art, Scroll 2: Corrections of Errors and Added Diagrams [Series note: Second of the \emph{Ten Mathematical Classics}] Dai Zhen Dongyuan of Xiuning}
\Unit{jiuzhang-011.2}{11.2}{粟率五十，糲米三十，粺米二十七，糳米二十四，御米二十一。{\zhsmall 《詩·大雅》鄭箋云：「米之率：糲十，粺九，糳八，侍御七。」疏云：「《九章》粟米之法：粟率五十，糲米三十，粺二十七，糳二十四，御二十一。言粟五升爲糲米三升，已下則米漸細，故數益少。」}}{The rate of millet is 50, coarse hulled grain 30, fine hulled grain 27, polished hulled grain 24, and imperial hulled grain 21. [Dai Zhen: Zheng's commentary on the Major Odes of the \emph{Book of Songs} says: ``The rates of hulled grain are: coarse 10, fine 9, polished 8, imperial 7.'' The subcommentary says: ``The method for millet and hulled grain in the \emph{Nine Chapters} has the rate of millet 50, coarse hulled grain 30, fine 27, polished 24, imperial 21. This means that 5 sheng of millet makes 3 sheng of coarse hulled grain, and going down from there the hulled grain grows gradually finer, so the numbers grow smaller.'']}
\Unit{jiuzhang-011.3}{11.3}{按其率，出錢六百二十，買羽二千一百翭，反之，當二百四十錢，一錢四翭；其三百八十錢，一錢三翭。{\zhsmall 已上舛誤不可通。參考上注，當云：「按其率，錢多物少；反之，錢少物多。出錢六百二十，買羽二千一百翭，當以除羽，得三，實餘二百四十，是謂三翭，復可增一翭。然則實餘之數卽是多者之錢，故曰實多。本以六百二十錢爲法，今以多者減之，則其餘三百八十悉是少者之錢，故曰法少也。二百四十錢，一錢四翭，乘得九百六十；其三百八十錢，一錢三翭，乘得一千一百四十。」}}{[Liu Hui: I note: In Respective rates, you spend 620 cash to buy 2,100 hou of feathers. Reverse it, and there should be 240 cash, 1 cash for 4 hou, and 380 cash of it, 1 cash for 3 hou.] [Dai Zhen: The above is corrupt and cannot be understood. Check it against the commentary above, and it should say: ``I note: In Respective rates there is more cash and fewer goods. In the reverse there is less cash and more goods. You spend 620 cash to buy 2,100 hou of feathers, and you should divide the feathers by it to get 3 with 240 left in the dividend. That means to 3 hou you can add 1 hou more. So what is left in the dividend is just the cash for the more, and that is why it says the dividend is the more. You started with 620 cash as the divisor. Now subtract the more from it, and all the remaining 380 is the cash for the fewer, and that is why it says the divisor is the fewer. For 240 cash, 1 cash for 4 hou, multiplying gives 960. For the 380 cash of it, 1 cash for 3 hou, multiplying gives 1,140.'']}
\Chapter{5}{卷第三}{Volume 3. Sharing by Grades (\emph{cuifen})}{Volume 3. Sharing by Grades (cuifen)}{Volume 3. Sharing by Grades (\emph{cuifen})}
\Unit{jiuzhang-011.4}{11.4}{《九章算術》卷三{\zhsmall 算經十書之二} 魏劉徽注 唐朝議大夫、行太史令、上輕車都尉臣李淳風等奉勅注釋}{Nine Chapters on the Mathematical Art, Scroll 3 [Series note: Second of the \emph{Ten Mathematical Classics}] Annotated by Liu Hui of Wei, and commented on and explained by imperial decree by Tang Grand Master for Court Deliberation, Acting Grand Astrologer, and Senior Commandant of Light Chariots, Your servant Li Chunfeng and his colleagues}
\Unit{jiuzhang-011.5}{11.5}{衰分{\zhsmall 以御貴賤禀稅}}{Sharing by Grades [Liu Hui: To handle high and low, rations, and taxes]}
\Unit{jiuzhang-011.6}{11.6}{衰分{\zhsmall 衰分，差也。}術曰：各置列衰，{\zhsmall 列衰，相與率也。重疊則可約。}副并爲法，以所分乘未并者，各自爲實。{\zhsmall 法集而衰别，數本一也。今以所分乘上别，以下集除之，一乘一除，適足相消，故所分猶存，且各應率而别也。於今有術，列衰各爲所求率，副并爲所有率，所分爲所有數。又以經分言之，假令甲家三人，乙家二人，丙家一人，并六人，共分十二，爲人得二也。欲復作逐家者，則當列置人數，以一人所得乘之。今此術先乗而後除也。}實如法而一。不滿法者，以法命之。}{Sharing by grades [Liu Hui: Sharing by grades means the shares are unequal.] Method: Set out each entry of the row of grades, [Liu Hui: The row of grades is a set of rates relative to one another. If they share a common factor, you can reduce them.] add them on the side as the divisor, and multiply those not added by what is to be shared, each separately as a dividend. [Liu Hui: The divisor gathers the grades together, and the grades are separate, yet at bottom it is one number. Now we multiply the separate entries above by what is to be shared and divide by the sum gathered below. The one multiplication and the one division are exactly sufficient to cancel each other out, so what is to be shared is still all there, and each share comes out apart according to its rate. In the ``Suppose there is'' method, each entry in the row of grades is a sought rate, the sum on the side is the given rate, and what is to be shared is the given number. Or put it in terms of dividing fractions. Suppose A's household has 3 people, B's household has 2 people, and C's household has 1 person, 6 people in all. Sharing 12 together gives 2 per person. If you want it household by household again, you should set out the numbers of people and multiply by what 1 person gets. This method multiplies first and divides afterward.] Divide the dividend by the divisor. For any remainder less than the divisor, name it by the divisor.}
\Unit{jiuzhang-011.7}{11.7}{今有大夫、不更、簪褭、上造、公士，凡五人，共獵得五鹿，欲以爵次分之，問各得幾何？荅曰：大夫得一鹿三分鹿之二，不更得一鹿三分鹿之一，簪褭得一鹿，上造得三分鹿之二，公士得三分鹿之一。}{Suppose there are a dafu, a bugeng, a zanniao, a shangzao, and a gongshi, 5 people in all, who go hunting together and get 5 deer, and want to share them by order of rank. Question: How much does each get? Answer: The dafu gets \(1\tfrac{2}{3}\) deer, the bugeng gets \(1\tfrac{1}{3}\) deer, the zanniao gets 1 deer, the shangzao gets \(\tfrac{2}{3}\) deer, and the gongshi gets \(\tfrac{1}{3}\) deer.}
\Unit{jiuzhang-011.8}{11.8}{術曰：列置爵數，各自爲衰，{\zhsmall 爵數者，謂大夫五，不更四，簪褭三，上造二，公士一也。《墨子·號令篇》以爵級爲賜，然則戰國之初有此名也。今有術，列衰各爲所求率，副并爲所有率，今有鹿數爲所有數，而今有之，卽得。}副并爲法，以五鹿乘未并者，各自爲實，實如法得一鹿。}{Method: Set out the rank numbers, each separately as a grade, [Liu Hui: The rank numbers mean: dafu 5, bugeng 4, zanniao 3, shangzao 2, gongshi 1. The Commands Chapter of the Mozi grants rewards by order of rank, so these titles existed at the beginning of the Warring States period. In the ``Suppose there is'' method, each entry in the row of grades is a sought rate, the sum on the side is the given rate, and the number of deer on hand is the given number. Apply ``Suppose there is'' to them, and you get the answer.] add them on the side as the divisor, multiply those not added by 5 deer, each separately as a dividend, and divide the dividend by the divisor to get the number of deer.}
\Unit{jiuzhang-011.9}{11.9}{今有牛、馬、羊食人苗，苗主責之粟五斗。羊主曰：「我羊食半馬。」馬主曰：「我馬食半牛。」今欲衰償之，問各出幾何？荅曰：牛主出二斗八升七分升之四，馬主出一斗四升七分升之二，羊主出七升七分升之一。}{Suppose there are an ox, a horse, and a sheep that eat someone's young crops, and the owner of the young crops demands 5 dou of millet in compensation. The owner of the sheep says, ``My sheep ate half as much as the horse.'' The owner of the horse says, ``My horse ate half as much as the ox.'' Now we want to repay this by grades. Question: How much does each pay? Answer: The owner of the ox pays 2 dou \(8\tfrac{4}{7}\) sheng, the owner of the horse pays 1 dou \(4\tfrac{2}{7}\) sheng, and the owner of the sheep pays \(7\tfrac{1}{7}\) sheng.}
\Unit{jiuzhang-011.10}{11.10}{術曰：置牛四、馬二、羊一，各自爲列衰，副并爲法，以五斗乘未并者，各自爲實，實如法得一斗。{\zhsmall 臣淳風等謹按：此術問意，羊食半馬，馬食半牛，是謂四羊當一牛，二羊當一馬。今術置羊一、馬二、牛四者，通其率以爲列衰。}}{Method: Set out 4 for the ox, 2 for the horse, and 1 for the sheep, each separately as the row of grades, add them on the side as the divisor, multiply those not added by 5 dou, each separately as a dividend, and divide the dividend by the divisor to get the number of dou. [Your servant Chunfeng and his colleagues respectfully note: What the question in this method means is that the sheep ate half as much as the horse and the horse ate half as much as the ox, so 4 sheep match 1 ox and 2 sheep match 1 horse. The method here sets out 1 for the sheep, 2 for the horse, and 4 for the ox to let their rates pass into one another as the row of grades.]}
\Unit{jiuzhang-011.11}{11.11}{今有甲持錢五百六十，乙持錢三百五十，丙持錢一百八十，凡三人俱出關，關稅百錢。欲以錢數多少衰出之，問各幾何？荅曰：甲出五十一錢一百九分錢之四十一，乙出三十二錢一百九分錢之一十二，丙出一十六錢一百九分錢之五十六。}{Suppose there are A carrying 560 cash, B carrying 350 cash, and C carrying 180 cash, 3 people in all leaving a border pass together, where the pass tax is 100 cash. We want them to pay it by grades according to how much cash each has. Question: How much does each pay? Answer: A pays \(51\tfrac{41}{109}\) cash, B pays \(32\tfrac{12}{109}\) cash, and C pays \(16\tfrac{56}{109}\) cash.}
\Unit{jiuzhang-011.12}{11.12}{術曰：各置錢數爲列衰，副并爲法，以百錢乘未并者，各自爲實，實如法得一錢。{\zhsmall 臣淳風等謹按：此術甲、乙、丙持錢數以爲列衰，副并爲所有率，未并者各爲所求率，百錢爲所有數，而今有之，卽得。}}{Method: Set out each amount of cash as the row of grades, add them on the side as the divisor, multiply those not added by 100 cash, each separately as a dividend, and divide the dividend by the divisor to get the number of cash. [Your servant Chunfeng and his colleagues respectfully note: This method takes the amounts of cash carried by A, B, and C as the row of grades. The sum on the side is the given rate, each of those not added is a sought rate, and 100 cash is the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-011.13}{11.13}{今有女子善織，日自倍，五日織五尺。問日織幾何？荅曰：初日織一寸三十一分寸之十九，次日織三寸三十一分寸之七，次日織六寸三十一分寸之十四，次日織一尺二寸三十一分寸之二十八，次日織二尺五寸三十一分寸之二十五。}{Suppose there is a woman skilled at weaving who doubles her output each day, and in 5 days weaves 5 chi. Question: How much does she weave each day? Answer: On the first day she weaves \(1\tfrac{19}{31}\) cun, on the next day she weaves \(3\tfrac{7}{31}\) cun, on the next day she weaves \(6\tfrac{14}{31}\) cun, on the next day she weaves 1 chi \(2\tfrac{28}{31}\) cun, and on the next day she weaves 2 chi \(5\tfrac{25}{31}\) cun.}
\Unit{jiuzhang-011.14}{11.14}{術曰：置一、二、四、八、十六爲列衰，副并爲法，以五尺乘未并者，各自爲實，實如法得一尺。}{Method: Set out 1, 2, 4, 8, and 16 as the row of grades, add them on the side as the divisor, multiply those not added by 5 chi, each separately as a dividend, and divide the dividend by the divisor to get the number of chi.}
\Unit{jiuzhang-011.15}{11.15}{今有北鄉算八千七百五十八，西鄉算七千二百三十六，南鄉算八千三百五十六，凡三鄉發傜三百七十八人。欲以算數多少衰出之，問各幾何？荅曰：北鄉遣一百三十五人一萬二千一百七十五分人之一萬一千六百三十七，西鄉遣一百一十二人一萬二千一百七十五分人之四千四，南鄉遣一百二十九人一萬二千一百七十五分人之八千七百九。}{Suppose there are 8,758 tax units in the North District, 7,236 tax units in the West District, and 8,356 tax units in the South District, and from the 3 districts in all, 378 people are levied for corvée labor. We want them to furnish the labor by grades according to the number of tax units. Question: How many from each? Answer: The North District sends \(135\tfrac{11{,}637}{12{,}175}\) people, the West District sends \(112\tfrac{4{,}004}{12{,}175}\) people, and the South District sends \(129\tfrac{8{,}709}{12{,}175}\) people.}
\Unit{jiuzhang-011.16}{11.16}{術曰：各置算數爲列衰，{\zhsmall 臣淳風等謹按：三鄉算數，約，可半者爲列衰。}副并爲法，以所發傜人數乘未并者，各自爲實，實如法得一人。{\zhsmall 按此術，今有之義也。}}{Method: Set out each number of tax units as the row of grades, [Your servant Chunfeng and his colleagues respectfully note: Reduce the numbers of tax units of the 3 districts. They can be halved, so halve them as the row of grades.] add them on the side as the divisor, multiply those not added by the number of people levied for corvée labor, each separately as a dividend, and divide the dividend by the divisor to get the number of people. [Liu Hui: I note: This method follows the idea of ``Suppose there is.'']}
\Unit{jiuzhang-011.17}{11.17}{今有禀粟，大夫、不更、簪褭、上造、公士凡五人，一十五斗。今有大夫一人後來，亦當禀五斗。倉無粟，欲以衰出之，問各幾何？荅曰：大夫出一斗四分斗之一，不更出一斗，𬖂褭出四分斗之三，上造出四分斗之二，公士出四分斗之一。}{Suppose there is a ration of millet for a dafu, a bugeng, a zanniao, a shangzao, and a gongshi, 5 people in all, of 15 dou. Now 1 dafu arrives later, and should also receive a ration of 5 dou. The granary has no millet, so we want them to contribute by grades. Question: How much does each contribute? Answer: The dafu contributes \(1\tfrac{1}{4}\) dou, the bugeng contributes 1 dou, the zanniao contributes \(\tfrac{3}{4}\) dou, the shangzao contributes \(\tfrac{2}{4}\) dou, and the gongshi contributes \(\tfrac{1}{4}\) dou.}
\Unit{jiuzhang-011.18}{11.18}{術曰：各置所禀粟斛斗數，爵次均之，以爲列衰，副并而加後來大夫亦五斗，得二十，以爲法，以五斗乘未并者，各自爲實，實如法得一斗。{\zhsmall 禀前五人十五斗者，大夫得五斗，不更得四斗，簪褭得三斗，上造得二斗，公士得一斗。欲令五人各依所得粟多少減與後來大夫，卽與前來大夫同。據前來大夫已得五斗，故言亦也。各以所得斗數爲衰，并得十五，而加後來大夫亦五斗，凡二十爲法也。是爲六人共出五斗，後來大夫亦俱損折。今有術，副并爲所有率，未并者各爲所求率，五斗爲所有數，而今有之，卽得。}}{Method: Set out in each case the number of hu and dou of millet rationed, apportioned by order of rank, as the row of grades. Add them on the side and add the 5 dou of the dafu who arrived later as well, to get 20 as the divisor. Multiply those not added by 5 dou, each separately as a dividend, and divide the dividend by the divisor to get the number of dou. [Liu Hui: When 15 dou is rationed to the first 5 people, the dafu gets 5 dou, the bugeng gets 4 dou, the zanniao gets 3 dou, the shangzao gets 2 dou, and the gongshi gets 1 dou. We want each of the 5 people to subtract from his share according to how much millet he got and give it to the dafu who came later, so that he ends up with the same as the dafu who came earlier. Because the dafu who came earlier already got 5 dou, it says also. Take each person's number of dou as a grade. Adding them gives 15, and adding the 5 dou of the dafu who came later as well gives 20 in all as the divisor. That makes the 6 people put up 5 dou together, and the dafu who came later takes a cut along with the rest. In the ``Suppose there is'' method, the sum on the side is the given rate, each of those not added is a sought rate, and 5 dou is the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.1}{12.1}{今有禀粟五斛，五人分之，欲令三人得三，二人得二。問各幾何？荅曰：三人，人得一斛一斗五升十三分升之五；二人，人得七斗六升十三分升之十二。}{Suppose there is a ration of 5 hu of millet to be shared among 5 people, and we want 3 people to get 3 and 2 people to get 2. Question: How much does each get? Answer: Of the 3 people, each gets 1 hu 1 dou \(5\tfrac{5}{13}\) sheng; of the 2 people, each gets 7 dou \(6\tfrac{12}{13}\) sheng.}
\Unit{jiuzhang-012.2}{12.2}{術曰：置三人人三、二人人二爲列衰，副并爲法。以五斛乘未并者，各自爲實。實如法得一斛。}{Method: Set out 3 people at 3 per person and 2 people at 2 per person as the row of grades, and add them on the side as the divisor. Multiply those not added by 5 hu, each separately as a dividend. Divide the dividend by the divisor to get the number of hu.}
\UnitHead{jiuzhang-012.3}{12.3}{返衰}{Reversed grades}
\Unit{jiuzhang-012.4}{12.4}{{\zhsmall 以爵次言之，大夫五，不更四。欲令高爵得多者，當使大夫一人受五分，不更一人受四分。人數爲母，分數爲子。母同則子齊，齊卽衰也。故上衰分宜以五、四爲列焉。今此令高爵出少，則當使大夫五人共出一人分，不更四人共出一人分，故謂之返衰。人數不同，則分數不齊，當令母互乘子。母互乘子，則動者爲不動者衰也。亦可先同其母，各以分母約其子，爲返衰。副并爲法，以所分乘未并者，各自爲實，實如法而一。}}{[Liu Hui: To put it by order of rank, a dafu is 5 and a bugeng is 4. When you want the higher rank to get more, you should have 1 dafu take 5 parts and 1 bugeng take 4 parts. The number of people is the denominator, and the number of parts is the numerator. When the denominators are the same, the numerators are in step, and what is in step is just the grades. So in the sharing by grades above, you should set 5 and 4 in the row. Here we have the higher rank pay less, so you should have 5 dafu together pay 1 person's part and 4 bugeng together pay 1 person's part. That is why it is called reversed grades. When the numbers of people are not the same, the numbers of parts are not in step, so you should have the denominators cross-multiply the numerators. Once the denominators cross-multiply the numerators, the moving ones make the grade of the unmoving one. You can also make their denominators the same first, and reduce each numerator by its denominator to get the reversed grades. Add them on the side as the divisor, multiply those not added by what is to be shared, each separately as a dividend, and divide the dividend by the divisor.]}
\Unit{jiuzhang-012.5}{12.5}{術曰：列置衰而令相乘，動者爲不動者衰。}{Method: Set out the grades and have them multiply together, so that the moving ones make the grade of the unmoving one.}
\Unit{jiuzhang-012.6}{12.6}{今有大夫、不更、簪褭、上造、公士，凡五人，共出百錢。欲令高爵出少，以次漸多。問各幾何？荅曰：大夫出八錢一百三十七分錢之一百四；不更出一十錢一百三十七分錢之一百三十；簪褭出一十四錢一百三十七分錢之八十二；上造出二十一錢一百三十七分錢之一百二十三；公士出四十三錢一百三十七分錢之一百九。}{Suppose there are a dafu, a bugeng, a zanniao, a shangzao, and a gongshi, 5 people in all, who together pay 100 cash. We want the higher rank to pay less, increasing gradually in order. Question: How much does each pay? Answer: The dafu pays \(8\tfrac{104}{137}\) cash; the bugeng pays \(10\tfrac{130}{137}\) cash; the zanniao pays \(14\tfrac{82}{137}\) cash; the shangzao pays \(21\tfrac{123}{137}\) cash; and the gongshi pays \(43\tfrac{109}{137}\) cash.}
\Unit{jiuzhang-012.7}{12.7}{術曰：置爵數，各自爲衰，而返衰之。副并爲法。以百錢乘未并者，各自爲實。實如法得一錢。}{Method: Set out the rank numbers, each separately as a grade, and reverse the grades. Add them on the side as the divisor. Multiply those not added by 100 cash, each separately as a dividend. Divide the dividend by the divisor to get the number of cash.}
\Unit{jiuzhang-012.8}{12.8}{今有甲持粟三升，乙持糲米三升，丙持糲飯三升。欲令合而分之，問各幾何？荅曰：甲二升一十分升之七；乙四升一十分升之五；丙一升一十分升之八。}{Suppose there are A carrying 3 sheng of millet, B carrying 3 sheng of coarse hulled grain, and C carrying 3 sheng of cooked coarse grain. We want to combine them and share them out. Question: How much does each get? Answer: A, \(2\tfrac{7}{10}\) sheng; B, \(4\tfrac{5}{10}\) sheng; C, \(1\tfrac{8}{10}\) sheng.}
\Unit{jiuzhang-012.9}{12.9}{術曰：以粟率五十、糲米率三十、糲飯率七十五爲衰，而返衰之。副并爲法。以九升乘未并者，各自爲實。實如法得一升。{\zhsmall 按：此術三人所持升數雖等，論其本率，精麤不同。米率雖少，令最得多；飯率雖多，返使得少。故令返之，使精得多而麤得少。於今有術，副并爲所有率，未并者各爲所求率，九升爲所有數，而今有之，卽得。}}{Method: Take the rate of 50 for millet, the rate of 30 for coarse hulled grain, and the rate of 75 for cooked coarse grain as the grades, and reverse the grades. Add them on the side as the divisor. Multiply those not added by 9 sheng, each separately as a dividend. Divide the dividend by the divisor to get the number of sheng. [Liu Hui: I note: In this method, although the 3 people carry the same number of sheng, when you look at their original rates, they are not equally fine or coarse. Although the rate of hulled grain is smaller, we have it get the most. Although the rate of cooked grain is larger, we have it get less instead. So we reverse them, letting the finer get more and the coarser get less. In the ``Suppose there is'' method, the sum on the side is the given rate, each of those not added is a sought rate, and 9 sheng is the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.10}{12.10}{今有絲一斤價直二百四十，今有錢一千三百二十八，問得絲幾何？荅曰：五斤八兩一十二銖五分銖之四。}{Suppose there is 1 jin of silk priced at 240, and now there is 1,328 cash. Question: How much silk do you get? Answer: 5 jin 8 liang \(12\tfrac{4}{5}\) zhu.}
\Unit{jiuzhang-012.11}{12.11}{術曰：以一斤價數爲法，以一斤乘今有錢數爲實，實如法得絲數。{\zhsmall 按：此術今有之義。以一斤價爲所有率，一斤爲所求率，今有錢爲所有數，而今有之，卽得。}}{Method: Take the price of 1 jin as the divisor, multiply the amount of cash on hand by 1 jin as the dividend, and divide the dividend by the divisor to get the amount of silk. [Liu Hui: I note: This method follows the idea of ``Suppose there is.'' Take the price of 1 jin as the given rate, 1 jin as the sought rate, and the cash on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.12}{12.12}{今有絲一斤價直三百四十五，今有絲七兩一十二銖，問得錢幾何？荅曰：一百六十一錢三十二分錢之二十三。}{Suppose there is 1 jin of silk priced at 345, and now there is 7 liang 12 zhu of silk. Question: How much cash do you get? Answer: \(161\tfrac{23}{32}\) cash.}
\Unit{jiuzhang-012.13}{12.13}{術曰：以一斤銖數爲法，以一斤價數乘七兩一十二銖爲實，實如法得錢數。{\zhsmall 按：此術亦今有之義。以絲一斤銖數爲所有率，價錢爲所求率，今有絲爲所有數，而今有之，卽得。}}{Method: Take the number of zhu in 1 jin as the divisor, multiply 7 liang 12 zhu by the price of 1 jin as the dividend, and divide the dividend by the divisor to get the amount of cash. [Liu Hui: I note: This method also follows the idea of ``Suppose there is.'' Take the number of zhu in 1 jin of silk as the given rate, the price in cash as the sought rate, and the silk on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.14}{12.14}{今有縑一丈價直一百二十八，今有縑一匹九尺五寸，問得錢幾何？荅曰：六百三十三錢五分錢之三。}{Suppose there is 1 zhang of double-thread silk priced at 128, and now there is 1 pi 9 chi 5 cun of double-thread silk. Question: How much cash do you get? Answer: \(633\tfrac{3}{5}\) cash.}
\Unit{jiuzhang-012.15}{12.15}{術曰：以一丈寸數爲法，以價錢數乘今有縑寸數爲實，實如法得錢數。{\zhsmall 臣淳風等謹按：此術亦今有之義。以縑一丈寸數爲所有率，價錢爲所求率，今有縑寸數爲所有數，而今有之，卽得。}}{Method: Take the number of cun in 1 zhang as the divisor, multiply the number of cun of double-thread silk on hand by the price in cash as the dividend, and divide the dividend by the divisor to get the amount of cash. [Your servant Chunfeng and his colleagues respectfully note: This method also follows the idea of ``Suppose there is.'' Take the number of cun in 1 zhang of double-thread silk as the given rate, the price in cash as the sought rate, and the number of cun of double-thread silk on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.16}{12.16}{今有布一匹價直一百二十五，今有布二丈七尺，問得錢幾何？荅曰：八十四錢八分錢之三。}{Suppose there is 1 pi of cloth priced at 125, and now there is 2 zhang 7 chi of cloth. Question: How much cash do you get? Answer: \(84\tfrac{3}{8}\) cash.}
\Unit{jiuzhang-012.17}{12.17}{術曰：以一匹尺數爲法，今有布尺數乘價錢爲實，實如法得錢數。{\zhsmall 按：此術亦今有之義。以一匹尺數爲所有率，價錢爲所求率，今有布爲所有數，今有之，卽得。}}{Method: Take the number of chi in 1 pi as the divisor, multiply the price in cash by the number of chi of cloth on hand as the dividend, and divide the dividend by the divisor to get the amount of cash. [Liu Hui: I note: This method also follows the idea of ``Suppose there is.'' Take the number of chi in 1 pi as the given rate, the price in cash as the sought rate, and the cloth on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.18}{12.18}{今有素一匹一丈價直六百二十五，今有錢五百，問得素幾何？荅曰：得素一匹。}{Suppose there is 1 pi 1 zhang of plain silk priced at 625, and now there is 500 cash. Question: How much plain silk do you get? Answer: You get 1 pi of plain silk.}
\Unit{jiuzhang-012.19}{12.19}{術曰：以價直爲法，以一匹一丈尺數乘今有錢數爲實，實如法得素數。{\zhsmall 按：此術亦今有之義。以價錢爲所有率，五丈尺數爲所求率，今有錢爲所有數，今有之，卽得。}}{Method: Take the price as the divisor, multiply the amount of cash on hand by the number of chi in 1 pi 1 zhang as the dividend, and divide the dividend by the divisor to get the amount of plain silk. [Liu Hui: I note: This method also follows the idea of ``Suppose there is.'' Take the price in cash as the given rate, the number of chi in 5 zhang as the sought rate, and the cash on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.20}{12.20}{今有與人絲一十四斤，約得縑一十斤。今與人絲四十五斤八兩，問得縑幾何？荅曰：三十二斤八兩。}{Suppose there is someone given 14 jin of silk, with the agreement to get 10 jin of double-thread silk. Now someone is given 45 jin 8 liang of silk. Question: How much double-thread silk do you get? Answer: 32 jin 8 liang.}
\Unit{jiuzhang-012.21}{12.21}{術曰：以一十四斤兩數爲法，以一十斤乘今有絲兩數爲實，實如法得縑數。{\zhsmall 此術亦今有之義。以一十四斤兩數爲所有率，一十斤爲所求率，今有絲爲所有數，今有之，卽得。}}{Method: Take the number of liang in 14 jin as the divisor, multiply the number of liang of silk on hand by 10 jin as the dividend, and divide the dividend by the divisor to get the amount of double-thread silk. [Liu Hui: This method also follows the idea of ``Suppose there is.'' Take the number of liang in 14 jin as the given rate, 10 jin as the sought rate, and the silk on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.22}{12.22}{今有絲一斤耗七兩，今有絲二十三斤五兩，問耗幾何？荅曰：一百六十三兩四銖半。}{Suppose there is 1 jin of silk with a loss of 7 liang, and now there is 23 jin 5 liang of silk. Question: How much is the loss? Answer: 163 liang \(4\tfrac{1}{2}\) zhu.}
\Unit{jiuzhang-012.23}{12.23}{術曰：以一斤展十六兩爲法，以七兩乘今有絲兩數爲實，實如法得耗數。{\zhsmall 按：此術亦今有之義。以一斤爲十六兩爲所有率，七兩爲所求率，今有絲爲所有數，而今有之，卽得。}}{Method: Take 1 jin expanded into 16 liang as the divisor, multiply the number of liang of silk on hand by 7 liang as the dividend, and divide the dividend by the divisor to get the amount of loss. [Liu Hui: I note: This method also follows the idea of ``Suppose there is.'' Take 1 jin as 16 liang as the given rate, 7 liang as the sought rate, and the silk on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-012.24}{12.24}{今有生絲三十斤，乾之，耗三斤十二兩。今有乾絲一十二斤，問生絲幾何？荅曰：一十三斤一十一兩十銖七分銖之二。}{Suppose there is 30 jin of raw silk, and on drying it, there is a loss of 3 jin 12 liang. Now there is 12 jin of dry silk. Question: How much raw silk was there? Answer: 13 jin 11 liang \(10\tfrac{2}{7}\) zhu.}
\Unit{jiuzhang-012.25}{12.25}{術曰：置生絲兩數，除耗數，餘以爲法。{\zhsmall 餘四百二十兩，卽乾絲率。}三十斤乘乾絲兩數爲實，實如法得生絲數。}{Method: Set out the number of liang of raw silk, take away the loss, and take the remainder as the divisor. [Liu Hui: The remainder is 420 liang, which is the rate for dry silk.] Multiply the number of liang of dry silk by 30 jin as the dividend, and divide the dividend by the divisor to get the amount of raw silk.}
\Unit{jiuzhang-012.26}{12.26}{{\zhsmall 凡所謂率者，細則俱細，麤則俱麤，兩數相推而已。故品物不同，如上縑、絲之比，得相與乘焉。三十斤凡四百八十兩，今生絲率四百八十兩，乾絲率四百二十兩，則其數相通，可俱爲銖，可俱爲兩，可俱爲斤，無所歸滯也。若然，宜以所有乾絲斤數乘生絲兩數爲實。今斤兩錯互而亦同歸者，使乾絲以兩數爲率，生絲以斤數爲率。譬之異類，亦各有一定之勢。}}{[Liu Hui: In every case, what we call rates are fine together if fine, and coarse together if coarse. It is simply two numbers determining each other. So when the kinds of goods are different, as with double-thread silk and silk above, you can multiply them together. 30 jin is 480 liang in all. Now the rate of raw silk is 480 liang and the rate of dry silk is 420 liang, so their numbers are open to one another. Both can be in zhu, both can be in liang, or both can be in jin, with nothing stuck or held up. That being so, you should multiply the number of liang of raw silk by the number of jin of given dry silk as the dividend. Here jin and liang are swapped around and still come to the same result, because you let dry silk take its number of liang as its rate and raw silk take its number of jin as its rate. Treat them like different kinds, and each still has its own fixed footing.]}
\Unit{jiuzhang-012.27}{12.27}{{\zhsmall 臣淳風等謹按：此術置生絲兩數，除耗數，餘卽乾絲之率，於今有術爲所有率；三十斤爲所求率；乾絲兩數爲所有數。凡所謂率者，細則俱細，麤則俱麤。今以斤乘兩者，乾絲卽以兩數爲率，生絲卽以斤數爲率，譬之異物，各有一定之率也。}}{[Your servant Chunfeng and his colleagues respectfully note: This method sets out the number of liang of raw silk and takes away the loss. What is left is the rate of dry silk. In the ``Suppose there is'' method, that is the given rate, 30 jin is the sought rate, and the number of liang of dry silk is the given number. In every case, what are called rates are fine together if fine, and coarse together if coarse. Here, when we multiply liang by jin, dry silk takes its number of liang as its rate and raw silk takes its number of jin as its rate. Treat them like different goods, and each has its own fixed rate.]}
\Unit{jiuzhang-013.1}{13.1}{今有田一畝，收粟六升太半升。今有田一頃二十六畝一百五十九步，問收粟幾何？荅曰：八斛四斗四升一十二分升之五。}{Suppose there is 1 mu of field that yields \(6\tfrac{2}{3}\) sheng of millet. Now there is a field of 1 qing 26 mu 159 bu. Question: How much millet does it yield? Answer: 8 hu 4 dou \(4\tfrac{5}{12}\) sheng.}
\Unit{jiuzhang-013.2}{13.2}{術曰：以畝二百四十步爲法，以六升太半升乘今有田積步爲實，實如法得粟數。{\zhsmall 按此術亦今有之義。以一畝步數爲所有率，六升太半升爲所求率，今有田積步爲所有數，而今有之，卽得。}}{Method: Take the 240 bu of a mu as the divisor, multiply the area in bu of the field on hand by \(6\tfrac{2}{3}\) sheng as the dividend, and divide the dividend by the divisor to get the amount of millet. [Liu Hui: I note: This method also follows the idea of ``Suppose there is.'' Take the number of bu in 1 mu as the given rate, \(6\tfrac{2}{3}\) sheng as the sought rate, and the area in bu of the field on hand as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-013.3}{13.3}{今有取保一歲，價錢二千五百。今先取一千二百，問當作日幾何？荅曰：一百六十九日二十五分日之二十三。}{Suppose there is a hired worker engaged for 1 year at a wage of 2,500 cash. Now 1,200 is taken in advance. Question: How many days should he work? Answer: \(169\tfrac{23}{25}\) days.}
\Unit{jiuzhang-013.4}{13.4}{術曰：以價錢爲法，以一歲三百五十四日乘先取錢數爲實，實如法得日數。{\zhsmall 按此術亦今有之義。以價爲所有率，一歲日數爲所求率，取錢爲所有數，而今有之，卽得。}}{Method: Take the wage in cash as the divisor, multiply the amount of cash taken in advance by the 354 days of 1 year as the dividend, and divide the dividend by the divisor to get the number of days. [Liu Hui: I note: This method also follows the idea of ``Suppose there is.'' Take the wage as the given rate, the number of days in 1 year as the sought rate, and the cash taken as the given number. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-013.5}{13.5}{今有貸人千錢，月息三十。今有貸人七百五十錢，九日歸之，問息幾何？荅曰：六錢四分錢之三。}{Suppose there is someone who lends another 1,000 cash at a monthly interest of 30. Now someone lends another 750 cash, and it is repaid in 9 days. Question: How much is the interest? Answer: \(6\tfrac{3}{4}\) cash.}
\Unit{jiuzhang-013.6}{13.6}{術曰：以月三十日乘千錢爲法。{\zhsmall 以三十日乘千錢爲法者，得三萬，是爲貸人錢三萬，一日息三十也。}以息三十乘今所貸錢數，又以九日乘之，爲實。實如法得一錢。{\zhsmall 以九日乘今所貸錢，爲今一日所有錢，於今有術爲所有數；息三十爲所求率；三萬錢爲所有率。此又可以一月三十日約息三十錢，爲十分一日，以乘今一日所有錢爲實，千錢爲法。爲率者，當等之於一也。故三十日或可乘本，或可約息，皆所以等之也。}}{Method: Multiply 1,000 cash by the 30 days of a month as the divisor. [Liu Hui: You multiply 1,000 cash by 30 days as the divisor to get 30,000. That means lending someone 30,000 cash brings an interest of 30 for 1 day.] Multiply the amount of cash now lent by the interest of 30, and multiply it again by 9 days, as the dividend. Divide the dividend by the divisor to get the number of cash. [Liu Hui: Multiply the cash now lent by 9 days, and you get the cash now on hand for 1 day. In the ``Suppose there is'' method, that is the given number, the interest of 30 is the sought rate, and 30,000 cash is the given rate. Here you can also reduce the interest of 30 cash by the 30 days of 1 month to get 10 parts for 1 day {\zhsmall [this edition: the calculation needs 1 cash for 1 day]}, and multiply the cash now on hand for 1 day by this as the dividend, taking 1,000 cash as the divisor. When you form rates, you should equalize them to 1. So the 30 days can either multiply the principal or reduce the interest. Both ways equalize them.]}
\UnitEnd{jiuzhang-013.7}{13.7}{九章算術卷三}{Nine Chapters on the Mathematical Art, Scroll 3}
\Chapter{6}{卷第四}{Volume 4. Small Width (\emph{shaoguang})}{Volume 4. Small Width (shaoguang)}{Volume 4. Small Width (\emph{shaoguang})}
\Unit{jiuzhang-014.1}{14.1}{《九章算術》卷四{\zhsmall 《算經十書》之二} 魏劉徽注 唐朝議大夫、行太史令、上輕車都尉臣李淳風等奉勅注釋}{Nine Chapters on the Mathematical Art, Scroll 4 [Series note: Second of the \emph{Ten Mathematical Classics}] Annotated by Liu Hui of Wei, and commented on and explained by imperial decree by Tang Grand Master for Court Deliberation, Acting Grand Astrologer, and Senior Commandant of Light Chariots, Your servant Li Chunfeng and his colleagues}
\Unit{jiuzhang-014.2}{14.2}{少廣{\zhsmall 以御積羃方圓}}{Small Width [Liu Hui: To handle volumes, areas, squares, and circles]}
\Unit{jiuzhang-014.3}{14.3}{少廣{\zhsmall 臣淳風等謹按：一畝之田，廣一步，長二百四十步。今欲截取其從少，以益其廣，故曰少廣。}}{Small width [Your servant Chunfeng and his colleagues respectfully note: A field of 1 mu has a breadth of 1 bu and a length of 240 bu. Now we want to cut off from its length to make it smaller and increase its breadth, and that is why it is called small width.]}
\Unit{jiuzhang-014.4}{14.4}{術曰：置全步及分母子，以最下分母徧乘諸分子及全步，{\zhsmall 臣淳風等謹按：以分母乘全步者，通其分也；以母乘子者，齊其子也。}各以其母除其子，置之於左；命通分者，又以分母徧乘諸分子及已通者，皆通而同之，并之爲法。{\zhsmall 臣淳風等謹按：諸子悉通，故可并之爲法。亦不宜用合分術，列數尤多，若用乘則算數至䌓，故别制此術，從省約。}置所求步數，以全步積分乘之爲實。{\zhsmall 此以田廣爲法，以畝積步爲實。法有分者，當同其母，齊其子，以同乘法實，而并齊於法。今以分母乘全步及子，子如母而一，竝以并全法，則法實俱長，意亦等也。故如法而一，得從步數。}實如法而一，得從步。}{Method: Set out the whole bu together with the denominators and numerators, and multiply all the numerators and the whole bu throughout by the lowest denominator. [Your servant Chunfeng and his colleagues respectfully note: Multiplying the whole bu by the denominator converts it into parts. Multiplying the numerators by the denominator brings the numerators into step.] Divide each numerator by its own denominator and place the result on the left. For those that remain to be converted into parts, multiply all the numerators and those already converted throughout by the denominator again, so they all pass into one another and become the same, and add them as the divisor. [Your servant Chunfeng and his colleagues respectfully note: All the numerators now pass into one another, so we can add them as the divisor. We should not use the method of combining fractions either. There are very many numbers in the row, and if we multiply them, the numbers in the calculation grow far too cumbersome, so he made this separate method to keep it short and simple.] Set out the sought number of bu, and multiply it by the accumulated parts of the whole bu as the dividend. [Liu Hui: Here we take the breadth of the field as the divisor and the area in bu of the mu as the dividend. When the divisor has fractions, you should make their denominators the same, bring their numerators into step, multiply both the divisor and the dividend by what was made the same, and add those brought into step into the divisor. Here we multiply the whole bu and the numerators by the denominator, divide each numerator by its denominator, and add them all into the whole divisor. Both the divisor and the dividend then grow together, and the idea is the same too. So dividing by the divisor gives the number of bu of the length.] Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.5}{14.5}{今有田廣一步半，求田一畝，問從幾何？荅曰：一百六十步。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, and we seek a field of 1 mu. Question: What is the length? Answer: 160 bu.}
\Unit{jiuzhang-014.6}{14.6}{術曰：下有半，是二分之一。以一爲二，半爲一，并之得三，爲法。置田二百四十步，亦以一爲二乘之，爲實。實如法得從步。}{Method: Below there is a half, which is \(\tfrac{1}{2}\). Take 1 as 2 and \(\tfrac{1}{2}\) as 1. Add them to get 3 as the divisor. Set out the field of 240 bu, take 1 as 2 here too and multiply it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.7}{14.7}{今有田廣一步半、三分步之一，求田一畝，問從幾何？荅曰：一百三十步一十一分步之一十。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu and \(\tfrac{1}{3}\) bu, and we seek a field of 1 mu. Question: What is the length? Answer: \(130\tfrac{10}{11}\) bu.}
\Unit{jiuzhang-014.8}{14.8}{術曰：下有三分，以一爲六，半爲三，三分之一爲二，并之得一十一，爲法。置田二百四十步，亦以一爲六乘之，爲實。實如法得從歩。}{Method: Below there are thirds. Take 1 as 6, \(\tfrac{1}{2}\) as 3, and \(\tfrac{1}{3}\) as 2. Add them to get 11 as the divisor. Set out the field of 240 bu, take 1 as 6 here too and multiply it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.9}{14.9}{今有田廣一步半、三分步之一、四分步之一，求田一畝，問從幾何？荅曰：一百一十五步五分步之一。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, and \(\tfrac{1}{4}\) bu, and we seek a field of 1 mu. Question: What is the length? Answer: \(115\tfrac{1}{5}\) bu.}
\Unit{jiuzhang-014.10}{14.10}{術曰：下有四分，以一爲一十二，半爲六，三分之一爲四，四分之一爲三，并之得二十五，以爲法。置田二百四十步，亦以一爲一十二乘之，爲實。實如法而一，得從步。}{Method: Below there are fourths. Take 1 as 12, \(\tfrac{1}{2}\) as 6, \(\tfrac{1}{3}\) as 4, and \(\tfrac{1}{4}\) as 3. Add them to get 25 as the divisor. Set out the field of 240 bu, take 1 as 12 here too and multiply it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.11}{14.11}{今有田廣一步半、三分步之一、四分步之一、五分步之一，求田一畝，問從幾何？荅曰：一百五步一百三十七分步之一十五。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, and \(\tfrac{1}{5}\) bu, and we seek a field of 1 mu. Question: What is the length? Answer: \(105\tfrac{15}{137}\) bu.}
\Unit{jiuzhang-014.12}{14.12}{術曰：下有五分，以一爲六十，半爲三十，三分之一爲二十，四分之一爲一十五，五分之一爲一十二，并之得一百三十七，以爲法。置田二百四十步，亦以一爲六十乘之，爲實。實如法得從步。}{Method: Below there are fifths. Take 1 as 60, \(\tfrac{1}{2}\) as 30, \(\tfrac{1}{3}\) as 20, \(\tfrac{1}{4}\) as 15, and \(\tfrac{1}{5}\) as 12. Add them to get 137 as the divisor. Set out the field of 240 bu, take 1 as 60 here too and multiply it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.13}{14.13}{今有田廣一步半、三分步之一、四分步之一、五分步之一、六分步之一，求田一畝，問從幾何？荅曰：九十七步四十九分步之四十七。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, \(\tfrac{1}{5}\) bu, and \(\tfrac{1}{6}\) bu, and we seek a field of 1 mu. Question: What is the length? Answer: \(97\tfrac{47}{49}\) bu.}
\Unit{jiuzhang-014.14}{14.14}{術曰：下有六分，以一爲一百二十，半爲六十，三分之一爲四十，四分之一爲三十，五分之一爲二十四，六分之一爲二十，并之得二百九十四，以爲法。置田二百四十歩，亦以一爲一百二十乘之，爲實。實如法得從步。}{Method: Below there are sixths. Take 1 as 120, \(\tfrac{1}{2}\) as 60, \(\tfrac{1}{3}\) as 40, \(\tfrac{1}{4}\) as 30, \(\tfrac{1}{5}\) as 24, and \(\tfrac{1}{6}\) as 20. Add them to get 294 as the divisor. Set out the field of 240 bu, take 1 as 120 here too and multiply it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.15}{14.15}{今有田廣一步半、三分步之一、四分步之一、五分步之一、六分步之一、七分步之一，求田一畝，問從幾何？荅曰：九十二步一百二十一分步之六十八。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, \(\tfrac{1}{5}\) bu, \(\tfrac{1}{6}\) bu, and \(\tfrac{1}{7}\) bu, and we seek a field of 1 mu. Question: What is the length? Answer: \(92\tfrac{68}{121}\) bu.}
\Unit{jiuzhang-014.16}{14.16}{術曰：下有七分，以一爲四百二十，半爲二百一十，三分之一爲一百四十，四分之一爲一百五，五分之一爲八十四，六分之一爲七十，七分之一爲六十，并之得一千八十九，以爲法。置田二百四十步，亦以一爲四百二十乘之，爲實。實如法得從步。}{Method: Below there are sevenths. Take 1 as 420, \(\tfrac{1}{2}\) as 210, \(\tfrac{1}{3}\) as 140, \(\tfrac{1}{4}\) as 105, \(\tfrac{1}{5}\) as 84, \(\tfrac{1}{6}\) as 70, and \(\tfrac{1}{7}\) as 60. Add them to get 1,089 as the divisor. Set out the field of 240 bu, take 1 as 420 here too and multiply it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.17}{14.17}{今有田廣一步半、三分步之一、四分步之一、五分步之一、六分步之一、七分步之一、八分步之一，求田一畝，問從幾何？荅曰：八十八步七百六十一分步之二百三十二。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, \(\tfrac{1}{5}\) bu, \(\tfrac{1}{6}\) bu, \(\tfrac{1}{7}\) bu, and \(\tfrac{1}{8}\) bu, and we seek a field of 1 mu. Question: What is the length? Answer: \(88\tfrac{232}{761}\) bu.}
\Unit{jiuzhang-014.18}{14.18}{術曰：下有八分，以一爲八百四十，半爲四百二十，三分之一爲二百八十，四分之一爲二百一十，五分之一爲一百六十八，六分之一爲一百四十，七分之一爲一百二十，八分之一爲一百五，并之得二千二百八十三，以爲法。置田二百四十步，亦以一爲八百四十乘之，爲實。實如法得從步。}{Method: At the bottom there are eighths. Take 1 as 840; \(\tfrac{1}{2}\) is 420, \(\tfrac{1}{3}\) is 280, \(\tfrac{1}{4}\) is 210, \(\tfrac{1}{5}\) is 168, \(\tfrac{1}{6}\) is 140, \(\tfrac{1}{7}\) is 120, \(\tfrac{1}{8}\) is 105. Add them to get 2,283, as the divisor. Set out the 240 bu of the field, take 1 as 840 here too and multiply by it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.19}{14.19}{今有田廣一步半、三分步之一、四分步之一、五分步之一、六分步之一、七分步之一、八分步之一、九分步之一，求田一畝，問從幾何？荅曰：八十四步七千一百二十九分步之五千九百六十四。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, \(\tfrac{1}{5}\) bu, \(\tfrac{1}{6}\) bu, \(\tfrac{1}{7}\) bu, \(\tfrac{1}{8}\) bu and \(\tfrac{1}{9}\) bu, and a field of 1 mu is wanted. Question: What is the length? Answer: \(84\tfrac{5{,}964}{7{,}129}\) bu.}
\Unit{jiuzhang-014.20}{14.20}{術曰：下有九分，以一爲二千五百二十，半爲一千二百六十，三分之一爲八百四十，四分之一爲六百三十，五分之一爲五百四，六分之一爲四百二十，七分之一爲三百六十，八分之一爲三百一十五，九分之一爲二百八十，并之得七千一百二十九，以爲法。置田二百四十步，亦以一爲二千五百二十乘之，爲實。實如法得從步。}{Method: At the bottom there are ninths. Take 1 as 2,520; \(\tfrac{1}{2}\) is 1,260, \(\tfrac{1}{3}\) is 840, \(\tfrac{1}{4}\) is 630, \(\tfrac{1}{5}\) is 504, \(\tfrac{1}{6}\) is 420, \(\tfrac{1}{7}\) is 360, \(\tfrac{1}{8}\) is 315, \(\tfrac{1}{9}\) is 280. Add them to get 7,129, as the divisor. Set out the 240 bu of the field, take 1 as 2,520 here too and multiply by it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-014.21}{14.21}{今有田廣一步半、三分步之一、四分步之一、五分步之一、六分步之一、七分步之一、八分步之一、九分步之一、十分步之一，求田一畝，問從幾何？荅曰：八十一步七千三百八十一分步之六千九百三十九。}{Suppose there is a field with a breadth of \(1\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, \(\tfrac{1}{5}\) bu, \(\tfrac{1}{6}\) bu, \(\tfrac{1}{7}\) bu, \(\tfrac{1}{8}\) bu, \(\tfrac{1}{9}\) bu and \(\tfrac{1}{10}\) bu, and a field of 1 mu is wanted. Question: What is the length? Answer: \(81\tfrac{6{,}939}{7{,}381}\) bu.}
\Unit{jiuzhang-014.22}{14.22}{術曰：下有一十分，以一爲二千五百二十，半爲一千二百六十，三分之一爲八百四十，四分之一爲六百三十，五分之一爲五百四，六分之一爲四百二十，七分之一爲三百六十，八分之一爲三百一十五，九分之一爲二百八十，十分之一爲二百五十二，并之得七千三百八十一，以爲法。置田二百四十步，亦以一爲二千五百二十乘之，爲實。實如法得從步。}{Method: At the bottom there are tenths. Take 1 as 2,520; \(\tfrac{1}{2}\) is 1,260, \(\tfrac{1}{3}\) is 840, \(\tfrac{1}{4}\) is 630, \(\tfrac{1}{5}\) is 504, \(\tfrac{1}{6}\) is 420, \(\tfrac{1}{7}\) is 360, \(\tfrac{1}{8}\) is 315, \(\tfrac{1}{9}\) is 280, \(\tfrac{1}{10}\) is 252. Add them to get 7,381, as the divisor. Set out the 240 bu of the field, take 1 as 2,520 here too and multiply by it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-015.1}{15.1}{今有田廣一步、半、三分步之一、四分步之一、五分步之一、六分步之一、七分步之一、八分步之一、九分步之一、十分步之一、十一分步之一，求田一畝。問從幾何？荅曰：七十九步八萬三千七百一十一分步之三萬九千六百三十一。}{Suppose there is a field with a breadth of 1 bu, \(\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, \(\tfrac{1}{5}\) bu, \(\tfrac{1}{6}\) bu, \(\tfrac{1}{7}\) bu, \(\tfrac{1}{8}\) bu, \(\tfrac{1}{9}\) bu, \(\tfrac{1}{10}\) bu and \(\tfrac{1}{11}\) bu, and a field of 1 mu is wanted. Question: What is the length? Answer: \(79\tfrac{39{,}631}{83{,}711}\) bu.}
\Unit{jiuzhang-015.2}{15.2}{術曰：下有一十一分，以一爲二萬七千七百二十，半爲一萬三千八百六十，三分之一爲九千二百四十，四分之一爲六千九百三十，五分之一爲五千五百四十四，六分之一爲四千六百二十，七分之一爲三千九百六十，八分之一爲三千四百六十五，九分之一爲三千八十，一十分之一爲二千七百七十二，一十一分之一爲二千五百二十，并之得八萬三千七百一十一，以爲法。置田二百四十步，亦以一爲二萬七千七百二十乘之，爲實。實如法得從步。}{Method: At the bottom there are elevenths. Take 1 as 27,720; \(\tfrac{1}{2}\) is 13,860, \(\tfrac{1}{3}\) is 9,240, \(\tfrac{1}{4}\) is 6,930, \(\tfrac{1}{5}\) is 5,544, \(\tfrac{1}{6}\) is 4,620, \(\tfrac{1}{7}\) is 3,960, \(\tfrac{1}{8}\) is 3,465, \(\tfrac{1}{9}\) is 3,080, \(\tfrac{1}{10}\) is 2,772, \(\tfrac{1}{11}\) is 2,520. Add them to get 83,711, as the divisor. Set out the 240 bu of the field, take 1 as 27,720 here too and multiply by it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-015.3}{15.3}{今有田廣一步、半、三分步之一、四分步之一、五分步之一、六分步之一、七分步之一、八分步之一、九分步之一、十分步之一、十一分步之一、十二分步之一，求田一畝。問從幾何？荅曰：七十七步八萬六千二十一分步之二萬九千一百八十三。}{Suppose there is a field with a breadth of 1 bu, \(\tfrac{1}{2}\) bu, \(\tfrac{1}{3}\) bu, \(\tfrac{1}{4}\) bu, \(\tfrac{1}{5}\) bu, \(\tfrac{1}{6}\) bu, \(\tfrac{1}{7}\) bu, \(\tfrac{1}{8}\) bu, \(\tfrac{1}{9}\) bu, \(\tfrac{1}{10}\) bu, \(\tfrac{1}{11}\) bu and \(\tfrac{1}{12}\) bu, and a field of 1 mu is wanted. Question: What is the length? Answer: \(77\tfrac{29{,}183}{86{,}021}\) bu.}
\Unit{jiuzhang-015.4}{15.4}{術曰：下有一十二分，以一爲八萬三千一百六十，半爲四萬一千五百八十，三分之一爲二萬七千七百二十，四分之一爲二萬七百九十，五分之一爲一萬六千六百三十二，六分之一爲一萬三千八百六十，七分之一爲一萬一千八百八十，八分之一爲一萬三百九十五，九分之一爲九千二百四十，一十分之一爲八千三百一十六，十一分之一爲七千五百六十，十二分之一爲六千九百三十，并之得二十五萬八千六十三，以爲法。置田二百四十步，亦以一爲八萬三千一百六十乘之，爲實。實如法得從步。}{Method: At the bottom there are twelfths. Take 1 as 83,160; \(\tfrac{1}{2}\) is 41,580, \(\tfrac{1}{3}\) is 27,720, \(\tfrac{1}{4}\) is 20,790, \(\tfrac{1}{5}\) is 16,632, \(\tfrac{1}{6}\) is 13,860, \(\tfrac{1}{7}\) is 11,880, \(\tfrac{1}{8}\) is 10,395, \(\tfrac{1}{9}\) is 9,240, \(\tfrac{1}{10}\) is 8,316, \(\tfrac{1}{11}\) is 7,560, \(\tfrac{1}{12}\) is 6,930. Add them to get 258,063, as the divisor. Set out the 240 bu of the field, take 1 as 83,160 here too and multiply by it, as the dividend. Divide the dividend by the divisor to get the length in bu.}
\Unit{jiuzhang-015.5}{15.5}{{\zhsmall 臣淳風等謹按：凡爲術之意，約省爲善。宜云：下有一十二分，以一爲二萬七千七百二十，半爲一萬三千八百六十，三分之一爲九千二百四十，四分之一爲六千九百三十，五分之一爲五千五百四十四，六分之一爲四千六百二十，七分之一爲三千九百六十，八分之一爲三千四百六十五，九分之一爲三千八十，十分之一爲二千七百七十二，十一分之一爲二千五百二十，十二分之一爲二千三百一十，并之得八萬六千二十一，以爲法。置田二百四十步，亦以一爲二萬七千七百二十乘之，以爲實。實如法得從步。其術亦得，知不繁也。}}{[Your servant Chunfeng and his colleagues respectfully note: Whenever we make a method, the idea is that short and sparing is good. It ought to say: At the bottom there are twelfths. Take 1 as 27,720; \(\tfrac{1}{2}\) is 13,860, \(\tfrac{1}{3}\) is 9,240, \(\tfrac{1}{4}\) is 6,930, \(\tfrac{1}{5}\) is 5,544, \(\tfrac{1}{6}\) is 4,620, \(\tfrac{1}{7}\) is 3,960, \(\tfrac{1}{8}\) is 3,465, \(\tfrac{1}{9}\) is 3,080, \(\tfrac{1}{10}\) is 2,772, \(\tfrac{1}{11}\) is 2,520, \(\tfrac{1}{12}\) is 2,310. Add them to get 86,021, as the divisor. Set out the 240 bu of the field, take 1 as 27,720 here too and multiply by it, as the dividend. Divide the dividend by the divisor to get the length in bu. This method gets there too, and we can see that it is not cumbersome.]}
\Unit{jiuzhang-015.6}{15.6}{今有積五萬五千二百二十五步，問爲方幾何？荅曰：二百三十五步。}{Suppose there is an area of 55,225 bu. Question: What is the side of the square? Answer: 235 bu.}
\Unit{jiuzhang-015.7}{15.7}{又有積二萬五千二百八十一步，問爲方幾何？荅曰：一百五十九步。}{Again, there is an area of 25,281 bu. Question: What is the side of the square? Answer: 159 bu.}
\Unit{jiuzhang-015.8}{15.8}{又有積七萬一千八百二十四步，問爲方幾何？荅曰：二百六十八步。}{Again, there is an area of 71,824 bu. Question: What is the side of the square? Answer: 268 bu.}
\Unit{jiuzhang-015.9}{15.9}{又有積五十六萬四千七百五十二步四分步之一，問爲方幾何？荅曰：七百五十一步半。}{Again, there is an area of \(564{,}752\tfrac{1}{4}\) bu. Question: What is the side of the square? Answer: \(751\tfrac{1}{2}\) bu.}
\Unit{jiuzhang-015.10}{15.10}{又有積三十九億七千二百一十五萬六百二十五步，問爲方幾何？荅曰：六萬三千二十五步。}{Again, there is an area of 3,972,150,625 bu. Question: What is the side of the square? Answer: 63,025 bu.}
\Unit{jiuzhang-015.11}{15.11}{開方{\zhsmall 求方羃之一面也。}}{Extracting the square root [Liu Hui: This is finding one side of a square area.]}
\Unit{jiuzhang-015.12}{15.12}{術曰：置積爲實。借一算，步之，超一等。{\zhsmall 言百之面十也，言萬之面百也。}議所得，以一乘所借一算爲法，而以除。{\zhsmall 先得黃甲之面，上下相命，是自乘而除也。}除已，倍法爲定法。{\zhsmall 倍之者，豫張兩面朱羃定袤，以待復除，故曰定法。}其復除，折法而下。{\zhsmall 欲除朱羃者，本當副置所得成方，倍之爲定法，以折議乘而以除。如是當復步之而止，乃得相命，故使就上折下。}復置借算，步之如初，以復議一乘之，{\zhsmall 欲除朱羃之角黃乙之羃，其意如初之所得也。}所得副，以加定法，以除。以所得副從定法。{\zhsmall 再以黄乙之面加定法者，是則張兩青羃之袤。}復除，折下如前。}{Method: Set out the area as the dividend. Borrow one counting rod and step it along, skipping one place. [Liu Hui: This says that the side of 100 is 10, and that the side of 10,000 is 100.] Estimate what you will get, multiply the one borrowed rod by it once to make the divisor, and divide with that. [Liu Hui: First we get the side of the yellow A. The number above and the number below are called out against each other, and this is multiplying the side by itself and taking it away.] When the division is done, double the divisor to make the fixed divisor. [Liu Hui: It is doubled in order to spread out in advance the fixed length of the vermilion areas on two sides, ready for the next division, and that is why it is called the fixed divisor.] For the next division, cut the divisor back and move it down. [Liu Hui: To take away the vermilion areas, we really ought to set out on the side the finished square that we have got, double it to make the fixed divisor, cut it back, estimate, multiply, and divide with that. Done like this, we would have to step along again until the stopping place, and only then could the numbers be called out against each other. That is why he has us cut back and move down straight from what stands above.] Set out the borrowed rod again and step it along as at the start. Multiply it once by the new estimate. [Liu Hui: This is to take away the area of the yellow B in the corner of the vermilion areas. The idea is the same as with what we got at the start.] Set what you get out on the side, add it to the fixed divisor, and divide with that. Join what you got on the side to the fixed divisor. [Liu Hui: Adding the side of the yellow B to the fixed divisor a second time spreads out the length of the two blue-green areas.] For the next division, cut back and move down as before.}
\Unit{jiuzhang-015.13}{15.13}{若開之不盡者，爲不可開，當以面命之。{\zhsmall 術或有以借算加定法而命分者，雖麤相近，不可用也。凡開積爲方，方之自乘當還復其積分。令不加借算而命分，則常微少；其加借算而命分，則又微多。其數不可得而定。故惟以面命之，爲不失耳。譬猶以三除十，以其餘爲三分之一，而復其數可舉。不以面命之，加定法如前，求其微數。微數無名者以爲分子，其一退以十爲母，其再退以百爲母。退之彌下，其分彌細，則朱羃雖有所乘之數，不足言之也。}}{If the extraction does not come to an end, the root cannot be extracted, and the number has to be named by its side. [Liu Hui: Some methods add the borrowed rod to the fixed divisor and name a fraction by that. It comes roughly near, but it cannot be used. Whenever you open up an area into a square, the side multiplied by itself has to give back the area with its parts. If you name the fraction without adding the borrowed rod, it is always slightly too little; if you name it with the borrowed rod added, it is slightly too much again. The number cannot be got and fixed. So only when it is named by its side is nothing lost. It is like dividing 10 by 3: you make \(\tfrac{1}{3}\) of what is left over, and the number can be brought back again. If you do not name it by its side, you add to the fixed divisor as before and look for the tiny numbers. The tiny numbers that have no name are made numerators. At the first step back the denominator is 10, at the second step back it is 100. The further down you step, the finer the parts, and then, although there is a number by which the vermilion areas are multiplied, it is not worth speaking of.]}
\Unit{jiuzhang-015.14}{15.14}{若實有分者，通分內子爲定實，乃開之。訖，開其母，報除。{\zhsmall 臣淳風等謹按：分母可開者，竝通之積先合二母。旣開之後，一母尚存，故開分母，求一母爲法，以報除也。}若母不可開者，又以母再乘定實，乃開之。訖，令如母而一。{\zhsmall 臣淳風等謹按：分母不可開者，本一母也。又以母乘之，乃合二母。旣開之後，亦一母存焉。故令如母而一，得全面也。}}{If the dividend has a fraction, convert into parts and add in the numerator to make the fixed dividend, and then extract the root. When this is done, extract the root of the denominator, and divide in return. [Your servant Chunfeng and his colleagues respectfully note: Where the root of the denominator can be extracted, the area that has been converted into parts has the denominator in it twice to begin with. After the extraction one denominator is still there. So we extract the root of the denominator to find the one denominator as the divisor, and divide in return by it.] If the root of the denominator cannot be extracted, multiply the fixed dividend once more by the denominator, and then extract the root. When this is done, divide by the denominator. [Your servant Chunfeng and his colleagues respectfully note: Where the root of the denominator cannot be extracted, there is one denominator in it at first. Multiply by the denominator again, and then it is in there twice. After the extraction, here too one denominator is left. So we divide by the denominator, and get the whole side.]}
\Unit{jiuzhang-015.15}{15.15}{{\zhsmall 又按：此術「開方」者，求方羃之一面也。「借一算」者，假借一算，空有列位之名，而無除積之實。方隅得面，是故借算列之於下也。「步之超一等」者，方十自乘，其積有百；方百自乘，其積有萬。故超位至百而言十，至萬而言百也。「議所得，以一乘所借一算爲法，而以除」者，先得黃甲之面，以方爲積者兩相乘，故開方除之，還令兩面上下相命，是自乘而除之也。「除已，倍法爲定法」者，實積未盡，當復更除，故豫張兩面朱羃定袤，以待復除，故曰定除也。「其復除，折法而下」者，欲除朱羃，本當副置所得成方，倍之爲定法，以折議乘之而以除。如是當復步之而止，乃得相命，故使就上折之而下也。「復置借算，步之如初，以復議一乘之，所得副，以加定法，以除」者，欲除朱羃之角黃乙之羃。「以所得副從定法」者，再以黃乙之羃加定法，是則張兩青羃之袤。故如前開之，卽合所問。}}{[Li Chunfeng: A further note: ``Extracting the square root'' in this method is finding one side of a square area. ``Borrow one counting rod'': the one rod is on loan. It has only the name of a place in the layout, and nothing real that would divide the area. It is at the corner of the square that we get the side, and therefore the borrowed rod is laid out at the bottom. ``Step it along, skipping one place'': a side of 10 multiplied by itself has an area of 100, and a side of 100 multiplied by itself has an area of 10,000. So we skip places, and on reaching 100 we say 10, and on reaching 10,000 we say 100. ``Estimate what you will get, multiply the one borrowed rod by it once to make the divisor, and divide with that'': first we get the side of the yellow A. An area that is a square comes from two sides multiplied together. So when we divide by extracting the square root, we have the two sides, above and below, called out against each other again, and this is multiplying the side by itself and taking it away. ``When the division is done, double the divisor to make the fixed divisor'': the area in the dividend is not used up yet, and we have to divide again. So we spread out in advance the fixed length of the vermilion areas on two sides, ready for the next division, and that is why it is called the fixed division. ``For the next division, cut the divisor back and move it down'': to take away the vermilion areas, we really ought to set out on the side the finished square that we have got, double it to make the fixed divisor, cut it back, estimate, multiply, and divide with that. Done like this, we would have to step along again until the stopping place, and only then could the numbers be called out against each other. That is why he has us cut it back straight from above and move it down. ``Set out the borrowed rod again and step it along as at the start. Multiply it once by the new estimate. Set what you get out on the side, add it to the fixed divisor, and divide with that'': this is to take away the area of the yellow B in the corner of the vermilion areas. ``Join what you got on the side to the fixed divisor'': adding the area of the yellow B to the fixed divisor {\zhsmall [this edition: the side, as in 15.12]} a second time spreads out the length of the two blue-green areas. So we extract the root as before, and this is what the question asked for.]}
\Unit{jiuzhang-016.1}{16.1}{今有積一千五百一十八步四分步之三，問爲圓周幾何？荅曰：一百三十五步。{\zhsmall 於徽術，當周一百三十八步一十分步之一。臣淳風等謹按：此依密率，爲周一百三十八步五十分步之九。}}{Suppose there is an area of \(1{,}518\tfrac{3}{4}\) bu. Question: What is the circumference of the circle? Answer: 135 bu. [Liu Hui: By Hui's method the circumference should be \(138\tfrac{1}{10}\) bu. Your servant Chunfeng and his colleagues respectfully note: By the precise rate the circumference is \(138\tfrac{9}{50}\) bu.]}
\Unit{jiuzhang-016.2}{16.2}{又有積三百步，問爲圓周幾何？荅曰：六十步。{\zhsmall 於徽術，當周六十一步五十分步之十九。臣淳風等謹按：依密率，爲周六十一步一百分步之四十一。}}{Again, there is an area of 300 bu. Question: What is the circumference of the circle? Answer: 60 bu. [Liu Hui: By Hui's method the circumference should be \(61\tfrac{19}{50}\) bu. Your servant Chunfeng and his colleagues respectfully note: By the precise rate the circumference is \(61\tfrac{41}{100}\) bu.]}
\UnitHead{jiuzhang-016.3}{16.3}{開圓}{Extract the circle}
\Unit{jiuzhang-016.4}{16.4}{術曰：置積步數，以十二乘之，以開方除之，卽得周。{\zhsmall 此術以周三徑一爲率，與舊圓田術相返覆也。於徽術，以三百一十四乘積，如二十五而一，所得，開方除之，卽周也。開方除之，卽徑。是爲據見羃以求周，猶失之於微少。其以二百乘積，一百五十七而一，開方除之，卽徑，猶失之於微多。}}{Method: Set out the number of bu of the area, multiply by 12, and divide by extracting the square root; this is the circumference. [Liu Hui: This method takes a circumference of 3 to a diameter of 1 as the rates, and is the old method for the circular field turned around. By Hui's method you multiply the area by 314, divide by 25, and divide what you get by extracting the square root; this is the circumference. Divide by extracting the square root; this is the diameter. Finding the circumference in this way from the area you see still misses, by slightly too little. If you multiply the area by 200, divide by 157, and divide by extracting the square root, this is the diameter, and it still misses, by slightly too much.]}
\Unit{jiuzhang-016.5}{16.5}{{\zhsmall 臣淳風等謹按：此注於徽術求周之法，其中不用「開方除之卽徑」六字，今本有者，衍賸也。依密率，八十八乘之，七而一。按：周三徑一之率，假令周六徑二，半周半徑相乘，得羃三；周六自乘，得三十六；俱以等數除，羃得一，周之數十二也。其積本周自乘，合以一乘之，十二而一，得積三也。術爲一乘不長，故以十二而一，得此積。今還原，置此積三，以十二乘之，復其本周自乘之數。凡物自乘，開方除之，復其本數。故開方除之，卽周。}}{[Your servant Chunfeng and his colleagues respectfully note: Where this commentary finds the circumference by Hui's method, the words ``divide by extracting the square root; this is the diameter,'' six characters, have no use. The present copies have them, but they are left over from somewhere. By the precise rate, multiply by 88 and divide by 7. We note: with the rates of a circumference of 3 to a diameter of 1, suppose that the circumference is 6 and the diameter 2. Half the circumference and half the diameter multiplied together give an area of 3. The circumference 6 multiplied by itself gives 36. Divide both by the common measure, and the area becomes 1 and the number for the circumference 12. For the area, the circumference itself, multiplied by itself, should be multiplied by 1 and divided by 12, and that gives the area 3. In the method, multiplying by 1 adds nothing, and so we divide by 12 and get this area. Now we go back to where it came from. Set out this area 3 and multiply it by 12, and that brings back the number of the circumference multiplied by itself. Whenever a thing has been multiplied by itself, dividing by extracting the square root brings back the number it was. So divide by extracting the square root, and this is the circumference.]}
\Unit{jiuzhang-016.6}{16.6}{今有積一百八十六萬八百六十七尺{\zhsmall 此尺謂立方之尺也。凡物有高深而言積者，曰立方。}問爲立方幾何？荅曰：一百二十三尺。}{Suppose there is a volume of 1,860,867 chi. [Liu Hui: These chi are cubic chi. Whenever a thing has height or depth and we speak of its volume, we say cubic.] Question: What is the side of the cube? Answer: 123 chi.}
\Unit{jiuzhang-016.7}{16.7}{今有積一千九百五十三尺八分尺之一，問爲立方幾何？荅曰：一十二尺半。}{Suppose there is a volume of \(1{,}953\tfrac{1}{8}\) chi. Question: What is the side of the cube? Answer: \(12\tfrac{1}{2}\) chi.}
\Unit{jiuzhang-016.8}{16.8}{今有積六萬三千四百一尺五百一十二分尺之四百四十七，問爲立方幾何？荅曰：三十九尺八分尺之七。}{Suppose there is a volume of \(63{,}401\tfrac{447}{512}\) chi. Question: What is the side of the cube? Answer: \(39\tfrac{7}{8}\) chi.}
\Unit{jiuzhang-016.9}{16.9}{又有積一百九十三萬七千五百四十一尺二十七分尺之一十七，問爲立方幾何？荅曰：一百二十四尺太半尺。}{Again, there is a volume of \(1{,}937{,}541\tfrac{17}{27}\) chi. Question: What is the side of the cube? Answer: \(124\tfrac{2}{3}\) chi.}
\Unit{jiuzhang-016.10}{16.10}{開立方{\zhsmall 立方適等，求其一面也。}}{Extracting the cube root [Liu Hui: A cube is exactly equal every way, and this is finding one of its sides.]}
\Unit{jiuzhang-016.11}{16.11}{術曰：置積爲實，借一算，步之，超二等。{\zhsmall 言千之面十，言百萬之面百。}議所得，以再乘所借一算爲法，而除之。{\zhsmall 再乘者，亦求爲方羃，以上議命而除之，則立方等也。}除已，三之爲定法。{\zhsmall 爲當復除，故豫張三面，以定方羃爲定法也。}復除，折而下。{\zhsmall 復除者，三面方羃以皆自乘之數，須得折議，定其厚薄爾。開平羃者，方百之面十；開立羃者，方千之面十。據定法已有成方之羃，故復除當以千爲百，折下一等也。}}{Method: Set out the volume as the dividend. Borrow one counting rod and step it along, skipping two places. [Liu Hui: This says that the side of 1,000 is 10, and that the side of 1,000,000 is 100.] Estimate what you will get, multiply the one borrowed rod by it twice to make the divisor, and divide with that. [Liu Hui: Multiplying twice is again meant to make a square area. Call out the estimate above against it and take the product away, and the cube is equal every way.] When the division is done, triple it to make the fixed divisor. [Liu Hui: Because we have to divide again, we spread out three faces in advance, and take their settled square areas as the fixed divisor.] For the next division, cut back and move down. [Liu Hui: For the next division, the square areas of the three faces are all numbers already multiplied by themselves, and we have to cut back and estimate to settle how thick they are. In opening up a flat area, the side of a square of 100 is 10; in opening up a solid one, the side of a cube of 1,000 is 10. The fixed divisor already has the area of a finished square in it, and so for the next division we have to turn 1,000 into 100, and cut back and move down one place.]}
\Unit{jiuzhang-016.12}{16.12}{以三乘所得數，置中行。{\zhsmall 設三亷之定長。}復借一算，置下行。{\zhsmall 欲以爲隅方，立方等未有定數，且置一算定其位。}步之，中超一，下超二位。{\zhsmall 上方法長自乘，而一折；中亷法但有長，故降一等；下隅法無面長，故又降一等也。}復置議，以一乘中，{\zhsmall 爲三亷備羃也。}再乘下，{\zhsmall 令隅自乘爲方羃也。}皆副以加定法。以定法除。{\zhsmall 三面、三亷、一隅皆已有羃，以上議命之，而除去三袤之厚也。}}{Multiply the number you got by 3, and set it out in the middle row. [Liu Hui: This lays down the fixed length of the three edges.] Borrow one counting rod again, and set it out in the bottom row. [Liu Hui: This is to become the cube in the corner. The equal sides of that cube have no fixed number yet, and for the time being one rod is set out to fix its place.] Step them along, the middle one skipping one place, the bottom one skipping two. [Liu Hui: The divisor for the squares, at the top, is a length multiplied by itself, and is cut back once. The divisor for the edges, in the middle, has only length, and so it goes one place lower. The divisor for the corner, at the bottom, has neither face nor length, and so it goes one place lower again.] Set out the new estimate, and multiply the middle by it once [Liu Hui: This makes the full areas of the three edges.] and the bottom by it twice. [Liu Hui: This has the corner multiplied by itself to make a square area.] Set both out on the side and add them to the fixed divisor. Divide with the fixed divisor. [Liu Hui: The three faces, the three edges and the one corner all have their areas now. Call out the estimate above against them, and that takes away the thickness of the three lengths.]}
\Unit{jiuzhang-016.13}{16.13}{除已，倍下，并中，從定法。{\zhsmall 凡再以中、三以下加定法者，三亷各當以兩面之羃連於兩方之面，一隅連於三亷之端，以待復除也。言不盡意，解此要當以棊，乃得明耳。}復除，折下如前。開之不盡者，亦爲不可開。{\zhsmall 術亦有以定法命分者，不如故羃開方，以微數爲分也。}}{When the division is done, double the bottom, add it to the middle, and join this to the fixed divisor. [Liu Hui: In every case where the middle is added to the fixed divisor twice and the bottom three times, it is because each of the three edges has to be joined, with the areas of two of its faces, to the faces of two squares, and the one corner to the ends of the three edges, ready for the next division. Words do not say all that is meant. To explain this you really have to use blocks, and only then does it become clear.] For the next division, cut back and move down as before. If the extraction does not come to an end, here too the root cannot be extracted. [Liu Hui: Among the methods there are also some that name the fraction by the fixed divisor. That is not as good as going on extracting from the area you had and taking the tiny numbers as the fraction.]}
\Unit{jiuzhang-016.14}{16.14}{若積有分者，通分內子爲定實，定實乃開之，訖，開其母以報除。{\zhsmall 臣淳風等按：分母可開者，竝通之。積先合三母，旣開之後，一母尙存，故開分母，求一母爲法，以報除也。}若母不可開者，又以母再乘定實，乃開之，訖，令如母而一。{\zhsmall 臣淳風等謹按：分母不可開者，本一母也。又以母再乘之，今合三母，旣開之後，一母猶存，故令如母而一，得全面也。}}{If the volume has a fraction, convert into parts and add in the numerator to make the fixed dividend, and then extract the root of the fixed dividend. When this is done, extract the root of the denominator, and divide in return by it. [Your servant Chunfeng and his colleagues note: Where the root of the denominator can be extracted, everything is converted into parts. The volume has the denominator in it three times to begin with. After the extraction one denominator is still there. So we extract the root of the denominator to find the one denominator as the divisor, and divide in return by it.] If the root of the denominator cannot be extracted, multiply the fixed dividend twice more by the denominator, and then extract the root. When this is done, divide by the denominator. [Your servant Chunfeng and his colleagues respectfully note: Where the root of the denominator cannot be extracted, there is one denominator in it at first. Multiply by the denominator twice more, and now it is in there three times. After the extraction one denominator is still left. So we divide by the denominator, and get the whole side.]}
\Unit{jiuzhang-016.15}{16.15}{{\zhsmall 按：開立方者，立方適等，求其一面之數也。借一算步之，超二等者，立方求積，方再自乘，就積開之，故超二位，言千之面十，言百萬之面百也。議所得，以再乘所借一算爲法，而以除者，求爲方羃，以議命之而除，則立方等也。除已，三之爲定法者，爲積未盡，當復更除，故豫張三面，已定方羃爲定法也。復除，折而下者，三面方羃皆已有自乘之數，須得折議，定其厚薄。據開平方，百之面十；其開立方，卽千之面十。而定法已有成方之羃，故復除之，當以千爲百，折下一等也。}}{[Li Chunfeng: ``Extracting the cube root'': a cube is exactly equal every way, and this is finding the number of one of its sides. ``Borrow one counting rod and step it along, skipping two places'': to find the volume of a cube, the side is multiplied by itself twice. Here we start from the volume and open it up, and so we skip two places. This says that the side of 1,000 is 10, and that the side of 1,000,000 is 100. ``Estimate what you will get, multiply the one borrowed rod by it twice to make the divisor, and divide with that'': this is meant to make a square area. Call out the estimate against it and take the product away, and the cube is equal every way. ``When the division is done, triple it to make the fixed divisor'': because the volume is not used up yet and we have to divide again, we spread out three faces in advance, and take the square areas already settled as the fixed divisor. ``For the next division, cut back and move down'': the square areas of the three faces all have in them numbers already multiplied by themselves, and we have to cut back and estimate to settle how thick they are. In extracting the square root, the side of 100 is 10; in extracting the cube root, it is the side of 1,000 that is 10. And the fixed divisor already has the area of a finished square in it, and so in dividing again we have to turn 1,000 into 100, and cut back and move down one place.]}
\Unit{jiuzhang-016.16}{16.16}{{\zhsmall 以三乘所得數，置中行者，設三亷之定長也。復借一算，置下行者，欲以爲隅方，立方等未有數，且置一算定其位也。步之，中超一，下超二者，上方法長自乘，而一折；中亷法但有長，故降一等；下隅法無面長，故又降一等也。復置議，以一乘中者，爲三亷借羃也。再乘下者，當令隅自乘爲方羃也。皆副以加定法，以定法除者，三面、三亷、一隅皆已有羃，以上議命之，而除去三袤之厚也。除已，倍下，併中，從定法者，三亷各當以兩面之羃連於兩方之面，一隅連於三亷之端，以待復除也。}}{[Li Chunfeng: ``Multiply the number you got by 3, and set it out in the middle row'': this lays down the fixed length of the three edges. ``Borrow one counting rod again, and set it out in the bottom row'': this is to become the cube in the corner. The equal sides of that cube have no number yet, and for the time being one rod is set out to fix its place. ``Step them along, the middle one skipping one, the bottom one skipping two'': the divisor for the squares, at the top, is a length multiplied by itself, and is cut back once. The divisor for the edges, in the middle, has only length, and so it goes one place lower. The divisor for the corner, at the bottom, has neither face nor length, and so it goes one place lower again. ``Set out the new estimate, and multiply the middle by it once'': this makes the borrowed areas of the three edges. ``And the bottom by it twice'': this is to have the corner multiplied by itself to make a square area. ``Set both out on the side and add them to the fixed divisor. Divide with the fixed divisor'': the three faces, the three edges and the one corner all have their areas now. Call out the estimate above against them, and that takes away the thickness of the three lengths. ``When the division is done, double the bottom, add it to the middle, and join this to the fixed divisor'': each of the three edges has to be joined, with the areas of two of its faces, to the faces of two squares, and the one corner to the ends of the three edges, ready for the next division.]}
\Unit{jiuzhang-016.17}{16.17}{{\zhsmall 其開之不盡者，折下如前開方，卽合所問。有分者，通分內子，開之，訖，開其母以報除。可開者，並通之。積先合三母，旣開之後，一母尙存，故開分母者，求一母爲法，以報除。若母不可開者，又以母再乘定實，乃開之，訖，令如母而一。分母不可開者，本一母，又以母再乘，今合三母，旣開之後，亦一母尙存，故令如母而一，得全面也。}}{[Li Chunfeng: If the extraction does not come to an end, cut back and move down as before in extracting the square root, and this is what the question asked for. If there is a fraction, convert into parts and add in the numerator, and extract the root. When this is done, extract the root of the denominator, and divide in return by it. Where the root can be extracted, everything is converted into parts. The volume has the denominator in it three times to begin with. After the extraction one denominator is still there. So we extract the root of the denominator to find the one denominator as the divisor, and divide in return by it. If the root of the denominator cannot be extracted, multiply the fixed dividend twice more by the denominator, and then extract the root. When this is done, divide by the denominator. Where the root of the denominator cannot be extracted, there is one denominator in it at first. Multiply twice more by the denominator, and now it is in there three times. After the extraction, here too one denominator is still there. So we divide by the denominator, and get the whole side.]}
\Unit{jiuzhang-017.1}{17.1}{今有積四千五百尺{\zhsmall 亦謂立方之尺也}，問爲立圓徑幾何？荅曰：二十尺。{\zhsmall 依密率，立圓徑二十八尺，計積四千一百九十尺二十一分尺之一十。}}{Suppose there is a volume of 4,500 chi. [Liu Hui: These too are cubic chi.] Question: What is the diameter of the sphere? Answer: 20 chi. [Unattributed annotation: By the precise rate, a sphere with a diameter of 28 chi {\zhsmall [this edition: 20 chi; \(\tfrac{11}{21}\) of 20 times 20 times 20 is this volume]} comes to a volume of \(4{,}190\tfrac{10}{21}\) chi.]}
\Unit{jiuzhang-017.2}{17.2}{又有積一萬六千四百四十八億六千六百四十三萬七千五百尺，問爲立圓徑幾何？荅曰：一萬四千三百尺。{\zhsmall 依密率，爲徑一萬四千六百四十三尺四分尺之三。}}{Again, there is a volume of 1,644,866,437,500 chi. Question: What is the diameter of the sphere? Answer: 14,300 chi. [Unattributed annotation: By the precise rate the diameter is \(14{,}643\tfrac{3}{4}\) chi.]}
\UnitHead{jiuzhang-017.3}{17.3}{開立圓}{Extract the sphere}
\Unit{jiuzhang-017.4}{17.4}{術曰：置積尺數，以十六乘之，九而一，所得開立方除之，卽丸徑。}{Method: Set out the number of chi of the volume, multiply by 16, divide by 9, and divide what you get by extracting the cube root; this is the diameter of the ball.}
\Unit{jiuzhang-017.5}{17.5}{{\zhsmall 立圓卽丸也。爲術者蓋依周三徑一之率，令圓羃居方羃四分之三，圓囷居立方亦四分之三。更令圓囷爲方率十二，爲丸率九，丸居圓囷又四分之三也。置四分自乘得十六，三分自乘得九，故丸居立方十六分之九也。故以十六乘積，九而一，得立方之積。丸徑與立方等，故開立方而除，得徑也。}}{[Liu Hui: The sphere is the ball. Whoever made the method must have gone by the rates of a circumference of 3 to a diameter of 1, and had the area of the circle occupy \(\tfrac{3}{4}\) of the area of the square, and the round granary likewise \(\tfrac{3}{4}\) of the cube. He then took the round granary as the rate of the square, 12, and for the ball the rate 9, so that the ball occupies \(\tfrac{3}{4}\) of the round granary in its turn. Set out the 4 parts and multiply them by themselves to get 16; the 3 parts multiplied by themselves give 9. So the ball occupies \(\tfrac{9}{16}\) of the cube. That is why you multiply the volume by 16 and divide by 9 to get the volume of the cube. The diameter of the ball is equal to the side of the cube, and so you divide by extracting the cube root and get the diameter.]}
\Unit{jiuzhang-017.6}{17.6}{{\zhsmall 然此意非也。何以驗之？取立方棊八枚，皆令立方一寸，積之爲立方二寸。規之爲圓囷，徑二寸，高二寸。又復橫規之，則其形有似牟合方蓋矣。八棊皆似陽馬，圓然也。按合蓋者，方率也，丸居其中，卽圓率也。推此言之，謂夫圓囷爲方率，豈不闕哉？以周三徑一爲圓率，則圓羃傷少；令圓囷爲方率，則丸積傷多。互相通補，是以丸與十六之率，偶與實相近，而丸猶傷多耳。觀立方之內，合蓋之外，雖衰殺有漸，而多少不掩。判合總結，方圓相纒，濃纖詭互，不可等正。欲陋形措意，懼失正理。敢不闕疑，以俟能言者。}}{[Liu Hui: But this idea is wrong. How can that be tested? Take eight cube blocks, each of them a cube of 1 cun, and pile them up into a cube of 2 cun. Round it off with the compasses into a round granary, with a diameter of 2 cun and a height of 2 cun. Then round it off with the compasses once more, crosswise, and its shape is something like two square umbrellas fitted together. The eight blocks are all like corner pyramids, only rounded. I note that the joined umbrellas are the rate of the square, and the ball that sits inside them is the rate of the circle. Going on from there, if someone says that the round granary is the rate of the square, isn't something missing? If a circumference of 3 to a diameter of 1 is taken as the rate of the circle, the area of the circle comes out too small. If the round granary is taken as the rate of the square, the volume of the ball comes out too big. The two make up for each other, and that is why the rate of the ball to 16 happens to come close to the truth; but the ball is still too big. Look at what is inside the cube and outside the joined umbrellas. It does thin out little by little, but how much of it there is does not match up. Take it apart, put it together, sum it all up: square and round are wound around each other, thick and thin change places in the strangest ways, and it cannot be evened out into anything regular. I would like to set down an idea from the crude shape, but I am afraid of missing the true principle. How could I dare not to leave open what is in doubt, and wait for someone who can say it?]}
\Unit{jiuzhang-017.7}{17.7}{{\zhsmall 黃金方寸重十六兩，金丸徑寸重九兩，率生於此，未曾驗也。《周官·考工記》：「㮚氏爲量，改煎金錫則不耗，不耗然後權之，權之然後凖之，凖之然後量之。」言錬金使極精，而後分之，則可以爲率也。}}{[Liu Hui: A cubic cun of gold weighs 16 liang, and a gold ball 1 cun in diameter weighs 9 liang. The rates arose from this, and they have never been tested. The Record of the Crafts in the \emph{Offices of Zhou} says: ``When the Li make measuring vessels, they melt the copper and tin over and over until there is no more loss. When there is no more loss, they weigh it; when they have weighed it, they level it; when they have leveled it, they measure it.'' That is to say, when metal has been refined until it is as pure as can be, and is divided up only then, rates can be made from it.]}
\Unit{jiuzhang-017.8}{17.8}{{\zhsmall 令丸徑自乘，三而一，開方除之，卽丸中之立方也。假令丸中立方五尺，五尺爲句，句自乘羃二十五尺，倍之得五十尺，以爲股羃，謂平面方五尺之弦也。以此弦羃爲股，亦以五尺爲句，并句股羃得七十五尺，是爲大弦羃。開方除之，則大弦可知也。大弦則中立方之長邪，邪卽丸徑也。故中立方自乘之羃，於丸徑自乘之羃三分之一也。令大弦還乘其羃，卽丸外立方之積也。大弦羃開之不盡，令其羃七十五再自乘之爲面，命得外立方積四十二萬一千八百七十五尺之面。又令中立方五尺自乘，又以方乘之，得積一百二十五尺。一百二十五尺自乘爲面，命得積一萬五千六百二十五尺之面。皆以六百二十五約之，外立方積六百七十五尺之面，中立方積二十五尺之面也。}}{[Liu Hui: Multiply the diameter of the ball by itself, divide by 3, and divide by extracting the square root; this is the cube inside the ball. Suppose that the cube inside the ball is 5 chi. Take the 5 chi as the base; the base multiplied by itself is an area of 25 chi. Double it to get 50 chi, and take this as the area on the altitude; it belongs to the hypotenuse in a flat square of 5 chi. Take the area on this hypotenuse for the altitude, again take 5 chi as the base, and add the areas on the base and the altitude to get 75 chi. This is the area on the great hypotenuse. Divide by extracting the square root, and the great hypotenuse can be known. The great hypotenuse is the long slant of the inner cube, and this slant is the diameter of the ball. So the area of the inner cube's side multiplied by itself is \(\tfrac{1}{3}\) of the area of the ball's diameter multiplied by itself. Multiply the area on the great hypotenuse by the great hypotenuse once more, and this is the volume of the cube outside the ball. The extraction from the area on the great hypotenuse does not come to an end. So multiply this area, 75, by itself twice, take the side of that, and name the volume of the outer cube: it is the side of 421,875 chi. Then multiply the 5 chi of the inner cube by itself and by the side again, to get a volume of 125 chi. Multiply the 125 chi by itself, take the side of that, and name the volume: it is the side of 15,625 chi. Reduce both by 625. The volume of the outer cube is the side of 675 chi, and the volume of the inner cube is the side of 25 chi.]}
\Unit{jiuzhang-017.9}{17.9}{{\zhsmall 張衡算又謂立方爲質，立圓爲渾。衡言質之與中外之渾：六百七十五尺之面，開方除之，不足一，謂外質積二十六也；內渾二十五之面，謂積五尺也。今徽令質言中渾，渾又言質，則二質相與之率，猶衡二渾相與之率也。衡蓋亦先二質之率，推以言渾之率也。衡又言質六十四之面，渾二十五之面。質復言渾，謂居質八分之五也。又云方八之面，圓六之面，圓渾相推，知其復以圓囷爲方率，渾爲圓率也，失之遠矣。衡說之自然，欲恊其陰陽奇耦之說，而不顧疎密矣。雖有文辭，斯亂道破義病也。置外質積二十六，以九乘之，十六而一，得積一十四尺八分之五，卽質中之渾也。以分母乘全內子，得一百一十七。又置內質積五，以分母乘之，得四十。是爲質居渾一百一十七分之四十，而渾率猶爲傷多也。}}{[Liu Hui: Zhang Heng's calculation, again, calls the cube the solid and the sphere the round. Heng says of the solid and the rounds inside it and outside it: the side of 675 chi, when you divide by extracting the square root, falls short by 1, and so he says that the volume of the outer solid is 26; the inner round is the side of 25, and so he says that its volume is 5 chi. Now I, Hui, have the solid tell of the round inside it, and the round tell of the solid in its turn. Then the rates of the two solids relative to one another are just like the rates of Heng's two rounds relative to one another. Heng too, it seems, started with the rates of the two solids, and went on from them to tell the rates of the rounds. Heng also says that the solid is the side of 64 and the round the side of 25. When the solid tells of the round again, this says that the round occupies \(\tfrac{5}{8}\) of the solid. He also says that the square is the side of 8 and the circle the side of 6. Going on from the circle to the round, you see that he too takes the round granary as the rate of the square and the round as the rate of the circle, and that is far off the mark. When Heng explains how things are so of themselves, he wants it to agree with the teaching of yin and yang, of odd and even, and does not care whether it is rough or precise. It may be finely worded, but this is the sickness of throwing the Way into confusion and breaking up the meaning. Set out the volume 26 of the outer solid, multiply by 9, and divide by 16 to get a volume of \(14\tfrac{5}{8}\) chi. This is the round inside the solid. Multiply the whole number by the denominator and add in the numerator to get 117. Then set out the volume 5 of the inner solid and multiply by the denominator to get 40. So the solid occupies \(\tfrac{40}{117}\) of the round, and the rate of the round is still too big.]}
\Unit{jiuzhang-017.10}{17.10}{{\zhsmall 假令方二尺，方四面并得八尺也，謂之方周。其中令圓徑與方等，亦二尺也。丸半徑以乘圓周之半，卽圓羃也；半方以乘方周之半，卽方羃也。然則方周知方羃之率也，圓周知圓羃之率也。按如衡術，方周率八之面，圓周率五之面也。令方周六十四尺之面，卽圓周四十尺之面也。又令徑一尺，方周四尺，自乘得十六尺之面，是爲圓周率十二之面，而徑率一之面也。衡亦以周三徑一之率爲非是，故更著此法，然增周太多，過其實矣。}}{[Liu Hui: Suppose that a square has a side of 2 chi. The four sides of the square added together make 8 chi, and this is called the perimeter of the square. Let the diameter of the circle inside it be equal to the side of the square, so that it too is 2 chi. Half the diameter of the ball multiplied by half the circumference of the circle is the area of the circle. Half the side of the square multiplied by half the perimeter of the square is the area of the square. So from the perimeter of the square you know the rate of the area of the square, and from the circumference of the circle you know the rate of the area of the circle. I note that by Heng's method the rate of the perimeter of the square is the side of 8, and the rate of the circumference of the circle the side of 5. If the perimeter of the square is the side of 64 chi, the circumference of the circle is the side of 40 chi. Now let the diameter be 1 chi. The perimeter of the square is 4 chi, and multiplied by itself this gives the side of 16 chi. So the rate of the circumference of the circle is the side of 12 {\zhsmall [this edition: the side of 10: 16 times \(\tfrac{5}{8}\)]}, and the rate of the diameter the side of 1. Heng too thought that the rates of a circumference of 3 to a diameter of 1 were not right, and so he wrote down this new way of doing it. But he added much too much to the circumference, and overshot the truth.]}
\Unit{jiuzhang-017.11}{17.11}{{\zhsmall 臣淳風等謹按：祖暅之謂劉徽、張衡二人皆以圓囷爲方率，丸爲圓率，乃設新法。祖暅之開立圓術曰：以二十一乘積，十一而一，開立方除之，卽立圓徑。其意何也？取立方棊一枚，令立樞於左後之下隅，從規去其右上之亷；又合而横規之，去其前上之亷、右前之亷。於是立方之棊分而爲四：規內棊一，謂之內棊；規外棊三，謂之外棊。規更合四棊，復橫斷之。以句股言之，令餘高爲句，內棊斷上方爲股，本方之數，其弦也。句股之法，以句羃減弦羃，則餘爲股羃。若令餘高自乘，減本方之羃，餘卽內減棊斷上方之羃也。本方之羃，卽外四棊之斷上羃。然則餘高自乘，卽外三棊之斷上羃矣。不問高卑，勢皆然也。}}{[Your servant Chunfeng and his colleagues respectfully note: Zu Gengzhi said that Liu Hui and Zhang Heng had both taken the round granary as the rate of the square and the ball as the rate of the circle, and so he set up a new way of doing it. Zu Gengzhi's method for extracting the sphere says: ``Multiply the volume by 21, divide by 11, and divide by extracting the cube root; this is the diameter of the sphere.'' What is the idea behind it? Take one cube block. Set up a pivot at the bottom corner on the left at the back, and with the compasses going lengthwise take away its upper right edge. Then put it together again, go across it with the compasses, and take away its upper front edge and its right front edge. The cube block is now divided into four. The one block inside the compasses is called the inner block; the three blocks outside the compasses are called the outer blocks. With the compasses, put the four blocks together again, and cut through them horizontally. To say it in terms of base and altitude: let the height left over be the base, and the side of the square where the inner block is cut the altitude; then the number of the original side is their hypotenuse. By the rule of base and altitude, subtract the area on the base from the area on the hypotenuse, and what is left is the area on the altitude. If the height left over is multiplied by itself and subtracted from the area on the original side, what is left is the area of the square where the inner subtracted block is cut. The area on the original side is the area where the outer four blocks are cut. So the height left over, multiplied by itself, is the area where the three outer blocks are cut. No matter whether you cut high or low, it always goes like this.]}
\Unit{jiuzhang-017.12}{17.12}{{\zhsmall 然固有所歸同而塗殊者爾，而乃控遠以演類，借况以析㣲。按陽馬方高數參等者，列而立之，横截去上，則高自乘與斷上羃數亦等焉。夫疊棊成立積，緣羃勢旣同，則積不容異。由此觀之，規之外三棊旁蹙爲一，卽一陽馬也。三分立方，則陽馬居一，內棊居二，可知矣。合八小方成一大方，合八內棊成一合蓋。內棊居小方三分之二，則合蓋居立方亦三分之二，較然驗矣。置三分之二，以圓羃率三乘之，如方羃率四而一，約而定之，以爲丸率。故曰丸居立方三分之一也。等數旣密，心亦昭晰。張衡放舊，貽哂於後；劉徽循故，未暇校新。夫豈難哉？抑未之思也。依密率，立此圓積，本以圓徑再自乘，十一乘之，二十一而一，約此積。今欲求其本積，故以二十一乘之，十一而一。凡物再自乘，開立方除之，復其本數。故立方除之，卽丸徑也。}}{[Li Chunfeng: There are, after all, things that come home to the same place by different roads. And so we reach for what is far off to draw out what is of a kind, and borrow a likeness to take the subtle thing apart. We note: take a corner pyramid whose two sides and height are three equal numbers, lay it in a row and stand it up, and cut across it and remove the top. Then the height multiplied by itself and the area at the cut are equal in number here too. Now, blocks piled up make the volume of a solid. Since the areas go the same way, the volumes cannot be different. Seen from here, the three blocks outside the compasses, pushed in from the sides to make one, are one corner pyramid. Divide the cube by 3, and we can see that the corner pyramid occupies one part and the inner block two. Eight small cubes put together make one large cube; eight inner blocks put together make one pair of joined umbrellas. The inner block occupies \(\tfrac{2}{3}\) of the small cube, and so the joined umbrellas likewise occupy \(\tfrac{2}{3}\) of the cube. This is tested, as plain as can be. Set out the \(\tfrac{2}{3}\), multiply by 3, the rate of the area of the circle, divide by 4, the rate of the area of the square, and reduce to settle it, as the rate of the ball. Therefore it is said: the ball occupies \(\tfrac{1}{3}\) of the cube {\zhsmall [this edition: \(\tfrac{1}{2}\), as 17.17 says: \(\tfrac{2}{3}\) times \(\tfrac{3}{4}\)]}. Once the numbers that match are precise, the mind too is bright and clear. Zhang Heng copied the old and left posterity something to smile at. Liu Hui kept to the beaten track and did not find the time to check it afresh. Was it really so hard? No, they just had not thought about it. By the precise rate, to set up the volume of this sphere we originally multiply the diameter of the circle by itself twice, multiply by 11 and divide by 21, and reduce to this volume. Now we want to find the original volume, and so we multiply by 21 and divide by 11. Whenever a thing has been multiplied by itself twice, dividing by extracting the cube root brings back the number it was. So extract the cube root, and this is the diameter of the ball.]}
\UnitHead{jiuzhang-017.13}{17.13}{九章算術卷四}{The Nine Chapters on the Mathematical Art, Chapter 4}
\Unit{jiuzhang-017.14}{17.14}{九章算術卷四訂訛補圖{\zhsmall 算經十書之二}}{The Nine Chapters on the Mathematical Art, Chapter 4: Corrections and Added Diagrams [Series note: The second of the Ten Books of the Mathematical Classics]}
\Unit{jiuzhang-017.15}{17.15}{休寧戴震東原。開方圖 {\zhsmall 注內稱黃甲幂者，卽初商所除方幂；稱黃乙幂、兩朱幂者，卽次商所除隅幂及兩廉幂；稱兩靑幂者，卽三商所除兩廉幂。凡次商以下皆有隅、有兩廉。}}{By Dai Zhen, called Dongyuan, of Xiuning. Diagram for extracting the square root [Dai Zhen: What the commentary calls the area of the yellow A is the square area taken away by the first quotient. What it calls the area of the yellow B and the two vermilion areas are the area of the corner and the areas of the two edges taken away by the second quotient. What it calls the two blue-green areas are the areas of the two edges taken away by the third quotient. From the second quotient on there is always a corner, and there are always two edges.]}
\Diagram{\begin{tikzpicture}[x=6.8mm,y=6.8mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.3pt] (0,0) -- (9.1,0) -- (9.1,9.1) -- (0,9.1) -- cycle;
\draw[line width=.3pt] (0.9,0) -- (0.9,9.1);
\draw[line width=.3pt] (0,0.9) -- (9.1,0.9);
\draw[line width=.3pt] (4.2,0.9) -- (4.2,9.1);
\draw[line width=.3pt] (0.9,4.2) -- (9.1,4.2);
\node at (6.65,7.1) {方};
\node at (6.91,6.48) {黃};
\node at (6.91,5.98) {甲};
\node at (6.39,6.48) {幂};
\node at (2.55,7.1) {廉};
\node at (2.81,6.48) {朱};
\node at (2.29,6.48) {幂};
\node[rotate=-90] at (7.15,2.55) {廉};
\node[rotate=-90] at (6.53,2.29) {朱};
\node[rotate=-90] at (6.53,2.81) {幂};
\node at (2.55,3.05) {隅};
\node at (2.81,2.43) {黃};
\node at (2.81,1.93) {乙};
\node at (2.29,2.43) {幂};
\node at (0.45,7.1) {廉};
\node at (0.45,6.55) {靑};
\node at (0.45,6) {幂};
\node[rotate=-90] at (7.15,0.45) {廉};
\node[rotate=-90] at (6.6,0.45) {靑};
\node[rotate=-90] at (6.05,0.45) {幂};
\node at (0.45,0.45) {隅};
\end{tikzpicture}}{The extraction of the square root. 方 square, 廉 edge, 隅 corner; 黃甲幂 yellow area A, 黃乙幂 yellow area B, 朱幂 vermilion area, 靑幂 blue-green area.}
\Unit{jiuzhang-017.16}{17.16}{祖暅之開立圓術曰：以二十一乘積，十一而一，開立方除之，卽立圓徑。其意何也？取立方棊一枚，令立樞於左後之下隅，從規去其右上之廉；又合而橫規之，去其前上之廉、右前之廉。於是立方之棊分而爲四：規內棊一，謂之內棊；規外棊三，謂之外棊。更合四棊，復横斷之。以句股言之，令餘高爲句，內棊斷上方爲股，本方之數，其弦也。句股之法，以句幂減弦幂，則餘爲股幂。若令餘高自乘，減本方之幂，餘卽內減棊斷上方之幂也。本方之幂，卽外四棊之斷上幂。然則餘高自乘，卽外三棊之斷上幂矣。不問高卑，勢皆然也。{\zhsmall 以上借立方棊以論立圓，而所言僅及句股弦與平幂，不足見圓術，當有脫誤。}}{[Li Chunfeng: Zu Gengzhi's method for extracting the sphere says: ``Multiply the volume by 21, divide by 11, and divide by extracting the cube root; this is the diameter of the sphere.'' What is the idea behind it? Take one cube block. Set up a pivot at the bottom corner on the left at the back, and with the compasses going lengthwise take away its upper right edge. Then put it together again, go across it with the compasses, and take away its upper front edge and its right front edge. The cube block is now divided into four. The one block inside the compasses is called the inner block; the three blocks outside the compasses are called the outer blocks. Put the four blocks together again, and cut through them horizontally. To say it in terms of base and altitude: let the height left over be the base, and the side of the square where the inner block is cut the altitude; then the number of the original side is their hypotenuse. By the rule of base and altitude, subtract the area on the base from the area on the hypotenuse, and what is left is the area on the altitude. If the height left over is multiplied by itself and subtracted from the area on the original side, what is left is the area of the square where the inner subtracted block is cut. The area on the original side is the area where the outer four blocks are cut. So the height left over, multiplied by itself, is the area where the three outer blocks are cut. No matter whether you cut high or low, it always goes like this.] [Dai Zhen: Up to here he borrows a cube block to discuss the sphere, but what he says gets only as far as base, altitude and hypotenuse and flat areas. That is not enough to show the method for the sphere. Something must have dropped out or gone wrong.]}
\Unit{jiuzhang-017.17}{17.17}{故曰丸居立方三分之一也。{\zhsmall 此句舛誤。據上言「置三分之二，以三乘之，如四而一」，乃丸居立方二分之一，非三分之一。况以上眀祖氏圓術，其率乃丸居立方二十一分之十一，下云「圓徑再自乘，十一乘之，如二十一而一」是也。若二分之一，於祖氏術不恊矣。又祖氏方幂率十四，圓幂率十一，亦不得用方幂四、圓幂三之疎率以解祖氏說。自「祖暅之開立方圓術曰」至此，似因傳寫旣訛，後人妄加竄改，遂不可通。今考立方與圓囷，猶之平方與平圓也，其率亦方積十四，圓囷積十一，而丸居圓囷三分之二，與十四分之十一通之，分母乘分母得四十二，分子乘分子得二十二，是爲丸居立方四十二分之二十二，卽二十一分之十一也。祖氏求圓囷、立圓、平圖三法，本條貫爲一。}}{[Li Chunfeng: Therefore it is said: the ball occupies \(\tfrac{1}{3}\) of the cube.] [Dai Zhen: This sentence is wrong. Going by what is said above, ``Set out the \(\tfrac{2}{3}\), multiply by 3, divide by 4,'' the ball occupies \(\tfrac{1}{2}\) of the cube, and not \(\tfrac{1}{3}\). Besides, Zu's method for the sphere is stated clearly above, and its rate is that the ball occupies \(\tfrac{11}{21}\) of the cube. The words further down, ``multiply the diameter of the circle by itself twice, multiply by 11, divide by 21,'' say just this. If it were \(\tfrac{1}{2}\), it would not agree with Zu's method. Also, Zu's rate for the area of the square is 14 and his rate for the area of the circle is 11, and so here too you may not use the rough rates, 4 for the area of the square and 3 for the area of the circle, to explain what Zu says. From ``Zu Gengzhi's method for extracting the cube sphere says'' down to here, it seems that the text had already been corrupted in copying, and that someone later then altered it recklessly, so that it became unintelligible. Now I have looked into it. The cube and the round granary are just like the flat square and the flat circle. Here too the rates are 14 for the volume of the cube and 11 for the volume of the round granary, and the ball occupies \(\tfrac{2}{3}\) of the round granary. Fit this with \(\tfrac{11}{14}\): denominator multiplied by denominator gives 42, numerator multiplied by numerator gives 22. So the ball occupies \(\tfrac{22}{42}\) of the cube, which is \(\tfrac{11}{21}\). Zu's three rules, for finding the round granary, the sphere and the flat circle, were originally strung together as one.]}
\Chapter{7}{卷第五}{Volume 5. Assessing Labor (\emph{shanggong})}{Volume 5. Assessing Labor (shanggong)}{Volume 5. Assessing Labor (\emph{shanggong})}
\Unit{jiuzhang-018.1}{18.1}{《九章算術》卷第五{\zhsmall 《算經十書》之二} 魏劉徽注 唐朝議大夫、行太史令、上輕車都尉臣李淳風等奉勅注釋}{Nine Chapters on the Mathematical Art, Scroll 5 [Series note: Second of the \emph{Ten Mathematical Classics}] With commentary by Liu Hui of Wei; annotated and explained by imperial decree by Tang Grand Master of Court Discussion, Acting Director of the Astronomical Bureau, and Supreme Commandant of Light Chariots, your servant Li Chunfeng and his colleagues.}
\Unit{jiuzhang-018.2}{18.2}{商功{\zhsmall 以御功程積實}}{Assessing Labor [Liu Hui: To handle labor norms and solid volumes]}
\Unit{jiuzhang-018.3}{18.3}{今有穿地積一萬尺，問：爲堅、壤各幾何？荅曰：爲堅七千五百尺，爲壤一萬二千五百尺。}{Suppose there is excavated ground with a volume of 10,000 chi. Question: How much compacted earth and how much loose earth does it make, respectively? Answer: It makes 7,500 chi of compacted earth and 12,500 chi of loose earth.}
\Unit{jiuzhang-018.4}{18.4}{術曰：穿地四，爲壤五{\zhsmall 壤謂息土}，爲堅三{\zhsmall 堅爲築土}，爲墟四{\zhsmall 墟謂穿坑。此皆其常率}。以穿地求壤，五之；求堅，三之；皆四而一{\zhsmall 今有術也}。以壤求穿，四之；求堅，三之；皆五而一。以堅求穿，四之；求壤，五之；皆三而一。}{Method: Excavated ground is 4, making loose earth 5 [Liu Hui: Loose earth means swollen soil], compacted earth 3 [Liu Hui: Compacted earth is rammed earth], and a pit 4. [Liu Hui: A pit means a dug-out hole. All of these are their standard rates.] To find loose earth from excavated ground, multiply it by 5; to find compacted earth, multiply it by 3; in both cases divide by 4. [Liu Hui: This is the ``Suppose there is'' method.] To find excavated ground from loose earth, multiply it by 4; to find compacted earth, multiply it by 3; in both cases divide by 5. To find excavated ground from compacted earth, multiply it by 4; to find loose earth, multiply it by 5; in both cases divide by 3.}
\Unit{jiuzhang-018.5}{18.5}{{\zhsmall 臣淳風等謹按：此術竝今有之義也。重張穿地積一萬尺爲所有數，堅率三、壤率五各爲所求率，墟率四爲所有率，而今有之，卽得。}}{[Your servant Chunfeng and his colleagues respectfully note: All these methods work by the idea of ``Suppose there is.'' Set out the 10,000 chi volume of excavated ground twice as the given number. Take the rate of 3 for compacted earth and the rate of 5 for loose earth each as the sought rate, and take the rate of 4 for a pit as the given rate. Apply ``Suppose there is'' to them, and you get the answer.]}
\Unit{jiuzhang-018.6}{18.6}{城垣隄溝壍渠皆同術。術曰：并上下廣而半之{\zhsmall 損廣補狹}，以高若深乘之，又以袤乘之，卽積尺。}{City walls, walls, dikes, ditches, moats, and canals all use the same method. Method: Add the upper and lower breadths and halve them [Liu Hui: Diminish the wider to fill out the narrower], multiply this by the height or depth, and then multiply by the length; this is the volume in chi.}
\Unit{jiuzhang-018.7}{18.7}{{\zhsmall 按此術「并上下廣而半之」者，以盈補虚，得中平之廣。「以高若深乘之」，堅率三、壤率五各爲所求率，墟率四爲所有率，而今有之，得一頭之立羃。「又以袤乘之」者，得立實之積，故爲積尺。}}{[Liu Hui: I note: In this method, ``add the upper and lower breadths and halve them'' takes from the excess to fill what is empty, and gives the mean level breadth. ``Multiply this by the height or depth,'' take the rate of 3 for compacted earth and the rate of 5 for loose earth each as the sought rate, and take the rate of 4 for a pit as the given rate, and apply ``Suppose there is'' to them, and this gives the vertical area of one end. ``And then multiply by the length'' gives the volume of the solid body, and so this is the volume in chi.]}
\Unit{jiuzhang-018.8}{18.8}{今有城，下廣四丈，上廣二丈，高五丈，袤一百二十六丈五尺。問：積幾何？荅曰：一百八十九萬七千五百尺。}{Suppose there is a city wall with a lower breadth of 4 zhang, an upper breadth of 2 zhang, a height of 5 zhang, and a length of 126 zhang 5 chi. Question: What is its volume? Answer: 1,897,500 chi.}
\Unit{jiuzhang-018.9}{18.9}{今有垣，下廣三尺，上廣二尺，高一丈二尺，袤二十二丈五尺八寸。問：積幾何？荅曰：六千七百七十四尺。}{Suppose there is a wall with a lower breadth of 3 chi, an upper breadth of 2 chi, a height of 1 zhang 2 chi, and a length of 22 zhang 5 chi 8 cun. Question: What is its volume? Answer: 6,774 chi.}
\Unit{jiuzhang-018.10}{18.10}{今有隄，下廣二丈，上廣八尺，高四尺，袤一十二丈七尺。問：積幾何？荅曰：七千一百一十二尺。}{Suppose there is a dike with a lower breadth of 2 zhang, an upper breadth of 8 chi, a height of 4 chi, and a length of 12 zhang 7 chi. Question: What is its volume? Answer: 7,112 chi.}
\Unit{jiuzhang-018.11}{18.11}{冬程人功四百四十四尺。問：用徒幾何？荅曰：一十六人一百一十一分人之二。}{The winter norm for a person's labor is 444 chi. Question: How many laborers are needed? Answer: \(16\tfrac{2}{111}\) people.}
\Unit{jiuzhang-018.12}{18.12}{術曰：以積尺爲實，程功尺數爲法，實如法而一，卽用徒人數。}{Method: Take the volume in chi as the dividend and the number of chi in the labor norm as the divisor; divide the dividend by the divisor, and this is the number of laborers needed.}
\Unit{jiuzhang-018.13}{18.13}{今有溝，上廣一丈五尺，下廣一丈，深五尺，袤七丈。問：積幾何？荅曰：四千三百七十五尺。}{Suppose there is a ditch with an upper breadth of 1 zhang 5 chi, a lower breadth of 1 zhang, a depth of 5 chi, and a length of 7 zhang. Question: What is its volume? Answer: 4,375 chi.}
\Unit{jiuzhang-018.14}{18.14}{春程人功七百六十六尺，并出土功五分之四，定功六百一十二尺五分尺之四。問：用徒幾何？荅曰：七人三千六十四分人之四百二十七。}{The spring norm for a person's labor is 766 chi, including the labor of carrying out the earth at \(\tfrac{4}{5}\) {\zhsmall [this edition: \(\tfrac{1}{5}\); the method takes \(\tfrac{1}{5}\) away]}, leaving a fixed labor of \(612\tfrac{4}{5}\) chi. Question: How many laborers are needed? Answer: \(7\tfrac{427}{3{,}064}\) people.}
\Unit{jiuzhang-018.15}{18.15}{術曰：置本人功，去其五分之一，餘爲法{\zhsmall 去其五分之一者，謂以四乘、五除也}；以溝積尺爲實；實如法而一，得用徒人數。}{Method: Set out a person's original labor, remove \(\tfrac{1}{5}\) of it, and take the remainder as the divisor [Liu Hui: Removing \(\tfrac{1}{5}\) of it means multiplying by 4 and dividing by 5]; take the volume of the ditch in chi as the dividend; divide the dividend by the divisor to get the number of laborers needed.}
\Unit{jiuzhang-018.16}{18.16}{{\zhsmall 按此術「本置人功，去其五分之一」者，謂以四乘之，五而一，除去出土之功，取其定功。乃通分内子以爲法。以分母乘溝積尺爲實者，法裏有分，實裏通之。實如法而一，卽用徒人數。此以一人之積尺除其衆尺，故用徒人數。不盡者，等數約之而命分也。}}{[Liu Hui: I note: In this method, ``originally set out a person's labor and remove \(\tfrac{1}{5}\) of it'' means to multiply it by 4 and divide by 5. That removes the labor of carrying out the earth and takes the fixed labor. Then convert into parts and add in the numerator to make the divisor. You multiply the volume of the ditch in chi by the denominator to make the dividend because there are parts in the divisor, so in the dividend you make them pass into one another. Divide the dividend by the divisor, and this is the number of laborers needed. Here you divide the total chi by one person's volume in chi, and so that is the number of laborers needed. If it does not come out even, reduce it by the common measure and name the fraction.]}
\Unit{jiuzhang-018.17}{18.17}{今有壍，上廣一丈六尺三寸，下廣一丈，深六尺三寸，袤一十三丈二尺一寸。問：積幾何？荅曰：一萬九百四十三尺八寸{\zhsmall 八寸者，謂穿地方尺，深八寸。此積餘有方寸中二分四釐五毫，乘之。貴欲從易，非其常定也}。}{Suppose there is a moat with an upper breadth of 1 zhang 6 chi 3 cun, a lower breadth of 1 zhang, a depth of 6 chi 3 cun, and a length of 13 zhang 2 chi 1 cun. Question: What is its volume? Answer: 10,943 chi 8 cun. [Liu Hui: The 8 cun means excavated ground a chi square and 8 cun deep. This volume has a remainder of 2 fen 4 li 5 hao within a square cun. Multiply it {\zhsmall [this edition: drop it, 棄 in the Siku quanshu]}. It chooses the easy way, not the regular fixed rule.]}
\Unit{jiuzhang-018.18}{18.18}{夏程人功八百七十一尺，并出土功五分之一，沙礫水石之功作太半，定功二百三十二尺一十五分尺之四。問：用徒幾何？荅曰：四十七人三千四百八十四分人之四百九。}{The summer norm for a person's labor is 871 chi, including the labor of carrying out the earth at \(\tfrac{1}{5}\); the labor for sand, gravel, water, and stone takes \(\tfrac{2}{3}\), leaving a fixed labor of \(232\tfrac{4}{15}\) chi. Question: How many laborers are needed? Answer: \(47\tfrac{409}{3{,}484}\) people.}
\Unit{jiuzhang-018.19}{18.19}{術曰：置本人功，去其出土功五分之一，又去沙礫水石之功太半，餘爲法；以壍積尺爲實；實如法而一，卽用徒人數。}{Method: Set out a person's original labor, remove \(\tfrac{1}{5}\) of it for the labor of carrying out the earth, and then remove \(\tfrac{2}{3}\) for the labor of sand, gravel, water, and stone, and take the remainder as the divisor; take the volume of the moat in chi as the dividend; divide the dividend by the divisor, and this is the number of laborers needed.}
\Unit{jiuzhang-018.20}{18.20}{{\zhsmall 按此術「置本人功，去其出土功五分之一」者，謂以四乘、五除。「又去沙礫水石作太半」者，一乘、三除，存其少半，取其定功。乃通分内子以爲法。以分母乘壍積尺爲實，法裏有分，實裏通之。實如法而一，卽用徒人數。不盡者，等數約之而命分也。}}{[Liu Hui: I note: In this method, ``set out a person's original labor and remove \(\tfrac{1}{5}\) of it for the labor of carrying out the earth'' means to multiply by 4 and divide by 5. ``And then remove sand, gravel, water, and stone, which take \(\tfrac{2}{3}\)'' means to multiply by 1 and divide by 3. That keeps its \(\tfrac{1}{3}\) and takes the fixed labor. Then convert into parts and add in the numerator to make the divisor. Multiply the volume of the moat in chi by the denominator to make the dividend. There are parts in the divisor, so in the dividend you make them pass into one another. Divide the dividend by the divisor, and this is the number of laborers needed. If it does not come out even, reduce it by the common measure and name the fraction.]}
\Unit{jiuzhang-018.21}{18.21}{今有穿渠，上廣一丈八尺，下廣三尺六寸，深一丈八尺，袤五萬一千八百二十四尺。問：積幾何？荅曰：一千七萬四千五百八十五尺六寸。}{Suppose there is an excavated canal with an upper breadth of 1 zhang 8 chi, a lower breadth of 3 chi 6 cun, a depth of 1 zhang 8 chi, and a length of 51,824 chi. Question: What is its volume? Answer: 10,074,585 chi 6 cun.}
\Unit{jiuzhang-018.22}{18.22}{秋程人功三百尺。問：用徒幾何？荅曰：三萬三千五百八十二人，功内少一十四尺四寸。}{The autumn norm for a person's labor is 300 chi. Question: How many laborers are needed? Answer: 33,582 people, falling 14 chi 4 cun short within their labor.}
\Unit{jiuzhang-018.23}{18.23}{一千人先到。問：當受袤幾何？荅曰：一百五十四丈三尺二寸八十一分寸之八。}{1,000 people arrive first. Question: What length should they be assigned? Answer: 154 zhang 3 chi \(2\tfrac{8}{81}\) cun.}
\Unit{jiuzhang-018.24}{18.24}{術曰：以一人功尺數乘先到人數爲實{\zhsmall 以一千人一日功爲實，立幂爲功}；并渠上下廣而半之，以深乘之爲法{\zhsmall 以渠廣深之立幂爲法}；實如法得袤尺。}{Method: Multiply the number of chi of one person's labor by the number of people arriving first as the dividend [Liu Hui: Take 1,000 people's one-day labor as the dividend. The vertical area makes the labor]; add the upper and lower breadths of the canal and halve them, and multiply by the depth as the divisor [Liu Hui: Take the vertical area of the canal's breadth and depth as the divisor]; divide the dividend by the divisor to get the length in chi.}
\Unit{jiuzhang-018.25}{18.25}{今有方堢壔{\zhsmall 堢者，堢城也。壔，音丁老切，又音纛，謂以土擁木也}，方一丈六尺，高一丈五尺。問：積幾何？荅曰：三千八百四十尺。}{Suppose there is a square fort-mound [Liu Hui: Bao means a walled fort. Dao is pronounced by combining the sounds of ding and lao, and is also pronounced like the word for a plumed standard. It means banking earth around timber], with a side of 1 zhang 6 chi and a height of 1 zhang 5 chi. Question: What is its volume? Answer: 3,840 chi.}
\Unit{jiuzhang-018.26}{18.26}{術曰：方自乘，以高乘之，卽積尺。}{Method: Multiply the side by itself, and multiply by the height; this is the volume in chi.}
\Unit{jiuzhang-018.27}{18.27}{今有圓堢壔，周四丈八尺，高一丈一尺。問：積幾何？荅曰：二千一百一十二尺{\zhsmall 於徽術，當積二千一十七尺一百五十七分尺之一百三十一。臣淳風等謹按：依密率，積二千一十六尺}。}{Suppose there is a round fort-mound with a circumference of 4 zhang 8 chi and a height of 1 zhang 1 chi. Question: What is its volume? Answer: 2,112 chi. [Liu Hui: By Hui's method, the volume should be \(2{,}017\tfrac{131}{157}\) chi. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the volume is 2,016 chi.]}
\Unit{jiuzhang-018.28}{18.28}{術曰：周自相乘，以高乘之，十二而一。}{Method: Multiply the circumference by itself, multiply by the height, and divide by 12.}
\Unit{jiuzhang-018.29}{18.29}{{\zhsmall 此章諸術亦以周三徑一爲率，皆非也。於徽術，當以周自乘，以高乘之，又以二十五乘之，三百一十四而一。此之圓羃亦如圓田之羃也，求羃亦如圓田，而以高乘羃也。臣淳風等謹按：依密率，以七乘之，八十八而一。}}{[Liu Hui: The methods in this chapter also take a circumference of 3 to a diameter of 1 as the rate, and all of them are wrong. By Hui's method, you should multiply the circumference by itself, multiply by the height, then multiply by 25, and divide by 314. The circular area here is just like the area of a circular field. You find the area just as for a circular field, and multiply the area by the height. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, multiply by 7 and divide by 88.]}
\Unit{jiuzhang-018.30}{18.30}{今有方亭，下方五丈，上方四丈，高五丈。問：積幾何？荅曰：一十萬一千六百六十六尺太半尺。}{Suppose there is a square pavilion with a lower side of 5 zhang, an upper side of 4 zhang, and a height of 5 zhang. Question: What is its volume? Answer: \(101{,}666\tfrac{2}{3}\) chi.}
\Unit{jiuzhang-018.31}{18.31}{術曰：上下方相乘，又各自乘，并之，以高乘之，三而一。}{Method: Multiply the upper and lower sides together, also multiply each by itself, add them, multiply by the height, and divide by 3.}
\Unit{jiuzhang-018.32}{18.32}{{\zhsmall 此章有壍堵、陽馬，皆合而成立方，蓋說算者乃立棊三品，以效高深之積。假令方亭上方一尺，下方三尺，高一尺，其用棊也，中央立方一，四面壍堵四，四角陽馬四。上下方相乘爲三尺，以高乘之，約積三尺，是爲得中央立方一、四面壍堵各一。上方自乘，亦得中央立方一。下方自乘爲九，以高乘之，得積九尺，是爲中央立方一、四面壍堵各二、四角陽馬各三也。上方自乘，以高乘之，得積一尺，又爲中央立方一。凡三品棊皆一而爲三，故三而一，得積尺。用棊之數：立方三，壍堵、陽馬各十二，凡二十七棊。十二與三更差次之，而成方亭者三，驗矣。爲術又可令方差自乘，以高乘之，三而一，卽四陽馬也；上下方相乘，以高乘之，卽中央立方及四面壍堵也；并之，以爲方亭積數也。}}{[Liu Hui: This chapter has moat banks and corner pyramids, and they all fit together to make a cube. That is why those who explain calculation set up three kinds of blocks to show volumes with height and depth. Suppose a square pavilion has an upper side of 1 chi, a lower side of 3 chi, and a height of 1 chi. The blocks it uses are 1 cube in the center, 4 moat banks on the four sides, and 4 corner pyramids at the four corners. Multiply the upper and lower sides together to get 3 chi, and multiply by the height, which reduces to a volume of 3 chi. That gives 1 central cube and 1 moat bank on each of the four sides. Multiply the upper side by itself, and that also gives 1 central cube. Multiply the lower side by itself to get 9, and multiply by the height to get a volume of 9 chi. That is 1 central cube, 2 moat banks on each of the four sides, and 3 corner pyramids at each of the four corners. Multiply the upper side by itself and multiply by the height to get a volume of 1 chi. That again is 1 central cube. In every case, all three kinds of blocks have become 3 for every 1. So divide by 3 to get the volume in chi. The blocks used come to 3 cubes, and 12 each of moat banks and corner pyramids, 27 blocks in all. Sort the 12s and the 3 into equal sets, and they make 3 square pavilions. That checks out. For another way to make the method, take the difference of the sides, multiply it by itself, multiply by the height, and divide by 3. That gives the 4 corner pyramids. Multiply the upper and lower sides together and multiply by the height. That gives the central cube and the moat banks on the four sides. Add them, and you have the volume of the square pavilion.]}
\Unit{jiuzhang-019.1}{19.1}{今有圓亭，下周三丈，上周二丈，高一丈。問積幾何？荅曰：五百二十七尺九分尺之七。{\zhsmall 於徽術，當積五百四尺四百七十一分尺之一百一十六也。按密率，爲積五百三尺三十三分尺之二十六。}}{Suppose there is a round pavilion with a lower circumference of 3 zhang, an upper circumference of 2 zhang, and a height of 1 zhang. Question: What is its volume? Answer: \(527\tfrac{7}{9}\) chi. [Liu Hui: By Hui's method, the volume should be \(504\tfrac{116}{471}\) chi.] [Unattributed annotation: By the precise rate, the volume is \(503\tfrac{26}{33}\) chi.]}
\Unit{jiuzhang-019.2}{19.2}{術曰：上下周相乘，又各自乘，并之，以高乘之，三十六而一。{\zhsmall 此術周三徑一之義，合以三除上下周，各爲上下徑，以相乘，又各自乘，并，以高乘之，三而一，爲方亭之積。假令三約上下周俱不盡，還通之，卽各爲上下徑。令上下徑分母相乘，又各自乘，并，以高乘之，爲三方亭之積。此合分母三相乘得九，分母各自乘亦得九，爲法除之，又三而一，得方亭之積。從方亭求圓亭之積，亦猶方羃中求圓羃，乃令圓率三乘之，方率四而一，得圓亭之積。前求方亭之積，乃以三而一；今求圓亭之積，亦各三乘之。二母旣同，故相凖折。惟以方羃四乘分母九，得三十六而連除之。}}{Method: Multiply the upper and lower circumferences together, also multiply each by itself, add them, multiply by the height, and divide by 36. [Liu Hui: This method goes by a circumference of 3 to a diameter of 1. You should divide the upper and lower circumferences by 3 to make the upper and lower diameters respectively, multiply them together, also multiply each by itself, add them, multiply by the height, and divide by 3 to get the volume of the square pavilion. Suppose reducing both the upper and lower circumferences by 3 does not come out even. Convert them back into parts, and each gives its upper or lower diameter. Multiply the denominators of the upper and lower diameters together, also multiply each by itself, add them, and multiply by the height. That makes the volume of 3 square pavilions. Here you should multiply the denominators 3 together to get 9, and each denominator multiplied by itself also gives 9. Take this as the divisor and divide by it, then divide by 3 again to get the volume of the square pavilion. Finding the volume of the round pavilion from the square pavilion is just like finding a circular area inside a square area. Multiply by the rate of the circle, 3, and divide by the rate of the square, 4, to get the volume of the round pavilion. Earlier, to find the volume of the square pavilion, you divided by 3. Now, to find the volume of the round pavilion, you also multiply each by 3. Since the two denominators are the same, they cancel each other out. You just multiply the denominator 9 by the square area 4 to get 36, and divide jointly by it.]}
\Unit{jiuzhang-019.3}{19.3}{{\zhsmall 於徽術，當上下周相乘，又各自乘，并，以高乘之，又二十五乘之，九百四十二而一。此方亭四角圓殺，比於方亭，二百分之一百五十七。爲術之意，先作方亭，三而一，則此據上下徑爲之者，當又以一百五十七乘之，六百而一也。今據周爲之，若於圓堢壔，又以二十五乘之，三百一十四而一，則先得三圓亭矣。故以三百一十四爲九百四十二而一，并除之。}{\zhsmall 臣淳風等謹按：依密率，以七乘之，二百六十四而一。}}{[Liu Hui: By Hui's method, you should multiply the upper and lower circumferences together, also multiply each by itself, add them, multiply by the height, then multiply by 25, and divide by 942. Here the four corners of the square pavilion are pared round, so compared to the square pavilion it is \(\tfrac{157}{200}\). The idea of the method is first to make the square pavilion and divide by 3. So when working from the upper and lower diameters, you should also multiply by 157 and divide by 600. Now, working from the circumferences, just as with the round fort-mound, if you also multiply by 25 and divide by 314, you get 3 round pavilions first. So you turn 314 into 942 and divide by it in one step.] [Your servant Chunfeng and his colleagues respectfully note: By the precise rate, multiply by 7 and divide by 264.]}
\Unit{jiuzhang-019.4}{19.4}{今有方錐，下方二丈七尺，高二丈九尺。問積幾何？荅曰：七千四十七尺。}{Suppose there is a square pyramid with a lower side of 2 zhang 7 chi and a height of 2 zhang 9 chi. Question: What is its volume? Answer: 7,047 chi.}
\Unit{jiuzhang-019.5}{19.5}{術曰：下方自乘，以高乘之，三而一。{\zhsmall 按：此術假令方錐下方二尺，高一尺，卽四陽馬。如術爲之，用十二陽馬成三方錐，故三而一，得陽馬也。}}{Method: Multiply the lower side by itself, multiply by the height, and divide by 3. [Liu Hui: I note: In this method, suppose a square pyramid has a lower side of 2 chi and a height of 1 chi. That is 4 corner pyramids. Work it by the method, and you use 12 corner pyramids to make 3 square pyramids. So dividing by 3 gives the corner pyramid {\zhsmall [this edition: gives one square pyramid, which is 4 corner pyramids]}.]}
\Unit{jiuzhang-019.6}{19.6}{今有圓錐，下周三丈五尺，高五丈一尺。問積幾何？荅曰：一千七百三十五尺一十二分尺之五。{\zhsmall 於徽術，當積一千六百五十八尺三百一十四分尺之十三。依密率，爲積一千六百五十六尺八十八分尺之四十七。}}{Suppose there is a circular cone with a lower circumference of 3 zhang 5 chi and a height of 5 zhang 1 chi. Question: What is its volume? Answer: \(1{,}735\tfrac{5}{12}\) chi. [Liu Hui: By Hui's method, the volume should be \(1{,}658\tfrac{13}{314}\) chi.] [Unattributed annotation: By the precise rate, the volume is \(1{,}656\tfrac{47}{88}\) chi.]}
\Unit{jiuzhang-019.7}{19.7}{術曰：下周自乘，以高乘之，三十六而一。{\zhsmall 按：此術圓錐下周以爲方錐下方。方錐下方令自乘，以高乘之，合三而一，得大錐方之積。大錐方之積合十二圓矣。今求一圓，復合十二除之，故令三乘十二，得三十六而連除。於徽術，當下周自乘，以高乘之，又以二十五乘之，九百四十二而一。圓錐比於方錐，亦二百分之一百五十七。令徑自乘者，亦當以一百五十七乘之，六百而一。其說如圓亭也。}{\zhsmall 臣淳風等謹按：依密率，以七乘之，二百六十四而一。}}{Method: Multiply the lower circumference by itself, multiply by the height, and divide by 36. [Liu Hui: I note: This method takes the lower circumference of the circular cone as the lower side of a square pyramid. Multiply the lower side of the square pyramid by itself, multiply by the height, and divide by 3 as you should to get the volume of the large square pyramid. The volume of the large square pyramid equals 12 circular cones. Now, to find 1 circular cone, you should divide by 12 again. So multiply 3 by 12 to get 36, and divide jointly. By Hui's method, you should multiply the lower circumference by itself, multiply by the height, then multiply by 25, and divide by 942. Compared to the square pyramid, the circular cone is also \(\tfrac{157}{200}\). If you multiply the diameter by itself, you should also multiply by 157 and divide by 600. The explanation is just as for the round pavilion.] [Your servant Chunfeng and his colleagues respectfully note: By the precise rate, multiply by 7 and divide by 264.]}
\Unit{jiuzhang-019.8}{19.8}{今有壍堵，下廣二丈，袤一十八丈六尺，高二丈五尺。問積幾何？荅曰：四萬六千五百尺。}{Suppose there is a moat bank with a lower breadth of 2 zhang, a length of 18 zhang 6 chi, and a height of 2 zhang 5 chi. Question: What is its volume? Answer: 46,500 chi.}
\Unit{jiuzhang-019.9}{19.9}{術曰：廣袤相乘，以高乘之，二而一。{\zhsmall 邪解立方得兩壍堵，雖復橢方，亦爲壍堵，故二而一。此則合所規羃。推其物體，蓋爲壍上疊也。其形如城而無上廣，與所規棊形異而同實。未聞所以名之爲壍堵之說也。}}{Method: Multiply the breadth and length together, multiply by the height, and divide by 2. [Liu Hui: Slice a cube slantwise, and you get two moat banks. Even if it is an oblong cuboid, it still makes moat banks, so divide by 2. This matches the prescribed area. Thinking of the physical object, it is probably an embankment piled above a moat. Its shape is like a city wall with no upper breadth. It differs in shape from the prescribed block, yet has the same volume. I have not heard the explanation of why it is called a moat bank.]}
\Unit{jiuzhang-019.10}{19.10}{今有陽馬，廣五尺，袤七尺，高八尺。問積幾何？荅曰：九十三尺少半尺。}{Suppose there is a corner pyramid with a breadth of 5 chi, a length of 7 chi, and a height of 8 chi. Question: What is its volume? Answer: \(93\tfrac{1}{3}\) chi.}
\Unit{jiuzhang-019.11}{19.11}{術曰：廣袤相乘，以高乘之，三而一。{\zhsmall 按：此術，陽馬之形，方錐一隅也。今謂四柱屋隅爲陽馬。假令廣袤各一尺，高一尺，相乘之，得立方積一尺。邪解立方得兩壍堵；邪解壍堵，其一爲陽馬，一爲鼈臑。陽馬居二，鼈臑居一，不易之率也。合兩鼈臑成一陽馬，合三陽馬而成一立方，故三而一。驗之以棊，其形露矣。悉割陽馬，凡爲六鼈臑。觀其割分，則體勢互通，蓋易了也。其棊或脩短，或廣狹，立方不等者，亦割分以爲六鼈臑。其形不悉相似，然見數同，積實均也。鼈臑殊形，然陽馬異體，則不純合。不純合，則難爲之矣。何則？按：邪解方棊以爲壍堵者，必當以半爲分；邪解壍堵以爲陽馬者，亦必當以半爲分，一從一横耳。設陽馬爲分内，鼈臑爲分外，棊雖或隨脩短廣狹，猶有此分常率。如殊形異體亦同也者，以此而已。}}{Method: Multiply the breadth and length together, multiply by the height, and divide by 3. [Liu Hui: I note: In this method, the shape of a corner pyramid is one corner of a square pyramid. Nowadays people call the corner of a four-pillar house a corner pyramid. Suppose the breadth and length are each 1 chi and the height is 1 chi. Multiply them together, and you get a cube with a volume of 1 chi. Slice the cube slantwise, and you get two moat banks. Slice a moat bank slantwise, and one part is a corner pyramid and the other is a turtle's forearm. The corner pyramid takes 2 parts and the turtle's forearm takes 1 part. This is a rate that cannot change. Put two turtle's forearms together and they make one corner pyramid. Put three corner pyramids together and they make one cube. So divide by 3. Check it with blocks, and the shape is plain to see. Slice all the corner pyramids, and in all they make 6 turtle's forearms. Look at how they are cut apart, and you see how the bodies fit into one another, so it is easy to grasp. When the block is longer or shorter, wider or narrower, so that the cube has unequal sides, you also cut and divide it into 6 turtle's forearms. Their shapes are not all alike, yet their actual numbers are the same and their solid volumes are equal. When the turtle's forearms differ in shape, the corner pyramids differ in body too, so they do not fit cleanly together. Because they do not fit cleanly together, it is hard to do. Why is that? I note: Slicing a square block slantwise to make moat banks must always divide it by half. Slicing a moat bank slantwise to make a corner pyramid must also always divide it by half, just one lengthwise and one crosswise. Set the corner pyramid as the inner part of the division and the turtle's forearm as the outer part. Even though the block may vary in being long or short, wide or narrow, it still keeps this constant rate of division. That different shapes and different bodies come out the same is simply for this reason.]}
\Unit{jiuzhang-019.12}{19.12}{{\zhsmall 其使鼈臑廣袤各高二尺，用壍堵、鼈臑之棊各二，皆用赤棊；又使陽馬之廣、袤、高各二尺，用立方之棊一，壍堵、陽馬之棊各二，皆用黑棊。棊之赤黑，接爲壍堵，廣、袤、高各二尺。於是中效其廣，又中分其高，令赤黑壍堵各自適當一方，高二尺，方二尺。每二分鼈臑，則一陽馬也。其餘兩端各積本體，合成一方焉。是爲别種而方者率居三，通其體而方者率居一。雖方隨棊改，而固有常然之勢也。}}{[Liu Hui: Make a turtle's forearm with breadth and length each, and height, 2 chi. It uses 2 each of moat-bank and turtle's-forearm blocks, all red blocks. Again, make a corner pyramid with breadth, length, and height each 2 chi. It uses 1 cube block, and 2 each of moat-bank and corner-pyramid blocks, all black blocks. Fit the red and black blocks together, and they make a moat bank of breadth, length, and height each 2 chi. Then check its breadth at the midpoint and also halve its height, so that the red and black moat banks each on their own exactly make one cube, 2 chi high and 2 chi square. Every 2 parts of turtle's forearm make 1 corner pyramid. At the two ends left over, each builds up its original body, and together they make one cube. So the cubes made from separate kinds take a rate of 3, while the cube made by merging their bodies takes a rate of 1. Even though the cubes change with the block, they always fit together in this constant way.]}
\Unit{jiuzhang-019.13}{19.13}{{\zhsmall 按：餘數具而可知者，有一、二分之别，卽一、二之爲率定矣。其於理也，豈虛矣？若爲數而窮之，置餘廣、袤、高之數，各半之，則四分之三又可知也。半之彌少，其餘彌細。至細曰微，微則無形。由是言之，安取餘哉？數而求窮之者，謂以情推，不用籌算。鼈臑之物，不同器用；陽馬之形，或隨脩短廣狹。然不有鼈臑，無以審陽馬之數；不有陽馬，無以知錐亭之數，功實之主也。}}{[Liu Hui: I note: In the rest of the quantity, what is all there and can be known separates into 1 part and 2 parts, and with that the rate of 1 to 2 is settled. In principle, could there be anything hollow in this? If you follow the numbers to the end, set out the remaining breadth, length, and height and halve each of them, and \(\tfrac{3}{4}\) becomes known once again. The more you halve it, the less there is, and the finer what remains. What is finest of all is called the minute, and what is minute has no shape. Seen that way, where would there be any remainder to take? Seeking to follow it to the end with numbers means reasoning from the way things are, without using counting rods. The turtle's forearm is not like any object that people use, and the corner pyramid may be long or short, wide or narrow, as it happens. Yet without the turtle's forearm there is no way to determine the number of the corner pyramid, and without the corner pyramid there is no way to know the numbers of pyramids and pavilions. It is what solid volumes of labor rest on.]}
\Unit{jiuzhang-020.1}{20.1}{今有鼈臑，下廣五尺，無袤；上袤四尺，無廣；高七尺。問積幾何？荅曰：二十三尺少半尺。}{Suppose there is a turtle's forearm with a lower breadth of 5 chi and no length, an upper length of 4 chi and no breadth, and a height of 7 chi. Question: What is its volume? Answer: \(23\tfrac{1}{3}\) chi.}
\Unit{jiuzhang-020.2}{20.2}{術曰：廣袤相乘，以高乘之，六而一。{\zhsmall 按此術：臑者，臂骨也。或曰半陽馬，其形有似鼈肘，故以名云。中破陽馬，得兩鼈臑，鼈臑之見數卽陽馬之半數。數同而實據半，故云六而一卽得。}}{Method: Multiply the breadth and length together, multiply by the height, and divide by 6. [Liu Hui: I note: In this method, nao means the arm bone. Some call it a half corner pyramid. Its shape looks like a turtle's elbow, and that is why it is named so. Split a corner pyramid down the middle, and you get two turtle's forearms. The actual number of a turtle's forearm is half the number of a corner pyramid. The numbers are the same while the solid takes half, so it says to divide by 6, and you get the answer.]}
\Unit{jiuzhang-020.3}{20.3}{今有羨除，下廣六尺，上廣一丈，深三尺；末廣八尺，無深；袤七尺。問積幾何？荅曰：八十四尺。}{Suppose there is a sloping tunnel with a lower breadth of 6 chi, an upper breadth of 1 zhang, and a depth of 3 chi; an end breadth of 8 chi with no depth; and a length of 7 chi. Question: What is its volume? Answer: 84 chi.}
\Unit{jiuzhang-020.4}{20.4}{術曰：并三廣，以深乘之，又以袤乘之，六而一。{\zhsmall 按此術：羨除，實隧道也。其所穿地，上平下邪，似兩鼈臑夾一壍堵，卽羨除之形。假令用此棊：上廣三尺，深一尺，下廣一尺；末廣一尺，無深；袤一尺。下廣皆壍堵之廣；上廣者，兩鼈臑與一壍堵相連之廣也。以深袤乘，得積五尺：鼈臑居二，壍堵居三，其於本棊皆以爲六，故六而一。合四陽馬以爲方錐。邪畫方錐之底，亦令爲中方。就中方削而上合，全爲中方錐之半。於是陽馬之棊悉中解矣。中錐離而爲四鼈臑焉，故外錐之半亦爲四鼈臑。雖背正異形，與常所謂鼈臑參不相似，實則同也。所云「夾壍堵」者，中錐之鼈臑也。凡壍堵上袤短者，連陽馬也；下袤短者，與鼈臑連也；下兩袤相等者，亦與鼈臑連也。并三廣，以高袤乘，六而一，皆其積也。今此羨除之廣，卽壍堵之袤也。}}{Method: Add the three breadths, multiply by the depth, then multiply by the length, and divide by 6. [Liu Hui: I note: In this method, a sloping tunnel is really a tunnel passage. The ground it digs out is flat on top and slanted underneath, looking like two turtle's forearms flanking one moat bank. That is the shape of a sloping tunnel. Suppose you use these blocks: an upper breadth of 3 chi, depth of 1 chi, lower breadth of 1 chi, end breadth of 1 chi with no depth, and length of 1 chi. The lower breadths are all the breadth of the moat bank. The upper breadth is the breadth of two turtle's forearms joined with one moat bank. Multiply by the depth and length, and you get a volume of 5 chi. The turtle's forearms take 2 and the moat bank takes 3. Counted in the original blocks, all of them become 6, so divide by 6. Put 4 corner pyramids together to make a square pyramid. Draw slantwise lines across the base of the square pyramid to make an inner square too. Pare upward from the inner square to meet at the top, making it altogether half of the inner square pyramid. With that, every one of the corner-pyramid blocks is split right down the middle. The inner pyramid breaks apart into 4 turtle's forearms, so the half in the outer pyramid also makes 4 turtle's forearms. Although their backs and fronts differ in shape, and compared with what is ordinarily called a turtle's forearm they do not look alike, their volumes are the same. What is called ``flanking a moat bank'' means the turtle's forearms of the inner pyramid. In every case, when a moat bank has a shorter upper length, it joins with corner pyramids. When its lower length is shorter, it joins with turtle's forearms. When its two lower lengths are equal, it also joins with turtle's forearms. Add the three breadths, multiply by the height and length, and divide by 6, and in every case you have the volume. Now, the breadth of this sloping tunnel is simply the length of the moat bank.]}
\Unit{jiuzhang-020.5}{20.5}{{\zhsmall 按此本是三廣不等，卽與鼈臑連者。别而言之：中央壍堵廣六尺，高三尺，袤七尺；末廣之兩旁，各一小鼈臑，皆與壍堵等。令小鼈臑居裏，大鼈臑居表，則大鼈臑出橢，皆方錐：下廣三尺，袤六尺，高七尺。分取其半，則爲袤三尺，以高廣乘之，三而一，卽半錐之積也。邪解半錐，得此兩大鼈臑。求其積，亦當六而一，合與常率矣。按陽馬之棊兩邪，棊底方。當其方也，不問旁角而割之，相半可知也。推此上連無成不方，故方錐與陽馬同實。角而割之者，相半之勢。此大小鼈臑可知更相表裏，但體有背正也。}}{[Liu Hui: I note: Here the three breadths are unequal to begin with, so this is the case that joins with turtle's forearms. To take them separately: the moat bank in the middle has a breadth of 6 chi, a height of 3 chi, and a length of 7 chi. On each of the two sides of the end breadth sits 1 small turtle's forearm, both equal to the moat bank. Put the small turtle's forearms on the inside and the large turtle's forearms on the outside. Then the large turtle's forearms come out oblong, all making a square pyramid with a lower breadth of 3 chi, length of 6 chi, and height of 7 chi. Split off half of it, and that gives a length of 3 chi. Multiply this by the height and breadth and divide by 3, and that is the volume of the half pyramid. Slice the half pyramid slantwise, and you get these two large turtle's forearms. To find their volume, you should also divide by 6, which agrees with the standard rate. I note: A corner-pyramid block has two slants, and the base of the block is square. Where it is square, no matter whether you cut it along the sides or through the corners, you can see that it divides in half. Carry this upward all the way, and nothing formed is not square, so a square pyramid and a corner pyramid have the same volume. Cutting through the corners is a way of cutting in half. So you can see that these large and small turtle's forearms trade inside and outside with one another, and differ only in whether their bodies face back or front.]}
\Unit{jiuzhang-020.6}{20.6}{今有芻甍，下廣三丈，袤四丈；上袤二丈，無廣；高一丈。問積幾何？荅曰：五千尺。}{Suppose there is a ridged haystack with a lower breadth of 3 zhang and length of 4 zhang, an upper length of 2 zhang with no breadth, and a height of 1 zhang. Question: What is its volume? Answer: 5,000 chi.}
\Unit{jiuzhang-020.7}{20.7}{術曰：倍下袤，上袤從之，以廣乘之，又以高乘之，六而一。{\zhsmall 推明義理者，舊說云：凡積芻甍有上下廣曰童，甍謂其屋蓋之茨也。是故甍之下廣袤與童之上廣袤等。正斬方亭兩邊，合之，卽芻甍之形也。假令下廣二尺，袤三尺；上袤一尺，無廣；高一尺。其用棊也，中央壍堵二，兩端陽馬各二。倍下袤，上袤從之，爲七尺，以高廣乘之，得羃十四尺。陽馬之羃各居一，壍堵之羃各居三，以高乘之，得積十四尺。其於本棊也，皆一而爲六，故六而一，卽得。亦可令上下袤差乘廣，以高乘之，三而一，卽四陽馬也；下廣乘上袤而半之，高乘之，卽二壍堵；并之，以爲甍積也。}}{Method: Double the lower length, add the upper length to it, multiply by the breadth, then multiply by the height, and divide by 6. [Liu Hui: To make the meaning clear, an old account says: In every case, when a piled ridged haystack has both upper and lower breadths, it is called a haystack. The ridge means the thatch of its roof covering. That is why the lower breadth and length of a ridged haystack equal the upper breadth and length of a haystack. Cut straight across two sides of a square pavilion and put them together, and you have the shape of a ridged haystack. Suppose the lower breadth is 2 chi and the length 3 chi, the upper length is 1 chi with no breadth, and the height is 1 chi. The blocks it uses are 2 moat banks in the center and 2 corner pyramids at each of the two ends. Double the lower length and add the upper length to it to get 7 chi, and multiply by the height and breadth to get an area of 14 chi. Each corner pyramid takes 1 of the area, and each moat bank takes 3 of the area. Multiply by the height, and you get a volume of 14 chi. Counted in the original blocks, every 1 becomes 6, so divide by 6, and you get the answer. You may also multiply the difference between the upper and lower lengths by the breadth, multiply by the height, and divide by 3. That gives the 4 corner pyramids. Multiply the lower breadth by the upper length, halve it, and multiply by the height. That gives the 2 moat banks. Add them to get the volume of the ridged haystack.]}
\Unit{jiuzhang-020.8}{20.8}{芻童、曲池、盤池、𡨋谷，皆同術。術曰：倍上袤，下袤從之；亦倍下袤，上袤從之；各以其廣乘之；并，以高若深乘之，皆六而一。{\zhsmall 按此術：假令芻童上廣一尺，袤二尺；下廣三尺，袤四尺；高一尺。其用棊也，中央立方二，四面壍堵六，四角陽馬四。倍下袤爲八，上袤從之爲十，以下廣乘之，得積三十尺，是爲得中央立方各三，兩邊壍堵各四，兩旁壍堵各六，四角陽馬亦各六。復倍上袤，下袤從之爲八，以高廣乘之，得積八尺，是爲得中央立方亦各三，兩端壍堵各二。并兩旁，三品棊皆一而爲六，故六而一，卽得。爲術又可令上下廣袤差相乘，以高乘之，三而一，亦四陽馬；上下廣袤互相乘，并而半之，以高乘之，卽四面六壍堵與二立方；并之，爲芻童積。又可令上下廣袤互相乘而半之，上下廣袤又各自乘，并，以高乘之，三而一，卽得也。}}{Haystacks, curved pools, basin pools, and dark valleys all use the same method. Method: Double the upper length and add the lower length to it; also double the lower length and add the upper length to it; multiply each by its own breadth; add them, multiply by the height or depth, and in all cases divide by 6. [Liu Hui: I note: In this method, suppose a haystack has an upper breadth of 1 chi and length of 2 chi, a lower breadth of 3 chi and length of 4 chi, and a height of 1 chi. The blocks it uses are 2 cubes in the center, 6 moat banks on the four sides, and 4 corner pyramids at the four corners. Double the lower length to get 8, add the upper length to get 10, and multiply by the lower breadth to get a volume of 30 chi. That gives 3 of each central cube, 4 of each moat bank on the two edges, 6 of each moat bank on the two flanks, and also 6 of each corner pyramid at the four corners. Again, double the upper length and add the lower length to get 8, and multiply by the height and breadth to get a volume of 8 chi. That gives 3 of each central cube as well, and 2 of each moat bank at the two ends. Add both parts, and all three kinds of blocks have become 6 for every 1. So divide by 6, and you get the answer. For another way to make the method, multiply the difference of the upper and lower breadths by the difference of the upper and lower lengths, multiply by the height, and divide by 3. That also gives the 4 corner pyramids. Cross-multiply the upper and lower breadths and lengths, add them, halve the sum, and multiply by the height. That gives the 6 moat banks on the four sides together with the 2 cubes. Add them, and you have the volume of the haystack. Or cross-multiply the upper and lower breadths and lengths and halve the sum, also multiply each of the upper and lower breadths by its own length, add them, multiply by the height, and divide by 3, and you get the answer.]}
\Unit{jiuzhang-020.9}{20.9}{其曲池者，并上中外周而半之，以爲上袤；亦并下中外周而半之，以爲下袤。{\zhsmall 此池環而不通匝，形如盤虵而曲之。亦云「周」者，謂如委榖依垣之周耳。引而伸之，周爲袤。求袤之意，環田也。}}{As for the curved pool, add the upper inner and outer circumferences and halve them to make the upper length; also add the lower inner and outer circumferences and halve them to make the lower length. [Liu Hui: This pool curves round without completing a full circle, shaped like a coiled snake bending around. It still calls it ``circumference'' just like the circumference of a heap of grain leaning against a wall. Draw it out and stretch it straight, and the circumference becomes the length. The idea of finding the length is that of the annular field.]}
\Unit{jiuzhang-020.10}{20.10}{今有芻童，下廣二丈，袤三丈；上廣三丈，袤四丈；高三丈。問積幾何？荅曰：一萬六千五百尺。}{Suppose there is a haystack with a lower breadth of 2 zhang and length of 3 zhang, an upper breadth of 3 zhang and length of 4 zhang, and a height of 3 zhang. Question: What is its volume? Answer: 16,500 chi {\zhsmall [this edition: the calculation gives 26,500]}.}
\Unit{jiuzhang-020.11}{20.11}{今有曲池，上中周二丈，外周四丈，廣一丈；下中周一丈四尺，外周二丈四尺，廣五尺；深一丈。問積幾何？荅曰：一千八百八十三尺三寸少半寸。}{Suppose there is a curved pool with an upper inner circumference of 2 zhang, outer circumference of 4 zhang, and breadth of 1 zhang; a lower inner circumference of 1 zhang 4 chi, outer circumference of 2 zhang 4 chi, and breadth of 5 chi; and a depth of 1 zhang. Question: What is its volume? Answer: 1,883 chi \(3\tfrac{1}{3}\) cun.}
\Unit{jiuzhang-020.12}{20.12}{今有盤池，上廣六丈，袤八丈；下廣四丈，袤六丈；深二丈。問積幾何？荅曰：七萬六百六十六尺太半尺。}{Suppose there is a basin pool with an upper breadth of 6 zhang and length of 8 zhang, a lower breadth of 4 zhang and length of 6 zhang, and a depth of 2 zhang. Question: What is its volume? Answer: \(70{,}666\tfrac{2}{3}\) chi.}
\Unit{jiuzhang-020.13}{20.13}{負土往來七十步，其二十步上下棚除，棚除二當平道五；踟蹰之間，十加一；載輸之間，三十步；定一返一百四十步。土籠積一尺六寸。秋程人功行五十九里半。問人到積尺及用徒各幾何？荅曰：人到二百四尺。用徒三百四十六人一百五十三分人之六十二。}{Carrying earth going and returning is 70 bu, of which 20 bu is going up and down a plank ramp, where 2 on the plank ramp count as 5 on level road; for pausing along the way, add 1 in 10; for loading and unloading, 30 bu; fixing one round trip at 140 bu. An earth basket holds a volume of 1 chi 6 cun. The autumn norm for a person's labor of travel is \(59\tfrac{1}{2}\) li. Question: What is the volume in chi delivered per person, and how many laborers are needed, respectively? Answer: Each person delivers 204 chi. Laborers needed: \(346\tfrac{62}{153}\) people.}
\Unit{jiuzhang-020.14}{20.14}{術曰：以一籠積尺乘程行步數，爲實。往來上下棚除二當平道五。{\zhsmall 棚閣除，邪道，有上下之難，故使二當五也。}置定往來步數，十加一，及載輸之間三十步，以爲法。除之，所得卽一人所到尺。{\zhsmall 按此術：棚閣除，邪道，有上下之難，故使二當五。置定往來步數，十加一，及載輸之間三十步，是爲往來求一返，凡用一百四十步。於今有術，爲所有行率；籠積一尺六寸，爲所求到土率；程行五十九里半，爲所有數；而今有之，卽人到尺數。「以所到約積尺，卽用徒人數」者，此一人之積除其衆積尺，故得用徒人數。爲術又可令往來一返所用之步約程行，爲返數；乘籠積，爲一人所到。以此術與今有術相反覆，則乘除之或先後，意各有所在而同歸耳。}以所到約積尺，卽用徒人數。}{Method: Multiply the volume in chi of one basket by the number of bu in the norm of travel as the dividend. For going and returning up and down the plank ramp, 2 count as 5 on level road. [Liu Hui: A planked trestle ramp is a slanted path with the difficulty of going up and down, so 2 are made to count as 5.] Set out the adjusted number of bu for going and returning, add 1 in 10, and add 30 bu for loading and unloading, and take this as the divisor. Divide by it, and the result is the chi delivered by one person. [Liu Hui: I note: In this method, a planked trestle ramp is a slanted path with the difficulty of going up and down, so 2 are made to count as 5. Set out the adjusted number of bu for going and returning, add 1 in 10, and add 30 bu for loading and unloading. This finds one round trip of going and returning, which uses 140 bu in all. In the ``Suppose there is'' method, this is the given rate of travel. The basket volume of 1 chi 6 cun is the sought rate of earth delivery. The norm of travel of \(59\tfrac{1}{2}\) li is the given number. Apply ``Suppose there is'' to them, and you get the number of chi delivered per person. ``Divide the volume in chi by what is delivered, and this is the number of laborers needed'' means dividing the total volume in chi by one person's volume, so you get the number of laborers needed. For another way to make the method, divide the norm of travel by the bu used in one round trip of going and returning to get the number of round trips, and multiply by the basket volume to get what one person delivers. Hold this method back and forth against the ``Suppose there is'' method, and whether multiplication or division comes first or second, each has its own reason, yet they come home to the same place.] Divide the volume in chi by what is delivered, and this is the number of laborers needed.}
\Unit{jiuzhang-021.1}{21.1}{今有𡨋谷，上廣二丈，袤七丈；下廣八尺，袤四丈；深六丈五尺。問積幾何？荅曰：五萬二千尺。載土往來二百步，載輸之間一里，程行五十八里；六人共車，車載三十四尺七寸。問人到積尺及用徒各幾何？荅曰：人到二百一尺五十分尺之十三；用徒二百五十八人一萬六十三分人之三千七百四十六。}{Suppose there is a dark valley with an upper breadth of 2 zhang and length of 7 zhang, a lower breadth of 8 chi and length of 4 zhang, and a depth of 6 zhang 5 chi. Question: What is its volume? Answer: 52,000 chi. Carting the earth going and returning is 200 bu, loading and unloading takes 1 li, and the norm of travel is 58 li; 6 people share a cart, and the cart carries 34 chi 7 cun. Question: What is the volume in chi delivered per person, and how many laborers are needed, respectively? Answer: Each person delivers \(201\tfrac{13}{50}\) chi; laborers needed: \(258\tfrac{3{,}746}{10{,}063}\) people.}
\Unit{jiuzhang-021.2}{21.2}{術曰：以一車積尺乘程行步數，爲實；置今往來步數，加載輸之間一里，以車六人乘之，爲法；除之，所得卽一人所到尺。{\zhsmall 按此術今有之義。以載輸及往來并得五百步，爲所有行率；車載三十四尺七寸，爲所求到土率；程行五十八里，通之爲步，爲所有數；而今有之，所得則一車所到。欲得人到者，當以六人除之，卽得。術有分，故亦更令乘法而并除者，亦用以半尺數以爲一人到土率，六人乘五百步爲行率也。又可以五百步爲行率，令六人約半積尺數爲一人到土率，以載土術入之。入之者，亦可求返數也。要取其會通而已。術恐有分，故令乘法而并除。以所到約積尺，卽用徒人數者，以一人所積尺除其衆積，故得用徒人數也。}以所到約積尺，卽用徒人數。}{Method: Multiply the volume in chi of one cart by the number of bu in the norm of travel as the dividend; set out the present number of bu for going and returning, add 1 li for loading and unloading, and multiply by the 6 people to a cart as the divisor; divide by it, and the result is the chi delivered by one person. [Liu Hui: I note: This method works by the idea of ``Suppose there is.'' Add loading and unloading to going and returning to get 500 bu as the given rate of travel. Take the cart load of 34 chi 7 cun as the sought rate of earth delivery. Take the norm of travel of 58 li and convert it into bu as the given number. Apply ``Suppose there is'' to them, and the result is what one cart delivers. To get what one person delivers, you should divide by the 6 people, and you get the answer. Because the method has a fraction, it also has you multiply the divisor and divide in one step. That also uses the half number of chi {\zhsmall [this edition: the whole load of 34 chi 7 cun, here and below]} as one person's rate of earth delivery and 6 people times 500 bu as the rate of travel. Or take 500 bu as the rate of travel, have the 6 people divide the half volume in chi to get one person's rate of earth delivery, and enter it into the earth-carting method. Entering it in, you can also find the number of round trips. The point is just to see how they meet and connect. The method guards against having fractions, so it has you multiply the divisor and divide in one step. When it says that dividing the volume in chi by what is delivered gives the number of laborers needed, that is because you divide the total volume by one person's volume in chi, so you get the number of laborers needed.] Divide the volume in chi by what is delivered, and this is the number of laborers needed.}
\Unit{jiuzhang-021.3}{21.3}{今有委粟平地，下周一十二丈，高二丈。問積及爲粟幾何？荅曰：積八千尺，{\zhsmall 於徽術，當積七千六百四十三尺一百五十七分尺之四十九。臣淳風等謹按：依密率，爲積七千六百三十六尺十一分尺之四。}爲粟二千九百六十二斛二十七分斛之二十六。{\zhsmall 於徽術，當粟二千八百三十斛一千四百一十三分斛之一千二百一十。臣淳風等謹按：依密率，爲粟二千八百二十八斛九十九分斛之二十八。}}{Suppose there is a heap of millet on flat ground with a lower circumference of 12 zhang and a height of 2 zhang. Question: What is its volume, and how much millet does it make? Answer: The volume is 8,000 chi, [Liu Hui: By Hui's method, the volume should be \(7{,}643\tfrac{49}{157}\) chi. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the volume is \(7{,}636\tfrac{4}{11}\) chi.] making \(2{,}962\tfrac{26}{27}\) hu of millet. [Liu Hui: By Hui's method, the millet should be \(2{,}830\tfrac{1{,}210}{1{,}413}\) hu. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the millet is \(2{,}828\tfrac{28}{99}\) hu.]}
\Unit{jiuzhang-021.4}{21.4}{今有委菽依垣，下周三丈，高七尺。問積及爲菽各幾何？荅曰：積三百五十尺，{\zhsmall 依徽術，當積三百三十四尺四百七十一分尺之一百八十六也。臣淳風等謹按：依密率，爲積三百三十四尺十一分尺之一。}爲菽一百四十四斛二百四十三分斛之八。{\zhsmall 依徽術，當菽一百三十七斛一萬二千七百一十七分斛之七千七百七十一。臣淳風等謹按：依密率，爲菽一百三十七斛八百九十一分斛之四百三十三。}}{Suppose there is a heap of soybeans leaning against a wall with a lower circumference of 3 zhang and a height of 7 chi. Question: What are its volume and the amount of soybeans it makes, respectively? Answer: The volume is 350 chi, [Liu Hui: By Hui's method, the volume should be \(334\tfrac{186}{471}\) chi. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the volume is \(334\tfrac{1}{11}\) chi.] making \(144\tfrac{8}{243}\) hu of soybeans. [Liu Hui: By Hui's method, the soybeans should be \(137\tfrac{7{,}771}{12{,}717}\) hu. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the soybeans are \(137\tfrac{433}{891}\) hu.]}
\Unit{jiuzhang-021.5}{21.5}{今有委米依垣内角，下周八尺，高五尺。問積及爲米幾何？荅曰：積三十五尺九分尺之五，{\zhsmall 於徽術，當積三十二尺四百七十一分尺之四百五十七。臣淳風等謹按：依密率，當積三十三尺三十三分尺之三十一。}爲米二十一斛七百二十九分斛之六百九十一。{\zhsmall 於徽術，當米二十斛三萬八千一百五十一分斛之三萬六千九百八十。臣淳風等謹按：依密率，爲米二十斛二千六百七十三分斛之二千五百四十。}}{Suppose there is a heap of hulled grain in the inner corner of a wall with a lower circumference of 8 chi and a height of 5 chi. Question: What is its volume, and how much hulled grain does it make? Answer: The volume is \(35\tfrac{5}{9}\) chi, [Liu Hui: By Hui's method, the volume should be \(32\tfrac{457}{471}\) chi {\zhsmall [this edition: \(33\tfrac{457}{471}\) in the Siku quanshu, as the calculation needs]}. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the volume should be \(33\tfrac{31}{33}\) chi.] making \(21\tfrac{691}{729}\) hu of hulled grain. [Liu Hui: By Hui's method, the hulled grain should be \(20\tfrac{36{,}980}{38{,}151}\) hu. Your servant Chunfeng and his colleagues respectfully note: By the precise rate, the hulled grain is \(20\tfrac{2{,}540}{2{,}673}\) hu.]}
\Unit{jiuzhang-021.6}{21.6}{委粟術曰：下周自乘，以高乘之，三十六而一。{\zhsmall 此猶圓錐也。於徽術，亦當下周自乘，以高乘之，又以二十五乘之，九百四十二而一也。}其依垣者，{\zhsmall 居圓錐之半也。}十八而一。{\zhsmall 於徽術，當令此下周自乘，以高乘之，又以二十五乘之，四百七十一而一。依垣之周半於全周，其自乘之羃居全周自乘之羃四分之一，故半全周之法以爲法也。}其依垣内角者，{\zhsmall 角，隅也。居圓錐四分之一也。}九而一。{\zhsmall 於徽術，當令此下周自乘而倍之，以高乘之，又以二十五乘之，四百七十一而一。依隅之周半於依垣，其自乘之羃居依垣自乘之羃四分之一，當半依垣之法以爲法。法不可半，故倍其實。}}{Method for heaped millet: Multiply the lower circumference by itself, multiply by the height, and divide by 36. [Liu Hui: This is just like a circular cone. By Hui's method, here too you should multiply the lower circumference by itself, multiply by the height, then multiply by 25, and divide by 942.] For one leaning against a wall, [Liu Hui: It is half of a circular cone.] divide by 18. [Liu Hui: By Hui's method, you should multiply this lower circumference by itself, multiply by the height, then multiply by 25, and divide by 471. The circumference leaning against a wall is half of the full circumference. Multiply it by itself, and the area is \(\tfrac{1}{4}\) of the area made by multiplying the full circumference by itself. So you halve the divisor for the full circumference to make the divisor.] For one leaning in an inner angle of a wall, [Liu Hui: An angle here is a corner. It is \(\tfrac{1}{4}\) of a circular cone.] divide by 9. [Liu Hui: By Hui's method, you should multiply this lower circumference by itself and double it, multiply by the height, then multiply by 25, and divide by 471. The circumference leaning in a corner is half of the circumference leaning against a wall. Multiply it by itself, and the area is \(\tfrac{1}{4}\) of the area made by multiplying the other by itself, so you should halve the divisor for leaning against a wall to make the divisor. The divisor cannot be halved, so you double the dividend.]}
\Unit{jiuzhang-021.7}{21.7}{{\zhsmall 又此術亦用周三徑一之率。假令以三除周得徑，若不盡，通分内子，卽爲徑之積分。令自乘，以高乘之，爲三方錐之積。分母自相乘得九，爲法，又當三而一，約方錐之積。從方錐中求圓錐之積，亦猶方羃求圓羃，乃當三乘之，四而一，得圓羃之積。前求方積乃合三而一，今求圓錐之積復合三乘之，二母旣同，故相凖折。惟以四乘分母九，得三十六，而連除圓錐之積。其圓錐之積與平地聚粟同，故三十六而一。臣淳風等謹依密率，以七乘之，其平地者二百六十四而一，依垣者一百三十二而一，依隅者六十六而一也。}}{[Liu Hui: Again, this method also uses the rate of 3 for the circumference to 1 for the diameter. Suppose you divide the circumference by 3 to get the diameter. If it does not divide out evenly, convert into parts and add in the numerator, and that is the total parts of the diameter. Multiply it by itself and multiply by the height to make the volume of 3 square pyramids. Multiply the denominator by itself to get 9 as the divisor, and you should also divide by 3 to reduce to the volume of a square pyramid. Finding the volume of a circular cone from inside a square pyramid is just like finding a circular area from a square area: you should multiply by 3 and divide by 4 to get the volume of the circular area. Earlier, finding the square volume called for dividing by 3. Now, finding the volume of the circular cone again calls for multiplying by 3. Since the two denominators are the same, they cancel each other out. You only multiply the denominator 9 by 4 to get 36, and divide jointly to get the volume of the circular cone. The volume of a circular cone is the same as millet piled on level ground, so you divide by 36. Your servant Chunfeng and his colleagues respectfully follow the precise rate: multiply by 7. For one on level ground divide by 264, for one leaning against a wall divide by 132, and for one leaning in a corner divide by 66.]}
\Unit{jiuzhang-021.8}{21.8}{程粟一斛，積二尺七寸；{\zhsmall 二尺七寸者，謂方一尺，深二尺七寸，凡積二千七百寸。}其米一斛，積一尺六寸五分寸之一；{\zhsmall 謂積一千六百二十寸。}其菽、荅、麻、麥一斛，皆二尺四寸十分寸之三。{\zhsmall 謂積二千四百三十寸。此爲以精麤爲率，而不等其槩也。粟率五，米率三，故米一斛於粟一斛五分斛之三。菽、荅、麻、麥亦如本率云。故謂此三量器爲槩，而皆不合於今斛。}}{By the norm, 1 hu of millet has a volume of 2 chi 7 cun; [Liu Hui: 2 chi 7 cun means 1 chi square and 2 chi 7 cun deep, a total volume of 2,700 cun.] for hulled grain, 1 hu has a volume of 1 chi \(6\tfrac{1}{5}\) cun; [Liu Hui: That means a volume of 1,620 cun.] for soybeans, small beans, hemp seed, and wheat, 1 hu is in all cases 2 chi \(4\tfrac{3}{10}\) cun. [Liu Hui: That means a volume of 2,430 cun. This goes by fineness and coarseness for the rate, rather than making their leveled measures equal. The rate for millet is 5 and the rate for hulled grain is 3, so 1 hu of hulled grain is \(\tfrac{3}{5}\) of 1 hu of millet. Soybeans, small beans, hemp seed, and wheat also follow their base rates. So it calls these three measuring vessels leveled measures, yet none of them agrees with today's hu.]}
\Unit{jiuzhang-021.9}{21.9}{{\zhsmall 當今大司農斛，圓徑一尺三寸五分五釐，正深一尺，於徽術爲積一千四百四十一寸，排成餘分，又有十分寸之三。王莽銅斛，於今尺爲深九寸五分五釐，徑一尺三寸六分八釐二毫，以徽術計之，於今斛爲容九斗七升四合有奇。《周官·考工記》：「㮚氏爲量，深一尺，内方一尺而圓外，其實一鬴。」於徽術，此圓積一千五百七十六寸。《左氏傳》曰：「齊舊四量：豆、區、釜、鍾。四升曰豆，各自其四，以登於釜，釜十則鍾。」鍾六斛四斗，釜六斗四升。方一尺，深一尺，其積一千寸。若此方積容四斗二升，則通外圓積成旁，容十斗四合一龠五分龠之三也。以數相乘之，則斛之制：方一尺而圓其外，庣旁一釐七毫，羃一百五十六寸四分寸之一，深一尺，積一千五百六十二寸半，容十斗。王莽銅斛與《漢書·律歷志》所論斛同。}}{[Liu Hui: Today's hu of the Grand Minister of Agriculture has a circular diameter of 1 chi 3 cun 5 fen 5 li and an exact depth of 1 chi. By Hui's method this gives a volume of 1,441 cun, and rounding up the remaining parts gives another \(\tfrac{3}{10}\) cun. Wang Mang's bronze hu, in today's chi, is 9 cun 5 fen 5 li deep, with a diameter of 1 chi 3 cun 6 fen 8 li 2 hao {\zhsmall [this edition: with 7 hao it holds as much as is said, with 2 hao a little less]}. Calculated by Hui's method, it holds 9 dou 7 sheng 4 ge and a fraction of today's hu. \emph{Offices of Zhou}, Artificers' Record: ``When the Li clan makes the measure, it is 1 chi deep, 1 chi square on the inside and round on the outside, and what it holds is 1 fu.'' By Hui's method, this circular volume is 1,576 cun {\zhsmall [this edition: the calculation gives 1,570]}. The \emph{Zuo Tradition} says: ``The four old measures of Qi were the dou, ou, fu, and zhong. 4 sheng make a dou. Each increases fourfold to climb up to the fu. 10 fu make a zhong.'' A zhong is 6 hu 4 dou, and a fu is 6 dou 4 sheng. A 1-chi square, 1 chi deep, has a volume of 1,000 cun. If this square volume holds 4 dou 2 sheng {\zhsmall [this edition: 6 dou 4 sheng, the fu of the line before, as the calculation needs]}, then including the outer circular volume that forms the side margins, it holds 10 dou 4 ge \(1\tfrac{3}{5}\) yue. Multiplying with these numbers, the design of the hu is: 1 chi square with its outside made round, a side margin of 1 li 7 hao {\zhsmall [this edition: taken off, not added: the circle about the square has 157 cun]}, area \(156\tfrac{1}{4}\) cun, depth 1 chi, volume \(1{,}562\tfrac{1}{2}\) cun, holding 10 dou. Wang Mang's bronze hu is the same as the hu discussed in the \emph{Book of Han}, Treatise on Pitchpipes and the Calendar.]}
\Unit{jiuzhang-022.1}{22.1}{今有穿地，袤一丈六尺，深一丈，上廣六尺，爲垣積五百七十六尺。問穿地下廣幾何？荅曰：三尺五分尺之三。}{Suppose there is excavated ground 1 zhang 6 chi in length, 1 zhang deep, and 6 chi in upper breadth, making a wall with a volume of 576 chi. Question: What is the lower breadth of the excavated ground? Answer: \(3\tfrac{3}{5}\) chi.}
\Unit{jiuzhang-022.2}{22.2}{術曰：置垣積尺，四之爲實。{\zhsmall 實：穿地四，爲堅三。垣，堅也。以堅求穿地，當四之，三而一也。}以深袤相乘，{\zhsmall 爲深袤之立實也。}又以三之爲法。{\zhsmall 以深袤乘之立實除垣積，則阬廣。又三之者，與堅率并除之。}所得倍之，{\zhsmall 阬有兩廣，先并而半之，卽爲廣狹之中平。今先得其中平，故又倍之，知兩廣全也。}減上廣，餘卽下廣。}{Method: Set out the wall's volume in chi and multiply it by 4 as the dividend. [Liu Hui: The dividend: 4 of excavated ground makes 3 of compacted earth. A wall is compacted earth. To find excavated ground from compacted earth, you should multiply it by 4 and divide by 3.] Multiply depth and length together [Liu Hui: This makes the vertical dividend of depth and length.] and also multiply it by 3 as the divisor. [Liu Hui: Divide the wall's volume by the vertical dividend from multiplying depth and length, and that gives the breadth of the pit. Multiplying it by 3 as well is to divide in one step with the rate for compacted earth.] Double the result, [Liu Hui: The pit has two breadths. First add them and halve the sum, and that is the average of the wide and the narrow. Here you get their average first, so you double it again to know the full sum of the two breadths.] subtract the upper breadth, and the remainder is the lower breadth.}
\Unit{jiuzhang-022.3}{22.3}{{\zhsmall 按此術：穿地四，爲堅三。垣，卽堅也。今以堅求穿地，當四乘之，三而一。深袤相乘者，爲深袤立羃。以深袤立羃除積，卽阬廣。又三之爲法，與堅率并除。所得倍之者，爲阬有兩廣，先并而半之，爲中平之廣。今此得中平之廣，故倍之，還爲兩廣并。故減上廣，餘卽下廣也。}}{[Liu Hui: I note on this method: 4 of excavated ground makes 3 of compacted earth. A wall is compacted earth. Here, to find excavated ground from compacted earth, you should multiply it by 4 and divide by 3. Multiplying depth and length together makes the vertical area of depth and length. Divide the volume by the vertical area of depth and length, and that is the breadth of the pit. Also multiplying it by 3 to make the divisor divides in one step with the rate for compacted earth. You double the result because the pit has two breadths, which were first added and halved to make the average breadth. Here you get the average breadth, so doubling it brings back the sum of the two breadths. So subtracting the upper breadth leaves the lower breadth.]}
\Unit{jiuzhang-022.4}{22.4}{今有倉，廣三丈，袤四丈五尺，容粟一萬斛。問高幾何？荅曰：二丈。}{Suppose there is a granary 3 zhang in breadth and 4 zhang 5 chi in length, holding 10,000 hu of millet. Question: What is its height? Answer: 2 zhang.}
\Unit{jiuzhang-022.5}{22.5}{術曰：置粟一萬斛積尺爲實，廣袤相乘爲法，實如法而一，得高尺。{\zhsmall 以廣袤之羃除積，故得高。按此術：本以廣袤相乘，以高乘之，得此積。今還原，置此廣袤相乘爲法除之，故得高也。}}{Method: Set out the volume in chi of the 10,000 hu of millet as the dividend, multiply breadth and length together as the divisor, and divide the dividend by the divisor to get the height in chi. [Liu Hui: Divide the volume by the area of breadth and length, and so you get the height. I note on this method: originally we multiplied breadth and length together and multiplied by the height to get this volume. Now we go back to where it came from. Set out this product of breadth and length as the divisor and divide by it, and so you get the height.]}
\Unit{jiuzhang-022.6}{22.6}{今有圓囷，{\zhsmall 圓囷，廩也，亦云圓囤也。}高一丈三尺三寸少半寸，容米二千斛。問周幾何？荅曰：五丈四尺。{\zhsmall 於徽術，當周五丈五尺二寸二十分寸之九。臣淳風等謹依密率，爲周五丈五尺一百分尺之二十七。}}{Suppose there is a round granary [Liu Hui: A round granary is a grain storehouse, also called a round bin.] 1 zhang 3 chi \(3\tfrac{1}{3}\) cun high, holding 2,000 hu of hulled grain. Question: What is its circumference? Answer: 5 zhang 4 chi. [Liu Hui: By Hui's method, the circumference should be 5 zhang 5 chi \(2\tfrac{9}{20}\) cun. Your servant Chunfeng and his colleagues respectfully follow the precise rate: the circumference is 5 zhang \(5\tfrac{27}{100}\) chi.]}
\Unit{jiuzhang-022.7}{22.7}{術曰：置米積尺，{\zhsmall 此卽猶圓堢壔之積。}以十二乘之，令高而一，所得開方除之，卽周。{\zhsmall 於徽術，當置米積尺，以三百一十四乘之爲實，二十五乘囷高爲法，所得開方除之，卽周也。此亦據見羃以求周，失之於微少也。}}{Method: Set out the volume in chi of the hulled grain, [Liu Hui: This is just like the volume of a round fort-mound.] multiply it by 12, divide by the height, and extract the square root of the result. That is the circumference. [Liu Hui: By Hui's method, you should set out the volume in chi of the hulled grain, multiply it by 314 as the dividend, and multiply the height of the granary by 25 as the divisor. Extract the square root of the result, and that is the circumference. Here too you find the circumference from the visible area, and it comes out slightly too small.]}
\Unit{jiuzhang-022.8}{22.8}{{\zhsmall 晉武庫中有漢時王莽所作銅斛，其篆書字題斛旁云：「律嘉量斛，方一尺而圓其外，庣旁九釐五毫，羃一百六十二寸，深一尺，積一千六百二十寸，容十斗。」及斛底云：「律嘉量斗，方尺而圜其外，庣旁九釐五毫，羃一尺六寸二分，深一寸，積一百六十二寸，容一斗。」合龠皆有文字。升居斛旁，合龠在斛耳上。後有讃文，與今《律歷志》同，亦魏晉所常用。今祖疏王莽銅斛文字、尺寸分數，然不盡得升合勺之文字。}}{[Unattributed annotation: In the Jin Imperial Armory there is a bronze hu made by Wang Mang in Han times. The inscription in seal script on the side of the hu reads: ``Standard fine-measure hu: 1 chi square with its outside round, side margin 9 li 5 hao, area 162 cun, depth 1 chi, volume 1,620 cun, capacity 10 dou.'' And on the bottom of the hu it reads: ``Standard fine-measure dou: 1 chi square with its outside round, side margin 9 li 5 hao, area 1 chi 6 cun 2 fen, depth 1 cun, volume 162 cun, capacity 1 dou.'' The ge and yue both have inscriptions. The sheng sits on the side of the hu, and the ge and yue are on the ears of the hu. Afterward there is a eulogy, the same as in today's Treatise on Pitchpipes and the Calendar. It was also commonly used in Wei and Jin. Now I roughly set out the inscriptions and the dimensions in chi, cun, and parts of Wang Mang's bronze hu, yet I have not gotten the full inscriptions of the sheng, ge, and shao.]}
\Unit{jiuzhang-022.9}{22.9}{{\zhsmall 按此術：本周自相乘，以高乘之，十二而一，得此積。今還元，置此積，以十二乘之，令高而一，卽復本周自乘之數。凡物自乘，開方除之，復其本。周自乘之數，故開方除之，卽得也。臣淳風等謹依密率，以八十八乘之爲實，七乘囷高爲法，實如法而一，開方除之，卽周也。}}{[Liu Hui: I note on this method: originally we multiplied the circumference by itself, multiplied by the height, and divided by 12 to get this volume. Now we go back to where it came from. Set out this volume, multiply it by 12, and divide by the height, and that brings back the original number of the circumference multiplied by itself. In every case when a thing is multiplied by itself, extracting its square root brings back what it was. This is the number of the circumference multiplied by itself, so extract its square root and you get the answer. Your servant Chunfeng and his colleagues respectfully follow the precise rate: multiply it by 88 as the dividend, multiply the height of the granary by 7 as the divisor, divide the dividend by the divisor, and extract the square root. That is the circumference.]}
\UnitHead{jiuzhang-022.10}{22.10}{九章算術卷五}{Nine Chapters on the Mathematical Art, Scroll 5}
\Unit{jiuzhang-022.11}{22.11}{九章算術卷五訂訛{\zhsmall 算經十書之二}休寧 戴震 東原}{Nine Chapters on the Mathematical Art, Scroll 5: Corrections of Errors [Series note: Second of the \emph{Ten Mathematical Classics}] Dai Zhen Dongyuan of Xiuning}
\Unit{jiuzhang-022.12}{22.12}{今有壍，上廣一丈六尺三寸，下廣一丈，深六尺三寸，袤十三丈二尺一寸。問積幾何？荅曰：一萬九百四十三尺八寸。{\zhsmall 此積以立方一尺者計之，餘有方尺而深八寸二分四釐五毫，實八十二萬四千五百分也。}}{Suppose there is a moat with an upper breadth of 1 zhang 6 chi 3 cun, a lower breadth of 1 zhang, a depth of 6 chi 3 cun, and a length of 13 zhang 2 chi 1 cun. Question: What is its volume? Answer: 10,943 chi 8 cun. [Dai Zhen: Reckoning this volume in 1-chi cubes leaves a 1-chi square with a depth of 8 cun 2 fen 4 li 5 hao, in fact 824,500 fen.]}
\Unit{jiuzhang-022.13}{22.13}{今有穿渠，上廣一丈八尺，下廣三尺六寸，深一丈八尺，袤五萬一千八百二十四尺。問積幾何？荅曰：一千七萬四千五百八十五尺六寸。{\zhsmall 此六寸亦方尺而深六寸，實積六百寸也。}}{Suppose there is an excavated canal with an upper breadth of 1 zhang 8 chi, a lower breadth of 3 chi 6 cun, a depth of 1 zhang 8 chi, and a length of 51,824 chi. Question: What is its volume? Answer: 10,074,585 chi 6 cun. [Dai Zhen: This 6 cun is also a 1-chi square with a depth of 6 cun, an actual volume of 600 cun.]}
\Chapter{8}{卷第六}{Volume 6. Fair Transport (\emph{junshu})}{Volume 6. Fair Transport (junshu)}{Volume 6. Fair Transport (\emph{junshu})}
\Unit{jiuzhang-023.1}{23.1}{《九章算術》卷第六{\zhsmall 《算經十書》之二}魏劉徽注。唐朝議大夫、行太史令、上輕車都尉臣李淳風等奉勅注釋。}{Nine Chapters on the Mathematical Art, Scroll 6 [Series note: Second of the \emph{Ten Mathematical Classics}] Annotated by Liu Hui of Wei. Your servant Li Chunfeng of Tang, Grand Master for Court Discussion, Acting Grand Astrologer, and Senior Commandant of Light Chariots, and his colleagues, commented on and explained it by imperial decree.}
\Unit{jiuzhang-023.2}{23.2}{均輸{\zhsmall 以御遠近勞費}}{Fair Transport [Liu Hui: To handle far and near, labor, and expense]}
\Unit{jiuzhang-023.3}{23.3}{今有均輸粟：甲縣一萬戸，行道八日；乙縣九千五百戸，行道十日；丙縣一萬二千三百五十戸，行道十三日；丁縣一萬二千二百戸，行道二十日，各到輸所。凡四縣賦當輸二十五萬斛，用車一萬乘。欲以道里遠近、戸數多少衰出之。問粟、車各幾何？荅曰：甲縣粟八萬三千一百斛，車三千三百二十四乘；乙縣粟六萬三千一百七十五斛，車二千五百二十七乘；丙縣粟六萬三千一百七十五斛，車二千五百二十七乘；丁縣粟四萬五百五十斛，車一千六百二十二乘。}{Suppose there is a fair transport of millet: County A has 10,000 households and travels on the road 8 days; County B has 9,500 households and travels on the road 10 days; County C has 12,350 households and travels on the road 13 days; County D has 12,200 households and travels on the road 20 days, each reaching the delivery place. In all, the levy of the 4 counties is to deliver 250,000 hu, using 10,000 carts. We want to have them furnish this by grades according to how far or near the road is and how many or few the households are. Question: How much millet and how many carts for each? Answer: County A, 83,100 hu of millet and 3,324 carts; County B, 63,175 hu of millet and 2,527 carts; County C, 63,175 hu of millet and 2,527 carts; County D, 40,550 hu of millet and 1,622 carts.}
\Unit{jiuzhang-023.4}{23.4}{均輸{\zhsmall 按：此均輸猶均運也。令戸率出車，以行道日數爲均，發粟爲輸。}術曰：令縣戸數各如其本行道日數而一，以爲衰。{\zhsmall 據甲行道八日，因使八戸共出一車；乙行道十日，因使十戸共出一車。計其在道，則皆戸一日出一車，故可爲均平之率也。}甲衰一百二十五，乙、丙衰各九十五，丁衰六十一，副并爲法。以賦粟車數乘未并者，各自爲實。{\zhsmall 衰分科率。}實如法得一車。{\zhsmall 各置所當出車，以其行道日數乘之，如戸數而一，得率，戸用車二百四十七分日之三十一，故謂之均。求此率以戸，當各計車之衰分也。}}{Fair transport [Liu Hui: I note: here ``fair transport'' is just like ``fair haulage.'' Households furnish carts by a rate, the number of travel days is used to make it fair, and dispatching millet is the transport.] method: Divide the number of households of each county by its own number of travel days to make the grades. [Liu Hui: Since A travels on the road 8 days, we have 8 households furnish 1 cart together. Since B travels on the road 10 days, we have 10 households furnish 1 cart together. Count their time on the road, and in all cases each household furnishes 1 cart for 1 day, so these can serve as equal and fair rates.] A's grade is 125, B's and C's grades are each 95, and D's grade is 61. Add them on the side as the divisor. Multiply those not added by the number of carts for the millet levy, each separately as a dividend. [Liu Hui: Apportioned rates of sharing by grades.] Divide the dividend by the divisor to get the number of carts. [Liu Hui: For each, set out the carts it should furnish, multiply by its number of travel days, and divide by the number of households. That gives the rate: each household uses a cart for \(\tfrac{31}{247}\) of a day {\zhsmall [this edition: \(2\tfrac{31}{47}\) days in the Siku quanshu, as the calculation gives]}, so it is called fair. To find this rate per household, you must in each case reckon with the graded share of the carts.]}
\Unit{jiuzhang-023.5}{23.5}{{\zhsmall 臣淳風等謹按：縣戸有多少之差，行道有遠近之異，欲其均等，故各令行道日數約戸爲衰。行道多者少其戸，行道少者多其戸，故各令約戸爲衰。以八日約除甲縣，得一百二十五；乙、丙各九十五；丁六十一。於今有術，副并爲所有率，未并者各爲所求率，以賦粟車數爲所有數，而今有之，各得車數。一旬除乙，十三除丙，各得九十五；二旬除丁，得六十一也。}}{[Your servant Chunfeng and his colleagues respectfully note: The counties differ in having more or fewer households, and vary in traveling farther or nearer on the road. To make them fair and equal, we have each reduce the households by the number of travel days to make the grades. Where the travel on the road is longer, we make its households fewer. Where the travel on the road is shorter, we make its households more. So we have each reduce the households to make the grades. Dividing and reducing County A by 8 days gives 125, B and C are each 95, and D is 61. In the ``Suppose there is'' method, the sum on the side is the given rate, those not added are each the sought rate, and the number of carts for the millet levy is the given number. Apply the ``Suppose there is'' method to them, and each county gets its number of carts. Dividing B by 1 ten-day period and C by 13 each gives 95. Dividing D by 2 ten-day periods gives 61.]}
\Unit{jiuzhang-023.6}{23.6}{有分者上下軰之。{\zhsmall 軰，配也。車牛人之數不可分裂，推少就多，均賦之宜。今按：甲分旣少，宜從於乙，滿法除之，有餘從丙；丁分又少，亦宜就丙，除之適盡。加乙、丙各一，上下軰益，以少從多也。}以二十五斛乘車數，卽粟數。}{When there are fractional parts, group them up and down. [Liu Hui: ``To group'' means to match. Numbers of carts, oxen, and people cannot be split apart. Shifting the smaller to join the larger is the proper way to make a levy fair. I now note: since A's part is smaller, it should go with B. When it reaches the divisor, divide it out, and the remainder goes with C. D's part is also smaller, so it too should join C, and dividing it out comes out exact. Adding 1 to each of B and C is grouping and increasing up and down, so that the smaller joins the larger.] Multiply the number of carts by 25 hu, and that is the amount of millet.}
\Unit{jiuzhang-023.7}{23.7}{今有均輸卒：甲縣一千二百人，薄塞；乙縣一千五百五十人，行道一日；丙縣一千二百八十人，行道二日；丁縣九百九十人，行道三日；戊縣一千七百五十人，行道五日。凡五縣賦輸卒一月一千二百人，欲以遠近、戸率多少衰出之。問縣各幾何？荅曰：甲縣二百二十九人；乙縣二百八十六人；丙縣二百二十八人；丁縣一百七十一人；戊縣二百八十六人。}{Suppose there is a fair transport of soldiers: County A has 1,200 people and borders the frontier; County B has 1,550 people and travels on the road 1 day; County C has 1,280 people and travels on the road 2 days; County D has 990 people and travels on the road 3 days; County E has 1,750 people and travels on the road 5 days. In all, the 5 counties are levied to transport 1,200 soldiers for 1 month, and we want to have them furnish these by grades according to how far or near they are, and how large or small their household rates are. Question: How many for each county? Answer: County A, 229 people; County B, 286 people; County C, 228 people; County D, 171 people; County E, 286 people.}
\Unit{jiuzhang-023.8}{23.8}{術曰：令縣卒各如其居所及行道日數而一，以爲衰。{\zhsmall 按：此亦以日數爲均，居所爲輸。甲無行道日，但以居所三十日爲率。言欲爲均平之率者，當使甲三十人而出一人，乙三十一人而出一人。出一人者，計役則皆一人一日，是以可爲均平之率。}甲衰四，乙衰五，丙衰四，丁衰三，戊衰五，副并爲法。以人數乘未并者，各自爲實。實如法而一。{\zhsmall 各置所當出人數，以其居所及行道日數乘之，如縣人數而一，得戸率，人役五日七分日之五。}{\zhsmall 臣淳風等謹按：爲衰，於今有術，副并爲所有率，未并者各爲所求率，以賦卒人數爲所有數。此術以别考，則意同，以廣異聞，故存之也。}}{Method: Divide each county's soldiers by its number of days at the post and on the road to make the grades. [Liu Hui: I note: here too the number of days is used to make it fair, and staying at the post is the transport. A has no travel days, and simply uses 30 days at the post as its rate. That is to say, if you want equal and fair rates, you should have A furnish 1 person out of 30 people and B furnish 1 person out of 31 people. For furnishing 1 person, count the service and in all cases it is 1 person for 1 day, so these can serve as equal and fair rates.] A's grade is 4, B's grade is 5, C's grade is 4, D's grade is 3, and E's grade is 5. Add them on the side as the divisor. Multiply those not added by the number of people, each separately as a dividend. Divide the dividend by the divisor. [Liu Hui: For each, set out the number of people it should furnish, multiply by its number of days at the post and on the road, and divide by the county's number of people. That gives the household rate: each person serves \(5\tfrac{5}{7}\) days.] [Your servant Chunfeng and his colleagues respectfully note: In making the grades, in the ``Suppose there is'' method, the sum on the side is the given rate, those not added are each the sought rate, and the number of levied soldiers is the given number. Examine this method separately, and the idea is the same. It is kept to broaden the range of differing accounts.]}
\Unit{jiuzhang-023.9}{23.9}{有分者上下軰之。{\zhsmall 軰，配也。今按：丁分最少，宜就戊除；不從乙者，丁近戊故也。滿法除之，有餘從乙。丙分又少，亦就乙除，有餘從甲，除之適盡。從甲、丙二分，其數正等，二者於乙遠近皆同，不以甲從乙者，方以下從上也。}}{When there are fractional parts, group them up and down. [Liu Hui: ``To group'' means to match. I now note: D's part is the smallest, so it should join E to be divided out. It does not go with B because D is closer to E. When it reaches the divisor, divide it out, and the remainder goes with B. C's part is also smaller, so it too joins B to be divided out, and the remainder goes with A, where dividing it out comes out exact. Even though the two parts of A and C are exactly equal in number, and both are at the same distance from B, we do not have A go with B because we are moving from below to above.]}
\Unit{jiuzhang-023.10}{23.10}{今有均賦粟：甲縣二萬五百二十戸，粟一斛二十錢，自輸其縣；乙縣一萬二千三百一十二戸，粟一斛十錢，至輸所二百里；丙縣七千一百八十二戸，粟一斛十二錢，至輸所一百五十里；丁縣一萬三千三百三十八戸，粟一斛十七錢，至輸所二百五十里；戊縣五千一百三十戸，粟一斛十三錢，至輸所一百五十里。凡五縣賦輸粟一萬斛。一車載二十五斛，與僦一里一錢。欲以縣戸賦粟，令費勞等。問縣各粟幾何？荅曰：甲縣三千五百七十一斛二千八百七十三分斛之五百一十七；乙縣二千三百八十斛二千八百七十三分斛之二千二百六十；丙縣一千三百八十八斛二千八百七十三分斛之二千二百七十六；丁縣一千七百一十九斛二千八百七十三分斛之一千三百一十三；戊縣九百三十九斛二千八百七十三分斛之二千二百五十三。}{Suppose there is a fair levy of millet: County A has 20,520 households, millet at 20 cash per hu, and delivers within its own county; County B has 12,312 households, millet at 10 cash per hu, and is 200 li from the delivery place; County C has 7,182 households, millet at 12 cash per hu, and is 150 li from the delivery place; County D has 13,338 households, millet at 17 cash per hu, and is 250 li from the delivery place; County E has 5,130 households, millet at 13 cash per hu, and is 150 li from the delivery place. In all, the 5 counties are levied to deliver 10,000 hu of millet. 1 cart carries 25 hu, and cart hire is paid at 1 cash per li. We want to levy millet according to the counties' households so that expense and labor are equal. Question: How much millet for each county? Answer: County A, \(3{,}571\tfrac{517}{2{,}873}\) hu; County B, \(2{,}380\tfrac{2{,}260}{2{,}873}\) hu; County C, \(1{,}388\tfrac{2{,}276}{2{,}873}\) hu; County D, \(1{,}719\tfrac{1{,}313}{2{,}873}\) hu; County E, \(939\tfrac{2{,}253}{2{,}873}\) hu.}
\Unit{jiuzhang-023.11}{23.11}{術曰：以一里僦價乘至輸所里，{\zhsmall 此以出錢爲均也。問者曰「一車載二十五斛，與僦一里一錢」，一錢卽一里僦價也。以乘里數者，欲知僦一車到輸所所用錢也。甲自輸其縣，則無取僦價也。}以一車二十五斛除之，{\zhsmall 欲知僦一斛所用錢。}加一斛粟價，則致一斛之費。{\zhsmall 加一斛之價於一斛僦直，卽凡餘粟取僦錢也。甲一斛之費二十，乙、丙各十八，丁二十七，戊十九也。}各以約其戸數，爲衰。{\zhsmall 言使甲二十戸共出一斛，乙、丙十八戸共出一斛，計其所費，則皆戸一錢，故可爲均賦之率也。}甲衰一千二十六，乙衰六百八十四，丙衰三百九十九，丁衰四百九十四，戊衰二百七十，副并爲法。所賦粟乘未并者，各自爲實。實如法而一。{\zhsmall 各置所當出粟，以其一斛之費乘之，如戸數而一，得率，戸出三錢二千八百七十三分錢之一千三百八十一。}}{Method: Multiply the li to the delivery place by the cart-hire price per li, [Liu Hui: Here paying out cash is used to make it fair. The questioner says, ``1 cart carries 25 hu, and cart hire is paid at 1 cash per li.'' 1 cash is the cart-hire price per li. You multiply by the number of li to find the cash spent to hire 1 cart to reach the delivery place. Since A delivers within its own county, it pays no cart-hire price.] divide by 25 hu for 1 cart, [Liu Hui: To find the cash spent on cart hire for 1 hu.] and add the price of 1 hu of millet, which gives the expense of delivering 1 hu. [Liu Hui: Adding the price of 1 hu to the cart-hire cost of 1 hu gives the total cash for the remaining millet and hiring carts. A's expense for 1 hu is 20, B's and C's are each 18, D's is 27, and E's is 19.] Use each to reduce its number of households to make the grades. [Liu Hui: That is to say, have 20 households of A furnish 1 hu together, and 18 households of B and of C furnish 1 hu together. Count their expense, and in all cases it is 1 cash per household, so these can serve as rates for a fair levy.] A's grade is 1,026, B's grade is 684, C's grade is 399, D's grade is 494, and E's grade is 270. Add them on the side as the divisor. Multiply those not added by the levied millet, each separately as a dividend. Divide the dividend by the divisor. [Liu Hui: For each, set out the millet it should furnish, multiply by its expense of 1 hu, and divide by the number of households. That gives the rate: each household pays out \(3\tfrac{1{,}381}{2{,}873}\) cash.]}
\Unit{jiuzhang-023.12}{23.12}{{\zhsmall 臣淳風等謹按：此以出錢爲均。問者曰「一車載二十五斛，與僦一里一錢」，一錢卽一里僦價也。以乘里數者，欲知僦一車到輸所用錢。甲自出其縣，則無取僦之價。以一車二十五斛除之者，欲知僦一斛所用錢。加一斛之價於一斛僦直，卽凡餘粟取僦錢。甲一斛之費二十，乙、丙各十八，丁二十七，戊十九。各以約其戸爲衰：甲衰一千二十六，乙衰六百八十四，丙衰三百九十九，丁衰四百九十四，戊衰二百七十。言使甲二十戸共出一斛，乙、丙十八戸共出一斛，計其所費，則皆戸一錢，故可爲均賦之率也。於今有術，副并爲所有率，未并者各爲所求率，賦粟一萬斛爲所有數。此今有、衰分之義也。}}{[Your servant Chunfeng and his colleagues respectfully note: Here paying out cash is used to make it fair. The questioner says, ``1 cart carries 25 hu, and cart hire is paid at 1 cash per li.'' 1 cash is the cart-hire price per li. We multiply by the number of li to find the cash spent to hire 1 cart to reach the delivery. Since A furnishes it from its own county, it pays no cart-hire price. We divide by 25 hu for 1 cart to find the cash spent on cart hire for 1 hu. Adding the price of 1 hu to the cart-hire cost of 1 hu gives the total cash for the remaining millet and hiring carts. A's expense for 1 hu is 20, B's and C's are each 18, D's is 27, and E's is 19. Using each to reduce its households makes the grades: A's grade is 1,026, B's grade is 684, C's grade is 399, D's grade is 494, and E's grade is 270. That is to say, have 20 households of A furnish 1 hu together, and 18 households of B and of C furnish 1 hu together. Count their expense, and in all cases it is 1 cash per household, so these can serve as rates for a fair levy. In the ``Suppose there is'' method, the sum on the side is the given rate, those not added are each the sought rate, and the 10,000 hu of levied millet is the given number. This is the principle of ``Suppose there is'' and sharing by grades.]}
\Unit{jiuzhang-023.13}{23.13}{{\zhsmall 計經賦之率，旣有戸算之率，亦有遠近貴賤之率。此二率者，各自相與通。通則甲二十，乙十二，丙七，丁十三，戊五。一斛之費爲之錢率。錢率約戸率者，則錢爲母，戸爲子。子不齊，令母互乘爲齊，卽衰也。若其不然，以一斛之費約戸數取衰，竝有分，當通分内子約之，於算甚䌓。此一章皆相與通功共率，畧相依似。以上二率、下一率亦可放此，從其簡易而已。又以分言之，使甲一戸出二十分斛之一，乙一戸出十八分斛之一，各以戸數乘之，亦可得一縣凡所當輸，俱爲衰也。乘之者，乘其子，母報除之。以此觀之，則以一斛之費約戸數者，其意不異矣。然則可置一斛之費而反衰之，約戸以乘戸率爲衰也。合分注曰：「母除爲率，率乘子爲齊。」反衰注曰：「先同其母，各以分母約其子，爲反衰。」以施其率，爲算旣約，且不妨處下也。}}{[Li Chunfeng: In reckoning the rates of a regular levy, there are both rates of households and tax units and rates of far and near and of dear and cheap. In each of these two sets of rates, the terms pass into one another on their own. When they pass into one another, A is 20, B is 12, C is 7, D is 13, and E is 5. The expense of 1 hu serves as their cash rate. When the cash rate reduces the household rate, the cash is the denominator and the households are the numerator. When the numerators are not in step, cross-multiply by the denominators to bring them into step, and those are the grades. Otherwise, if you reduce the household numbers by the expense of 1 hu to get the grades and they all have fractional parts, you have to convert into parts, add in the numerators, and reduce them, which is very cumbersome to calculate. This whole chapter in all cases lets the labors pass into one another and share common rates, all roughly alike. The two rates above and the one rate below can also follow this model, just taking what is short and easy. Again, put it in terms of fractions. Have 1 household of A furnish \(\tfrac{1}{20}\) hu and 1 household of B furnish \(\tfrac{1}{18}\) hu, and multiply each by the number of households. That also gives the total each county should deliver, and all alike serve as grades. To multiply it means multiplying its numerator and dividing in return by the denominator. Seen this way, reducing the number of households by the expense of 1 hu is no different in principle. So you can set out the expense of 1 hu and form reversed grades from it, reduce the households, and multiply by the household rates to make the grades. The commentary on combining fractions says, ``Divide by the denominator to get the rate. Multiply the numerator by the rate to bring it into step.'' The commentary on reversed grades says, ``First make their denominators the same, and in each case reduce the numerator by its denominator to form the reversed grades.'' Apply this to their rates, and the calculation is both short and does not get in the way of standing below.]}
\Unit{jiuzhang-024.1}{24.1}{今有均賦粟：甲縣四萬二千算，粟一斛二十，傭價一日一錢，自輸其縣；乙縣三萬四千二百七十二算，粟一斛十八，傭價一日十錢，到輸所七十里；丙縣一萬九千三百二十八算，粟一斛十六，傭價一日五錢，到輸所一百四十里；丁縣一萬七千七百算，粟一斛十四，傭價一日五錢，到輸所一百七十五里；戊縣二萬三千四十算，粟一斛十二，傭價一日五錢，到輸所二百一十里；已縣一萬九千一百三十六算，粟一斛一十，傭價一日五錢，到輸所二百八十里。凡六縣賦粟六萬斛，皆輸甲縣。六人共車，車載二十五斛，重車日行五十里，空車日行七十里，載輸之間各一日。粟有貴賤，傭各别價，以算出錢，令費勞等。問縣各粟幾何？荅曰：甲縣一萬八千九百四十七斛一百三十三分斛之四十九；乙縣一萬八百二十七斛一百三十三分斛之九；丙縣七千二百一十八斛一百三十三分斛之六；丁縣六千七百六十六斛一百三十三分斛之一百二十二；戊縣九千二十二斛一百三十三分斛之七十四；己縣七千二百一十八斛一百三十三分斛之六。}{Suppose there is a fair levy of millet: County A has 42,000 tax units, millet at 20 per hu, a wage of 1 cash per day, and delivers within its own county; County B has 34,272 tax units, millet at 18 per hu, a wage of 10 cash per day, and is 70 li from the delivery place; County C has 19,328 tax units, millet at 16 per hu, a wage of 5 cash per day, and is 140 li from the delivery place; County D has 17,700 tax units, millet at 14 per hu, a wage of 5 cash per day, and is 175 li from the delivery place; County E has 23,040 tax units, millet at 12 per hu, a wage of 5 cash per day, and is 210 li from the delivery place; County F has 19,136 tax units, millet at 10 per hu, a wage of 5 cash per day, and is 280 li from the delivery place. In all, the 6 counties are levied 60,000 hu of millet, all delivered to County A. 6 people share a cart, a cart carries 25 hu, a loaded cart travels 50 li a day, an empty cart travels 70 li a day, and there is 1 day each for loading and unloading. Millet is dear or cheap, and hired labor has a separate price in each place; paying out cash by tax units, make expense and labor equal. Question: How much millet for each county? Answer: County A, \(18{,}947\tfrac{49}{133}\) hu; County B, \(10{,}827\tfrac{9}{133}\) hu; County C, \(7{,}218\tfrac{6}{133}\) hu; County D, \(6{,}766\tfrac{122}{133}\) hu; County E, \(9{,}022\tfrac{74}{133}\) hu; County F, \(7{,}218\tfrac{6}{133}\) hu.}
\Unit{jiuzhang-024.2}{24.2}{術曰：以車程行空、重相乘爲法，并空、重以乘道里，各自爲實，實如法得一日。{\zhsmall 臣淳風等謹按：此術重往空還，一輸再行道也。置空行一里用七十分日之一，重行一里用五十分日之一，齊而同之，空、重行一里之路，往返用一百七十五分日之六。定言之者，一百七十五里之路，往返用六日也。故并空、重者，齊其子也；空、重相乘者，同其母也。於今有術，至輸所里爲所有數，六爲所求率，齊一百七十五爲所有率，而今有之，卽各得輸所用日也。}}{Method: Multiply together the cart's norms of travel empty and loaded as the divisor. Add empty and loaded and multiply by the road distance in li, each separately as a dividend. Divide the dividend by the divisor to get the number of days. [Your servant Chunfeng and his colleagues respectfully note: In this method, you go loaded and return empty, so a single delivery travels the road twice. Set out that traveling 1 li empty takes \(\tfrac{1}{70}\) of a day and traveling 1 li loaded takes \(\tfrac{1}{50}\) of a day. Bring them into step and make them the same, and a 1-li road traveled empty and loaded takes \(\tfrac{6}{175}\) of a day going and returning. Put in definite terms, a road of 175 li takes 6 days going and returning. So adding empty and loaded brings their numerators into step, and multiplying empty and loaded together makes their denominators the same. In the ``Suppose there is'' method, the li to the delivery place is the given number, 6 is the sought rate, and the brought-into-step 175 is the given rate. Apply the ``Suppose there is'' method to them, and each gets the days spent in delivery.]}
\Unit{jiuzhang-024.3}{24.3}{加載輸各一日，{\zhsmall 欲得幾日也。}而以六人乘之，{\zhsmall 欲知致一車用人也。}又以傭價乘之，{\zhsmall 欲知致車人傭直幾錢。}以二十五斛除之，{\zhsmall 欲知致一斛之傭直也。}加一斛粟價，卽致一斛之費。{\zhsmall 加一斛之價於致一斛之傭直，卽凡輸一斛餘粟取傭所用錢。}各以約其算數爲衰。{\zhsmall 今按：甲衰四十二，乙衰二十四，丙衰十六，丁衰十五，戊衰二十，已衰十六。於今有術，副并爲所有率，未并者各自爲所求率，所賦粟爲所有數，此今有衰分之義也。}副并爲法，以所賦粟乘未并者，各自爲實，實如法得一斛。{\zhsmall 各置所當出粟，以其一斛之費乘之，如算數而一，得率，算出九錢一百三十三分錢之三。又載輸之間各一日者，卽二日也。}}{Add 1 day each for loading and unloading, [Liu Hui: To get how many days it takes.] and multiply by 6 people, [Liu Hui: To find how many people are used to deliver 1 cart.] then multiply by the wage, [Liu Hui: To find how many cash the wage cost is for the people delivering a cart.] and divide by 25 hu. [Liu Hui: To find the wage cost of delivering 1 hu.] Add the price of 1 hu of millet, and that is the expense of delivering 1 hu. [Liu Hui: Adding the price of 1 hu to the wage cost of delivering 1 hu gives the total cash spent to deliver 1 hu, for the remaining millet and hiring labor.] Use each to reduce its number of tax units to make the grades. [Liu Hui: I now note: A's grade is 42, B's grade is 24, C's grade is 16, D's grade is 15, E's grade is 20, and F's grade is 16. In the ``Suppose there is'' method, the sum on the side is the given rate, those not added are each separately the sought rate, and the levied millet is the given number. This is the principle of ``Suppose there is'' and sharing by grades.] Add them on the side as the divisor. Multiply those not added by the levied millet, each separately as a dividend. Divide the dividend by the divisor to get the number of hu. [Liu Hui: For each, set out the millet it should furnish, multiply by its expense of 1 hu, and divide by the number of tax units. That gives the rate: each tax unit pays out \(9\tfrac{3}{133}\) cash. Also, ``1 day each for loading and unloading'' means 2 days.]}
\Unit{jiuzhang-024.4}{24.4}{今有粟七斗，三人分舂之，一人爲糲米，一人爲粺米，一人爲糳米，令米數等。問取粟爲米各幾何？荅曰：糲米取粟二斗一百二十一分斗之一十；粺米取粟二斗一百二十一分斗之三十八；糳米取粟二斗一百二十一分斗之七十三；爲米各一斗六百五分斗之一百五十一。}{Suppose there are 7 dou of millet, which 3 people divide to pound: 1 person makes coarse hulled grain, 1 person makes fine hulled grain, and 1 person makes polished hulled grain, making the amounts of hulled grain equal. Question: How much millet does each take and how much hulled grain does each make? Answer: Coarse hulled grain takes \(2\tfrac{10}{121}\) dou of millet; fine hulled grain takes \(2\tfrac{38}{121}\) dou of millet; polished hulled grain takes \(2\tfrac{73}{121}\) dou of millet; each makes \(1\tfrac{151}{605}\) dou of hulled grain.}
\Unit{jiuzhang-024.5}{24.5}{術曰：列置糲米三十，粺米二十七，糳米二十四，而反衰之。{\zhsmall 此先約三率：糲爲十，粺爲九，糳爲八。欲令米等者，其取粟糲率十分之一，粺率九分之一，糳率八分之一，當齊其子，故曰反衰也。臣淳風等謹按：米有精麤之異，有多少之差。據率，粺、糳少而糲多；用粟，則粺、糳多而糲少。米若依本率之分，粟當倍率，故今反衰之，使精取多而麤得少。}副并爲法，以七斗乘未并者，各自爲取粟實，實如法得一斗。{\zhsmall 於今有術，副并爲所有率，未并者各爲所求率，粟七斗爲所有數，而今有之，故各得取粟也。}若求米等者，以本率各乘定所取粟爲實，以粟率五十爲法，實如法得一斗。{\zhsmall 若徑求爲米等數者，置糲米三用粟五，粺米二十七用粟五十，糳米十二用粟二十五，齊其粟，同其米，并齊爲法，以七斗乘同爲實，所得卽爲米斗數。}}{Method: Set out coarse hulled grain 30, fine hulled grain 27, and polished hulled grain 24, and form reversed grades from them. [Liu Hui: Here you first reduce the three rates: coarse becomes 10, fine becomes 9, and polished becomes 8. To make the hulled grain equal, the rates of millet taken are \(\tfrac{1}{10}\) for coarse, \(\tfrac{1}{9}\) for fine, and \(\tfrac{1}{8}\) for polished. You have to bring their numerators into step, so it says to form reversed grades from them. Your servant Chunfeng and his colleagues respectfully note: Hulled grain differs in being fine or coarse, and varies in being more or less. By the rates, fine and polished are less while coarse is more. In millet used, fine and polished take more while coarse takes less. If the hulled grain follows the shares of the base rates, the millet must go opposite to the rates, so here we form reversed grades from them, making the finer take more and the coarser get less.] Add them on the side as the divisor. Multiply those not added by 7 dou, each separately as the dividend for millet taken. Divide the dividend by the divisor to get the number of dou. [Liu Hui: In the ``Suppose there is'' method, the sum on the side is the given rate, those not added are each the sought rate, and the 7 dou of millet is the given number. Apply the ``Suppose there is'' method to them, and so each gets the millet it takes.] If you want the equal amount of hulled grain, for each multiply its base rate by the fixed amount of millet taken as the dividend, take the millet rate 50 as the divisor, and divide the dividend by the divisor to get the number of dou. [Liu Hui: If you want to find the equal amount of hulled grain made directly, set out that 3 of coarse hulled grain uses 5 of millet, 27 of fine hulled grain uses 50 of millet, and 12 of polished hulled grain uses 25 of millet. Bring their millet into step and make their hulled grain the same. Add the brought-into-step quantities as the divisor, and multiply the made-the-same quantity by 7 dou as the dividend. The result is the number of dou of hulled grain.]}
\Unit{jiuzhang-024.6}{24.6}{今有人當稟粟二斛，倉無粟，欲與米一、菽二以當所稟粟。問各幾何？荅曰：米五斗一升七分升之三；菽一斛二升七分升之六。}{Suppose someone is due a ration of 2 hu of millet, but the granary has no millet, so we want to give 1 of hulled grain and 2 of soybeans to match the millet ration. Question: How much of each? Answer: Hulled grain, 5 dou \(1\tfrac{3}{7}\) sheng; soybeans, 1 hu \(2\tfrac{6}{7}\) sheng.}
\Unit{jiuzhang-024.7}{24.7}{術曰：置米一、菽二，求爲粟之數，并之得三九分之八，以爲法。亦置米一、菽二，而以粟二斛乘之，各自爲實，實如法得一斛。{\zhsmall 臣淳風等謹按：置粟率五乘米一，米率三除之，得一三分之二，卽是米一之粟也；粟率十以乘菽二，菽率九除之，得二九分之二，卽是菽二之粟也。并全得三，齊子并之得二十四，同母得二十七，約之得九分之八，故云并之得三九分之八。米一、菽二當粟三九分之八，此其粟率也。於今有術，米一、菽二皆爲所求率，當粟三九分之八爲所有率，粟二斛爲所有數。凡言率者當相與通之，則爲米九、菽十八當粟三十五也。亦有置米一、菽二，求其爲粟之率，以爲列衰，副并爲法，以粟乘列衰爲實，所得卽米一、菽二所求粟也。以米、菽本率而今有之，卽合所問。}}{Method: Set out 1 of hulled grain and 2 of soybeans, find their amounts in millet, and add them to get \(3\tfrac{8}{9}\) as the divisor. Also set out 1 of hulled grain and 2 of soybeans, and multiply them by 2 hu of millet, each separately as a dividend. Divide the dividend by the divisor to get the number of hu. [Your servant Chunfeng and his colleagues respectfully note: Set out the millet rate 5, multiply 1 of hulled grain by it, and divide by the hulled-grain rate 3 to get \(1\tfrac{2}{3}\). That is the millet for 1 of hulled grain. Multiply 2 of soybeans by the millet rate 10 and divide by the soybean rate 9 to get \(2\tfrac{2}{9}\). That is the millet for 2 of soybeans. Adding the whole numbers gives 3. Bringing the numerators into step and adding them gives 24, making the denominators the same gives 27, and reducing gives \(\tfrac{8}{9}\), so it says adding them gives \(3\tfrac{8}{9}\). 1 of hulled grain and 2 of soybeans match \(3\tfrac{8}{9}\) of millet. That is their millet rate. In the ``Suppose there is'' method, 1 of hulled grain and 2 of soybeans are both sought rates, the matching \(3\tfrac{8}{9}\) of millet is the given rate, and 2 hu of millet is the given number. In every case when speaking of rates, we should make them pass into one another, which makes 9 of hulled grain and 18 of soybeans match 35 of millet. You can also set out 1 of hulled grain and 2 of soybeans, find their rates in millet to make the row of grades, add them on the side as the divisor, and multiply the row of grades by the millet as the dividends. The results are the millet sought for 1 of hulled grain and 2 of soybeans. Apply the ``Suppose there is'' method to them with the base rates of hulled grain and soybeans, and it matches what was asked.]}
\Unit{jiuzhang-025.1}{25.1}{今有取傭負鹽二斛，行一百里，與錢四十。今負鹽一斛七斗三升少半升，行八十里，問與錢幾何？荅曰：二十七錢十五分錢之十一。}{Suppose someone is hired to carry 2 hu of salt for 100 li and is given 40 cash. Now he carries 1 hu 7 dou \(3\tfrac{1}{3}\) sheng of salt for 80 li. Question: How much cash is given? Answer: \(27\tfrac{11}{15}\) cash.}
\Unit{jiuzhang-025.2}{25.2}{術曰：置鹽二斛升數，以一百里乘之，爲法。{\zhsmall 按：此術以負鹽二斛升數乘所行一百里，得二萬里，是爲負鹽一升行二萬里，得錢四十，於今有術爲所有率。升數乘所行里爲法，於今有術爲所有數也。}以四十錢乘今負鹽升數，又以八十里乘之，爲實。實如法得一錢。{\zhsmall 以今負鹽升數乘所行里，今負鹽一升凡所行里也。於今有術，以所有四十錢爲所求率也。《衰分》章「貸人千錢」與此同。}}{Method: Set out the number of sheng in 2 hu of salt and multiply it by 100 li as the divisor. [Liu Hui: I note: this method multiplies the number of sheng in 2 hu of salt carried by the 100 li traveled to get 20,000 li. That is carrying 1 sheng of salt for 20,000 li and getting 40 cash, which in the ``Suppose there is'' method is the given rate. Multiplying the number of sheng by the li traveled makes the divisor, which in the ``Suppose there is'' method is the given number.] Multiply the number of sheng of salt carried now by 40 cash, and then multiply by 80 li as the dividend. Divide the dividend by the divisor to get the amount in cash. [Liu Hui: Multiply the number of sheng of salt carried now by the li traveled, and that is the total li traveled carrying 1 sheng of salt now. In the ``Suppose there is'' method, you take the given 40 cash as the sought rate. ``Lending someone 1,000 cash'' in the Sharing by Grades chapter is the same as this.]}
\Unit{jiuzhang-025.3}{25.3}{今有負籠重一石一十七斤，行七十六步，五十返。今負籠重一石，行百步，問返幾何？荅曰：五十七返二千六百三分返之一千六百二十九。}{Suppose someone carries a basket weighing 1 dan 17 jin, walking 76 bu for 50 round trips. Now he carries a basket weighing 1 dan, walking 100 bu. Question: How many round trips? Answer: \(57\tfrac{1{,}629}{2{,}603}\) round trips.}
\Unit{jiuzhang-025.4}{25.4}{術曰：以故所行步數乘故籠重斤數，爲法。{\zhsmall 此法謂負一斤一返所行之積步也。}今籠重斤數乘今步，又以返數乘之，爲實。實如法得一返。{\zhsmall 按：此法，負一斤一返所行之積步；此實者，一斤一日所行之積步。故以一返之課除終日之程，卽是返數也。}}{Method: Multiply the former number of bu traveled by the weight in jin of the former basket as the divisor. [Liu Hui: This divisor means the accumulated bu traveled in 1 round trip carrying 1 jin.] Multiply the weight in jin of the present basket by the present bu, and then multiply by the number of round trips as the dividend. Divide the dividend by the divisor to get the number of round trips. [Liu Hui: I note: this divisor is the accumulated bu traveled in 1 round trip carrying 1 jin, and this dividend is the accumulated bu traveled in 1 day carrying 1 jin. So dividing the full day's norm by the task of 1 round trip gives the number of round trips.]}
\Unit{jiuzhang-025.5}{25.5}{{\zhsmall 臣淳風等謹按：此術所行步多者得返少，所行步少者得返多。然則所行者，今返率也。故令所得返乘今返之率爲實，而以故返之率爲法，今有術也。按：此負籠又有輕重，於是爲術者因令重者得返少，輕者得返多，故又因其率以乘法實者，重今有之義也。然此意非也。按：此籠雖輕而行有限，籠過重則人力遺。力有遺而術無窮，人行有限而籠輕重不等，使其有限之力隨彼無窮之變，故知此術率乖理也。若故所行有空行返數，設以問者，當因其所負以爲返率，則今返之數可得而知也。假令空行一日六十里，負重一斛行四十里，減重一斗進二里半，負重三斗以下與空行同。今負籠重六斗，往還行一百步，問返幾何？荅曰：一百五十返。術曰：置重行率，加十里，以里法通之，爲實；以一返之步爲法。實如法而一，卽得也。}}{[Your servant Chunfeng and his colleagues respectfully note: In this method, someone who travels more bu gets fewer round trips, and someone who travels fewer bu gets more round trips. Then the bu traveled are the rate for the present round trips. So multiplying the round trips found by the rate for the present round trips as the dividend, and taking the rate for the former round trips as the divisor, is the ``Suppose there is'' method. Note: Here carrying the basket also involves heavy and light loads, so the maker of the method makes the heavier get fewer round trips and the lighter get more round trips. That is why multiplying divisor and dividend by their rates as well is the principle of the repeated ``Suppose there is.'' Yet this idea is wrong. Note: Even though the basket may be light, walking has a limit. When the basket is too heavy, a person's strength falls short. Strength can fall short, yet the method has no bound. A person's walking has a limit, while baskets are not equal in being heavy or light. Making that limited strength follow an unbounded change is how we know that the rates of this method go against reason. If in the former walking there is a number of round trips walking empty, and you set up a question from it, you should base the rate of round trips on what is carried, and then you can know the present number of round trips. Suppose walking empty is 60 li a day, carrying a load of 1 hu is 40 li, reducing the load by 1 dou gains \(2\tfrac{1}{2}\) li, and carrying a load of 3 dou or less is the same as walking empty. Now someone carries a basket weighing 6 dou, walking 100 bu going and returning. Question: How many round trips? Answer: 150 round trips. Method: Set out the rate for walking loaded, add 10 li, and convert it by the li divisor as the dividend. Take the bu of 1 round trip as the divisor. Divide the dividend by the divisor, and you get the answer.]}
\Unit{jiuzhang-025.6}{25.6}{今有程傳委輸，空車日行七十里，重車日行五十里。今載太倉粟輸上林，五日三返。問太倉去上林幾何？荅曰：四十八里十八分里之十一。}{Suppose there is regulated relay transport of supplies: an empty cart travels 70 li a day, and a loaded cart travels 50 li a day. Now millet from the Great Granary is loaded and transported to Shanglin, with 3 round trips in 5 days. Question: How far is the Great Granary from Shanglin? Answer: \(48\tfrac{11}{18}\) li.}
\Unit{jiuzhang-025.7}{25.7}{術曰：并空重里數，以三返乘之，爲法。令空重相乘，又以五日乘之，爲實。實如法得一里。{\zhsmall 此亦如上術。率：一百七十五里之路，往返用六日也。於今有術，則五日爲所有數，一百七十五里爲所求率，六日爲所有率。以此所得，則三返之路。今求一返，當以三約之，因令乘法而并除也。爲術亦可各置空重行一里用日之率，以爲列衰，副并爲法。以五日乘列衰爲實。實如法，所得卽各空重行日數也。各以一日所行以乘，爲凡日所行。三返約之，爲上林去太倉之數。}}{Method: Add the numbers of li for empty and loaded, and multiply by the 3 round trips as the divisor. Multiply empty and loaded together, and multiply again by the 5 days as the dividend. Divide the dividend by the divisor to get the result in li. [Liu Hui: This is also like the method above. As a rate, a road of 175 li takes 6 days going and returning. In the ``Suppose there is'' method, 5 days is the given number, 175 li is the sought rate, and 6 days is the given rate. What you get from this is the road for 3 round trips. Now we are looking for 1 round trip, so we should reduce it by 3. That is why we have it multiply the divisor and divide in one step. To make a method, you can also set out separately the rates of days used to travel 1 li empty and loaded as the row of grades, and add them on the side as the divisor. Multiply the row of grades by the 5 days as the dividends. Divide the dividends by the divisor, and what you get is the number of days traveled empty and loaded, each on its own. Multiply each by the distance traveled in 1 day to get what is traveled over all the days. Reduce this by the 3 round trips to get how far Shanglin is from the Great Granary.]}
\Unit{jiuzhang-025.8}{25.8}{{\zhsmall 臣淳風等謹按：此術重往空還，一輸再還道。置空行一里用七十分日之一，重行一里用五十分日之一。齊而同之，空重行一里之路，往返用一百七十五分日之六。定言之者，一百七十五里之路，往返用六日。故并空重者，并齊也；空重相乘者，同其母也。於今有術，五日爲所有數，一百七十五爲所求率，六爲所有率。以此所得，則三返之路。今求一返者，當以三約之，故令乘法而并除，亦當約之也。}}{[Your servant Chunfeng and his colleagues respectfully note: In this method, the cart goes loaded and returns empty, so one delivery covers the road twice. Set out that traveling 1 li empty takes \(\tfrac{1}{70}\) of a day, and traveling 1 li loaded takes \(\tfrac{1}{50}\) of a day. Bring them into step and make them the same: going and returning empty and loaded over a road of 1 li takes \(\tfrac{6}{175}\) of a day. Put in fixed terms, a road of 175 li takes 6 days going and returning. So adding empty and loaded adds what has been brought into step, and multiplying empty and loaded together makes their denominators the same. In the ``Suppose there is'' method, 5 days is the given number, 175 is the sought rate, and 6 is the given rate. What you get from this is the road for 3 round trips. Now, since we are looking for 1 round trip, we should reduce it by 3. So we have it multiply the divisor and divide in one step, and we should reduce the result as well.]}
\Unit{jiuzhang-025.9}{25.9}{今有絡絲一斤爲練絲十二兩，練絲一斤爲靑絲一斤十二銖。今有靑絲一斤，問本絡絲幾何？荅曰：一斤四兩十六銖三十三分銖之十六。}{Suppose there is 1 jin of reeled silk that makes 12 liang of refined silk, and 1 jin of refined silk that makes 1 jin 12 zhu of blue silk. Now there is 1 jin of blue silk. Question: How much reeled silk was there originally? Answer: 1 jin 4 liang \(16\tfrac{16}{33}\) zhu.}
\Unit{jiuzhang-025.10}{25.10}{術曰：以練絲十二兩乘靑絲一斤十二銖，爲法。以靑絲一斤銖數乘練絲一斤兩數，又以絡絲一斤乘之，爲實。實如法得一斤。}{Method: Multiply the 12 liang of refined silk by the 1 jin 12 zhu of blue silk as the divisor. Multiply the number of zhu in 1 jin of blue silk by the number of liang in 1 jin of refined silk, and multiply again by the 1 jin of reeled silk as the dividend. Divide the dividend by the divisor to get the result in jin.}
\Unit{jiuzhang-025.11}{25.11}{{\zhsmall 按：練絲一斤爲靑絲一斤十二銖，此練率三百八十四，靑率三百九十六也。又絡絲一斤爲練絲十二兩，此絡率十六，練率十二也。置今有靑絲一斤，以練率三百八十四乘之，爲實，實如靑絲率三百九十六而一，所得，靑絲一斤練絲之數也。又以絡率十六乘之，所得爲實，以練率十二爲法，所得卽練絲用絡絲之數也。是謂重今有也。雖各有率，不用中間，故令後實乘前實，後法乘前法，而并除也。故以練絲兩數爲實，靑絲銖數爲法。}}{[Liu Hui: I note: 1 jin of refined silk makes 1 jin 12 zhu of blue silk. Here the refined rate is 384 and the blue rate is 396. Again, 1 jin of reeled silk makes 12 liang of refined silk. Here the reeled rate is 16 and the refined rate is 12. Set out the 1 jin of blue silk we now have, multiply it by the refined rate 384 as the dividend, and divide the dividend by 396, the rate for blue silk. What you get is the amount of refined silk for 1 jin of blue silk. Multiply it again by the reeled rate 16 to make the dividend, and take the refined rate 12 as the divisor. What you get is the amount of reeled silk used for the refined silk. This is called the repeated ``Suppose there is''. Although each has its own rate, we do not use the middle result. So we have the later dividend multiply the earlier dividend and the later divisor multiply the earlier divisor, and divide in one step. That is why we take the number of liang of refined silk as the dividend and the number of zhu of blue silk as the divisor.]}
\Unit{jiuzhang-025.12}{25.12}{{\zhsmall 一曰：又置絡絲一斤兩數與練絲十二兩，約之，絡得四，練得三，此其相與之率。又置練絲一斤銖數與靑絲一斤十二銖，約之，練得三十二，靑得三十三，亦其相與之率。齊其靑絲、絡絲，同其二練，絡得一百二十八，靑得九十九，練得九十六，卽三率悉通矣。今有練絲一斤爲所有數，絡絲一百二十八爲所求率，靑絲九十九爲所有率。爲率之意猶此，但不先約諸率耳。凡率錯互不通者，皆積齊同用之。放此，雖四五轉不異也。言同其二練者，以明三率之相與通耳，於術無以異也。}}{[Liu Hui: Another explanation: Again, set out the number of liang in 1 jin of reeled silk and the 12 liang of refined silk. Reduce them, and reeled gets 4 and refined gets 3. These are their rates relative to one another. Again, set out the number of zhu in 1 jin of refined silk and the 1 jin 12 zhu of blue silk. Reduce them, and refined gets 32 and blue gets 33. These too are their rates relative to one another. Bring the blue silk and reeled silk into step and make the two refined silks the same. Reeled gets 128, blue gets 99, and refined gets 96, and now all three rates pass into one another. The 1 jin of refined silk we now have {\zhsmall [this edition: the blue silk of the question]} is the given number, 128 for reeled silk is the sought rate, and 99 for blue silk is the given rate. The idea in forming the rates is just this, only we do not reduce the various rates beforehand. In every case where rates interlock and do not pass into one another, we handle them all by repeating bringing into step and making the same over and over. Follow this, and even four or five conversions are no different. Speaking of making the two refined silks the same only makes clear that the three rates pass into one another. In the method there is no difference.]}
\Unit{jiuzhang-025.13}{25.13}{{\zhsmall 又一術：今有靑絲一斤銖數乘練絲一斤兩數，爲實，以靑絲一斤十二銖爲法，所得卽用練絲兩數。以絡絲一斤乘所得，爲實，以練絲十二兩爲法，所得卽用絡絲斤數也。}}{[Liu Hui: Another method: Multiply the number of zhu in the 1 jin of blue silk we now have by the number of liang in 1 jin of refined silk as the dividend, and take the 1 jin 12 zhu of blue silk as the divisor. What you get is the number of liang of refined silk used. Multiply what you get by the 1 jin of reeled silk as the dividend, and take the 12 liang of refined silk as the divisor. What you get is the number of jin of reeled silk used.]}
\Unit{jiuzhang-026.1}{26.1}{今有惡粟二十斗，舂之，得糲米九斗。今欲求粺米十斗，問惡粟幾何？荅曰：二十四斗六升八十一分升之七十四。}{Suppose there are 20 dou of inferior millet, and pounding it gives 9 dou of coarse hulled grain. Now we want to get 10 dou of fine hulled grain. Question: How much inferior millet does it take? Answer: 24 dou \(6\tfrac{74}{81}\) sheng.}
\Unit{jiuzhang-026.2}{26.2}{術曰：置糲米九斗，以九乘之，爲法。亦置粺米十斗，以十乘之，又以惡粟二十斗乘之，爲實。實如法得一斗。{\zhsmall 按：此術置今有求粺米十斗，以糲米率十乘之，如糲率九而一，卽糲亦化爲惡粟矣。此亦重今有之義。爲術之意猶絡絲也。雖各有率，不問中間，故令後實乘前實，後法乘前法，而并除之也。}}{Method: Set out the 9 dou of coarse hulled grain and multiply it by 9 as the divisor. Also set out the 10 dou of fine hulled grain, multiply it by 10, and multiply again by the 20 dou of inferior millet as the dividend. Divide the dividend by the divisor to get the result in dou. [Liu Hui: I note: In this method, set out the 10 dou of fine hulled grain we now want, multiply it by 10, the rate for coarse hulled grain, and divide by the coarse rate 9 {\zhsmall [this edition: 9 is the rate of the fine hulled grain]}. Then the coarse hulled grain too turns into inferior millet {\zhsmall [this edition: for this it is still to be multiplied by 20 and divided by 9]}. This is also the principle of the repeated ``Suppose there is''. The idea in forming the method is just like that of reeled silk. Although each has its own rate, we do not ask about the middle step. So we have the later dividend multiply the earlier dividend and the later divisor multiply the earlier divisor, and divide in one step.]}
\Unit{jiuzhang-026.3}{26.3}{今有善行者行一百步，不善行者行六十步。今不善行者先行一百步，善行者追之，問幾何步及之？荅曰：二百五十步。}{Suppose there is a fast walker who walks 100 bu while a slow walker walks 60 bu. Now the slow walker starts 100 bu ahead, and the fast walker chases after him. Question: In how many bu will he catch up to him? Answer: 250 bu.}
\Unit{jiuzhang-026.4}{26.4}{術曰：置善行者一百步，減不善行者六十步，餘四十步，以爲法。以善行者之一百步乘不善行者先行一百步，爲實。實如法得一步。{\zhsmall 按：此術以六十步減一百步，餘四十步，卽不善行者先行率也。善行者行一百步，追及率。約之，追及率得五，先行率得二。於今有術，不善行者先行一百步爲所有數，五爲所求率，二爲所有率，而今有之，得追及步也。}}{Method: Set out the fast walker's 100 bu and subtract the slow walker's 60 bu. The remainder, 40 bu, serves as the divisor. Multiply the fast walker's 100 bu by the 100 bu the slow walker started ahead as the dividend. Divide the dividend by the divisor to get the result in bu. [Liu Hui: I note: In this method, subtract 60 bu from 100 bu, and the 40 bu left is the slow walker's head-start rate. The 100 bu the fast walker walks is the catch-up rate. Reduce them, and the catch-up rate gets 5 and the head-start rate gets 2. In the ``Suppose there is'' method, the 100 bu the slow walker started ahead is the given number, 5 is the sought rate, and 2 is the given rate. Apply the ``Suppose there is'' method to it, and you get the bu to catch up.]}
\Unit{jiuzhang-026.5}{26.5}{今有不善行者先行十里，善行者追之一百里，先至不善行者二十里。問善行者幾何里及之？荅曰：三十三里少半里。}{Suppose there is a slow walker who starts 10 li ahead, and a fast walker who chases after him for 100 li and gets 20 li ahead of the slow walker. Question: After how many li did the fast walker catch up to him? Answer: \(33\tfrac{1}{3}\) li.}
\Unit{jiuzhang-026.6}{26.6}{術曰：置不善行者先行十里，以善行者先至二十里增之，以爲法。以不善行者先行十里乘善行者一百里，爲實。實如法得一里。{\zhsmall 按：此術不善行者旣先行十里，後不及二十里，并之，得三十里也，謂之先行率。善行者一百里爲追及率。約之，先行率得三，三爲所有率，而今有之，卽得也。其意如上術。}}{Method: Set out the 10 li the slow walker started ahead and increase it by the 20 li the fast walker got ahead, as the divisor. Multiply the 10 li the slow walker started ahead by the fast walker's 100 li as the dividend. Divide the dividend by the divisor to get the result in li. [Liu Hui: I note: In this method, the slow walker first started 10 li ahead and afterward fell short by 20 li. Add them to get 30 li, and call this the head-start rate. The fast walker's 100 li is the catch-up rate. Reduce them, and the head-start rate gets 3, and 3 is the given rate. Apply the ``Suppose there is'' method to it, and you get the answer. Its idea is like the method above.]}
\Unit{jiuzhang-026.7}{26.7}{今有兔先走一百步，犬追之二百五十步，不及三十步而止。問犬不止，復行幾何步及之？荅曰：一百七步七分步之一。}{Suppose there is a hare that runs 100 bu ahead, and a dog chases it for 250 bu and stops 30 bu short. Question: If the dog does not stop, how many more bu must it run to catch up to it? Answer: \(107\tfrac{1}{7}\) bu.}
\Unit{jiuzhang-026.8}{26.8}{術曰：置兔先走一百步，以犬走不及三十步減之，餘爲法。以不及三十步乘犬追步數，爲實。實如法得一步。{\zhsmall 按：此術以不及三十步減先走一百步，餘七十步，爲兔先走率。犬行二百五十步爲追及率。約之，先走率得七，追及率得二十五。於今有術，不及三十步爲所有數，二十五爲所求率，七爲所有率，而今有之，卽得也。}}{Method: Set out the 100 bu the hare ran ahead, and subtract the 30 bu the dog fell short. The remainder is the divisor. Multiply the 30 bu it fell short by the number of bu the dog chased as the dividend. Divide the dividend by the divisor to get the result in bu. [Liu Hui: I note: In this method, subtract the 30 bu it fell short from the 100 bu run ahead, and the 70 bu left is the hare's head-start rate. The 250 bu the dog ran is the catch-up rate. Reduce them, and the head-start rate gets 7 and the catch-up rate gets 25. In the ``Suppose there is'' method, the 30 bu it fell short is the given number, 25 is the sought rate, and 7 is the given rate. Apply the ``Suppose there is'' method to it, and you get the answer.]}
\Unit{jiuzhang-026.9}{26.9}{今有人持金十二斤出關，關稅之，十分而取一。今關取金二斤，償錢五千。問金一斤値錢幾何？荅曰：六千二百五十。}{Suppose there is a person carrying 12 jin of gold out through a pass. The pass taxes it, taking 1 part in 10. Now the pass takes 2 jin of gold and pays back 5,000 cash. Question: How much cash is 1 jin of gold worth? Answer: 6,250.}
\Unit{jiuzhang-026.10}{26.10}{術曰：以十乘二斤，以十二斤減之，餘爲法。以十乘五千，爲實。實如法得一。{\zhsmall 按：此術置十二斤，以一乘之，十而一，得一斤五分斤之一，卽所當稅者也。減二斤，餘卽關取盈金。以盈除所償錢，卽金値也。今術旣以十二斤爲所稅，則是以十爲母，故以十乘二斤及所償錢，通其率。於今有術，五千錢爲所有數，十爲所求率，八爲所有率，而今有之，卽得也。}}{Method: Multiply the 2 jin by 10 and subtract the 12 jin. The remainder is the divisor. Multiply 5,000 by 10 as the dividend. Divide the dividend by the divisor to get 1 for each divisor. [Liu Hui: I note: In this method, set out 12 jin, multiply it by 1, and divide by 10 to get \(1\tfrac{1}{5}\) jin, which is what should be taxed. Subtract this from the 2 jin, and what is left is the excess gold taken by the pass. Divide the cash paid back by the excess, and that gives the value of the gold. Since this method takes 12 jin as what is taxed, it is taking 10 as the denominator. So it multiplies the 2 jin and the cash paid back by 10 to let their rates pass into one another. In the ``Suppose there is'' method, 5,000 cash is the given number, 10 is the sought rate, and 8 is the given rate. Apply the ``Suppose there is'' method to it, and you get the answer.]}
\Unit{jiuzhang-026.11}{26.11}{今有客馬日行三百里。客去忘持衣，日已三分之一，主人乃覺，持衣追，及與之而還，至家視日四分之三。問主人馬不休，日行幾何？荅曰：七百八十里。}{Suppose there is a guest's horse that travels 300 li a day. The guest leaves and forgets to take his clothes. When \(\tfrac{1}{3}\) of the day has already passed, the host realizes it, takes the clothes and chases after him, catches up, gives them to him, and returns. When he arrives home, he looks at the sun and it is \(\tfrac{3}{4}\) of the day. Question: If the host's horse does not rest, how far does it travel in a day? Answer: 780 li.}
\Unit{jiuzhang-026.12}{26.12}{術曰：置四分日之三，除三分日之一，{\zhsmall 按：此術「置四分日之三，除三分日之一」者，除卽減也。減之，餘有十二分之五，卽是主人追客還用日率也。}半其餘以爲法。{\zhsmall 去其還，存其往。率之者，子不可半，故倍母，二十四分之五，是爲主人與客均行用日之率也。}副置法，增三分日之一，{\zhsmall 法二十四分之五者，主人往追用日之分也。三分之一者，客去主人未覺之前獨行用日之分也。并連此數，得二十四分日之十三，則主人追及前用日之分也，是爲客用日率也。然則主人用日率者，客馬行率也；客用日率者，主人馬行率也。母同則子齊，是爲客馬行率五，主人馬行率十三。於今有術，三百里爲所有數，十三爲所求率，五爲所有率，而今有之，卽得也。}以三百里乘之，爲實。實如法得主人馬一日行。{\zhsmall 欲知主人追客所行里者，以三百里乘主人均行日分子十三，以母二十四而一，得一百六十二里半。以此乘主人均行日分母二十四，如客馬與主人均行用日分子五而一，亦得主人馬一日行七百八十里也。}}{Method: Set out \(\tfrac{3}{4}\) of a day and take away \(\tfrac{1}{3}\) of a day, [Liu Hui: I note: In this method, in ``set out \(\tfrac{3}{4}\) of a day and take away \(\tfrac{1}{3}\) of a day,'' taking away means subtracting. Subtract it, and \(\tfrac{5}{12}\) is left, which is the rate of days the host used to chase the guest and return.] halve the remainder as the divisor. [Liu Hui: Drop his return and keep his going out. In forming its rate, the numerator cannot be halved, so double the denominator to get \(\tfrac{5}{24}\). This is the rate of days the host used in traveling the same distance as the guest.] Set out the divisor on the side and increase it by \(\tfrac{1}{3}\) of a day, [Liu Hui: The divisor \(\tfrac{5}{24}\) is the part of a day the host used going out in pursuit. The \(\tfrac{1}{3}\) is the part of a day the guest traveled alone after leaving, before the host realized it. Add and join these numbers to get \(\tfrac{13}{24}\) of a day. That is the part of a day used before the host caught up, and it is the rate of days used by the guest. Then the rate of days used by the host is the travel rate of the guest's horse, and the rate of days used by the guest is the travel rate of the host's horse. When the denominators are the same, the numerators are brought into step. So the guest's horse has travel rate 5, and the host's horse has travel rate 13. In the ``Suppose there is'' method, 300 li is the given number, 13 is the sought rate, and 5 is the given rate. Apply the ``Suppose there is'' method to it, and you get the answer.] and multiply it by 300 li as the dividend. Divide the dividend by the divisor to get what the host's horse travels in 1 day. [Liu Hui: If you want to know the li the host traveled chasing the guest, multiply 300 li by 13, the numerator of the host's days for equal travel, and divide by the denominator 24 to get \(162\tfrac{1}{2}\) li. Multiply this by 24, the denominator of the host's days for equal travel, and divide by 5, the numerator of the days used for equal travel by the guest's horse and the host, and you also get that the host's horse travels 780 li in 1 day.]}
\Unit{jiuzhang-026.13}{26.13}{今有金箠，長五尺，斬本一尺，重四斤；斬末一尺，重二斤。問次一尺各重幾何？荅曰：末一尺重二斤；次一尺重二斤八兩；次一尺重三斤；次一尺重三斤八兩；次一尺重四斤。}{Suppose there is a metal rod 5 chi long. Cut 1 chi from the base and it weighs 4 jin. Cut 1 chi from the tip and it weighs 2 jin. Question: How much does each successive 1 chi weigh? Answer: The tip 1 chi weighs 2 jin, the next 1 chi weighs 2 jin 8 liang, the next 1 chi weighs 3 jin, the next 1 chi weighs 3 jin 8 liang, and the next 1 chi weighs 4 jin.}
\Unit{jiuzhang-026.14}{26.14}{術曰：令末重減本重，餘卽差率也。又置本重，以四間乘之，爲下第一衰。副置，以差率減之，每尺各自爲衰。{\zhsmall 按：此術五尺有四間者，有四差也。令本末相減，餘卽四差之凡數也。以四約之，卽得每尺之差。以差數減本重，餘卽次尺之重也。爲術所置，如是而已。今此率以四爲母，故令母乘本爲衰，通其率也。亦可置末重，以四間乘之，爲上第一衰，以差重率加之，爲次下衰也。}副置下第一衰，以爲法。以本重四斤徧乘列衰，各自爲實。實如法得一斤。{\zhsmall 以下第一衰爲法，以本重乘其分母之數，而又反此率乘本重爲實。一乘一除，勢無損益，故惟本存焉。衆衰相推爲率，則其餘可知也。亦可副置末衰爲法，而以末重二斤乘列衰爲實。此雖迂廽，然是其舊，故就新而言之也。}}{Method: Subtract the tip weight from the base weight, and the remainder is the difference rate. Also set out the base weight and multiply it by the 4 intervals as the first lower grade. Set it out on the side and subtract the difference rate from it, so each chi separately serves as a grade. [Liu Hui: I note: In this method, 5 chi have 4 intervals, which means there are 4 differences. Subtract base and tip from each other, and what is left is the total of the 4 differences. Reduce it by 4, and you get the difference per chi. Subtract that difference from the base weight, and what is left is the weight of the next chi. What the method sets out is just this and nothing more. Here this rate takes 4 as denominator, so we multiply the base by the denominator as the grade to let the rates pass into one another. You can also set out the tip weight, multiply it by the 4 intervals as the first upper grade, and add the rate of the weight difference to it to make the next lower grades.] Set out the first lower grade on the side as the divisor. Multiply the row of grades throughout by the base weight 4 jin, each separately as a dividend. Divide the dividends by the divisor to get the result in jin. [Liu Hui: We take the first lower grade as the divisor, which multiplies the base weight by the number of its denominator, and then turn back and multiply this rate by the base weight as the dividend. With one multiplication and one division, the setup neither diminishes nor increases it, so only the base remains. Since all the grades follow from one another as rates, you can know the rest. You can also set out the tip grade on the side as the divisor and multiply the row of grades by the tip weight 2 jin as the dividends. Although this is roundabout, it is the old way, so I explain it in light of the new.]}
\Unit{jiuzhang-027.1}{27.1}{今有五人分五錢，令上二人所得與下三人等。問各得幾何？荅曰：甲得一錢六分錢之二，乙得一錢六分錢之一，丙得一錢，丁得六分錢之五，戊得六分錢之四。}{Suppose there are 5 people sharing 5 cash, such that what the upper 2 people get equals what the lower 3 people get. Question: How much does each get? Answer: A gets \(1\tfrac{2}{6}\) cash, B gets \(1\tfrac{1}{6}\) cash, C gets 1 cash, D gets \(\tfrac{5}{6}\) cash, and E gets \(\tfrac{4}{6}\) cash.}
\Unit{jiuzhang-027.2}{27.2}{術曰：置錢錐行衰，{\zhsmall 按此術錐行者，謂如立錐：初一、次二、次三、次四、次五，各均爲一例者也。}并上二人爲九，并下三人爲六。六少於九三，{\zhsmall 數不得等，但以五、四、三、二、一爲率也。}以三均加焉，副并爲法。以所分錢乘未并者，各自爲實。實如法得一錢。}{Method: Set out the awl-row grades for the cash, [Liu Hui: I note: In this method, awl-row means like an upright awl: first 1, next 2, next 3, next 4, next 5, each uniform in a single pattern.] add the upper 2 people to get 9, and add the lower 3 people to get 6. 6 is less than 9 by 3. [Liu Hui: The numbers cannot be equal if you merely take 5, 4, 3, 2, 1 as the rates.] Add 3 uniformly to them, and add them on the side as the divisor. Multiply those not added by the cash being shared, each separately as a dividend. Divide the dividends by the divisor to get the result in cash.}
\Unit{jiuzhang-027.3}{27.3}{{\zhsmall 此問者，令上二人與下三人等，上下部差一人，其差三。均加上部，則得二三；均加下部，則得三三。下部猶差一人，差得一，以通於本率，卽上下部等也。於今有術，副并爲所有率，未并者各爲所求率，五錢爲所有數，而今有之，卽得等耳。假令七人分七錢，欲令上二人與下五人等，則上下部差三人。并上部爲十三，下部爲十五，下多上少，下不足減上，當以上下部列差而後均減，乃合所問耳。此可倣下術：令上二人分二錢半爲上率，令下三人分二錢半爲下率，上下二率以少減多，餘爲實；置二人、三人，各半之，減五人，餘爲法。實如法得一錢，卽衰相去也。下衰率六分之五者，丁所得錢數也。}}{[Liu Hui: In this problem, we make the upper 2 people equal the lower 3 people. The upper and lower groups differ by 1 person, and their difference is 3. Add it uniformly to the upper group and you get two 3s. Add it uniformly to the lower group and you get three 3s. The lower group still differs by 1 person and gets one more in the difference. When that passes into the original rates, the upper and lower groups are equal. In the ``Suppose there is'' method, the sum on the side is the given rate, those not added are each the sought rate, and 5 cash is the given number. Apply the ``Suppose there is'' method to it, and you get them equal. Suppose 7 people share 7 cash, and we want to make the upper 2 people equal the lower 5 people. Then the upper and lower groups differ by 3 people. Add the upper group to get 13, and add the lower group to get 15. The lower is more and the upper is less, so the lower is not enough to subtract the upper. You should set out the difference of the upper and lower groups and then subtract uniformly, and only then does it match what is asked. This can follow the method below: have the upper 2 people share \(2\tfrac{1}{2}\) cash as the upper rate, and have the lower 3 people share \(2\tfrac{1}{2}\) cash as the lower rate. Subtract the lesser of the upper and lower rates from the greater, and the remainder is the dividend. Set out 2 people and 3 people, halve each, and subtract them from 5 people, and the remainder is the divisor. Divide the dividend by the divisor to get the result in cash, which is the difference between grades. The lower grade rate, \(\tfrac{5}{6}\), is the amount of cash D gets.]}
\Unit{jiuzhang-027.4}{27.4}{今有竹九節，下三節容四升，上四節容三升。問中間二節欲均容，各多少？荅曰：下初一升六十六分升之二十九，次一升六十六分升之二十二，次一升六十六分升之一十五，次一升六十六分升之八，次一升六十六分升之一，次六十六分升之六十，次六十六分升之五十三，次六十六分升之四十六，次六十六分升之三十九。}{Suppose there is a bamboo of 9 sections: the lower 3 sections hold 4 sheng, and the upper 4 sections hold 3 sheng. Question: If the capacities are to grade evenly through the middle 2 sections, how much does each hold? Answer: The first at the bottom holds \(1\tfrac{29}{66}\) sheng, the next \(1\tfrac{22}{66}\) sheng, the next \(1\tfrac{15}{66}\) sheng, the next \(1\tfrac{8}{66}\) sheng, the next \(1\tfrac{1}{66}\) sheng, the next \(\tfrac{60}{66}\) sheng, the next \(\tfrac{53}{66}\) sheng, the next \(\tfrac{46}{66}\) sheng, and the next \(\tfrac{39}{66}\) sheng.}
\Unit{jiuzhang-027.5}{27.5}{術曰：以下三節分四升爲下率，以上四節分三升爲上率，{\zhsmall 此二率者，各其平率也。}上下率以少減多，餘爲實，{\zhsmall 按此上下節各分所容爲率者，各其平率。上下以少減多者，餘爲中間五節半之凡差，故以爲實也。}置四節、三節，各半之，以減九節，餘爲法。實如法得一升，卽衰相去也。{\zhsmall 按此術上下節所容已定之節，中間相去節數也。實者，中間五節半之凡差也。故實如法而一，則每節之差也。}下率一升少半升者，下第二節容也。{\zhsmall 一升少半升者，下三節通分四升之平率。平率卽爲中分節之容也。}}{Method: Divide 4 sheng by the lower 3 sections as the lower rate, and divide 3 sheng by the upper 4 sections as the upper rate. [Liu Hui: These two rates are each their average rate.] Subtract the lesser of the upper and lower rates from the greater, and the remainder is the dividend. [Liu Hui: I note: Here, dividing what the upper and lower sections hold separately to make rates gives each their average rate. Subtract the lesser of the upper and lower from the greater, and what is left is the total difference over the middle \(5\tfrac{1}{2}\) sections, so we take this as the dividend.] Set out the 4 sections and 3 sections, halve each, and subtract them from the 9 sections. The remainder is the divisor. Divide the dividend by the divisor to get the result in sheng, which is the difference between grades. [Liu Hui: I note: In this method, this is the number of sections lying between the sections whose capacities are already fixed among the upper and lower sections. The dividend is the total difference over the middle \(5\tfrac{1}{2}\) sections. So dividing the dividend by the divisor gives the difference per section.] The lower rate, \(1\tfrac{1}{3}\) sheng, is the capacity of the second section from the bottom. [Liu Hui: \(1\tfrac{1}{3}\) sheng is the average rate of 4 sheng divided evenly among the lower 3 sections. The average rate is the capacity of the middle section of the division.]}
\Unit{jiuzhang-027.6}{27.6}{今有鳬起南海，七日至北海；鴈起北海，九日至南海。今鳬、鴈俱起，問何日相逢？荅曰：三日十六分日之十五。}{Suppose there is a wild duck setting out from the Southern Sea that reaches the Northern Sea in 7 days, and a wild goose setting out from the Northern Sea that reaches the Southern Sea in 9 days. Now the wild duck and wild goose set out together. Question: In how many days will they meet? Answer: \(3\tfrac{15}{16}\) days.}
\Unit{jiuzhang-027.7}{27.7}{術曰：并日數爲法，日數相乘爲實，實如法得一日。{\zhsmall 按此術置鳬七日一至，鴈九日一至。齊其至，同其日，定六十三日鳬九至，鴈七至。令鳬鴈俱起而問相逢者，是爲共至。并齊以除同，卽得相逢日。故并日數爲法者，并齊之意；日數相乘爲實者，猶以同爲實也。一日鳬飛七分至之一，鴈飛九分至之一。齊而同之，鳬飛定日行六十三分至之九，鴈飛定日行六十三分至之七。是爲南北海相去六十三分，鳬日行九分，鴈日行七分也。并鳬鴈一日所行，以除南北相去，而得相逢日也。}}{Method: Add the numbers of days as the divisor, and multiply the numbers of days together as the dividend. Divide the dividend by the divisor to get the result in days. [Liu Hui: I note: This method sets out that the wild duck makes 1 arrival in 7 days and the wild goose makes 1 arrival in 9 days. Bring their arrivals into step and make their days the same, and that fixes it: in 63 days the wild duck makes 9 arrivals and the wild goose makes 7 arrivals. When we have the wild duck and wild goose set out together and ask when they meet, that is a joint arrival. Add what has been brought into step to divide what has been made the same, and you get the day they meet. So adding the numbers of days as the divisor has the idea of adding what has been brought into step, and multiplying the numbers of days together as the dividend is like taking what has been made the same as the dividend. In 1 day the wild duck flies \(\tfrac{1}{7}\) of an arrival and the wild goose flies \(\tfrac{1}{9}\) of an arrival. Bring them into step and make them the same, and that fixes the wild duck's daily flight at \(\tfrac{9}{63}\) of an arrival and the wild goose's daily flight at \(\tfrac{7}{63}\) of an arrival. This means the Southern and Northern Seas are 63 parts apart, the wild duck travels 9 parts a day, and the wild goose travels 7 parts a day. Add what the wild duck and wild goose travel in 1 day to divide how far south and north are apart, and you get the day they meet.]}
\Unit{jiuzhang-027.8}{27.8}{今有甲發長安，五日至齊；乙發齊，七日至長安。今乙發已先二日，甲乃發長安。問幾何日相逢？荅曰：二日十二分日之一。}{Suppose there is A, who sets out from Chang'an and reaches Qi in 5 days, and B, who sets out from Qi and reaches Chang'an in 7 days. Now B has already set out 2 days earlier when A sets out from Chang'an. Question: In how many days will they meet? Answer: \(2\tfrac{1}{12}\) days.}
\Unit{jiuzhang-027.9}{27.9}{術曰：并五日、七日以爲法。{\zhsmall 按此術并五日、七日爲法者，猶并齊爲法。置甲五日一至，乙七日一至，齊而同之，定三十五日甲七至，乙五至。并之爲十二至者，用三十五日也。謂甲乙與發之率耳。然則日化爲至，當除日，故以爲法也。}以乙先發二日減七日，{\zhsmall 減七日者，言甲乙俱發，今以發爲始發之端，於本道里則餘分也。}餘以乘甲日數爲實。{\zhsmall 七者，長安去齊之率也；五者，後發相去之率也。今問後發，故舍七用五，以乘甲五日爲二十五日。言甲七至、乙五至，更相去用此二十五日也。}實如法得一日。}{Method: Add 5 days and 7 days as the divisor. [Liu Hui: I note: In this method, adding 5 days and 7 days as the divisor is like adding what has been brought into step as the divisor. Set out that A makes 1 arrival in 5 days and B makes 1 arrival in 7 days. Bring them into step and make them the same, and that fixes it: in 35 days A makes 7 arrivals and B makes 5 arrivals. Adding them makes 12 arrivals, and that takes 35 days. This simply means the rate of A and B setting out together. Then days have turned into arrivals, which should divide days, so we take this as the divisor.] Subtract the 2 days B set out ahead from 7 days, [Liu Hui: Subtracting from 7 days means that A and B set out together. Take this departure as the starting point of their setting out, and in terms of the original road distance it is the remaining part.] and multiply A's number of days by the remainder as the dividend. [Liu Hui: 7 is the rate of the distance from Chang'an to Qi, and 5 is the rate of their separation at the later departure. Now the question asks about the later departure, so we drop 7 and use 5, and multiply A's 5 days by it to get 25 days. This means that A's 7 arrivals and B's 5 arrivals, going back and forth between them, take these 25 days.] Divide the dividend by the divisor to get the result in days.}
\Unit{jiuzhang-027.10}{27.10}{{\zhsmall 一日甲行五分至之一，乙行七分至之一。齊而同之，甲定日行三十五分至之七，乙定日行三十五分至之五。是爲齊去長安三十五分，甲日行七分，乙日行五分也。今乙先行發二日，已行十分，餘相去二十五分，故減乙二日，餘令相乘，爲二十五分。}}{[Liu Hui: In 1 day A travels \(\tfrac{1}{5}\) of an arrival and B travels \(\tfrac{1}{7}\) of an arrival. Bring them into step and make them the same, and that fixes A's daily travel at \(\tfrac{7}{35}\) of an arrival and B's daily travel at \(\tfrac{5}{35}\) of an arrival. This means Qi is 35 parts from Chang'an, A travels 7 parts a day, and B travels 5 parts a day. Now B has already set out 2 days ahead and has traveled 10 parts, and 25 parts of separation remain. So we subtract B's 2 days and multiply with the remainder to get 25 parts.]}
\Unit{jiuzhang-027.11}{27.11}{今有一人三日爲牡瓦三十八枚，一人二日爲牝瓦七十六枚。今令一人一日作瓦，牝牡相半，問成瓦幾何？荅曰：二十五枚少半枚。}{Suppose there is 1 person who makes 38 male tiles in 3 days {\zhsmall [this edition: in 1 day in the Siku quanshu, as the answer needs]}, and 1 person who makes 76 female tiles in 2 days {\zhsmall [this edition: in 1 day]}. Now have 1 person make tiles for 1 day, half female and half male. Question: How many tiles are completed? Answer: \(25\tfrac{1}{3}\) tiles.}
\Unit{jiuzhang-027.12}{27.12}{術曰：并牝牡爲法，牝牡相乘爲實，實如法得一枚。{\zhsmall 此術亦與鳬鴈術同，牝牡瓦相并，猶如鳬鴈日飛相并也。}{\zhsmall 臣淳風等謹按：此術并牝牡爲法者，并齊之意；牝牡相乘爲實者，猶以同爲實也。故實如法卽得也。}}{Method: Add female and male as the divisor, and multiply female and male together as the dividend. Divide the dividend by the divisor to get the result in tiles. [Liu Hui: This method is also the same as the wild duck and wild goose method: adding the female and male tiles together is just like adding the daily flights of the wild duck and wild goose together.] [Your servant Chunfeng and his colleagues respectfully note: In this method, adding female and male as the divisor has the idea of adding what has been brought into step, and multiplying female and male together as the dividend is like taking what has been made the same as the dividend. So dividing the dividend by the divisor gets the answer.]}
\Unit{jiuzhang-027.13}{27.13}{今有一人一日矯矢五十，一人一日羽矢三十，一人一日筈矢十五。今令一人一日自矯、羽、筈，問成矢幾何？荅曰：八矢少半矢。}{Suppose there is 1 person who straightens 50 arrows in 1 day, 1 person who feathers 30 arrows in 1 day, and 1 person who notches 15 arrows in 1 day. Now have 1 person in 1 day straighten, feather, and notch them himself. Question: How many arrows are completed? Answer: \(8\tfrac{1}{3}\) arrows.}
\Unit{jiuzhang-028.2}{28.2}{術曰：矯矢五十，用徒一人；羽矢五十，用徒一人太半人；筈矢五十，用徒三人少半人。并之，得六人，以爲法；以五十矢爲實。實如法得一矢。{\zhsmall 按：此術言成矢五十，用徒六人一日工也。此同功共作，猶鳬鴈共至之類，亦以同爲實，并齊爲法。可令矢互乘一人爲齊，矢相乘爲同。今先令同於五十矢，矢同則徒齊，其歸一也。以此術爲鳬鴈者，當鴈飛九日而一至，鳬飛七日而一至七分至之二，并之，得二至七分至之二，以爲法；以九日爲實，實如法而一，得一人日矯矢之數也。}}{Method: Straightening 50 arrows takes 1 worker, feathering 50 arrows takes \(1\tfrac{2}{3}\) workers, and notching 50 arrows takes \(3\tfrac{1}{3}\) workers. Add them to get 6 people as the divisor, and take 50 arrows as the dividend. Divide the dividend by the divisor to get the result in arrows. [Liu Hui: I note: This method says that completing 50 arrows takes 6 workers for 1 day's work. Working together on a common labor like this is of the same kind as the wild duck and wild goose making a joint arrival. Here too we take what has been made the same as the dividend and add what has been brought into step as the divisor. You could cross-multiply the arrows with 1 person to bring them into step, and multiply the arrows together to make them the same. Here we first make them the same at 50 arrows. When the arrows are made the same, the workers are brought into step, and it comes to the same thing in the end. If you do the wild duck and wild goose by this method, the wild goose should fly 9 days and make 1 arrival, and the wild duck should fly 7 days and make \(1\tfrac{2}{7}\) arrivals {\zhsmall [this edition: 9 days in the Siku quanshu, as the calculation needs]}. Add them to get \(2\tfrac{2}{7}\) arrivals as the divisor, take 9 days as the dividend, and divide the dividend by the divisor to get the number of arrows straightened by 1 person in a day.]}
\Unit{jiuzhang-028.3}{28.3}{今有假田，初假之歲三畝一錢，明年四畝一錢，後年五畝一錢，凡三歲得一百。問田幾何？荅曰：一頃二十七畝四十七分畝之三十一。}{Suppose there is a rented field. In the first year of renting, 3 mu yield 1 cash. The next year, 4 mu yield 1 cash. The year after that, 5 mu yield 1 cash. In all 3 years it yields 100. Question: How large is the field? Answer: 1 qing \(27\tfrac{31}{47}\) mu.}
\Unit{jiuzhang-028.4}{28.4}{術曰：置畝數及錢數，令畝數互乘錢數，并以爲法；畝數相乘，又以百錢乘之，爲實。實如法得一畝。{\zhsmall 按：此術令畝互乘錢者，齊其錢；畝數相乘者，同其畝。同於六十，則初假之歲得錢二十，明年得錢十五，後年得錢十二也。凡三歲得錢一百，爲所有數；同畝爲所求率；四十七錢爲所有率。今有之，卽得也。齊其錢，同其畝，亦如鳬鴈術。於今有術，百錢爲所有數，同畝爲所求率，并齊爲所有率。臣淳風等謹按：假田六十畝，初歲得錢二十，明年得錢十五，後年得錢十二，并之得錢四十七，是爲得田六十畝三歲所治。於今有術，百錢爲所有數，六十畝爲所求率，四十七爲所有率，而今有之，卽合問也。}}{Method: Set out the numbers of mu and the numbers of cash. Cross-multiply the numbers of cash by the numbers of mu and add them as the divisor. Multiply the numbers of mu together and multiply again by 100 cash as the dividend. Divide the dividend by the divisor to get the result in mu. [Liu Hui: I note: In this method, cross-multiplying cash by mu brings the cash into step, and multiplying the numbers of mu together makes the mu the same. When we make them the same at 60, the first year of renting yields 20 cash, the next year yields 15 cash, and the year after that yields 12 cash. In all 3 years it yields 100 cash, which is the given number. The mu made the same is the sought rate, and 47 cash is the given rate. Apply the ``Suppose there is'' method to it, and you get the answer. Bringing the cash into step and making the mu the same is also like the wild duck and wild goose method. In the ``Suppose there is'' method, 100 cash is the given number, the mu made the same is the sought rate, and the sum of what has been brought into step is the given rate. Your servant Chunfeng and his colleagues respectfully note: For a rented field of 60 mu, the first year yields 20 cash, the next year yields 15 cash, and the year after that yields 12 cash. Add them to get 47 cash, which is what comes from getting a field of 60 mu cultivated over 3 years. In the ``Suppose there is'' method, 100 cash is the given number, 60 mu is the sought rate, and 47 is the given rate. Apply the ``Suppose there is'' method to it, and it matches the question.]}
\Unit{jiuzhang-028.5}{28.5}{今有程耕，一人一日發七畝，一人一日耕三畝，一人一日耰種五畝。今令一人一日自發、耕、耰種之，問治田幾何？荅曰：一畝一百一十四步七十一分步之六十六。}{Suppose there is a plowing norm: 1 person breaks ground on 7 mu in 1 day, 1 person plows 3 mu in 1 day, and 1 person harrows and sows 5 mu in 1 day. Now have 1 person in 1 day break ground, plow, and harrow and sow it himself. Question: How much field is cultivated? Answer: 1 mu \(114\tfrac{66}{71}\) bu.}
\Unit{jiuzhang-028.6}{28.6}{術曰：置發、耕、耰畝數，令互乘人數，并以爲法；畝數相乘爲實。實如法得一畝。{\zhsmall 此猶鳬鴈術也。}{\zhsmall 臣淳風等謹按：此術亦發、耕、耰種畝數互乘人者，齊其人；畝數相乘者，同其畝。故并齊爲法，以同爲實。計田一百五畝，發用十五人，耕用三十五人，種用二十一人，并之得七十一工，治得一百五畝，故以爲實；而一人一日所治，故以人數爲法除之，卽得也。}}{Method: Set out the numbers of mu for breaking ground, plowing, and harrowing. Cross-multiply them with the numbers of people and add them as the divisor. Multiply the numbers of mu together as the dividend. Divide the dividend by the divisor to get the result in mu. [Liu Hui: This is just like the wild duck and wild goose method.] [Your servant Chunfeng and his colleagues respectfully note: In this method too, cross-multiplying the people by the numbers of mu for breaking ground, plowing, and harrowing and sowing brings the people into step, and multiplying the numbers of mu together makes the mu the same. So we add what has been brought into step as the divisor and take what has been made the same as the dividend. Reckon a field of 105 mu: breaking ground takes 15 people, plowing takes 35 people, and sowing takes 21 people. Add them to get 71 units of labor, which cultivate 105 mu, so we take that as the dividend. And to find what 1 person cultivates in 1 day, we divide it by the number of people as the divisor, and get the answer.]}
\Unit{jiuzhang-028.7}{28.7}{今有池，五渠注之。其一渠開之，少半日一滿；次，一日一满；次，二日半一滿；次，三日一满；次，五日一滿。今皆決之，問幾何日滿池？荅曰：七十四分日之十五。}{Suppose there is a pond with 5 canals pouring into it. Open the first canal, and it fills once in \(\tfrac{1}{3}\) of a day. The next fills it once in 1 day, the next once in \(2\tfrac{1}{2}\) days, the next once in 3 days, and the next once in 5 days. Now open all of them. Question: In how many days will the pond be filled? Answer: \(\tfrac{15}{74}\) of a day.}
\Unit{jiuzhang-028.8}{28.8}{術曰：各置渠一日滿池之數，并以爲法。{\zhsmall 按：此術其一渠少半日滿者，是一日三滿也；次一日一滿；次二日半滿者，是一日五分滿之二也；次三日滿者，是一日三分滿之一也；次五日滿者，是一日五分滿之一也。并之，得四滿十五分滿之十四也。}以一日爲實，實如法得一日。{\zhsmall 此猶矯矢之術也。先令同於一日，日同則滿齊。自鳬鴈至此，其爲同齊有二術焉，可隨率宜也。}}{Method: Set out separately the number of times each canal fills the pond in 1 day, and add them as the divisor. [Liu Hui: I note: In this method, when the first canal fills the pond in \(\tfrac{1}{3}\) of a day, that is 3 fillings in 1 day. The next is 1 filling in 1 day. When the next fills it in \(2\tfrac{1}{2}\) days, that is \(\tfrac{2}{5}\) of a filling in 1 day. When the next fills it in 3 days, that is \(\tfrac{1}{3}\) of a filling in 1 day. When the next fills it in 5 days, that is \(\tfrac{1}{5}\) of a filling in 1 day. Add them to get \(4\tfrac{14}{15}\) fillings.] Take 1 day as the dividend, and divide the dividend by the divisor to get the result in days. [Liu Hui: This is just like the method for straightening arrows. First make them the same at 1 day. When the days are made the same, the fillings are brought into step. From the wild duck and wild goose down to here, there are two methods for making the same and bringing into step. You may follow whichever suits the rates.]}
\Unit{jiuzhang-028.9}{28.9}{其一術：列置日數及滿數，{\zhsmall 其一渠少半日滿者，是一日三滿也；次一日一滿；次二日半滿者，是五日二滿；次三日一滿；次五日一滿。此謂之列置日數及滿數也。}令日互相乘滿，并以爲法；日數相乘爲實。實如法得一日。{\zhsmall 亦如鳬鴈術也。}{\zhsmall 臣淳風等謹按：此其一渠少半日滿池者，是一日三滿池也；次一日一滿；次二日半滿者，是五日再滿；次三日一滿；次五日一滿。此謂列置日數於右行，及滿數於左行。以日互乘滿者，齊其滿；日數相乘者，同其日。滿齊而日同，故并齊以除同，卽得也。}}{One of the methods: Set out the numbers of days and the numbers of fillings, [Liu Hui: When the first canal fills the pond in \(\tfrac{1}{3}\) of a day, that is 3 fillings in 1 day. The next is 1 filling in 1 day. When the next fills it in \(2\tfrac{1}{2}\) days, that is 2 fillings in 5 days. The next is 1 filling in 3 days. The next is 1 filling in 5 days. This is what setting out the numbers of days and the numbers of fillings means.] cross-multiply the fillings by the days and add them as the divisor, and multiply the numbers of days together as the dividend. Divide the dividend by the divisor to get the result in days. [Liu Hui: This is also like the wild duck and wild goose method.] [Your servant Chunfeng and his colleagues respectfully note: Here, when the first canal fills the pond in \(\tfrac{1}{3}\) of a day, that is 3 fillings of the pond in 1 day. The next is 1 filling in 1 day. When the next fills it in \(2\tfrac{1}{2}\) days, it fills twice in 5 days. The next is 1 filling in 3 days. The next is 1 filling in 5 days. This means setting out the numbers of days in the right column and the numbers of fillings in the left column. Cross-multiplying the fillings by the days brings the fillings into step, and multiplying the numbers of days together makes the days the same. Once the fillings are brought into step and the days are made the same, add what has been brought into step to divide what has been made the same, and you get the answer.]}
\Unit{jiuzhang-028.10}{28.10}{今有人持米出三關，外關三而取一，中關五而取一，内關七而取一，餘米五斗。問本持米幾何？荅曰：十斗九升八分升之三。}{Suppose there is a person carrying hulled grain out through 3 passes: the outer pass takes 1 out of 3, the middle pass takes 1 out of 5, and the inner pass takes 1 out of 7, and 5 dou of hulled grain remain. Question: How much hulled grain was he carrying originally? Answer: 10 dou \(9\tfrac{3}{8}\) sheng.}
\Unit{jiuzhang-028.11}{28.11}{術曰：置米五斗，以所稅者三之、五之、七之，爲實；以餘不稅者二、四、六互相乘，爲法。實如法得一斗。{\zhsmall 此亦重今有術也。所稅者，謂今所當稅之定。三、五、七皆爲所求率，二、四、六皆爲所有率。置今有餘米五斗，以七乘之，六而一，卽内關未稅之本米也。又以三乘之，二而一，卽外關未稅之本米也。今從末求本，不問中間，故令中率轉相乘而同之，亦如絡絲術。}}{Method: Set out the 5 dou of hulled grain and multiply it by the taxed numbers 3, 5, and 7 as the dividend. Multiply the untaxed remainders 2, 4, and 6 together with one another as the divisor. Divide the dividend by the divisor to get the result in dou. [Liu Hui: This is also the repeated ``Suppose there is'' method. What is taxed means the fixed amount now subject to tax. Here 3, 5, and 7 are all sought rates, and 2, 4, and 6 are all given rates. Set out the 5 dou of remaining hulled grain we now have, multiply it by 7, and divide by 6. This is the original hulled grain at the inner pass before it was taxed {\zhsmall [this edition: here the middle pass is missing: multiply by 5 and divide by 4]}. Multiply again by 3 and divide by 2. This is the original hulled grain at the outer pass before it was taxed. Here we look for the original from the final amount and do not ask about the middle steps. So we have the middle rates multiply together one after another to make them the same, just as in the method for reeled silk.]}
\Unit{jiuzhang-028.12}{28.12}{{\zhsmall 又一術：外關三而取一，則其餘本米三分之二也。求外關所稅之餘，則當置三分乘之二而一。欲知中關，以四乘之，五而一；欲知内關，以六乘之，七而一。凡餘分者，乘其母，而以三、五、七相乘，得一百五，爲分母；二、四、六相乘，得四十八，爲分子。約而言之，則是餘米於本所持三十五分之十六也。於今有術，餘米五斗爲所有數，分母三十五爲所求率，分子十六爲所有率也。}}{[Liu Hui: Another method: The outer pass takes 1 out of 3, so what remains is \(\tfrac{2}{3}\) of the original hulled grain. To find what remains after the tax at the outer pass, you should set it out, multiply it by 3 parts, and divide by 2 {\zhsmall [this edition: multiply by 2 and divide by 3]}. To know the middle pass, multiply it by 4 and divide by 5. To know the inner pass, multiply it by 6 and divide by 7. In every case with remaining parts, multiply their denominators. Multiply 3, 5, and 7 together to get 105 as the denominator, and multiply 2, 4, and 6 together to get 48 as the numerator. To put it in reduced terms, the remaining hulled grain is \(\tfrac{16}{35}\) of what was originally carried. In the ``Suppose there is'' method, the 5 dou of remaining hulled grain is the given number, the denominator 35 is the sought rate, and the numerator 16 is the given rate.]}
\Unit{jiuzhang-028.13}{28.13}{今有人持金出五關，前關二而稅一，次關三而稅一，次關四而稅一，次關五而稅一，次關六而稅一。并五關所稅，適重一斤。問本持金幾何？荅曰：一斤三兩四銖五分銖之四。}{Suppose there is a person carrying gold out through 5 passes: the first pass taxes 1 out of 2, the next pass taxes 1 out of 3, the next pass taxes 1 out of 4, the next pass taxes 1 out of 5, and the next pass taxes 1 out of 6. Add what is taxed at the 5 passes, and it weighs exactly 1 jin. Question: How much gold was he carrying originally? Answer: 1 jin 3 liang \(4\tfrac{4}{5}\) zhu.}
\Unit{jiuzhang-028.14}{28.14}{術曰：置一斤，通所稅者以乘之，爲實；亦通其不稅者，以減所通，餘爲法。實如法得一斤。{\zhsmall 此意猶上術也。置一斤通所稅者，謂令二、三、四、五、六相乘，爲分母，七百二十也。通其所不稅者，謂令所稅之餘一、二、三、四、五相乘，爲分子，一百二十也。約而言之，是爲餘金於本所持六分之一也。以子減母，凡五關所稅六分之五也。於今有術，所稅一斤爲所有數，分母六爲所求率，分子五爲所有率。此亦重今有之義。又雖各有率，不問中間，故令中率轉相乘而連除之，卽得也。置一以爲持金之本率，以稅率乘之、除之，則其率亦成積分也。}}{Method: Set out 1 jin, let the taxed numbers pass into one another, and multiply it by that as the dividend. Also let the untaxed ones pass into one another and subtract that from the first result, and the remainder is the divisor. Divide the dividend by the divisor to get the result in jin. [Liu Hui: The idea here is just like the method above. Setting out 1 jin and letting the taxed numbers pass into one another means multiplying 2, 3, 4, 5, and 6 together as the denominator, which is 720. Letting the untaxed ones pass into one another means multiplying together the remainders after tax, 1, 2, 3, 4, and 5, as the numerator, which is 120. To put it in reduced terms, the remaining gold is \(\tfrac{1}{6}\) of what was originally carried. Subtract the numerator from the denominator, and in all the 5 passes tax \(\tfrac{5}{6}\). In the ``Suppose there is'' method, the 1 jin taxed is the given number, the denominator 6 is the sought rate, and the numerator 5 is the given rate. This is also the principle of the repeated ``Suppose there is''. Again, although each has its own rate, we do not ask about the middle steps. So we have the middle rates multiply together one after another and divide jointly, and you get the answer. Set out 1 as the original rate of gold carried, multiply and divide it by the tax rates, and its rate also becomes a product of fractions.]}
\UnitHead{jiuzhang-028.15}{28.15}{《九章算術》卷第六終}{End of Volume 6 of the Nine Chapters on the Mathematical Art}
\Unit{jiuzhang-028.16}{28.16}{《九章算術》卷六訂訛{\zhsmall 《算經十書》之二} 休寧戴震東原}{Corrigenda to Volume 6 of the Nine Chapters on the Mathematical Art [Series note: Second of the \emph{Ten Mathematical Classics}] Dai Zhen, Dongyuan, of Xiuning}
\Unit{jiuzhang-028.17}{28.17}{臣淳風等謹按：爲衰。於今有術，副并爲所有率，未并者各爲所求率，以賦卒人數爲所有數。此術以别考，則意同，以廣異聞，故存之也。{\zhsmall 「爲衰」二字上有脫文，當云「各令居所及行道日數約縣卒爲衰」。}}{[Your servant Chunfeng and his colleagues respectfully note: as the grades. In the ``Suppose there is'' method, the sum on the side is the given rate, those not added are each the sought rate, and the number of levied soldiers is the given number. If we examine this method separately, its idea is the same, so to broaden the record of differing accounts we preserve it.] [Dai Zhen: Before the two characters ``as the grades'' there is missing text. It should read ``in each case have the number of days at the station and on the road reduce the county soldiers as the grades.'']}
\Unit{jiuzhang-028.18}{28.18}{計經賦之率，旣有戸算之率，亦有遠近、貴賤之率。此二率者，各自相與通。通則甲二十，乙十二，丙七，丁十三，戊五。一斛之費謂之錢率。錢率約戸率者，則錢爲母，戸爲子。子不齊，令母互乘爲齊，卽衰也。若其不然，以一斛之費約戸數取衰，並有分，當通分内子約之，於算甚繁。此一章皆相與通功共率，畧相依似。以上二率、下一率，亦可放此，從其簡易而已。又以分言之，使甲一戸出二十分斛之一，乙一戸出十八分斛之一，各以戸數乘之，亦可得一縣凡所當輸，俱未衰也。乘之者，乘其子，母報除之。以此觀之，則以一斛之費約戸數者，其意不異矣。然則可置一斛之費而反衰之，約戸以乘戸數爲衰也。合分注曰：「母除爲率，率乘子爲齊。」反衰注曰：「先同其母，各以分母約其子爲反衰。」施其率爲算，旣約且不妨處下也。{\zhsmall 計經賦之率至此多舛誤不可通。}}{In calculating the rates of the regular levy, there is both the rate of household tax units and the rate of distance and price. These two rates each pass into one another on their own. When they pass into one another, A is 20, B is 12, C is 7, D is 13, and E is 5. The cost of 1 hu is called the cash rate. When the cash rate reduces the household rate, cash is the denominator and households are the numerator. When the numerators are not brought into step, have the denominators cross-multiply to bring them into step, and these are the grades. Otherwise, if you reduce the number of households by the cost of 1 hu to get the grades, all of them have parts, and you would have to convert into parts, add in the numerators, and reduce them, which is very cumbersome in calculation. This whole chapter is all about letting labor pass from one to another and sharing rates, and its parts roughly resemble one another. The two rates above and the one rate below can also follow this model, simply taking what is straightforward and easy. Again, to put it in terms of parts: let 1 household of A contribute \(\tfrac{1}{20}\) hu and 1 household of B contribute \(\tfrac{1}{18}\) hu. Multiply each by the number of households, and you also get the total that one county should deliver. All of them are not yet grades {\zhsmall [this edition: \mbox{爲,} not \mbox{未,} in 23.13: all of these serve as proportional parts]}. To multiply by it is to multiply its numerator and divide in return by the denominator. Look at it this way: reducing the number of households by the cost of 1 hu is no different in sense. Then you may set out the cost of 1 hu and form reversed grades from it, reducing households to multiply by the number of households as the grades. The note on combining fractions says: ``Dividing by the denominator makes the rate, and multiplying the numerator by the rate brings it into step.'' The note on reversed grades says: ``First make their denominators the same, and in each case reduce its numerator by the denominator to make the reversed grades.'' Applying these rates in calculation is both reduced and does not hinder placing them below. [Dai Zhen: From calculating the rates of the regular levy down to here, there are many corruptions and errors, and it cannot be made sense of.]}
\Unit{jiuzhang-028.19}{28.19}{術曰：以下三節分四升爲下率，以上四節分三升爲上率。{\zhsmall 謂之率者，以四節、三節爲分母，三升、四升爲分子，母互乘子，得上率九，下率十六，母相乘得十二。}上下率以少減多，餘爲實。{\zhsmall 十六減九，餘七。}置四節、三節，各半之，以減九節，餘爲法。實如法得一升，卽衰相去也。{\zhsmall 以十二通五節半，得六十六，爲一升之率。}}{Method: Divide 4 sheng by the bottom 3 sections as the lower rate, and divide 3 sheng by the top 4 sections as the upper rate. [Dai Zhen: Calling them rates means you take 4 sections and 3 sections as the denominators, and 3 sheng and 4 sheng as the numerators. Cross-multiply the denominators with the numerators, and you get 9 for the upper rate and 16 for the lower rate. Multiply the denominators together, and you get 12.] Subtract the smaller of the upper and lower rates from the larger. The remainder is the dividend. [Dai Zhen: Subtracting 9 from 16 leaves 7.] Set out 4 sections and 3 sections, halve each, and subtract them from 9 sections. The remainder is the divisor. Divide the dividend by the divisor to get the amount in sheng. This is the interval between grades. [Dai Zhen: Convert \(5\tfrac{1}{2}\) sections into parts with 12, and you get 66 as the rate for 1 sheng.]}
\Chapter{9}{卷第七}{Volume 7. Too Much and Not Enough (\emph{ying buzu})}{Volume 7. Too Much and Not Enough (ying buzu)}{Volume 7. Too Much and Not Enough (\emph{ying buzu})}
\Unit{jiuzhang-029.1}{29.1}{九章算術卷七{\zhsmall 算經十書之二} 魏劉徽注 唐朝議大夫行太史令上輕車都尉臣李淳風等奉勅注釋}{Nine Chapters on the Mathematical Art, Scroll 7 [Series note: Second of the \emph{Ten Mathematical Classics}] Commentary by Liu Hui of Wei. Commentary and explication by imperial decree by your servant Li Chunfeng of Tang, Grand Master for Court Discussion, Acting Director of the Astronomical Bureau, and Supreme Commandant of Light Chariots, and his colleagues}
\Unit{jiuzhang-029.2}{29.2}{盈不足{\zhsmall 以御隱雜互見}}{Too Much and Not Enough [Liu Hui: To handle what is hidden and mixed, coming to light through one another]}
\Unit{jiuzhang-029.3}{29.3}{今有共買物，人出八，盈三；人出七，不足四。問人數、物價各幾何？荅曰：七人，物價五十三。}{Suppose there are people buying an item together. If each person pays 8, there is an excess of 3. If each person pays 7, there is a shortfall of 4. Question: How many people are there, and what is the price of the item? Answer: 7 people, and the price of the item is 53.}
\Unit{jiuzhang-029.4}{29.4}{今有共買鷄，人出九，盈十一；人出六，不足十六。問人數、鷄價各幾何？荅曰：九人，鷄價七十。}{Suppose there are people buying a chicken together. If each person pays 9, there is an excess of 11. If each person pays 6, there is a shortfall of 16. Question: How many people are there, and what is the price of the chicken? Answer: 9 people, and the price of the chicken is 70.}
\Unit{jiuzhang-029.5}{29.5}{今有共買璡，人出半，盈四；人出少半，不足三。問人數、璡價各幾何？荅曰：四十二人，璡價十七。}{Suppose there are people buying a jade-like stone together. If each person pays \(\tfrac{1}{2}\), there is an excess of 4. If each person pays \(\tfrac{1}{3}\), there is a shortfall of 3. Question: How many people are there, and what is the price of the jade-like stone? Answer: 42 people, and the price of the jade-like stone is 17.}
\Unit{jiuzhang-029.6}{29.6}{今有共買牛，七家共出一百九十，不足三百三十；九家共出二百七十，盈三十。問家數、牛價各幾何？荅曰：一百二十六家，牛價三千七百五十。{\zhsmall 按此術并盈不足者爲衆家之差，故以爲實。置所出率，各以家數除之，各得一家所出率，以少減多者，得一家之差。以除，卽家數。以出率乘之，減盈，故得牛價也。}}{Suppose there are households buying an ox together. If 7 households together pay 190, there is a shortfall of 330. If 9 households together pay 270, there is an excess of 30. Question: How many households are there, and what is the price of the ox? Answer: 126 households, and the price of the ox is 3,750. [Liu Hui: I note: in this method, adding the excess and the shortfall gives the difference for all the households, so we take it as the dividend. Set out the rates paid and divide each by the number of households, and for each you get the rate paid by one household. Subtract the smaller from the larger, and you get the difference for one household. Divide by this, and you have the number of households. Multiply by the rate paid and subtract the excess, and you get the price of the ox.]}
\Unit{jiuzhang-029.7}{29.7}{盈不足{\zhsmall 按盈者謂之朓，不足者謂之朒，所出率謂之假令。盈朒維乘兩設者，欲爲齊同之意。}}{Too Much and Not Enough [Liu Hui: I note: too much is called running ahead, not enough is called lagging behind, and the rates paid are called the assumptions. Cross-multiplying the two suppositions by the excess and the lag is meant to apply the idea of bringing into step and making the same.]}
\Unit{jiuzhang-029.8}{29.8}{術曰：盈不足相與同共買物者，置所出率，盈、不足各居其下。令維乘所出率，并以爲實，并盈、不足爲法。{\zhsmall 據共買物，人出八，盈三；人出七，不足四。齊其假令，同其盈朒，盈朒俱十二。通計齊則不盈不朒之正數，故可并以爲實，并盈不足爲法。齊之三十二者，是四假令，有盈十二；齊之二十一者，是三假令，亦朒十二。并七假令合爲一實，故并三四爲法。}有分者通之。{\zhsmall 若兩設有分者，齊其子，同其母。此問兩設俱見零分，故齊其子，同其母。}副置所出率，以少減多，餘以約法、實。實爲物價，法爲人數。{\zhsmall 令下維乘上訖，以同約之。不可約，故以乘同之。所出率以少減多者，餘謂之設差，以爲少設，則并盈朒是爲定實。故以少設約法則爲人數，約實則爲物價。盈朒當與少設相通，不可徧約，亦當分母乘設差爲約法、實。}}{Method: In a case of too much and not enough when people join together to buy an item, set out the rates paid, and place the excess and the shortfall each below its own. Cross-multiply them with the rates paid and add them as the dividend. Add the excess and the shortfall as the divisor. [Liu Hui: Take buying an item together. Each person pays 8, with an excess of 3, and each person pays 7, with a shortfall of 4. Bring their assumptions into step and make their excess and lag the same, so that both excess and lag are 12. Reckoning the numbers brought into step together gives the true number with neither excess nor lag, so we can add them as the dividend and add the excess and the shortfall as the divisor. The 32 brought into step is 4 assumptions, with an excess of 12. The 21 brought into step is 3 assumptions, with a lag of 12 as well. Adding the 7 assumptions combines them into one dividend, so we add 3 and 4 as the divisor.] If there are fractions, convert them. [Liu Hui: If the two suppositions have fractions, bring their numerators into step and make their denominators the same. In this problem both suppositions show fractional parts, so we bring their numerators into step and make their denominators the same.] Set out the rates paid on the side, subtract the smaller from the larger, and reduce the divisor and the dividend by the remainder. The dividend is the price of the item, and the divisor is the number of people. [Liu Hui: When cross-multiplying the lower numbers by the upper ones is done, reduce by the common denominator. When it cannot be reduced, multiply to make them the same. Subtract the smaller of the rates paid from the larger. The remainder is called the difference of the suppositions. Take this as the lesser supposition, and adding the excess and the lag makes the fixed dividend. So reducing the divisor by the lesser supposition gives the number of people, and reducing the dividend by it gives the price of the item. The excess and the lag must pass into one another with the lesser supposition. If it cannot reduce both throughout, you should also multiply the difference of the suppositions by the denominator to reduce the divisor and the dividend.]}
\Unit{jiuzhang-029.9}{29.9}{其一術曰：并盈、不足爲實，以所出率以少減多，餘爲法。實如法得一人。以所出率乘之，減盈、增不足，卽物價。{\zhsmall 此術意謂盈不足爲衆人之差，以所出率以少減多餘爲一人之差，以一人之差約衆人之差，故得人數也。}}{One of the methods: Add the excess and the shortfall as the dividend. Subtract the smaller of the rates paid from the larger, and take the remainder as the divisor. Divide the dividend by the divisor to get the number of people. Multiply this by the rate paid, and subtract the excess or add the shortfall. This is the price of the item. [Liu Hui: The idea of this method is that the excess and the shortfall make the difference for all the people, and subtracting the smaller of the rates paid from the larger leaves the difference for one person. Reduce the difference for all the people by the difference for one person, and you get the number of people.]}
\Unit{jiuzhang-029.10}{29.10}{今有共買金，人出四百，盈三千四百；人出三百，盈一百。問人數、金價各幾何？荅曰：三十三人，金價九千八百。}{Suppose there are people buying gold together. If each person pays 400, there is an excess of 3,400. If each person pays 300, there is an excess of 100. Question: How many people are there, and what is the price of the gold? Answer: 33 people, and the price of the gold is 9,800.}
\Unit{jiuzhang-029.11}{29.11}{今有共買羊，人出五，不足四十五；人出七，不足三。問人數、羊價各幾何？荅曰：二十一人，羊價一百五十。}{Suppose there are people buying a sheep together. If each person pays 5, there is a shortfall of 45. If each person pays 7, there is a shortfall of 3. Question: How many people are there, and what is the price of the sheep? Answer: 21 people, and the price of the sheep is 150.}
\UnitHead{jiuzhang-029.12}{29.12}{兩盈兩不足}{Two Excesses and Two Shortfalls}
\Unit{jiuzhang-029.13}{29.13}{術曰：兩盈、兩不足相與同共買物者，置所出率，盈、不足各居其下。令維乘所出率，以少減多，餘爲實。兩盈、兩不足以少減多，餘爲法。有分者通之。副置所出率，以少減多，餘以約法、實。實爲物價，法爲人數。}{Method: In a case of two excesses or two shortfalls when people join together to buy an item, set out the rates paid, and place the excesses or the shortfalls each below its own. Cross-multiply them with the rates paid and subtract the smaller from the larger. The remainder is the dividend. Subtract the smaller of the two excesses or the two shortfalls from the larger. The remainder is the divisor. If there are fractions, convert them. Set out the rates paid on the side, subtract the smaller from the larger, and reduce the divisor and the dividend by the remainder. The dividend is the price of the item, and the divisor is the number of people.}
\Unit{jiuzhang-029.14}{29.14}{{\zhsmall 按此術兩盈者，兩設皆逾於正數；兩不足者，兩設皆不足於正數。其所以變化，則兩不足亦猶兩盈。而或有勢同而情違者，當其爲實，俱令不足，其相乘減，則遺其所不足焉。故其餘所以爲實者，無朒數以損焉。葢出而有餘，兩盈兩設皆逾於正數。假令與共買物，人出八，盈三；人出九，盈十。齊其假令，同其兩盈，兩盈俱三十。舉齊則兼去，其餘所以爲實者，無盈數。兩盈以少減多，餘爲法。齊之八十者，是十假令，而凡盈三十，是三以十齊之；齊之二十七者，是三假令，而凡盈三十，是十以三齊之。兩盈共十三，以三減十，餘七假令爲一實，故令以三減十，餘七爲法。所出率以少減多，餘謂之設差，因設差爲少設，則兩盈之差是爲定實。故以少設約法則爲人數，約實則得物價。}}{[Liu Hui: I note: in this method, with two excesses, both suppositions exceed the true number. With two shortfalls, both suppositions fall short of the true number. In the way the transformation works, two shortfalls are just like two excesses. Yet sometimes the outward form is the same while the actual situation runs the other way. When we form the dividend, even though both are assumed to fall short, multiplying and subtracting them casts off what they fall short by. So what remains to form the dividend has no lag number to diminish it. Indeed, when paying leaves a surplus, with two excesses both suppositions exceed the true number. Assume people buy an item together. Each person pays 8, with an excess of 3, and each person pays 9, with an excess of 10. Bring their assumptions into step and make their two excesses the same, so that both excesses are 30. Take the numbers brought into step, and both excesses drop out together, so what remains to form the dividend has no excess number. Subtract the smaller of the two excesses from the larger, and the remainder is the divisor. The 80 brought into step is 10 assumptions, having in all an excess of 30, which is 3 brought into step by 10. The 27 brought into step is 3 assumptions, having in all an excess of 30, which is 10 brought into step by 3. The two excesses together make 13. Subtracting 3 from 10 leaves 7 assumptions as one dividend, so we subtract 3 from 10 and take the remainder 7 as the divisor. Subtract the smaller of the rates paid from the larger. The remainder is called the difference of the suppositions. Take the difference of the suppositions as the lesser supposition, and the difference of the two excesses is the fixed dividend. So reducing the divisor by the lesser supposition gives the number of people, and reducing the dividend by it gives the price of the item.]}
\Unit{jiuzhang-029.15}{29.15}{其一術曰：置所出率，以少減多，餘爲法。兩盈、兩不足以少減多，餘爲實。實如法而一，得人數。以所出率乘之，減盈、増不足，卽物價。{\zhsmall 置所出率，以少減多，得一人之差。兩盈、兩不足相減，餘爲衆人之差。故以一人之差除之，得人數。以所出率乘之，減盈、增不足，卽物價。}}{One of the methods: Set out the rates paid and subtract the smaller from the larger. The remainder is the divisor. Subtract the smaller of the two excesses or the two shortfalls from the larger. The remainder is the dividend. Divide the dividend by the divisor to get the number of people. Multiply this by the rate paid, and subtract the excess or add the shortfall. This is the price of the item. [Liu Hui: Set out the rates paid and subtract the smaller from the larger, and you get the difference for one person. Subtract the two excesses or the two shortfalls from each other, and what is left is the difference for all the people. So divide by the difference for one person, and you get the number of people. Multiply this by the rate paid, and subtract the excess or add the shortfall, and that is the price of the item.]}
\Unit{jiuzhang-029.16}{29.16}{今有共買豕，人出一百，盈一百；人出九十，適足。問人數、豕價各幾何？荅曰：一十人，豕價九百。}{Suppose there are people buying a pig together. If each person pays 100, there is an excess of 100. If each person pays 90, it is exactly sufficient. Question: How many people are there, and what is the price of the pig? Answer: 10 people, and the price of the pig is 900.}
\Unit{jiuzhang-029.17}{29.17}{今有共買犬，人出五，不足九十；人出五十，適足。問人數、犬價各幾何？荅曰：二人，犬價一百。}{Suppose there are people buying a dog together. If each person pays 5, there is a shortfall of 90. If each person pays 50, it is exactly sufficient. Question: How many people are there, and what is the price of the dog? Answer: 2 people, and the price of the dog is 100.}
\Unit{jiuzhang-029.18}{29.18}{盈適足、不足適足}{Excess and Exactly Sufficient, Shortfall and Exactly Sufficient}
\Unit{jiuzhang-029.19}{29.19}{術曰：以盈及不足之數爲實。置所出率，以少減多，餘爲法。實如法得一人。其求物價者，以適足乘人數，得物價。{\zhsmall 盈不足數爲實者，數單見，卽衆人差，故以爲實。所出率以少減多者，餘卽一人差，故以爲法。以除衆人差，得人數。以適足乘人數，卽得物價也。此術意謂所出率以少減多者，餘是一人不足之差，不足數爲衆人之差，以一人差約之，故得人之數也。}}{Method: Take the number of the excess or the shortfall as the dividend. Set out the rates paid and subtract the smaller from the larger. The remainder is the divisor. Divide the dividend by the divisor to get the number of people. To find the price of the item, multiply the number of people by the rate that is exactly sufficient to get the price of the item. [Liu Hui: Taking the excess or shortfall number as the dividend: the number appears by itself and is directly the difference for all the people, so we take it as the dividend. Subtract the smaller of the rates paid from the larger, and the remainder is the difference for one person, so we take it as the divisor. Divide the difference for all the people by it, and you get the number of people. Multiply the number of people by the rate that is exactly sufficient, and you get the price of the item. The idea of this method is that subtracting the smaller of the rates paid from the larger leaves the shortfall difference for one person, and the shortfall number is the difference for all the people. Reduce it by the difference for one person, and you get the number of people.]}
\Unit{jiuzhang-029.20}{29.20}{今有米在十斗桶中，不知其數。滿中添粟而舂之，得米七斗。問故米幾何？荅曰：二斗五升。}{Suppose there is hulled grain in a 10-dou bucket, of unknown amount. You add millet to fill it and pound it, getting 7 dou of hulled grain. Question: How much original hulled grain was there? Answer: 2 dou 5 sheng.}
\Unit{jiuzhang-029.21}{29.21}{術曰：以盈不足術求之。假令故米二斗，不足二升；令之三斗，有餘二升。{\zhsmall 按桶受一斛。若使故米二斗，須添粟八斗以滿之。八斗得糲米四斗八升，課於七斗，是爲不足二升。若使故米三斗，須添粟七斗以滿之。七斗得糲米四斗二升，課於七斗，是爲有餘二升。以盈不足維乘假令之數者，欲爲齊同之意。實如法，卽得故米斗數，乃不盈不朒之正數也。}}{Method: Find it by the method of too much and not enough. Assume the original hulled grain is 2 dou, and there is a shortfall of 2 sheng. Assume it is 3 dou, and there is a surplus of 2 sheng. [Liu Hui: I note: the bucket holds 1 hu. If you make the original hulled grain 2 dou, you must add 8 dou of millet to fill it. The 8 dou yield 4 dou 8 sheng of coarse hulled grain. Compared with 7 dou, this is a shortfall of 2 sheng. If you make the original hulled grain 3 dou, you must add 7 dou of millet to fill it. The 7 dou yield 4 dou 2 sheng of coarse hulled grain. Compared with 7 dou, this is a surplus of 2 sheng. Cross-multiplying the assumed numbers by the excess and the shortfall is meant to apply the idea of bringing into step and making the same. Divide the dividend by the divisor, and you get the number of dou of original hulled grain, which is the true number with neither excess nor lag.]}
\Unit{jiuzhang-030.1}{30.1}{今有垣高九尺，瓜生其上，蔓日長七寸；瓠生其下，蔓日長一尺。問：幾何日相逢？瓜、瓠各長幾何？荅曰：五日十七分日之五。瓜長三尺七寸十七分寸之一。瓠長五尺二寸十七分寸之十六。}{Suppose there is a wall 9 chi high. A melon grows at its top, its vine lengthening 7 cun a day. A gourd grows at its base, its vine lengthening 1 chi a day. Question: In how many days will they meet? How long will the melon and the gourd each grow? Answer: \(5\tfrac{5}{17}\) days. The melon grows 3 chi \(7\tfrac{1}{17}\) cun long. The gourd grows 5 chi \(2\tfrac{16}{17}\) cun long.}
\Unit{jiuzhang-030.2}{30.2}{術曰：假令五日，不足五寸；令之六日，有餘一尺二寸。}{Method: Assume 5 days, and there is a shortfall of 5 cun. Assume it is 6 days, and there is a surplus of 1 chi 2 cun.}
\Unit{jiuzhang-030.3}{30.3}{{\zhsmall 按：假令五日不足五寸者，瓜生五日，下垂蔓三尺五寸；瓠生五日，上延蔓五尺；課於九尺之垣，是爲不足五寸。令之六日有餘一尺二寸者，若使瓜生六日，下垂蔓四尺二寸；瓠生六日，上延蔓六尺；課於九尺之垣，是爲有餘一尺二寸。以盈不足維乘假令之數者，欲爲齊同之意。實如法而一，卽設差不盈不朒之正數，卽得日數。以瓜、瓠一日之長乘之，故各得其長之數也。}}{[Liu Hui: I note: when you assume 5 days with a shortfall of 5 cun, the melon grows for 5 days and trails its vine downward 3 chi 5 cun, and the gourd grows for 5 days and extends its vine upward 5 chi. Compared with the 9-chi wall, this is a shortfall of 5 cun. When you assume 6 days with a surplus of 1 chi 2 cun, if the melon grows for 6 days it trails its vine downward 4 chi 2 cun, and if the gourd grows for 6 days it extends its vine upward 6 chi. Compared with the 9-chi wall, this is a surplus of 1 chi 2 cun. Cross-multiplying the assumed numbers by the excess and the shortfall is meant to apply the idea of bringing into step and making the same. Divide the dividend by the divisor, and you get the true number of the difference of the suppositions with neither excess nor lag, which gives the number of days. Multiply this by the growth of the melon and the gourd in 1 day, and you get the length of each.]}
\Unit{jiuzhang-030.4}{30.4}{今有蒲生一日長三尺，莞生一日長一尺。蒲生日自半，莞生日自倍。問：幾何日而長等？荅曰：二日十三分日之六。各長四尺八寸十三分寸之六。}{Suppose there is a cattail that grows 3 chi in its first day, and a rush that grows 1 chi in its first day. Each day the cattail halves its growth, and each day the rush doubles its growth. Question: In how many days will their lengths be equal? Answer: \(2\tfrac{6}{13}\) days. Each is 4 chi \(8\tfrac{6}{13}\) cun long.}
\Unit{jiuzhang-030.5}{30.5}{術曰：假令二日，不足一尺五寸；令之三日，有餘一尺七寸半。}{Method: Assume 2 days, and there is a shortfall of 1 chi 5 cun. Assume it is 3 days, and there is a surplus of 1 chi \(7\tfrac{1}{2}\) cun.}
\Unit{jiuzhang-030.6}{30.6}{{\zhsmall 按：假令二日不足一尺五寸者，蒲生二日，長四尺五寸；莞生二日，長三尺；是爲未相及一尺五寸，故曰不足。令之三日有餘一尺七寸半者，蒲增前七寸半，莞增前四尺，是爲過一尺七寸半，故曰有餘。以盈不足乘除之。又以後一日所長各乘日分子，如日分母而一者，各得日分子之長也。故各增二長，卽得其數。}}{[Liu Hui: I note: when you assume 2 days with a shortfall of 1 chi 5 cun, the cattail grows for 2 days to 4 chi 5 cun, and the rush grows for 2 days to 3 chi. They have not yet caught up with each other by 1 chi 5 cun, so it says a shortfall. When you assume 3 days with a surplus of 1 chi \(7\tfrac{1}{2}\) cun, the cattail adds \(7\tfrac{1}{2}\) cun to what it had before, and the rush adds 4 chi to what it had before. This goes past by 1 chi \(7\tfrac{1}{2}\) cun, so it says a surplus. Multiply and divide them by too much and not enough. Then multiply what each grows on the following day by the numerator of the days and divide by the denominator of the days, and for each you get the growth for the numerator of the days. So increase each of the two lengths, and you get their numbers.]}
\Unit{jiuzhang-030.7}{30.7}{今有垣厚五尺，兩鼠對穿。大鼠日一尺，小鼠亦日一尺。大鼠日自倍，小鼠日自半。問：幾何日相逢？各穿幾何？荅曰：二日十七分日之二。大鼠穿三尺四寸十七分寸之十二。小鼠穿一尺五寸十七分寸之五。}{Suppose there is a wall 5 chi thick, and two rats bore through it from opposite sides. The large rat bores 1 chi a day, and the small rat also bores 1 chi a day. Each day the large rat doubles its boring, and each day the small rat halves its boring. Question: In how many days will they meet? How far will each bore? Answer: \(2\tfrac{2}{17}\) days. The large rat bores 3 chi \(4\tfrac{12}{17}\) cun. The small rat bores 1 chi \(5\tfrac{5}{17}\) cun.}
\Unit{jiuzhang-030.8}{30.8}{術曰：假令二日，不足五寸；令之三日，有餘三尺七寸半。大鼠日倍，二日合穿三尺；小鼠日自半，合穿一尺五寸；并大鼠所穿，合尺五寸；課於垣厚五尺，是爲不足五寸。令之三日，大鼠穿得七尺，小鼠穿得一尺七寸半，并之以減垣厚五尺，有餘三尺七寸半。以盈不足術求之，卽得。以後一日所穿乘日分子，如日分母而一，卽各得日分子之中所穿。故各増二日定穿，卽合所問也。}{Method: Assume 2 days, and there is a shortfall of 5 cun. Assume it is 3 days, and there is a surplus of 3 chi \(7\tfrac{1}{2}\) cun. The large rat doubles each day and bores 3 chi in all in 2 days. The small rat halves itself each day and bores 1 chi 5 cun in all. Add what the large rat bores, and that makes in all chi 5 cun {\zhsmall [this edition: 4 chi 5 cun; the 4 is missing]}. Compared with the wall's thickness of 5 chi, this is a shortfall of 5 cun. Assume it is 3 days. The large rat bores 7 chi, and the small rat bores 1 chi \(7\tfrac{1}{2}\) cun. Add them and subtract the wall's thickness of 5 chi, and there is a surplus of 3 chi \(7\tfrac{1}{2}\) cun. Find it by the method of too much and not enough, and you get the answer. Multiply what each bores on the following day by the numerator of the days and divide by the denominator of the days, and for each you get what it bores within the numerator of the days. So add to each the fixed boring of 2 days, and this matches what was asked.}
\Unit{jiuzhang-030.9}{30.9}{今有醇酒一斗，直錢五十；行酒一斗，直錢一十。今將錢三十，得酒二斗。問：醇、行酒各得幾何？荅曰：醇酒二升半，行酒一斗七升半。}{Suppose there is fine wine worth 50 cash per dou and ordinary wine worth 10 cash per dou. Now you take 30 cash and get 2 dou of wine. Question: How much fine wine and how much ordinary wine do you get? Answer: \(2\tfrac{1}{2}\) sheng of fine wine, and 1 dou \(7\tfrac{1}{2}\) sheng of ordinary wine.}
\Unit{jiuzhang-030.10}{30.10}{術曰：假令醇酒五升，行酒一斗五升，有餘一十；令之醇酒二升，行酒一斗八升，不足二。}{Method: Assume 5 sheng of fine wine and 1 dou 5 sheng of ordinary wine, and there is a surplus of 10. Assume 2 sheng of fine wine and 1 dou 8 sheng of ordinary wine, and there is a shortfall of 2.}
\Unit{jiuzhang-030.11}{30.11}{{\zhsmall 據醇酒五升直錢二十五，行酒一斗五升直錢十五，課於三十，是爲有餘十。據醇酒二升直錢一十，行酒一斗八升直錢一十八，課於三十，是爲不足二。以盈不足術求之。此問已有重說及其齊同之意也。}}{[Liu Hui: Take 5 sheng of fine wine, worth 25 cash, and 1 dou 5 sheng of ordinary wine, worth 15 cash. Compared with 30, this is a surplus of 10. Take 2 sheng of fine wine, worth 10 cash, and 1 dou 8 sheng of ordinary wine, worth 18 cash. Compared with 30, this is a shortfall of 2. Find it by the method of too much and not enough. This problem already has repeated explanations as well as its idea of bringing into step and making the same.]}
\Unit{jiuzhang-030.12}{30.12}{今有大器五、小器一，容三斛；大器一、小器五，容二斛。問：大、小器各容幾何？荅曰：大器容二十四分斛之十三，小器二十四分斛之七。}{Suppose there are 5 large vessels and 1 small vessel holding 3 hu, and 1 large vessel and 5 small vessels holding 2 hu. Question: How much do the large and small vessels each hold? Answer: The large vessel holds \(\tfrac{13}{24}\) hu, and the small vessel holds \(\tfrac{7}{24}\) hu.}
\Unit{jiuzhang-030.13}{30.13}{術曰：假令大器五斗，小器亦五斗，盈十斗；令之大器五斗五升，小器二斗五升，不足二斗。}{Method: Assume the large vessel holds 5 dou and the small vessel also holds 5 dou, and there is an excess of 10 dou. Assume the large vessel holds 5 dou 5 sheng and the small vessel holds 2 dou 5 sheng, and there is a shortfall of 2 dou.}
\Unit{jiuzhang-030.14}{30.14}{{\zhsmall 按：大器容五斗，大器五容二斛五斗，以減三斛，餘五斗，卽小器一所容，故曰小器亦五斗。小器五容二斛五斗，大器一，合爲三斛，課於兩斛，乃多十斗。令之大器五斗五升，大器五合容二斛七斗五升，以減三斛，餘二斗五升，卽小器一所容，故曰小器二斗五升。大器一容五斗五升，小器五合容一斛二斗五升，合爲一斛八斗，課於二斛，少二斗，故曰不足二斗。以盈不足維乘之，各并爲實，并盈不足爲法，除之。}}{[Liu Hui: I note: if the large vessel holds 5 dou, then 5 large vessels hold 2 hu 5 dou. Subtract this from 3 hu, and 5 dou remain, which is what 1 small vessel holds, so it says the small vessel also holds 5 dou. Then 5 small vessels hold 2 hu 5 dou, and with 1 large vessel they combine to 3 hu. Compared with 2 hu, this is 10 dou over. Assume the large vessel holds 5 dou 5 sheng. Then 5 large vessels together hold 2 hu 7 dou 5 sheng. Subtract this from 3 hu, and 2 dou 5 sheng remain, which is what 1 small vessel holds, so it says the small vessel holds 2 dou 5 sheng. Then 1 large vessel holds 5 dou 5 sheng, and 5 small vessels together hold 1 hu 2 dou 5 sheng, combining to 1 hu 8 dou. Compared with 2 hu, this is 2 dou less, so it says a shortfall of 2 dou. Cross-multiply them by the excess and the shortfall, add each pair as the dividend, add the excess and the shortfall as the divisor, and divide.]}
\Unit{jiuzhang-030.15}{30.15}{今有漆三得油四，油四和漆五。今有漆三斗，欲令分以易油，還自和餘漆。問：出漆、得油、和漆各幾何？荅曰：出漆一斗一升四分升之一，得油一斗五升，和漆一斗八升四分升之三。}{Suppose there is lacquer: 3 gets 4 of oil, and 4 of oil mixes with 5 of lacquer. Now you have 3 dou of lacquer and want to set part of it aside to trade for oil and come back to mix it with the remaining lacquer. Question: How much lacquer do you pay out, how much oil do you get, and how much lacquer do you mix? Answer: You pay out 1 dou \(1\tfrac{1}{4}\) sheng of lacquer, get 1 dou 5 sheng of oil, and mix 1 dou \(8\tfrac{3}{4}\) sheng of lacquer.}
\Unit{jiuzhang-030.16}{30.16}{術曰：假令出漆九升，不足六升；令之出漆一斗二升，有餘二升。}{Method: Assume 9 sheng of lacquer is paid out, and there is a shortfall of 6 sheng. Assume 1 dou 2 sheng of lacquer is paid out, and there is a surplus of 2 sheng.}
\Unit{jiuzhang-030.17}{30.17}{{\zhsmall 按：此術三斗之漆，出九升，得油一斗二升，可和漆一斗五升，餘有二斗一升，則六升無油可和，故曰不足六升。令之出漆一斗二升，則易得油一斗六升，可和漆二斗。於三斗之中已出一斗二升，餘有一斗八升，見在油合和得漆二斗，則是有餘二升。以盈不足維乘之爲實，并盈不足爲法，實如法而一，得出漆升數。求油及和漆者，四、五各爲所求率，四、三各爲所有率，而今有之，卽得也。}}{[Liu Hui: I note: in this method, out of 3 dou of lacquer, if you pay out 9 sheng, you get 1 dou 2 sheng of oil, which can mix with 1 dou 5 sheng of lacquer. There are 2 dou 1 sheng left, so 6 sheng have no oil to mix with, and so it says a shortfall of 6 sheng. Assume you pay out 1 dou 2 sheng of lacquer. Trading gets 1 dou 6 sheng of oil, which can mix with 2 dou of lacquer. Out of the 3 dou, 1 dou 2 sheng have already been paid out, leaving 1 dou 8 sheng. The oil on hand can mix with 2 dou of lacquer, so there is a surplus of 2 sheng. Cross-multiply them by the excess and the shortfall as the dividend, add the excess and the shortfall as the divisor, and divide the dividend by the divisor to get the number of sheng of lacquer paid out. To find the oil and the mixed lacquer, take 4 and 5 each as the sought rate, and 4 and 3 each as the given rate {\zhsmall [this edition: 3 and 4, in the order of the sought rates]}, and apply the method of Suppose There Is to get them.]}
\Unit{jiuzhang-030.18}{30.18}{今有玉方一寸，重七兩；石方一寸，重六兩。今有石立方三寸，中有玉，并重十一斤。問：玉、石重各幾何？荅曰：玉十四寸，重六斤二兩；石十三寸，重四斤十四兩。}{Suppose there is jade 1 cun on a side weighing 7 liang, and stone 1 cun on a side weighing 6 liang. Now there is a stone cube 3 cun on a side with jade inside, weighing 11 jin in all. Question: How much do the jade and the stone each weigh? Answer: Jade 14 cun, weighing 6 jin 2 liang. Stone 13 cun, weighing 4 jin 14 liang.}
\Unit{jiuzhang-030.19}{30.19}{術曰：假令皆玉，多十三兩；令之皆石，不足十四兩。不足爲玉，多爲石。各以一寸之重乘之，得玉、石之積重。}{Method: Assume it is all jade, and it is 13 liang over. Assume it is all stone, and there is a shortfall of 14 liang. The shortfall is the jade, and the amount over is the stone. Multiply each by the weight of 1 cun to get the total weights of the jade and the stone.}
\Unit{jiuzhang-030.20}{30.20}{{\zhsmall 立方三寸，是一靣之方，計積二十七寸。玉方一寸重七兩，石方一寸重六兩，是爲玉、石重差一兩。假令皆玉，合有一百八十九兩，課於十一斤，有餘十三兩。玉重而石輕，故有此多。卽二十七寸之中有十三寸，寸損一兩，則以爲石重，故言多爲石。言多之數，出於石以爲玉。假令皆石，合有一百六十二兩，課於十一斤，少十四兩，故曰不足。此不足卽以重爲輕，故令減少數於石重，卽二十七寸之中有十四寸，寸增一兩，則以爲玉重也。}}{[Liu Hui: A cube of 3 cun is the square side of one face, giving a volume of 27 cun. Jade 1 cun on a side weighs 7 liang, and stone 1 cun on a side weighs 6 liang, so the difference in weight between jade and stone is 1 liang. Assume it is all jade, and altogether there are 189 liang. Compared with 11 jin, there is a surplus of 13 liang. Jade is heavy and stone is light, so there is this amount over. That is, among the 27 cun there are 13 cun that each diminish by 1 liang to become the weight of stone, so it says the amount over is the stone. The number said to be over comes from taking stone as jade. Assume it is all stone, and altogether there are 162 liang. Compared with 11 jin, it is 14 liang less, so it says a shortfall. This shortfall comes from taking the heavy as the light, so we subtract the amount it is less by from the stone weight. That is, among the 27 cun there are 14 cun that each increase by 1 liang to become the weight of jade.]}
\Unit{jiuzhang-031.1}{31.1}{今有善田一畝價三百，惡田七畝價五百。今并買一頃，價錢一萬。問善、惡田各幾何？荅曰：善田十二畝半，惡田八十七畝半。}{Suppose there is good field costing 300 for 1 mu and poor field costing 500 for 7 mu. Now you buy 1 qing in all at a price of 10,000 cash. Question: How much good field and how much poor field are there? Answer: \(12\tfrac{1}{2}\) mu of good field, and \(87\tfrac{1}{2}\) mu of poor field.}
\Unit{jiuzhang-031.2}{31.2}{術曰：假令善田二十畝，惡田八十畝，多一千七百一十四錢七分錢之二；令之善田十畝，惡田九十畝，不足五百七十一錢七分錢之三。{\zhsmall 按：善田二十畝直錢六千，惡田八十畝直錢五千七百一十四七分錢之二，課於一萬，是多一千七百一十四錢七分錢之二。令之善田十畝直錢三千，惡田九十畝直錢六千四百二十八七分錢之四，課於一萬，是爲不足五百七十一錢七分錢之三。以盈不足術求之也。}}{Method: Assume 20 mu of good field and 80 mu of poor field, and it is \(1{,}714\tfrac{2}{7}\) cash over. Assume 10 mu of good field and 90 mu of poor field, and there is a shortfall of \(571\tfrac{3}{7}\) cash. [Liu Hui: I note: 20 mu of good field are worth 6,000 cash, and 80 mu of poor field are worth \(5{,}714\tfrac{2}{7}\) cash. Compared with 10,000, this is \(1{,}714\tfrac{2}{7}\) cash over. Assume 10 mu of good field, worth 3,000 cash, and 90 mu of poor field, worth \(6{,}428\tfrac{4}{7}\) cash. Compared with 10,000, this is a shortfall of \(571\tfrac{3}{7}\) cash. Find it by the method of too much and not enough.]}
\Unit{jiuzhang-031.3}{31.3}{今有黃金九枚，白銀十一枚，稱之重適等。交易其一，金輕十三兩。問金、銀一枚各重幾何？荅曰：金重二斤三兩十八銖，銀重一斤十三兩六銖。}{Suppose there are 9 pieces of gold and 11 pieces of silver, whose weights are exactly equal when weighed. If you exchange one piece between them, the gold is lighter by 13 liang. Question: How much do 1 piece of gold and 1 piece of silver each weigh? Answer: The gold weighs 2 jin 3 liang 18 zhu, and the silver weighs 1 jin 13 liang 6 zhu.}
\Unit{jiuzhang-031.4}{31.4}{術曰：假令黃金三斤，白銀二斤十一分斤之五，不足四十九，於右行；令之黃金二斤，白銀一斤十一分斤之七，多十五，於左行。以分母各乘其行内之數，以盈不足維乘所出率，并以爲實；并盈不足爲法。實如法得黃金重；分母乘法以除，得銀重。約之得分也。}{Method: Assume gold is 3 jin and silver is \(2\tfrac{5}{11}\) jin, with a shortfall of 49, in the right column. Assume gold is 2 jin and silver is \(1\tfrac{7}{11}\) jin, 15 over, in the left column. Multiply the number in each column by its denominator, cross-multiply the rates paid by the excess and the shortfall, and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the weight of the gold. Multiply the divisor by the denominator and divide to get the weight of the silver. Reduce to get the fraction.}
\Unit{jiuzhang-031.5}{31.5}{{\zhsmall 按：此術假令黃金九、白銀十一俱重二十七斤，金九約之得三斤，銀十一約之得二斤十一分斤之五，各爲金、銀一枚重數。就金重二十七斤之中減一金之重以益銀，銀重二十七斤之中減一銀之重以益金，則金重二十六斤十一分斤之五，銀重二十七斤十一分斤之六。以少減多，則金輕十七兩十一分兩之五，課於十三兩，多四兩十一分兩之五，通分内子言之，是爲不足四十九。又令之黃金九，一枚重二斤，九枚重十八斤，白銀十一亦合重十八斤也，乃以十一除之，得一枚一斤十一分斤之七，爲銀一枚之重數。今就金重十八斤之中減一枚金以益銀，復減一枚銀以益金，則金重十七斤十一分斤之七，銀重十八斤十一分斤之四。以少減多，卽金輕十一分斤之八，課於十三兩，少一兩十一分兩之四，通分内子言之，是爲多十五。以盈不足術求之，實如法得金重。「分母乘法以除」者，謂銀兩分母同，須通法而後乃除，得銀重。餘皆約之者，術省故也。}}{[Liu Hui: I note: in this method, assume that the 9 pieces of gold and the 11 pieces of silver both weigh 27 jin. Reduce by 9 for the gold to get 3 jin, and reduce by 11 for the silver to get \(2\tfrac{5}{11}\) jin. These are the weights of 1 piece of gold and 1 piece of silver. From the 27 jin of gold, subtract the weight of 1 piece of gold to increase the silver, and from the 27 jin of silver, subtract the weight of 1 piece of silver to increase the gold. Then the gold weighs \(26\tfrac{5}{11}\) jin, and the silver weighs \(27\tfrac{6}{11}\) jin. Subtract the smaller from the larger, and the gold is lighter by \(17\tfrac{5}{11}\) liang. Compared with 13 liang, this is \(4\tfrac{5}{11}\) liang more. Convert into parts and add in the numerator, and this is a shortfall of 49. Again, assume that for the 9 pieces of gold, 1 piece weighs 2 jin, so 9 pieces weigh 18 jin, and the 11 pieces of silver also weigh 18 jin in all. Divide by 11, and you get \(1\tfrac{7}{11}\) jin per piece as the weight of 1 piece of silver. Now from the 18 jin of gold, subtract 1 piece of gold to increase the silver, and again subtract 1 piece of silver to increase the gold. Then the gold weighs \(17\tfrac{7}{11}\) jin, and the silver weighs \(18\tfrac{4}{11}\) jin. Subtract the smaller from the larger, and the gold is lighter by \(\tfrac{8}{11}\) jin. Compared with 13 liang, this is \(1\tfrac{4}{11}\) liang less. Convert into parts and add in the numerator, and this is 15 over. Find it by the method of too much and not enough, and divide the dividend by the divisor to get the weight of the gold. ``Multiply the divisor by the denominator and divide'' means that both denominators of the silver are the same, so you must convert the divisor before dividing to get the weight of the silver. As for reducing all the remainders, it is because the method is concise.]}
\Unit{jiuzhang-031.6}{31.6}{今有良馬與駑馬發長安至齊，齊去長安三千里。良馬初日行一百九十三里，日增十三里；駑馬初日行九十七里，日減半里。良馬先至齊，復還迎駑馬。問幾何日相逢及各行幾何？荅曰：十五日一百九十一分日之一百三十五而相逢。良馬行四千五百三十四里一百九十一分里之四十六。駑馬行一千四百六十五里一百九十一分里之一百四十五。}{Suppose there are a good horse and a slow horse setting out from Chang'an for Qi, and Qi is 3,000 li from Chang'an. The good horse travels 193 li on the first day and increases by 13 li each day. The slow horse travels 97 li on the first day and decreases by \(\tfrac{1}{2}\) li each day. The good horse reaches Qi first and turns back to meet the slow horse. Question: In how many days will they meet, and how far does each travel? Answer: They meet in \(15\tfrac{135}{191}\) days. The good horse travels \(4{,}534\tfrac{46}{191}\) li, and the slow horse travels \(1{,}465\tfrac{145}{191}\) li.}
\Unit{jiuzhang-031.7}{31.7}{術曰：假令十五日，不足三百三十七里半；令之十六日，多一百四十里。以盈不足維乘假令之數，并而爲實；并盈不足爲法。實如法而一，得日數。不盡者，以等數除之而命分。{\zhsmall 求良馬行者：十四乘益疾里數而半之，加良馬初日之行里數，以乘日分子，如日分母而一，所得及其不盡而命分，加於前良馬凡行里數，卽得。求駑馬行者：以十四乘半里，以減駑馬初日之行里數，餘以并初日之行，又半之，乘十五日，得駑馬十五日之凡行。又以十五日乘半里，以減駑馬初日之行，餘以乘日分子，如日分母而一，所得加前里，卽駑馬定行里數。其奇半里者，爲半法，以半法增殘分，卽得。其不盡者而命分。}}{Method: Assume 15 days, and there is a shortfall of \(337\tfrac{1}{2}\) li. Assume 16 days, and it is 140 li over. Cross-multiply the assumed numbers by the excess and the shortfall and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the number of days. For what does not divide evenly, divide by the common measure and name the fraction. [Liu Hui: To find how far the good horse travels: multiply the li of speed increase by 14 and halve it. Add the li traveled by the good horse on the first day {\zhsmall [this edition: words are missing here; Dai Zhen supplies them in 32.16]}, multiply by the numerator of the days, and divide by the denominator of the days. Add what you get, together with what does not divide evenly named as a fraction, to the total li previously traveled by the good horse, and you get the answer. To find how far the slow horse travels: multiply \(\tfrac{1}{2}\) li by 14 and subtract it from the li traveled by the slow horse on the first day. Add the remainder to the travel of the first day, then halve it, and multiply by 15 days to get the total travel of the slow horse in 15 days. Again, multiply \(\tfrac{1}{2}\) li by 15 days and subtract it from the travel of the slow horse on the first day. Multiply the remainder by the numerator of the days and divide by the denominator of the days. Add what you get to the previous li, and this is the fixed number of li traveled by the slow horse. As for the odd \(\tfrac{1}{2}\) li, take it as half the divisor, and add half the divisor to the remaining parts, and you get the answer. For what does not divide evenly, name the fraction.]}
\Unit{jiuzhang-031.8}{31.8}{{\zhsmall 按：「令十五日不足三百三十七里半」者，據良馬十五日凡行四千二百六十里，除先去齊三千里，定還迎駑馬一千二百六十里；駑馬凡十五日凡行一千四百二里半。并良、駑二馬所行，得二千六百六十二里半，課於三千里，少三百三十七里半，故曰不足。「令之十六日多一百四十里」者，據良馬十六日凡行四千六百四十八里，先除去齊三千里，定還迎駑馬一千六百四十八里；駑馬十六日凡行一千四百九十二里。并良、駑二馬所行，得三千一百四十里，課於三千里，餘有一百四十里，故謂之多也。}}{[Liu Hui: I note: as for ``assume 15 days, and there is a shortfall of \(337\tfrac{1}{2}\) li,'' the good horse travels 4,260 li in all in 15 days. Remove the 3,000 li of going to Qi first, and that leaves a fixed 1,260 li returning to meet the slow horse. In all 15 days, the slow horse travels \(1{,}402\tfrac{1}{2}\) li in all. Add what the two horses, good and slow, travel, and you get \(2{,}662\tfrac{1}{2}\) li. Compared with 3,000 li, this is \(337\tfrac{1}{2}\) li less, so it says a shortfall. As for ``assume 16 days, and it is 140 li over,'' the good horse travels 4,648 li in all in 16 days. First remove the 3,000 li of going to Qi, and that leaves a fixed 1,648 li returning to meet the slow horse. In 16 days, the slow horse travels 1,492 li in all. Add what the two horses, good and slow, travel, and you get 3,140 li. Compared with 3,000 li, 140 li remain over, so it calls this over.]}
\Unit{jiuzhang-031.9}{31.9}{{\zhsmall 「以盈不足維乘假令之數，并而爲實；并盈不足爲法；實如法而一，得日數」者，卽設差不盈不朒之正數。以二馬初日所行里乘十五日，爲十五日平行數。求初末益疾減遲之數者，并一與十四，以十四乘而半之，爲中平之積；又令益疾減遲里數乘之，各爲減益之中平里，故各減益平行數，得十五日定行里。若求後一日，以十六日之定行里數乘日分子，如日分母而一，各得日分子之定行里數，故各并十五日定行里，卽得。其駑馬奇半里者，法爲全里之分，故破半里爲半法，以增殘分，卽合所問也。}}{[Liu Hui: ``Cross-multiply the assumed numbers by the excess and the shortfall and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the number of days.'' This is the true number of the difference of the suppositions with neither excess nor lag. Multiply the li traveled by the two horses on the first day by 15 days, and you get the uniform travel numbers for 15 days. To find the numbers of speeding up and slowing down from first to last, add 1 and 14, multiply by 14, and halve it to make the leveled product. Then multiply this by the li of speeding up and slowing down, and each gives the leveled li of decrease or increase. So subtract from or add to each uniform travel number, and you get the fixed li traveled in 15 days. To find the following day, multiply the fixed number of li traveled on the 16th day by the numerator of the days and divide by the denominator of the days. For each you get the fixed number of li traveled in the numerator of the days. So add each to the fixed li traveled in 15 days, and you get the answer. As for the slow horse's odd \(\tfrac{1}{2}\) li, the divisor is the parts of a full li, so break the \(\tfrac{1}{2}\) li into half the divisor and add it to the remaining parts, and this matches what was asked.]}
\Unit{jiuzhang-032.1}{32.1}{今有人持錢之蜀賈，利十三。初返歸一萬四千，次返歸一萬三千，次返歸一萬二千，次返歸一萬一千，後返歸一萬。凡五返歸錢，本利俱盡。問本持錢及利各幾何？荅曰：本三萬四百六十八錢三十七萬一千二百九十三分錢之八萬四千八百七十六；利二萬九千五百三十一錢三十七萬一千二百九十三分錢之二十八萬六千四百一十七。}{Suppose there is a person who takes cash to Shu to trade, with a profit of 3 in 10. On the first return he brings back 14,000, on the next return he brings back 13,000, on the next return he brings back 12,000, on the next return he brings back 11,000, and on the last return he brings back 10,000. In all, in 5 returns of cash, both principal and profit are exhausted. Question: How much were the principal cash taken, and how much was the profit? Answer: The principal is \(30{,}468\tfrac{84{,}876}{371{,}293}\) cash, and the profit is \(29{,}531\tfrac{286{,}417}{371{,}293}\) cash.}
\Unit{jiuzhang-032.2}{32.2}{術曰：假令本錢三萬，不足一千七百三十八錢半；令之四萬，多三萬五千三百九十錢八分。}{Method: Assume the principal cash is 30,000, and there is a shortfall of \(1{,}738\tfrac{1}{2}\) cash. Assume it is 40,000, and it is \(35{,}390\tfrac{8}{10}\) cash over.}
\Unit{jiuzhang-032.3}{32.3}{{\zhsmall 按：假令本錢三萬，并利爲三萬九千，除初返歸留，餘加利爲三萬二千五百；除二返歸留，餘又加利爲二萬五千三百五十；除第三返歸留，餘又加利爲一萬七千三百五十五；除第四返歸留，餘又加利爲八千二百六十一錢半；除第五返歸留，合一萬錢，不足一千七百三十八錢半。若使本錢四萬，并利爲五萬二千，除初返歸留，餘加利爲四萬九千四百；除第二返歸留，餘又加利爲四萬七千三百二十；除第三返歸留，餘又加利爲四萬五千九百一十六；除第四返歸留，餘又加利爲四萬五千三百九十錢八分；除第五返歸留，合一萬，餘三萬五千三百九十錢八分，故曰多。}}{[Liu Hui: I note: assume the principal cash is 30,000. Adding the profit makes 39,000. Remove what he brings back and leaves on the first return, and add profit to the remainder, and that makes 32,500. Remove what he brings back and leaves on the second return, and again add profit to the remainder, and that makes 25,350. Remove what he brings back and leaves on the third return, and again add profit to the remainder, and that makes 17,355. Remove what he brings back and leaves on the fourth return, and again add profit to the remainder, and that makes \(8{,}261\tfrac{1}{2}\) cash. Remove what he brings back and leaves on the fifth return, which amounts to 10,000 cash, and there is a shortfall of \(1{,}738\tfrac{1}{2}\) cash. If you make the principal cash 40,000, adding the profit makes 52,000. Remove what he brings back and leaves on the first return, and add profit to the remainder, and that makes 49,400. Remove what he brings back and leaves on the second return, and again add profit to the remainder, and that makes 47,320. Remove what he brings back and leaves on the third return, and again add profit to the remainder, and that makes 45,916. Remove what he brings back and leaves on the fourth return, and again add profit to the remainder, and that makes \(45{,}390\tfrac{8}{10}\) cash. Remove what he brings back and leaves on the fifth return, which amounts to 10,000, and \(35{,}390\tfrac{8}{10}\) cash remain, so it says over.]}
\Unit{jiuzhang-032.4}{32.4}{{\zhsmall 又術：置後返歸一萬，以十乘之，十三而一，卽後所持之本；加一萬一千，又以十乘之，十三而一，卽第四返之本；加一萬二千，又以十乘之，十三而一，卽第三返之本；加一萬三千，又以十乘之，十三而一，卽第二返之本；加一萬四千，又以十乘之，十三而一，卽初持之本。并五返之錢，以減之，卽利也。}}{[Liu Hui: Another method: Set out the 10,000 brought back on the last return, multiply it by 10, and divide by 13. This is the principal taken last. Add 11,000, multiply again by 10, and divide by 13. This is the principal for the fourth return. Add 12,000, multiply again by 10, and divide by 13. This is the principal for the third return. Add 13,000, multiply again by 10, and divide by 13. This is the principal for the second return. Add 14,000, multiply again by 10, and divide by 13. This is the principal taken at first. Add the cash of the 5 returns and subtract this from it. That is the profit.]}
\UnitHead{jiuzhang-032.5}{32.5}{九章算術卷七終}{End of Scroll 7 of the Nine Chapters on the Mathematical Art}
\Unit{jiuzhang-032.6}{32.6}{九章算術卷七訂訛{\zhsmall 算經十書之二}休寧戴震東原}{Corrections of Errors in Scroll 7 of the Nine Chapters on the Mathematical Art [Series note: Second of the \emph{Ten Mathematical Classics}] Dai Zhen, styled Dongyuan, of Xiuning}
\Unit{jiuzhang-032.7}{32.7}{副置所出率，以少減多，餘以約法、實，實爲物價，法爲人數。{\zhsmall 此術前列四問，本通爲一，徽注辭不達意。據第二問：人出九，盈十一；人出六，不足十六。以十六互乘九，得一百四十四；以十一互乘六，得六十六；并之，二百一十，爲實，所謂「相與同共買物者，置所出率，盈、不足各居其下，令維乘所出率，并以爲實」也。盈十一及不足十六，并之，二十七，爲法，所謂「幷盈、不足爲法」也。於出九減出六，餘三，以三約實二百一十，得價七十；以三約法二十七，得九人，所謂「副置所出率，以少減多，餘以約法、實，實爲物價，法爲人數」也。其第一問所出率相減餘一，則法、實無庸約，故維乘并之，徑得物價；并盈、不足，徑得人數，偶省一算耳。}}{Set out the rates paid on the side, subtract the smaller from the larger, and reduce the divisor and the dividend by the remainder. The dividend is the price of the item, and the divisor is the number of people. [Dai Zhen: The four problems listed before this method originally run together as one, and Hui's commentary does not get the meaning across. Take the second problem. Each person pays 9, with an excess of 11, and each person pays 6, with a shortfall of 16. Cross-multiply 9 by 16 to get 144, and cross-multiply 6 by 11 to get 66. Add them, and 210 is the dividend. This is what is meant by ``when people join together to buy an item, set out the rates paid, place the excess and the shortfall each below its own, cross-multiply them with the rates paid, and add them as the dividend.'' Add the excess 11 and the shortfall 16, and 27 is the divisor. This is what is meant by ``add the excess and the shortfall as the divisor.'' Subtract the payment of 6 from the payment of 9, and 3 is left. Reduce the dividend 210 by 3 to get the price 70, and reduce the divisor 27 by 3 to get 9 people. This is what is meant by ``set out the rates paid on the side, subtract the smaller from the larger, and reduce the divisor and the dividend by the remainder. The dividend is the price of the item, and the divisor is the number of people.'' In the first problem, subtracting the rates paid from each other leaves 1, so the divisor and the dividend do not need to be reduced. So cross-multiplying and adding them straightaway gives the price of the item, and adding the excess and the shortfall straightaway gives the number of people. It merely happens to save one calculation.]}
\Unit{jiuzhang-032.8}{32.8}{{\zhsmall 第三問：人出半，盈四；人出少半，不足三。半卽二分之一，少半卽三分之一也。又卽爲二人共出一，盈四；三人共出一，不足三。以二分通三之一，得二；以三分通二之一，得三，是齊其子也。二分、三分相乘，得六，是同其母也。以盈四互乘二，得八；以不足三互乘三，得九；并之，十七，爲實，是盈、不足維乘所出率，并以爲實也。盈四及不足三并而爲七，以分母相乘所得六通而齊之，得四十二，爲法，是并盈、不足爲法也。二、三相減，餘一，以約法、實，亦無庸約，故徑得物價、人數。}}{[Dai Zhen: In the third problem, each person pays half, with an excess of 4, and each person pays a lesser half, with a shortfall of 3. Half is \(\tfrac{1}{2}\), and a lesser half is \(\tfrac{1}{3}\). This is also the same as 2 people together paying 1, with an excess of 4, and 3 people together paying 1, with a shortfall of 3. Convert the 1 of \(\tfrac{1}{3}\) with the 2 parts to get 2, and convert the 1 of \(\tfrac{1}{2}\) with the 3 parts to get 3. This is bringing their numerators into step. Multiply the 2 parts and the 3 parts together to get 6. This is making their denominators the same. Cross-multiply 2 by the excess 4 to get 8, and cross-multiply 3 by the shortfall 3 to get 9. Add them, and 17 is the dividend. This is cross-multiplying the rates paid by the excess and the shortfall and adding them as the dividend. Add the excess 4 and the shortfall 3 to make 7. Convert it and bring it into step with the 6 you got from multiplying the denominators together, and you get 42 as the divisor. This is adding the excess and the shortfall as the divisor. Subtract 2 and 3 from each other, and 1 is left. Reducing the divisor and the dividend by it, here too there is no need to reduce, so you straightaway get the price of the item and the number of people.]}
\Unit{jiuzhang-032.9}{32.9}{{\zhsmall 第四問：七家共出一百九十，不足三百三十；九家共出二百七十，盈三十。以九家互乘一百九十，得一千七百一十；以七家互乘二百七十，得一千八百九十，猶之齊其子也。七家、九家相乘，得六十三，猶之同其母也。以盈三十互乘一千七百一十，得五萬一千三百；以不足三百三十互乘一千八百九十，得六十二萬三千七百；并之，六十七萬五千，爲實，是盈、不足維乘所出率，并以爲實也。盈三十及不足三百三十并而爲三百六十，以六十三通而齊之，得二萬二千六百八十，爲法，是并盈、不足爲法也。於一千八百九十減一千七百一十，餘一百八十，以一百八十約實六十七萬五千，得價三千七百五十；以一百八十約法二萬二千六百八十，得一百二十六家，是副置所出率，以少減多，餘以約法、實也。三、四兩問皆所謂「有分者通之」也。}}{[Dai Zhen: In the fourth problem, 7 households together pay 190, with a shortfall of 330, and 9 households together pay 270, with an excess of 30. Cross-multiply 190 by 9 households to get 1,710, and cross-multiply 270 by 7 households to get 1,890. This is like bringing their numerators into step. Multiply 7 households and 9 households together to get 63. This is like making their denominators the same. Cross-multiply 1,710 by the excess 30 to get 51,300, and cross-multiply 1,890 by the shortfall 330 to get 623,700. Add them, and you get 675,000 as the dividend. This is cross-multiplying the rates paid by the excess and the shortfall and adding them as the dividend. Add the excess 30 and the shortfall 330 to make 360. Convert it and bring it into step with 63 to get 22,680 as the divisor. This is adding the excess and the shortfall as the divisor. Subtract 1,710 from 1,890, and 180 is left. Reduce the dividend 675,000 by 180 to get the price 3,750, and reduce the divisor 22,680 by 180 to get 126 households. This is setting out the rates paid on the side, subtracting the smaller from the larger, and reducing the divisor and the dividend by the remainder. Both the third and fourth problems are what is meant by ``if there are fractions, convert them.'']}
\Unit{jiuzhang-032.10}{32.10}{按此術：兩盈者，兩設皆逾於正數；兩不足者，兩設皆不足於正數。其所以變化，則兩不足亦猶兩盈。而或有勢同而情違者，當其爲實，俱令不足，其相乘減，則遺其所不足焉。故其餘所以爲實者，無朒數以損焉。葢出而有餘兩盈，兩設皆逾於正數。{\zhsmall 以上訛舛不可通}}{[Liu Hui: I note on this method: With two excesses, both suppositions go past the true number. With two shortfalls, both suppositions fall short of the true number. In how they change, two shortfalls are just like two excesses. Yet there are cases where the shape is the same while the actual situation goes the other way. When we make the dividend, both are set as shortfalls, and when you multiply them together and subtract, what they fall short of is left out. So what remains to serve as the dividend has no lagging number to diminish it. Presumably, coming out with a surplus, two excesses, both suppositions go past the true number.] [Dai Zhen: The passage above is corrupt and confused and cannot be made sense of.]}
\Unit{jiuzhang-032.11}{32.11}{術曰：以盈不足術求之。假令故米二斗，不足二升；令之三斗，有餘二升。{\zhsmall 此下有脫文，當云：以盈、不足維乘假令之數，并爲實；并盈、不足爲法；實如法而一，得故米斗數。}}{Method: Find it by the method of too much and not enough. Assume the original hulled grain is 2 dou, and there is a shortfall of 2 sheng. Assume it is 3 dou, and there is a surplus of 2 sheng. [Dai Zhen: Text has dropped out here. It should read: Cross-multiply the assumed numbers by the excess and the shortfall, and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the number of dou of original hulled grain.]}
\Unit{jiuzhang-032.12}{32.12}{術曰：假令五日，不足五寸；令之六日，有餘一尺二寸。{\zhsmall 此下有脫文，當云：以盈、不足維乘假令之數，并爲實；并盈、不足爲法；實如法而一，得日數。}}{Method: Assume 5 days, and there is a shortfall of 5 cun. Assume 6 days, and there is a surplus of 1 chi 2 cun. [Dai Zhen: Text has dropped out here. It should read: Cross-multiply the assumed numbers by the excess and the shortfall, and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the number of days.]}
\Unit{jiuzhang-032.13}{32.13}{術曰：假令二日，不足一尺五寸；令之三日，有餘一尺七寸半。{\zhsmall 此下有脫文，當云：以盈、不足維乘假令之數，并爲實；并盈、不足爲法；實如法而一，得日數。不盡者，等數約之而命分。以後一日所長乘日分子，如日分母而一，各增二長，爲二物共長齊等之數。}}{Method: Assume 2 days, and there is a shortfall of 1 chi 5 cun. Assume 3 days, and there is a surplus of 1 chi \(7\tfrac{1}{2}\) cun. [Dai Zhen: Text has dropped out here. It should read: Cross-multiply the assumed numbers by the excess and the shortfall, and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the number of days. If it does not divide evenly, reduce it by the common measure and name it as a fraction. Multiply the growth on the following day by the numerator of the fraction of a day, divide by the denominator of the fraction of a day, and add each to the two lengths to get the number at which both things have grown to equal length.]}
\Unit{jiuzhang-032.14}{32.14}{術曰：假令醇酒五升，行酒一斗五升，有餘一十；令之醇酒二升，行酒一斗八升，不足二。{\zhsmall 此下有脫文，當云：各以盈、不足維乘之，并爲實；并盈、不足爲法；實如法而一，得二酒之數。}}{Method: Assume 5 sheng of pure wine and 1 dou 5 sheng of ordinary wine, and there is a surplus of 10. Assume 2 sheng of pure wine and 1 dou 8 sheng of ordinary wine, and there is a shortfall of 2. [Dai Zhen: Text has dropped out here. It should read: Cross-multiply each by the excess and the shortfall, and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the amounts of the two wines.]}
\Unit{jiuzhang-032.15}{32.15}{術曰：假令一十五日，不足三百三十七里半；令之一十六日，多一百四十里。以盈、不足維乘假令之數，并而爲實；并盈、不足爲法；實如法而一，得日數。不盡者，以等數除之而命分。{\zhsmall 此下有脫文，當云：求二馬各行里數，以一十五日初、末之行并而半之，一十五乘之；又以後一日之定行乘日分子，日分母爲法而一，各加於前；破半里爲半法，以入殘分。}}{Method: Assume 15 days, and there is a shortfall of \(337\tfrac{1}{2}\) li. Assume 16 days, and that is 140 li too much. Cross-multiply the assumed numbers by the excess and the shortfall, and add them as the dividend. Add the excess and the shortfall as the divisor. Divide the dividend by the divisor to get the number of days. If it does not divide evenly, divide by the common measure and name it as a fraction. [Dai Zhen: Text has dropped out here. It should read: To find the number of li each of the two horses travels, add the travel of the first and last of the 15 days, halve it, and multiply by 15. Then multiply the fixed travel of the following day by the numerator of the fraction of a day, divide taking the denominator of the fraction of a day as the divisor, and add each to what came before. Break the \(\tfrac{1}{2}\) li into half the divisor, and enter it into the remaining fraction.]}
\Unit{jiuzhang-032.16}{32.16}{求良馬行者，一十四乘益疾里數而半之，加良馬初日之行里數。{\zhsmall 此下有脫文，當云：以乘一十五日，得一十五日之凡行；又以一十五日乘益疾里數，加良馬初日之行。}}{[Liu Hui: To find the travel of the good horse: multiply the number of li of increased speed by 14 and halve it, and add the number of li traveled by the good horse on the first day.] [Dai Zhen: Text has dropped out here. It should read: Multiply this by 15 days to get the total travel of 15 days. Then multiply the number of li of increased speed by 15 days and add the first day's travel of the good horse.]}
\Chapter{10}{卷第八}{Volume 8. Measures Side by Side (\emph{fangcheng})}{Volume 8. Measures Side by Side (fangcheng)}{Volume 8. Measures Side by Side (\emph{fangcheng})}
\Unit{jiuzhang-033.1}{33.1}{九章算術卷八{\zhsmall 算經十書之二} 魏劉徽注 唐朝議大夫、行太史令、上輕車都尉臣李淳風等奉勅注釋}{Nine Chapters on the Mathematical Art, Scroll 8 [Series note: Second of the \emph{Ten Mathematical Classics}] Commentary by Liu Hui of Wei. Annotated and explained by imperial decree by Your Servant Li Chunfeng, Grand Master for Court Discussion, Acting Director of the Astronomical Bureau, and Senior Commandant of Light Chariots of the Tang, and his colleagues.}
\Unit{jiuzhang-033.2}{33.2}{方程{\zhsmall 以御錯糅正負}}{Measures Side by Side [Liu Hui: For handling what is intermingled, positive and negative.]}
\Unit{jiuzhang-033.3}{33.3}{今有上禾三秉，中禾二秉，下禾一秉，實三十九斗；上禾二秉，中禾三秉，下禾一秉，實三十四斗；上禾一秉，中禾二秉，下禾三秉，實二十六斗。問上、中、下禾實一秉各幾何？荅曰：上禾一秉九斗四分斗之一，中禾一秉四斗四分斗之一，下禾一秉二斗四分斗之三。}{Suppose there are 3 bundles of top-grade grain, 2 bundles of middle-grade grain, and 1 bundle of low-grade grain, with a yield of 39 dou; 2 bundles of top-grade grain, 3 bundles of middle-grade grain, and 1 bundle of low-grade grain, with a yield of 34 dou; and 1 bundle of top-grade grain, 2 bundles of middle-grade grain, and 3 bundles of low-grade grain, with a yield of 26 dou. Question: What is the yield of 1 bundle each of top-grade, middle-grade, and low-grade grain? Answer: 1 bundle of top-grade grain, \(9\tfrac{1}{4}\) dou; 1 bundle of middle-grade grain, \(4\tfrac{1}{4}\) dou; 1 bundle of low-grade grain, \(2\tfrac{3}{4}\) dou.}
\Unit{jiuzhang-033.4}{33.4}{方程{\zhsmall 程，課程也。羣物總雜，各列有數，總言其實。令每行爲率，二物者再程，三物者三程，皆如物數程之，並列爲行，故謂之方程。行之左右無所同存，且爲有所據而言耳。此都術也，以空言難曉，故特繫之禾以決之。又列中行如右行也。}}{Measures side by side [Liu Hui: ``Measure'' means a task measure. When various things are all mixed together, each is listed with its own number, and their total amount is stated together. We make each column a rate. For two things you measure twice, for three things you measure three times. In every case you measure them according to the number of things, and set them side by side in columns. That is why it is called measures side by side. Whether a column goes on the left or the right has nothing fixed about it. It is only so that we have something to go by when we speak. This is a general method. Because bare words are hard to grasp, it is tied specifically to grain to settle it. And the middle column is laid out like the right column.]}
\Unit{jiuzhang-033.5}{33.5}{術曰：置上禾三秉，中禾二秉，下禾一秉，實三十九斗，於右方。中、左禾列如右方。以右行上禾徧乘中行，而以直除。{\zhsmall 爲術之意，令少行減多行，反覆相減，則頭位必先盡。上無一位，則此行亦闕一物矣。然而舉率以相減，不害餘數之課也。若消去頭位，則下去一物之實。如是叠令左右行相減，審其正負，則可得而知。先令右行上禾乘中行，爲齊同之意。爲齊同者，謂中行上禾亦乘右行也。從簡易，雖不言齊同，以齊同之意觀之，其義然矣。}又乘其次，亦以直除。{\zhsmall 復去左行首。}然以中行中禾不盡者{\zhsmall 徧乘左行}而以直除。{\zhsmall 亦令兩行相乘，去行之中禾也。}左方下禾不盡者，上爲法，下爲實。實卽下禾之實。{\zhsmall 上、中禾皆去，故餘數是下禾實，非但一秉。欲約衆秉之實，當以禾秉數爲法。列此下禾之秉實，乘兩行以直除，則下禾之位自決矣。各以其餘一位之秉除其下實，卽斗數矣。用算繁而不省，所以别爲法約也。然猶不如自用其舊，廣異法也。}}{Method: Set out 3 bundles of top-grade grain, 2 bundles of middle-grade grain, 1 bundle of low-grade grain, and the yield 39 dou on the right. Lay out the middle and left columns of grain like the right. Multiply the middle column throughout by the top-grade grain of the right column, and eliminate directly. [Liu Hui: The idea of the method is to subtract the smaller column from the larger column. Keep subtracting back and forth, and the head position is bound to run out first. When one position is gone at the top, this column is also missing one thing. Yet subtracting the whole rates from one another does no harm to the task of the remaining numbers. If you cancel away the head position, the yield of one thing is removed below. Subtract the left and right columns from one another step by step like this and watch their positives and negatives carefully, and you can find it out and know it. Multiplying the middle column first by the top-grade grain of the right column carries the idea of bringing into step and making the same. What bringing into step and making the same means is that the top-grade grain of the middle column would also multiply the right column. For ease and simplicity, it does not speak of bringing into step and making the same, yet if you look at it with the idea of bringing into step and making the same, that is really what it means.] Next multiply the following one, and eliminate directly as well. [Liu Hui: Again removing the head of the left column.] Then, with what remains of the middle-grade grain in the middle column [Liu Hui: multiply the left column throughout] and eliminate directly. [Liu Hui: This also has the two columns multiply each other, removing the middle-grade grain from the column.] In what remains of the low-grade grain on the left, the upper number is the divisor and the lower number is the dividend. The dividend is the yield of the low-grade grain. [Liu Hui: Both the top-grade and middle-grade grain have been removed, so what remains is the yield of the low-grade grain, not of 1 bundle alone. To reduce the yield of many bundles, you must take the number of bundles of grain as the divisor. If you set out these bundles and yield of the low-grade grain, multiply the two columns, and eliminate directly, then the low-grade grain position settles itself. Divide each column's lower dividend by the bundles in its one remaining position, and you get the number of dou. That uses counting rods clumsily without saving work, which is why a separate method for reducing is made. Yet that is still not as good as keeping to its own old way. It is only to widen the range of different methods.]}
\Unit{jiuzhang-033.6}{33.6}{求中禾，以法乘中行下實，而除下禾之實。{\zhsmall 此謂中、下兩禾實。下禾一秉實數先見，將中秉求中禾，其列實以減下實。而左方下禾不唯一秉，下禾實旣以法爲母，則中行下實不以法爲母，於率不通。故先以法乘其實而同之，俱令法爲母，而除下禾實。以下禾先見之實令乘下禾秉數，卽得下禾一位之列實。減於下實，則其數是中禾之實也。}餘如中禾秉數而一，卽中禾之實。{\zhsmall 餘中禾一位之實也。故以一位秉數約之，乃得一秉之實也。}求上禾，亦以法乘右行下實，而除下禾、中禾之實。{\zhsmall 此右行三禾共實，合三位之實，故以二位秉數約之，乃得上禾一秉之實。此右行三禾共實，合中、下禾之實，其數並見，以中、下禾先見之實令乘右行中、下禾秉數以減之，故亦如前各求列實以減下實也。}餘如上禾秉數而一，卽上禾之實。實皆如法，各得一斗。{\zhsmall 三實同用。不滿法者，以法命之。母實皆當除之。}}{To find the middle-grade grain, multiply the lower dividend of the middle column by the divisor, and take away the yield of the low-grade grain. [Liu Hui: This refers to the yields of both the middle-grade and low-grade grain. The yield of 1 bundle of low-grade grain has already appeared first. When you take the middle bundles to find the middle-grade grain, you subtract its entry dividend from the lower dividend. But the low-grade grain on the left is not just 1 bundle. Since the yield of the low-grade grain already takes the divisor as its denominator, while the lower dividend of the middle column does not take the divisor as its denominator, their rates do not pass into one another. So you first multiply its dividend by the divisor to make them the same, giving both the divisor as denominator, and then take away the yield of the low-grade grain. Multiply the yield of the low-grade grain already found by the number of bundles of low-grade grain, and you get the entry dividend for the single low-grade grain position. Subtract this from the lower dividend, and that number is the yield of the middle-grade grain.] Divide the remainder by the number of bundles of middle-grade grain, and that is the yield of the middle-grade grain. [Liu Hui: What remains is the yield of the single middle-grade grain position. So reducing it by the number of bundles in that single position gives the yield of 1 bundle.] To find the top-grade grain, also multiply the lower dividend of the right column by the divisor, and take away the yields of the low-grade and middle-grade grain. [Liu Hui: This right column holds the combined yield of all three grains, uniting the yields of three positions, so you reduce it by the numbers of bundles in two positions to get the yield of 1 bundle of top-grade grain. This right column holds the combined yield of all three grains, uniting the yields of the middle-grade and low-grade grain, whose numbers have both been found. Multiply the yields of the middle-grade and low-grade grain already found by the numbers of bundles of middle-grade and low-grade grain in the right column to subtract them. So here too, just as before, you find each entry dividend to subtract it from the lower dividend.] Divide the remainder by the number of bundles of top-grade grain, and that is the yield of the top-grade grain. Divide all the dividends by the divisor, each getting 1 dou per divisor. [Liu Hui: All three dividends use it alike. Where a dividend is less than the divisor, name it by the divisor. Both the denominator and the dividend are to be divided.]}
\Unit{jiuzhang-033.7}{33.7}{今有上禾七秉，損實一斗，益之下禾二秉，而實十斗；下禾八秉，益實一斗，與上禾二秉，而實十斗。問上、下禾實一秉各幾何？荅曰：上禾一秉實一斗五十二分斗之十八，下禾一秉實五十二分斗之四十一。}{Suppose there are 7 bundles of top-grade grain whose yield, diminished by 1 dou and increased by 2 bundles of low-grade grain, is 10 dou; and 8 bundles of low-grade grain whose yield, increased by 1 dou and together with 2 bundles of top-grade grain, is 10 dou. Question: What is the yield of 1 bundle each of top-grade and low-grade grain? Answer: 1 bundle of top-grade grain yields \(1\tfrac{18}{52}\) dou, and 1 bundle of low-grade grain yields \(\tfrac{41}{52}\) dou.}
\Unit{jiuzhang-033.8}{33.8}{術曰：如方程。損之曰益，益之曰損。{\zhsmall 問者之辭雖以損益爲說，今按實云上禾七秉、下禾二秉，實十一斗；上禾二秉、下禾八秉，實九斗也。「損之曰益」，言損一斗，餘當十斗，今欲全其實，當加所損也。「益之曰損」，言益實一斗，乃滿十斗，今欲加本實，當減所加，卽得也。}損實一斗者，其實過十斗也；益實一斗者，其實不滿十斗也。{\zhsmall 重諭損益數者，各以損益之數損益之也。}}{Method: Proceed as in measures side by side. What is diminished is called increased. What is increased is called diminished. [Liu Hui: Although the wording of the question speaks in terms of diminishing and increasing, now, going by the actual yield, it says: 7 bundles of top-grade grain and 2 bundles of low-grade grain yield 11 dou, and 2 bundles of top-grade grain and 8 bundles of low-grade grain yield 9 dou. ``What is diminished is called increased'' means that when 1 dou is diminished, what remains amounts to 10 dou. Now if you want its full yield, you must add what was diminished. ``What is increased is called diminished'' means that when the yield is increased by 1 dou, it just reaches 10 dou. Now if you want to add the original yield, you must subtract what was added, and you get it.] Where the yield is diminished by 1 dou, its yield exceeds 10 dou. Where the yield is increased by 1 dou, its yield is less than 10 dou. [Liu Hui: Explaining the diminished and increased numbers a second time means diminishing or increasing each by the amount it was diminished or increased.]}
\Unit{jiuzhang-033.9}{33.9}{今有上禾二秉，中禾三秉，下禾四秉，實皆不滿斗。上取中，中取下，下取上，各一秉，而實滿斗。問上、中、下禾實一秉各幾何？荅曰：上禾一秉實二十五分斗之九，中禾一秉實二十五分斗之七，下禾一秉實二十五分斗之四。}{Suppose there are 2 bundles of top-grade grain, 3 bundles of middle-grade grain, and 4 bundles of low-grade grain, all with yields less than a dou. Top-grade takes from middle-grade, middle-grade takes from low-grade, and low-grade takes from top-grade, 1 bundle each, and the yields reach a dou. Question: What is the yield of 1 bundle each of top-grade, middle-grade, and low-grade grain? Answer: 1 bundle of top-grade grain yields \(\tfrac{9}{25}\) dou, 1 bundle of middle-grade grain yields \(\tfrac{7}{25}\) dou, and 1 bundle of low-grade grain yields \(\tfrac{4}{25}\) dou.}
\Unit{jiuzhang-033.10}{33.10}{術曰：如方程，各置所取。{\zhsmall 置上禾二秉爲右行之上，中禾三秉爲中行之中，下禾四秉爲左行之下，所取一秉及實一斗各從其位。諸行相借取之物，皆依此例。}以正負術入之。}{Method: Proceed as in measures side by side, setting out for each what it takes. [Liu Hui: Set out 2 bundles of top-grade grain at the top of the right column, 3 bundles of middle-grade grain in the middle of the middle column, and 4 bundles of low-grade grain at the bottom of the left column. The 1 bundle taken and the yield of 1 dou each follow their own position. In all columns where things are borrowed and taken from one another, follow this pattern.] Enter it by the method of positive and negative.}
\Unit{jiuzhang-033.11}{33.11}{正負術曰：{\zhsmall 今兩算得失相反，要令正負以名之。正算赤，負算黑，否則以邪正爲異。方程自有赤黑相取，左右數相推求之術，而其并減之勢不得交通，故使赤黑相消奪之。於算或減或益，同行異位殊爲二品，各有并減之差，見於下焉。著此二條，特繫之禾，以成此二條之意。故赤黑相雜，足以定上下之程；減益雖殊，足以通左右之數；差實雖分，足以應同異之率。然則其正無入負之，負無入正之，其率不妄也。}}{Method of positive and negative: [Liu Hui: Now, when two counting rods are opposite in gain and loss, we must name them positive and negative. Positive counting rods are red, and negative counting rods are black. Otherwise, you tell them apart by laying them slanted or upright. Measures side by side already has a method in which red and black take from one another and the numbers on the left and right are worked out from one another. Yet adding and subtracting cannot simply pass into one another there, so we make red and black cancel each other out. In the counting rods, some are diminished and some are increased. Within the same column, different positions fall into two distinct kinds, and each has its difference from adding or subtracting, which shows up at the bottom. We set down these two rules and tie them specifically to grain to bring out the meaning of these two rules. So red and black mixed together are enough to fix the upper and lower measures. Though diminishing and increasing differ, they are enough to let the numbers on the left and right pass into one another. Though the difference dividends are kept apart, they are enough to match the rates of like and unlike. And so, when a positive with nothing against it is made negative and a negative with nothing against it is made positive, the rate does not go astray.]}
\Unit{jiuzhang-033.12}{33.12}{同名相除，{\zhsmall 此爲以赤除赤，以黑除黑。行求相減者，爲法頭位也。然則頭位同名者，當用此條；頭位異名者，當用下條。}異名相益，{\zhsmall 益行減行，當各以其類矣。其異名者，非其類也。非其類者，猶無對也，非所得減也。故赤用黑對則除黑，無對則除赤，赤黑并於本數。此爲相益之，皆所以爲消奪。消奪之與減益成一實也。術本取要，必除行首，至於他位，不嫌多少，故或令相減，或令相并，理無同異，一也。}正無入負之，負無入正之。{\zhsmall 無入爲無對也。無所得減，則使消奪者居位也。其當以列實或減下實，而中行正負雜者，亦用此條。此條者，同名減實，異名益實，正無入負之，負無入正之也。}}{The same names are subtracted from each other, [Liu Hui: This means subtracting red from red and black from black. When columns are subtracted from each other, it is to take the head position as the rule. So when the head positions have the same name, you must use this rule. When the head positions have different names, you must use the rule below.] different names are added to each other, [Liu Hui: Whether you increase a column or diminish a column, each must go by its own kind. Those of different names are not of the same kind. What is not of the same kind is as if it had no counterpart, and cannot be subtracted. So when red is paired with black, black is removed. When there is no counterpart, red is removed, and red and black are combined into the original number. This is what we mean by adding them to each other, and all of it is for canceling out. Canceling out and diminishing or increasing come to one and the same reality. The method aims at what is essential: it must remove the head of the column. As for the other positions, it does not mind whether they are greater or smaller. So whether it makes them subtract from one another or add to one another, in principle there is no distinction of same and different. It is all one.] a positive with nothing against it is made negative, a negative with nothing against it is made positive. [Liu Hui: ``With nothing against it'' means that it has no counterpart. When there is nothing to subtract from, the canceler takes the position. When you need to subtract an entry dividend from a lower dividend, as the case may be, and the middle column mixes positives and negatives, you use this rule too. This rule is: the same names diminish the dividend, different names increase the dividend, a positive with nothing against it is made negative, and a negative with nothing against it is made positive.]}
\Unit{jiuzhang-033.13}{33.13}{其異名相除，同名相益，正無入正之，負無入負之。{\zhsmall 此條異名相除爲例，故亦與上條互取。凡正負所以記其同異，使二品互相取而已矣。言負者未必負於少，言正者未必正於多。故毎一行之中，雖復赤黑異算，無傷。然則可得使頭位常相與異名。此條之實兼通矣，遂以二條反覆一率。觀其毎與上下互相取位，則隨算而言耳，猶一術也。又本設諸行，欲因減數以相去耳，故其多少無限，令上下相命而已。若以正負相減，如數有舊増法者，每行可均之，不但數物左右之也。}}{Otherwise, different names are subtracted from each other, the same names are added to each other, a positive with nothing against it is made positive, a negative with nothing against it is made negative. [Liu Hui: This rule takes subtracting different names from each other as its pattern, so it also interchanges with the rule above. In every case, positive and negative simply mark sameness and difference, so that the two kinds take from one another, and nothing more. What is called negative is not necessarily negative for being less. What is called positive is not necessarily positive for being more. So within any single column, even if red and black are given different counting rods, it does no harm. That way, you can always make the head positions have different names from each other. What this rule actually does covers both cases, so the two rules work one rate back and forth. Look at how each exchanges positions with what is above and below: you simply speak according to the counting rods, and it is still one method. And at bottom, we set up the columns simply so that by subtracting numbers they cancel each other away. So there is no limit on how large or small they are. You merely make upper and lower match each other. If, when you subtract with positive and negative, the numbers have a previously increased divisor, you can equalize each column, not merely shift the numbers of things left and right.]}
\Unit{jiuzhang-034.1}{34.1}{今有上禾五秉，損實一斗一升，當下禾七秉；上禾七秉，損實二斗五升，當下禾五秉。問上、下禾實一秉各幾何？荅曰：上禾一秉五升，下禾一秉二升。}{Suppose there are 5 bundles of top-grade grain whose yield, diminished by 1 dou 1 sheng, matches 7 bundles of low-grade grain; and 7 bundles of top-grade grain whose yield, diminished by 2 dou 5 sheng, matches 5 bundles of low-grade grain. Question: What is the yield of 1 bundle each of top-grade and low-grade grain? Answer: 1 bundle of top-grade grain, 5 sheng; 1 bundle of low-grade grain, 2 sheng.}
\Unit{jiuzhang-034.2}{34.2}{術曰：如方程。置上禾五秉正，下禾七秉負，損實一斗一升正。{\zhsmall 言上禾五秉之實多，減其一斗一升，餘是與下禾七秉相當數也。故互其算，令相折除，以一斗一升爲差。爲差者，上禾之餘實也。}次置上禾七秉正，下禾五秉負，損實二斗五升正。以正負術八之。{\zhsmall 按：正負之術，本設列行，物程之數不限多少，必令與實上下相次，而以每行各自爲率。然而或減或益，同行異位，殊爲二品，并減之差見於下也。}}{Method: Proceed as in measures side by side. Set out 5 bundles of top-grade grain positive, 7 bundles of low-grade grain negative, and the diminished yield 1 dou 1 sheng positive. [Liu Hui: This says that the yield of 5 bundles of top-grade grain is larger. Subtracting 1 dou 1 sheng from it leaves a number matching 7 bundles of low-grade grain. So we make their counting rods opposite so that they offset and subtract from each other, taking 1 dou 1 sheng as the difference. This difference is the surplus yield of the top-grade grain.] Next set out 7 bundles of top-grade grain positive, 5 bundles of low-grade grain negative, and the diminished yield 2 dou 5 sheng positive. Enter it by the method of positive and negative {\zhsmall [this edition: \mbox{入,} enter, in the Siku quanshu, for the \mbox{八,} eight, of the print]}. [Liu Hui: I note: In the method of positive and negative, the columns we set out at the start put no limit on how large or small the numbers in the measures of things are, but they must stand in order above and below with the dividend, each column separately forming a rate. Yet some are diminished and some are increased. Within the same column, different positions fall into two distinct kinds, and the difference from adding or subtracting appears at the bottom.]}
\Unit{jiuzhang-034.3}{34.3}{今有上禾六秉，損實一斗八升，當下禾十秉；下禾十五秉，損實五升，當上禾五秉。問上、下禾實一秉各幾何？荅曰：上禾一秉實八升，下禾一秉實三升。}{Suppose there are 6 bundles of top-grade grain whose yield, diminished by 1 dou 8 sheng, matches 10 bundles of low-grade grain; and 15 bundles of low-grade grain whose yield, diminished by 5 sheng, matches 5 bundles of top-grade grain. Question: What is the yield of 1 bundle each of top-grade and low-grade grain? Answer: 1 bundle of top-grade grain yields 8 sheng, and 1 bundle of low-grade grain yields 3 sheng.}
\Unit{jiuzhang-034.4}{34.4}{術曰：如方程。置上禾六秉正，下禾十秉負，損實一斗八升正；次置上禾五秉負，下禾十五秉正，損實五升正。以正負術入之。{\zhsmall 言上禾六秉之實多，減損其一斗八升，餘是與下禾十秉相當之數，故亦互其算，而以一斗八升爲差實。差實者，下禾之餘實。}}{Method: Proceed as in measures side by side. Set out 6 bundles of top-grade grain positive, 10 bundles of low-grade grain negative, and the diminished yield 1 dou 8 sheng positive. Next set out 5 bundles of top-grade grain negative, 15 bundles of low-grade grain positive, and the diminished yield 5 sheng positive. Enter it by the method of positive and negative. [Liu Hui: This says that the yield of 6 bundles of top-grade grain is larger. Diminishing it by 1 dou 8 sheng leaves a number matching 10 bundles of low-grade grain. So we also make their counting rods opposite, and take 1 dou 8 sheng as the difference dividend. The difference dividend is the surplus yield of the low-grade grain {\zhsmall [this edition: of the top-grade grain: 6 of its bundles have 18 sheng more than 10 of the low grade]}.]}
\Unit{jiuzhang-034.5}{34.5}{今有上禾三秉，益實六斗，當下禾十秉；下禾五秉，益實一斗，當上禾二秉。問上、下禾實一秉各幾何？荅曰：上禾一秉實八斗，下禾一秉實三斗。}{Suppose there are 3 bundles of top-grade grain whose yield, increased by 6 dou, matches 10 bundles of low-grade grain; and 5 bundles of low-grade grain whose yield, increased by 1 dou, matches 2 bundles of top-grade grain. Question: What is the yield of 1 bundle each of top-grade and low-grade grain? Answer: 1 bundle of top-grade grain yields 8 dou, and 1 bundle of low-grade grain yields 3 dou.}
\Unit{jiuzhang-034.6}{34.6}{術曰：如方程。置上禾三秉正，下禾十秉負，益實六斗正；次置上禾二秉負，下禾五秉正，益實一斗正。以正負術入之。{\zhsmall 言上禾三秉之實少，益其六斗，然後於下禾十秉相當也。故亦互其算，而以六斗爲差實。差實者，下禾之餘實。}}{Method: Proceed as in measures side by side. Set out 3 bundles of top-grade grain positive, 10 bundles of low-grade grain negative, and the increased yield 6 dou positive {\zhsmall [this edition: negative, as the calculation needs]}. Next set out 2 bundles of top-grade grain negative, 5 bundles of low-grade grain positive, and the increased yield 1 dou positive {\zhsmall [this edition: negative]}. Enter it by the method of positive and negative. [Liu Hui: This says that the yield of 3 bundles of top-grade grain is smaller. Only after increasing it by 6 dou does it match 10 bundles of low-grade grain. So we also make their counting rods opposite, and take 6 dou as the difference dividend. The difference dividend is the surplus yield of the low-grade grain.]}
\Unit{jiuzhang-034.7}{34.7}{今有牛五、羊二，直金十兩；牛二、羊五，直金八兩。問牛、羊各直金幾何？荅曰：牛一直金一兩二十一分兩之十三，羊一直金二十一分兩之二十。}{Suppose there are 5 oxen and 2 sheep worth 10 liang of gold, and 2 oxen and 5 sheep worth 8 liang of gold. Question: How much gold is each ox and sheep worth? Answer: 1 ox is worth \(1\tfrac{13}{21}\) liang of gold, and 1 sheep is worth \(\tfrac{20}{21}\) liang of gold.}
\Unit{jiuzhang-034.8}{34.8}{術曰：如方程。{\zhsmall 假令爲同齊，頭位爲牛，左右行相乘定，更置牛十、羊四，直金二十兩；左行牛十、羊二十五，直金四十兩。牛數等同，金多二十兩者，羊差二十一使之然也。以少行減多行，則牛數盡，惟羊與直金之數見，可得而知也。以小推大，雖四五行不異也。}}{Method: Proceed as in measures side by side. [Liu Hui: Suppose we make them the same and bring them into step, with oxen in the head position. Once the left and right columns are fixed by multiplying each other, set out anew 10 oxen and 4 sheep worth 20 liang of gold, and in the left column 10 oxen and 25 sheep worth 40 liang of gold. The number of oxen is equal and the same. The 20 liang more of gold is brought about by the difference of 21 sheep. Subtract the smaller column from the larger column, and the number of oxen runs out. Only the numbers of sheep and of the gold they are worth remain in view, so you can find it out and know it. Reason from the small to the large, and even with four or five columns it is no different.]}
\Unit{jiuzhang-034.9}{34.9}{今有賣牛二、羊五，以買十三豕，有餘錢一千；賣牛三、豕三，以買九羊，錢適足；賣羊六、豕八，以買五牛，錢不足六百。問牛、羊、豕價各幾何？荅曰：牛價一千二百，羊價五百，豕價三百。}{Suppose there are 2 oxen and 5 sheep sold to buy 13 pigs, with a surplus of 1,000 cash; 3 oxen and 3 pigs sold to buy 9 sheep, with the cash exactly sufficient; and 6 sheep and 8 pigs sold to buy 5 oxen, with a shortfall of 600 cash. Question: What are the prices of an ox, a sheep, and a pig each? Answer: The price of an ox is 1,200, the price of a sheep is 500, and the price of a pig is 300.}
\Unit{jiuzhang-034.10}{34.10}{術曰：如方程。置牛二、羊五正，豕十三負，餘錢數正；次置牛三正，羊九負，豕三正；次置牛五負，羊六正，豕八正，不足錢負。以正負術入之。{\zhsmall 此中行買賣相折，錢適足，但互買賣算而已，故下無錢直也。設欲以此行如方程法，先令牛二徧乘左行，而以右行直除之，是終於下實虚缺矣。故注曰：「正無實負，負無實正」，方爲類也。方將以别實加不足之數與實物作實。《盈不足》章「黃金白銀」與此相當：「假令黃金九，白銀十一，稱之重適等。交易其一，金輕十三兩。問金、銀一枚各重幾何？」與此同。}}{Method: Proceed as in measures side by side. Set out 2 oxen and 5 sheep positive, 13 pigs negative, and the surplus cash positive. Next set out 3 oxen positive, 9 sheep negative, and 3 pigs positive. Next set out 5 oxen negative, 6 sheep positive, 8 pigs positive, and the shortfall cash negative. Enter it by the method of positive and negative. [Liu Hui: In this middle column, buying and selling offset each other and the cash is exactly sufficient. You simply set opposite counting rods for buying and selling, so there is no cash value at the bottom. Suppose you want to work this column by the method of measures side by side. First you multiply the left column throughout by the 2 oxen and eliminate directly with the right column. That leaves the lower dividend empty and missing. So the note says: ``a positive with no dividend is made negative, a negative with no dividend is made positive.'' Only then do they fall into the same kind. We are then about to add the separate dividend to the shortfall number to serve as the dividend for the actual things. ``Gold and Silver'' in the Too Much and Not Enough chapter corresponds to this: ``Assume there are 9 of gold and 11 of silver. When weighed, their weights are exactly equal. Exchange 1 of each, and the gold is 13 liang lighter. Question: What is the weight of 1 piece each of gold and silver?'' It is the same as this.]}
\Unit{jiuzhang-034.11}{34.11}{今有五雀、六燕，集稱之衡，雀俱重，燕俱輕。一雀一燕交而處，衡適平。并燕、雀重一斤。問燕、雀一枚各重幾何？荅曰：雀重一兩十九分兩之十三，燕重一兩十九分兩之五。}{Suppose there are 5 sparrows and 6 swallows gathered and weighed on a balance. The sparrows together are heavy and the swallows together are light. When 1 sparrow and 1 swallow exchange places, the balance is exactly level. Combined, the swallows and sparrows weigh 1 jin. Question: What is the weight of 1 swallow and 1 sparrow each? Answer: A sparrow weighs \(1\tfrac{13}{19}\) liang, and a swallow weighs \(1\tfrac{5}{19}\) liang.}
\Unit{jiuzhang-034.12}{34.12}{術曰：如方程，交易質之，各重八兩。{\zhsmall 此四雀一燕與一雀五燕衡適平，并重一斤，故各八兩。列兩行程數，左行頭位其數是一，可省乘。令右行徧乘左行，而取其法實於左。左行數多，以右行取其數。左頭位減盡，中法下實，卽每枚當重宜可知也。按：此四雀一燕與一雀五燕其重等，是三雀四燕重相當，雀率重四，燕率重三也。諸再程之率，皆可異術求之，卽其數也。}}{Method: Proceed as in measures side by side. Exchange and match them, and each weighs 8 liang. [Liu Hui: Here 4 sparrows and 1 swallow are exactly level on the balance with 1 sparrow and 5 swallows. Combined they weigh 1 jin, so each weighs 8 liang. When you list the measure numbers of the two columns, the head position of the left column has the number 1, so you can skip multiplying. Have the right column multiply the left column throughout, and take the divisor and dividend on the left. The left column's numbers are larger, so take them away using the right column. When the left head position is subtracted away completely, the middle is the divisor and the bottom is the dividend, so you can readily know what each one weighs. I note: Here 4 sparrows and 1 swallow are equal in weight to 1 sparrow and 5 swallows. That means 3 sparrows and 4 swallows match in weight, so the weight rate of a sparrow is 4 and the weight rate of a swallow is 3. All rates of two measures can be found by another method, and give the same numbers.]}
\Unit{jiuzhang-034.13}{34.13}{今有甲、乙二人持錢，不知其數。甲得乙半而錢五十，乙得甲太半而亦錢五十。問甲、乙持錢各幾何？荅曰：甲持三十七錢半，乙持二十五錢。}{Suppose there are two people, A and B, holding cash of unknown amounts. When A gets \(\tfrac{1}{2}\) of B's, the cash is 50. When B gets \(\tfrac{2}{3}\) of A's, the cash is also 50. Question: How much cash do A and B each hold? Answer: A holds \(37\tfrac{1}{2}\) cash, and B holds 25 cash.}
\Unit{jiuzhang-034.14}{34.14}{術曰：如方程，損益之。{\zhsmall 此問者言一甲半乙而五十，太半甲一乙亦五十也。各以分母乘其全，内子，行定：二甲一乙而錢一百，二甲三乙而錢一百五十。於是乃如方程。諸物有分者倣此。}}{Method: Proceed as in measures side by side, diminishing and increasing them. [Liu Hui: What this question says is that 1 A and \(\tfrac{1}{2}\) B make 50, and \(\tfrac{2}{3}\) of A and 1 B also make 50. Multiply each whole by its denominator and add in the numerator, and the columns are fixed: 2 A and 1 B make 100 cash, and 2 A and 3 B make 150 cash. Then proceed as in measures side by side. For all things that have fractions, follow this model.]}
\Unit{jiuzhang-034.15}{34.15}{今有二馬、一牛價過一萬，如半馬之價；一馬、二牛價不滿一萬，如半牛之價。問牛、馬價各幾何？荅曰：馬價五千四百五十四錢十一分錢之六，牛價一千八百一十八錢十一分錢之二。}{Suppose there are 2 horses and 1 ox whose price exceeds 10,000 by the price of \(\tfrac{1}{2}\) a horse, and 1 horse and 2 oxen whose price is less than 10,000 by the price of \(\tfrac{1}{2}\) an ox. Question: What are the prices of an ox and a horse each? Answer: The price of a horse is \(5{,}454\tfrac{6}{11}\) cash, and the price of an ox is \(1{,}818\tfrac{2}{11}\) cash.}
\Unit{jiuzhang-034.16}{34.16}{術曰：如方程，損益之。{\zhsmall 此一馬半與一牛價直一萬也，二牛半與一馬亦直一萬也。一馬半與一牛，通分内子，右行爲三馬二牛，直錢二萬；二牛半於一馬，通分内子，左行爲二馬五牛，直錢二萬也。}}{Method: Proceed as in measures side by side, diminishing and increasing them. [Liu Hui: Here \(1\tfrac{1}{2}\) horses and 1 ox are worth 10,000, and \(2\tfrac{1}{2}\) oxen and 1 horse are also worth 10,000. For \(1\tfrac{1}{2}\) horses and 1 ox, convert into parts and add in the numerator: the right column becomes 3 horses and 2 oxen, worth 20,000 cash. For \(2\tfrac{1}{2}\) oxen with 1 horse, convert into parts and add in the numerator: the left column becomes 2 horses and 5 oxen, worth 20,000 cash.]}
\Unit{jiuzhang-034.17}{34.17}{今有武馬一匹，中馬二匹，下馬三匹，皆載四十石，至阪，皆不能上。武馬借中馬一匹，中馬借下馬一匹，下馬借武馬一匹，乃皆上。問武、中、下馬一匹各力引幾何？荅曰：武馬一匹力引二十二石七分石之六，中馬一匹力引十七石七分石之一，下馬一匹力引五石七分石之五。}{Suppose there is 1 warhorse, 2 middle-grade horses, and 3 low-grade horses, all carrying 40 dan. Coming to a slope, none of them can get up. The warhorse borrows 1 middle-grade horse, the middle-grade horses borrow 1 low-grade horse, and the low-grade horses borrow 1 warhorse, and then all of them get up. Question: What is the pulling strength of 1 warhorse, 1 middle-grade horse, and 1 low-grade horse each? Answer: 1 warhorse has a pulling strength of \(22\tfrac{6}{7}\) dan, 1 middle-grade horse has a pulling strength of \(17\tfrac{1}{7}\) dan, and 1 low-grade horse has a pulling strength of \(5\tfrac{5}{7}\) dan.}
\Unit{jiuzhang-034.18}{34.18}{術曰：如方程，各置所借，以正負術入之。}{Method: Proceed as in measures side by side, setting out for each what it borrows, and enter it by the method of positive and negative.}
\Unit{jiuzhang-035.1}{35.1}{今有五家共井，甲二綆不足如乙一綆，乙三綆不足如丙一綆，丙四綆不足如丁一綆，丁五綆不足如戊一綆，戊六綆不足如甲一綆。各得所不足一綆，皆逮。問井深、綆長各幾何？荅曰：井深七丈二尺一寸，甲綆長二丈六尺五寸，乙綆長一丈九尺一寸，丙綆長一丈四尺八寸，丁綆長一丈二尺九寸，戊綆長七尺六寸。}{Suppose there are 5 families sharing a well: 2 of A's well-ropes fall short by 1 of B's well-ropes, 3 of B's well-ropes fall short by 1 of C's well-ropes, 4 of C's well-ropes fall short by 1 of D's well-ropes, 5 of D's well-ropes fall short by 1 of E's well-ropes, and 6 of E's well-ropes fall short by 1 of A's well-ropes. When each gets the 1 well-rope it is short of, all reach. Question: What are the depth of the well and the length of each well-rope? Answer: The well is 7 zhang 2 chi 1 cun deep, A's well-rope is 2 zhang 6 chi 5 cun long, B's well-rope is 1 zhang 9 chi 1 cun long, C's well-rope is 1 zhang 4 chi 8 cun long, D's well-rope is 1 zhang 2 chi 9 cun long, and E's well-rope is 7 chi 6 cun long.}
\Unit{jiuzhang-035.2}{35.2}{術曰：如方程，以正負術入之。{\zhsmall 此率初如方程爲之，名各一逮井。其後法得七百二十一，實七十六，是爲七百二十一綆而七十六逮井，而戊一綆逮之數定，逮七百二十一分之七十六。是故七百二十一爲井深，七十六爲戊綆之長，舉率以言之。}}{Method: Proceed as in measures side by side, and enter it by the method of positive and negative. [Liu Hui: For these rates, you first work them as in measures side by side, naming each as 1 reach of the well. Afterward, the divisor comes out 721 and the dividend 76. That means 721 well-ropes make 76 reaches of the well, so the amount reached by 1 of E's well-ropes is fixed: it reaches \(\tfrac{76}{721}\). For this reason, we take 721 as the depth of the well and 76 as the length of E's well-rope, stating it in terms of the rates.]}
\Unit{jiuzhang-035.3}{35.3}{今有白禾二步，靑禾三步，黃禾四步，黑禾五步，實各不滿斗。白取靑、黃，靑取黃、黑，黃取黑、白，黑取白、靑，各一步，而實滿斗。問白、靑、黃、黑禾實一步各幾何？荅曰：白禾一步實一百一十一分斗之三十三，靑禾一步實一百一十一分斗之二十八，黃禾一步實一百一十一分斗之十七，黑禾一步實一百一十一分斗之十。}{Suppose there are 2 bu of white grain, 3 bu of blue-green grain, 4 bu of yellow grain, and 5 bu of black grain, each with a yield less than a dou. White takes from blue-green and yellow, blue-green takes from yellow and black, yellow takes from black and white, and black takes from white and blue-green, 1 bu from each, and the yields reach a dou. Question: What is the yield of 1 bu each of white, blue-green, yellow, and black grain? Answer: 1 bu of white grain yields \(\tfrac{33}{111}\) dou, 1 bu of blue-green grain yields \(\tfrac{28}{111}\) dou, 1 bu of yellow grain yields \(\tfrac{17}{111}\) dou, and 1 bu of black grain yields \(\tfrac{10}{111}\) dou.}
\Unit{jiuzhang-035.4}{35.4}{術曰：如方程，各置所取，以正負術入之。}{Method: Proceed as in measures side by side, setting out for each what it takes, and enter it by the method of positive and negative.}
\Unit{jiuzhang-035.5}{35.5}{今有甲禾二秉，乙禾三秉，丙禾四秉，重皆過於石。甲二重如乙一，乙三重如丙一，丙四重如甲一。問甲、乙、丙禾一秉各重幾何？荅曰：甲禾一秉重二十三分石之十七，乙禾一秉重二十三分石之十一，丙禾一秉重二十三分石之十。}{Suppose there are 2 bundles of grain A, 3 bundles of grain B, and 4 bundles of grain C, all weighing more than a dan. A's 2 are heavier by as much as B's 1, B's 3 are heavier by as much as C's 1, and C's 4 are heavier by as much as A's 1. Question: What is the weight of 1 bundle each of grain A, B, and C? Answer: 1 bundle of grain A weighs \(\tfrac{17}{23}\) dan, 1 bundle of grain B weighs \(\tfrac{11}{23}\) dan, and 1 bundle of grain C weighs \(\tfrac{10}{23}\) dan.}
\Unit{jiuzhang-035.6}{35.6}{術曰：如方程，置重過於石之物爲負。{\zhsmall 此問者言甲禾二秉之重過於一石也。其過者幾何？如乙一秉重矣。互其算，令相折除，以石爲之差實。差實者，如甲禾餘實，故置算相與同也。}以正負術入之。{\zhsmall 此入頭位異名相除者，正無入正之，負無入負之也。}}{Method: Proceed as in measures side by side, setting the thing by which the weight exceeds a dan as negative. [Liu Hui: What this question says is that the weight of 2 bundles of grain A exceeds 1 dan. By how much does it exceed it? By as much as the weight of 1 bundle of grain B. Make their counting rods opposite so that they offset and subtract from each other, taking the dan as the difference dividend. The difference dividend is like the surplus yield of grain A, so the counting rods are set out with the same sign.] Enter it by the method of positive and negative. [Liu Hui: This enters by the rule where head positions of different names are subtracted from each other: a positive with nothing against it is made positive, and a negative with nothing against it is made negative.]}
\Unit{jiuzhang-035.7}{35.7}{今有令一人，吏五人，從者十人，食雞十；令十人，吏一人，從者五人，食雞八；令五人，吏十人，從者一人，食雞六。問令、吏、從者食雞各幾何？荅曰：令一人食一百二十二分雞之四十五，吏一人食一百二十二分雞之四十一，從者一人食一百二十二分雞之九十七。}{Suppose there is 1 magistrate, 5 clerks, and 10 attendants who eat 10 chickens; 10 magistrates, 1 clerk, and 5 attendants who eat 8 chickens; and 5 magistrates, 10 clerks, and 1 attendant who eat 6 chickens. Question: How much chicken do a magistrate, a clerk, and an attendant each eat? Answer: 1 magistrate eats \(\tfrac{45}{122}\) of a chicken, 1 clerk eats \(\tfrac{41}{122}\) of a chicken, and 1 attendant eats \(\tfrac{97}{122}\) of a chicken.}
\Unit{jiuzhang-035.8}{35.8}{術曰：如方程，以正負術入之。}{Method: Proceed as in measures side by side, and enter it by the method of positive and negative.}
\Unit{jiuzhang-035.9}{35.9}{今有五羊、四犬、三雞、二兔，直錢一千四百九十六；四羊、二犬、六雞、三兔，直錢一千一百七十五；三羊、一犬、七雞、五兔，直錢九百五十八；二羊、三犬、五雞、一兔，直錢八百六十一。問羊、犬、雞、兔價各幾何？荅曰：羊價一百七十七，犬價一百二十一，雞價二十三，兔價二十九。}{Suppose there are 5 sheep, 4 dogs, 3 chickens, and 2 rabbits worth 1,496 cash; 4 sheep, 2 dogs, 6 chickens, and 3 rabbits worth 1,175 cash; 3 sheep, 1 dog, 7 chickens, and 5 rabbits worth 958 cash; and 2 sheep, 3 dogs, 5 chickens, and 1 rabbit worth 861 cash. Question: What are the prices of a sheep, a dog, a chicken, and a rabbit each? Answer: The price of a sheep is 177, the price of a dog is 121, the price of a chicken is 23, and the price of a rabbit is 29.}
\Unit{jiuzhang-035.10}{35.10}{術曰：如方程，以正負術入之。}{Method: Proceed as in measures side by side, and enter it by the method of positive and negative.}
\Unit{jiuzhang-035.11}{35.11}{今有麻九斗，麥七斗，菽三斗，荅二斗，𮮐五斗，直錢一百四十；麻七斗，麥六斗，菽四斗，荅五斗，𮮐三斗，直錢一百二十八；麻三斗，麥五斗，菽七斗，荅六斗，𮮐四斗，直錢一百一十六；麻二斗，麥五斗，菽三斗，答九斗，𮮐四斗，直錢一百一十二；麻一斗，麥三斗，菽二斗，荅八斗，𮮐五斗，直錢九十五。問一斗直幾何？荅曰：麻一斗七錢，麥一斗四錢，菽一斗三錢，荅一斗五錢，𮮐一斗六錢。}{Suppose there are 9 dou of hemp seed, 7 dou of wheat, 3 dou of soybeans, 2 dou of small beans, and 5 dou of glutinous millet, worth 140 cash; 7 dou of hemp seed, 6 dou of wheat, 4 dou of soybeans, 5 dou of small beans, and 3 dou of glutinous millet, worth 128 cash; 3 dou of hemp seed, 5 dou of wheat, 7 dou of soybeans, 6 dou of small beans, and 4 dou of glutinous millet, worth 116 cash; 2 dou of hemp seed, 5 dou of wheat, 3 dou of soybeans, 9 dou of small beans, and 4 dou of glutinous millet, worth 112 cash; and 1 dou of hemp seed, 3 dou of wheat, 2 dou of soybeans, 8 dou of small beans, and 5 dou of glutinous millet, worth 95 cash. Question: How much is 1 dou worth? Answer: 1 dou of hemp seed, 7 cash; 1 dou of wheat, 4 cash; 1 dou of soybeans, 3 cash; 1 dou of small beans, 5 cash; 1 dou of glutinous millet, 6 cash.}
\Unit{jiuzhang-035.12}{35.12}{術曰：如方程，以正負術入之。{\zhsmall 此麻麥與均輸、少廣章之重衰、積分，皆爲大事。其拙於精理徒按本術者，或用算而布氊，方好煩而喜誤，曾不知其非，反欲以多爲貴。故其算也，莫不闇於設通而專於一端。至於此類，苟務其成，然或失之，不可謂要約。更有異術者，庖丁解牛，游刅理間，故能歷久其刅如新。夫數，猶刅也，易簡用之則動中庖丁之理，故能和神愛刅，速而寡尤。凡《九章》爲大事，按法皆不盡一百算也。雖布算不多，然足以算多。世人多以方程爲難，或盡布算之象在綴正負而已，未暇以論其設動無方，斯膠柱調瑟之類。聊復恢演，爲作新術，著之於此，將亦啓導疑意。網羅道精，豈傳之空言？記其施用之例，著䇿之數，每舉一隅焉。}}{Method: Proceed as in measures side by side, and enter it by the method of positive and negative. [Liu Hui: This hemp-seed and wheat problem, together with the compound grades and accumulated fractions of the Fair Transport and Small Width chapters, are all major undertakings. Those who are clumsy at subtle principles and merely follow the original method sometimes cover a whole felt mat with counting rods. They love complication and are prone to error, never realizing what is wrong with this, and instead prize using many. So in their calculations, none of them fails to be in the dark about contriving ways through while sticking exclusively to one end. When it comes to things of this sort, they carelessly push just to get it done, yet sometimes miss the mark. You cannot call that concise and essential. When there is another method as well, it is like Cook Ding carving an ox. Guiding his blade through the natural seams, he could go on for a long time with his blade as good as new. Numbers are like a blade. Use them with ease and simplicity, and every move hits Cook Ding's principle. That way you keep your mind in harmony and spare the blade, work fast, and make few mistakes. In every case, when the \emph{Nine Chapters} deals with major undertakings, if you follow the rules none of them uses up all 100 counting rods. Though not many rods are laid out, they are enough to calculate much. People in the world mostly take measures side by side to be hard. Some think the whole picture of laying out counting rods lies merely in stringing together positives and negatives, never taking time to discuss how its setups and moves have no fixed way. That is just like gluing the bridges to tune a zither. So I have ventured to expand and develop it further, making a new method and setting it down here, hoping also to open up and guide hesitant minds. To gather in the essence of the Way, how could you pass it on in bare words? I record examples of its practical use and note the number of rods, each time lifting one corner.]}
\Unit{jiuzhang-035.13}{35.13}{{\zhsmall 方程新術曰：以正負術入之。令左右相減，先去下實，又轉去物位，求其一行二物正負相借者，易其相當之率。又令二物與他行互相去取，轉其二物相借之數，卽皆相當之率也。各據二物相當之率，對易其數，卽各當之率也。更置減行及其下實，各以其物本率今有之，求其所同，并以爲法。其當相并而行中正負雜者，同名相從，異名相消，餘以爲法。以下實爲實。實如法，卽合所問也。一物各以本率今有之，卽皆合所問也。率不通者，齊之。}}{[Liu Hui: New method of measures side by side: Enter it by the method of positive and negative. Subtract the left and right columns from each other. First remove the lower dividend, then turn to removing the positions of things, looking for a column where two things borrow against each other as positive and negative, and exchange them for their corresponding rates. Next have these two things and the other columns eliminate and take from each other, shifting the numbers where two things borrow against each other, and all of these are corresponding rates. Going by each pair's corresponding rate for two things, swap their numbers across, and these are each thing's respective rates. Set out anew a subtracted column together with its lower dividend. Apply the suppose-there-is rule to each thing by its own rate to find what makes them the same, and add them as the divisor. When they are to be added together and positives and negatives are mixed in the column, the same names go together and different names cancel each other, and the remainder is taken as the divisor. Take the lower dividend as the dividend. Divide the dividend by the divisor, and that fits what was asked. From that one thing, apply the suppose-there-is rule to each by its own rate, and all will fit what was asked. Where the rates do not pass into one another, bring them into step.]}
\Unit{jiuzhang-035.14}{35.14}{{\zhsmall 其一術曰：置羣物通率爲列衰。更置減行羣物之數，各以其率乘之，并以爲法。其當相并而行中正負雜者，同名相從，異名相消，餘爲法。以減行下實乘列衰，各自爲實。實如法而一，卽得。}}{[Liu Hui: One of the methods: Set out the rates that let the various things pass into one another as the row of grades. Set out anew the numbers of the various things in a subtracted column, multiply each by its rate, and add them as the divisor. When they are to be added together and positives and negatives are mixed in the column, the same names go together and different names cancel each other, and the remainder is the divisor. Multiply the row of grades by the lower dividend of the subtracted column, each separately as a dividend. Divide each dividend by the divisor, and you get the answer.]}
\Unit{jiuzhang-035.15}{35.15}{{\zhsmall 以舊術爲之，凡應置五行。今欲要約，先置第三行，以減第四行及減第三行。次置第二行，以第二行減第三行，去其頭位。次置右行，去其頭位。次以第四行減左行頭位。次以左行去第四行及第二行頭位。次以第五行減第二行頭位，餘可半。次以第二行去第四行頭位，餘約之爲法、實，如法而一，得空，卽有𮮐價。以法減第二行，得荅價；左行得麥價；第三行麻價；右行得菽價。如此凡用七十七算。}}{[Liu Hui: If you do this by the old method, in all you should set out 5 columns. Now, wanting to be concise, first set out the third column, to subtract it from the fourth column and subtract it from the third column. Next set out the second column. Subtract the second column from the third column, removing its head position. Next set out the right column, and remove its head position. Next subtract the fourth column from the head position of the left column. Next use the left column to remove the head positions of the fourth column and the second column. Next subtract the fifth column from the head position of the second column. The remainder can be halved. Next use the second column to remove the head position of the fourth column. Reduce the remainder to serve as the divisor and dividend, divide by the divisor, and you get a blank, which gives the price of glutinous millet. By the rule, subtracting from the second column gives the price of small beans. The left column gives the price of wheat, the third column the price of hemp seed, and the right column gives the price of soybeans. Done like this, in all you use 77 counting rods.]}
\Unit{jiuzhang-035.16}{35.16}{{\zhsmall 以新術爲此：先以第四行減第三行。次以第三行去右行及第二行、第四行下位，又以減右行下位，不足減乃止。次以左行減第三行下位。次以第三行去左行下位。訖，廢去第三行。次以第四行去左行下位，右行當左行下位。次以右行去第二行及第四行下位。次以第二行減第四行及左行願位。次以第四行減右行菽位，不足減乃止。次以左行減第二行頭位，餘可再半。次以第四行去右行及第二行頭位。次以第二行去右行頭位，餘約之，上得五，下得三，是菽五當荅三。}}{[Liu Hui: Doing this by the new method: First subtract the fourth column from the third column. Next use the third column to remove the lower positions of the right column, the second column, and the fourth column. Then subtract it again from the lower position of the right column, stopping when there is not enough to subtract. Next subtract the left column from the lower position of the third column. Next use the third column to remove the lower position of the left column. When this is done, discard the third column. Next use the fourth column to remove the lower position of the left column, and the right column matches the lower position of the left column. Next use the right column to remove the lower positions of the second column and the fourth column. Next subtract the second column from the wish positions {\zhsmall [this edition: \mbox{頭,} head, is meant]} of the fourth column and the left column. Next subtract the fourth column from the soybean position of the right column, stopping when there is not enough to subtract. Next subtract the left column from the head position of the second column. The remainder can be halved twice. Next use the fourth column to remove the head positions of the right column and the second column. Next use the second column to remove the head position of the right column. Reducing the remainder gives 5 above and 3 below, which means 5 of soybeans match 3 of small beans.]}
\Unit{jiuzhang-035.17}{35.17}{{\zhsmall 次以左行去第三行菽位，又以減第四行及右行菽位，不足減乃止。次以右行減第二行頭位，不足減乃止。次以第三行去左行頭位。次以左行去右行頭位，餘上得六，下得五，是爲荅六當𮮐五。次以右行去左行荅位，餘約之，上爲二，下爲三。次以左行去第二行下位。以第二行去第四行下位，又以減左行下位。次右行去第二行下位，餘上得三，下得四，是爲麥三當菽四。次以第二行減第四行下位。次以第四行去第二行下位，餘上得四，下得七，是爲麻四當麥七。是爲相當之率舉矣。據麻四當麥七，卽爲麻價率七而麥價率四；又麥三當菽四，卽爲麥價率四而菽價率三；又荅六當𮮐五，卽爲荅價率五而𮮐價率六；而率通矣。}}{[Liu Hui: Next use the left column to remove the soybean position of the third column, and also subtract it from the soybean positions of the fourth column and the right column, stopping when there is not enough to subtract. Next subtract the right column from the head position of the second column, stopping when there is not enough to subtract. Next use the third column to remove the head position of the left column. Next use the left column to remove the head position of the right column. The remainder gives 6 above and 5 below, which is 6 of small beans matching 5 of glutinous millet. Next use the right column to remove the small-bean position of the left column. Reducing the remainder gives 2 above and 3 below. Next use the left column to remove the lower position of the second column. Use the second column to remove the lower position of the fourth column, and also subtract it from the lower position of the left column. Next the right column removes the lower position of the second column. The remainder gives 3 above and 4 below, which is 3 of wheat matching 4 of soybeans. Next subtract the second column from the lower position of the fourth column. Next use the fourth column to remove the lower position of the second column. The remainder gives 4 above and 7 below, which is 4 of hemp seed matching 7 of wheat. With this, all the corresponding rates have been brought out. Going by 4 of hemp seed matching 7 of wheat, the price rate of hemp seed is 7 and the price rate of wheat is 4. Again, 3 of wheat matching 4 of soybeans makes the price rate of wheat 4 and the price rate of soybeans 3. Again, 6 of small beans matching 5 of glutinous millet makes the price rate of small beans 5 and the price rate of glutinous millet 6. And the rates pass into one another.]}
\Unit{jiuzhang-035.18}{35.18}{{\zhsmall 更置第三行，以第四行減之，餘有麻一斗、菽四斗、荅三斗負，下實四正。求其同爲麻之數，以菽率三、荅率五各乘菽、荅斗數，如麻率七而一，菽得一斗七分斗之五正，荅得二斗七分斗之一負，則菽、荅化爲麻。以并之，令同名相從，異名相消，餘爲定麻七分斗之四，以爲法。置下實四爲實，以分母乘之，實得二十八，而分子化爲法矣。以法除，得七，卽麻一斗之價。置麥率四、菽率三、荅率五、𮮐率六，皆以其斗數乘之，各自爲實，以麻率七爲法，所得卽同爲麻之數。}}{[Liu Hui: Set out the third column anew and subtract the fourth column from it. What remains is 1 dou of hemp seed, 4 dou of soybeans, 3 dou of small beans negative, and the lower dividend 4 positive. To find their numbers made the same as hemp seed, multiply the numbers of dou of soybeans and small beans by the soybean rate 3 and the small-bean rate 5 respectively, and divide by the hemp-seed rate 7. Soybeans give \(1\tfrac{5}{7}\) dou positive, and small beans give \(2\tfrac{1}{7}\) dou negative. So soybeans and small beans are turned into hemp seed. Add them together, letting the same names go together and different names cancel each other, and the remainder is \(\tfrac{4}{7}\) dou of fixed hemp seed, taken as the divisor. Set out the lower dividend 4 as the dividend, multiply it by the denominator so that the dividend becomes 28, and the numerator becomes the divisor. Divide by the divisor and you get 7, which is the price of 1 dou of hemp seed. Set out the wheat rate 4, soybean rate 3, small-bean rate 5, and glutinous-millet rate 6. Multiply all of them by their numbers of dou, each separately as a dividend, and take the hemp-seed rate 7 as the divisor. What you get is the numbers made the same as hemp seed.]}
\Unit{jiuzhang-035.19}{35.19}{{\zhsmall 亦可使置本行實與物，同通之，各以本率今有之，求其本率所得，并以爲法。如此則無正負之異矣，擇異同而已。又可以一術爲之：置五行通率，爲麻七、麥四、菽三、荅五、𮮐六，以爲列衰。減行麻一斗，菽四斗正，荅三斗負，各以其率乘之。訖，令同名相從，異名相消，餘爲法。又置下實乘列衰，所得各爲實。此可以實約法，則不復乘列衰，各以列衰如所約，知其價。如此則凡用一百二十四算也。}}{[Liu Hui: You can also set out the dividend and items of an original column, make them the same and let them pass into one another, apply the Suppose-there-is method to each by its own rate, find what each yields at its own rate, and add them to make the divisor. Done this way, there is no distinction of positive and negative. You just pick out what is different and what is the same. You can also do it by another method. Set out the common rates of the five columns as the row of grades: 7 for hemp seed, 4 for wheat, 3 for soybeans, 5 for small beans, and 6 for glutinous millet. In a reduced column there is 1 dou of hemp seed, 4 dou of soybeans positive, and 3 dou of small beans negative. Multiply each by its rate. When this is done, let those of the same name combine with each other and those of different names cancel each other out, and take the remainder as the divisor. Again, set out the lower dividend and multiply the row of grades by it. Each result makes a dividend. Here you can reduce the divisor by the dividend, and then you do not multiply the row of grades again. Divide each entry of the row of grades by the reduced divisor, and you know its price. Done in this way, it uses 124 calculations in all.]}
\Unit{jiuzhang-035.20}{35.20}{《九章算術》卷八訂訛 休寧 載震 東原}{Nine Chapters on the Mathematical Art, Book 8: Corrections of Errors. Dai Zhen {\zhsmall [this edition: 載 in the print for \mbox{戴,} Dai]}, Dongyuan, of Xiuning}
\Unit{jiuzhang-035.21}{35.21}{術曰：置上禾三秉，中禾二秉，下禾一秉，實三十九斗，於右方。中、左禾列如右方。以右行上禾徧乘中行，而以直除。{\zhsmall 古字直、値通用，直除猶言對減也。以右行上禾徧乘中行，復以中行上禾徧乘右行，然後可相對減。古人文省，故但舉一以該之。}}{Method: Set out 3 bundles of top-grade grain, 2 bundles of middle-grade grain, 1 bundle of low-grade grain, and a yield of 39 dou on the right. Lay out the middle and left columns of grain like the right. Multiply the middle column throughout by the top-grade grain of the right column, and eliminate directly. [Dai Zhen: In ancient writing, the words for ``direct'' and ``opposite'' were used interchangeably, so ``eliminate directly'' is like saying ``subtract opposite entries.'' You multiply the middle column throughout by the top-grade grain of the right column, and again multiply the right column throughout by the top-grade grain of the middle column. Only then can you subtract them opposite each other. The ancients wrote concisely, so they mentioned only one to cover both.]}
\Unit{jiuzhang-036.1}{36.1}{又乘其次，亦以直除。{\zhsmall 此謂右行上禾徧乘左行，復以左行上禾徧乘右行，亦相對減。古人文多省畧。}}{Again multiply the next one, and also eliminate directly. [Dai Zhen: This means multiplying the left column throughout by the top-grade grain of the right column, again multiplying the right column throughout by the top-grade grain of the left column, and also subtracting them opposite each other. The ancients often wrote elliptically.]}
\Unit{jiuzhang-036.2}{36.2}{然以中行中禾不盡者{\zhsmall 古人單用然字，不曰然後者，然猶乃也。}徧乘左行。{\zhsmall 此以中行、左行所減之餘，如前徧乘，文亦從省。}}{Then, by what remains unexhausted of the middle-grade grain in the middle column, [Dai Zhen: The ancients used ``so'' alone instead of saying ``and then,'' for ``so'' here means ``then.''] multiply the left column throughout. [Dai Zhen: Here you take the remainders from subtracting the middle and left columns and multiply throughout as before. The wording is again abbreviated.]}
\Unit{jiuzhang-036.3}{36.3}{用算繁而不省，所以别爲法，約也。然猶不如自用其舊，廣異法也。{\zhsmall 「用法繁而不省」以下，訛舛衍文。}}{[Liu Hui: Using calculations is cumbersome and not economical, which is why a separate method is made, for brevity. Yet it is still not as good as using the old one itself. It is to broaden the variety of methods.] [Dai Zhen: From ``using the method is cumbersome and not economical'' onward, the text is corrupt and confused, with extraneous words.]}
\Unit{jiuzhang-036.4}{36.4}{益行減行，當各以其類矣。其異名者，非其類也。非其類者，猶無對也，非所得減也。故赤用黑對則除黑，無對則除赤。赤黑并於本數，此爲相益之。皆所以爲消奪，消奪之與減益成一實也。{\zhsmall 此注多訛舛。據方程術，無論物有幾品，遞減至一物乃止；又以赤黑别正負。首位赤減赤、黑減黑者，同名伯除也；次位以下遇赤用黑對則相益，此條是也。首位赤減黑、黑減赤者，異名相除也；次位以下遇皆赤皆黑則相益，後條是也。由此言之，注之謬顯然。葢傳寫失真，後人復妄加改竄，遂不可通。}}{[Liu Hui: Increasing a column and subtracting from a column should each go according to its kind. Those of different names are not of the same kind. What is not of the same kind is like having no counterpart, and is not something that can be subtracted. So when red is paired against black, you remove black. When there is no counterpart, you remove red. Red and black are combined into the original number. This is adding them to each other. All of this is for canceling and taking away, and canceling and taking away amount to one and the same reality as subtracting and adding.] [Dai Zhen: This commentary is full of corruptions and confusions. By the method of measures side by side, no matter how many kinds of items there are, you subtract step by step until one item remains, and stop. Red and black are also used to tell positive and negative apart. When in the first position red is subtracted from red or black from black, this is ``the same names are subtracted from each other'' {\zhsmall [this edition: 伯 in the print for \mbox{相,} each other]}. When in the second position and below you meet red paired against black, they are added to each other. This is the present rule. When in the first position red is subtracted from black or black from red, this is ``different names are subtracted from each other.'' When in the second position and below you meet all red or all black, they are added to each other. This is the following rule. Seen from this, the error in the commentary is obvious. Copying must have lost the true text, and later people again recklessly altered and tampered with it, so that it became unintelligible.]}
\Unit{jiuzhang-036.5}{36.5}{正無入負之。{\zhsmall 入字原本訛作人，下文及注並同。據注云「無入爲無對也」，無對之說亦未分曉。釋方程者專爲遇空位起例，而左右兩行相對減，或正宜變爲負，或負宜變爲正，往往不得其義例。今考同名相除、異名相益者，如下實左右俱正，所減之餘屬左行則去右行，屬右行則去左行。其物品以正減正，餘在所去之行，爲正無入；以負減負，餘在所去之行，爲負無入；以正從負，爲正無入；以負從正，爲負無入。負對空位而負數在所去之行，與以負減負同例；正對空位而正數在所去之行，與以正從負同例。此皆所謂正無入負之、負無入正之也。異名相除、同名相益者，如下實左右俱正，并爲一數，則無分於左右。其物品以負減正，餘或左或右，爲正無入；以正減負，餘或左或右，爲負無入；以正從正，爲正無入；以負從負，爲負無入。正對空位，與以負減正同例；負對空位，與以負從負同例。此皆所謂正無入正之、負無入負之也。由是言之，在所去之行則其數無入，而或左或右以與無分於左右合爲一行，因亦謂之無入。人字乃傳寫之誤，明矣。今悉改正。}}{A positive with nothing to enter is made negative. [Dai Zhen: In the original edition, the word ``enter'' was corrupted into ``person,'' and the same holds in the text below and in the commentary. According to the commentary, ``with nothing to enter means having no counterpart,'' yet the explanation of ``having no counterpart'' is also not clear. Those who explain measures side by side set up rules only for meeting an empty position. Yet when the left and right columns are subtracted opposite each other, and sometimes a positive ought to change to negative or a negative ought to change to positive, they often miss the principle of the rule. Now examine ``the same names are subtracted from each other, different names are added to each other.'' If the lower dividends on the left and right are both positive, when the remainder after subtraction belongs to the left column you discard the right column, and when it belongs to the right column you discard the left column. Among the items, when a positive is subtracted from a positive and the remainder is in the discarded column, it is a positive with nothing to enter. When a negative is subtracted from a negative and the remainder is in the discarded column, it is a negative with nothing to enter. When a positive joins a negative, it is a positive with nothing to enter. When a negative joins a positive, it is a negative with nothing to enter. When a negative faces an empty position and the negative number is in the discarded column, it follows the same rule as subtracting a negative from a negative. When a positive faces an empty position and the positive number is in the discarded column, it follows the same rule as a positive joining a negative. All of these are what is meant by ``a positive with nothing to enter is made negative, a negative with nothing to enter is made positive.'' Now for ``different names are subtracted from each other, the same names are added to each other.'' If the lower dividends on the left and right are both positive, they are added into one number, so there is no distinction between left and right. Among the items, when a negative is subtracted from a positive and the remainder is either on the left or on the right, it is a positive with nothing to enter. When a positive is subtracted from a negative and the remainder is either on the left or on the right, it is a negative with nothing to enter. When a positive joins a positive, it is a positive with nothing to enter. When a negative joins a negative, it is a negative with nothing to enter. When a positive faces an empty position, it follows the same rule as subtracting a negative from a positive. When a negative faces an empty position, it follows the same rule as a negative joining a negative. All of these are what is meant by ``a positive with nothing to enter is made positive, a negative with nothing to enter is made negative.'' Seen from this, when a number is in the discarded column it has nothing to enter, and whether on the left or on the right, when it combines into one column with what makes no distinction between left and right, it is also said to have nothing to enter. That ``person'' was an error in copying is clear. I have now corrected it throughout.]}
\Unit{jiuzhang-036.6}{36.6}{無入爲無對也，無所得減，則使消奪者居位也。}{[Liu Hui: ``With nothing to enter'' means having no counterpart. When there is nothing to be subtracted, you let what cancels and takes away occupy the position.]}
\Unit{jiuzhang-036.7}{36.7}{其當以列實或減下實{\zhsmall 此句訛舛。據後注内方程新術，以列衰乘下實，又以列衰乘羣物之數，并爲法；其當相并而行中正負雜者，同名相從，異名相消。似卽此所舉。}}{[Liu Hui: Where you ought to use the entry dividends or subtract the lower dividend] [Dai Zhen: This sentence is corrupt and confused. By the new method for measures side by side in the commentary below, you multiply the lower dividend by the row of grades, and also multiply the numbers of the various items by the row of grades and add them to make the divisor. Where they ought to be added together but positive and negative are mixed in the column, those of the same name combine with each other and those of different names cancel each other out. This seems to be what is referred to here.]}
\Unit{jiuzhang-036.8}{36.8}{此條異名相除爲例，故亦與上條互取。凡正負所以記其同異，使二品互相取而已矣。言負者未必負於少，言正者未必正於多。故每一行之中，雖復赤黑異算，無傷。然則可得使頭位常相與異名，此條之實兼通矣。遂以二條反覆一率。觀其每與上下互相取位，則隨算而言耳，猶一術也。又本設諸行，欲因減數以相去耳，故其多少無限，令上下相命而已。若以正負相減，如數有舊增法者，每行可均之，不但數物左右之也。{\zhsmall 此注皆不分曉，當由傳寫失真，後人又妄加改竄，遂不可通。}}{[Liu Hui: This rule takes ``different names are subtracted from each other'' as its case, so it also interchanges with the preceding rule. In every case, positive and negative are only there to mark sameness and difference, so that the two kinds take from one another. What is called negative is not necessarily negative because it is less, and what is called positive is not necessarily positive because it is more. So within every column, even if red and black are different counting rods, it does no harm. In that case, you can always make the head positions have different names relative to each other, and the actual working of this rule carries through both ways. So the two rules turn a single rate back and forth. Look at how each takes positions back and forth with what is above and below. It is just spoken according to the counting rods, and it is still one and the same method. Besides, setting up the columns in the first place is just to clear them against one another by subtracting numbers. So there is no limit to how large or small they are, as long as upper and lower entries are named in relation to one another. If you subtract positive and negative from each other, as where numbers have an old method of increase, every column can be leveled out, not just adjusting the counted items left and right.] [Dai Zhen: None of this commentary is clear. Copying must have lost the true text, and later people again recklessly altered and tampered with it, so that it became unintelligible.]}
\Unit{jiuzhang-036.9}{36.9}{此中行買賣相折，錢適足，但互買賣算而已，故下無錢直也。設欲以此行如方程法，先令牛二徧乘左行，而以右行直除之，是終於下實虚缺矣。故注曰「正無實負，負無實正」，方爲類也。方將以别實加不足之數與實物作實。{\zhsmall 此注訛脫不分曉。據術意，應列三行。先令右行牛二徧乘中行，復令中行牛三徧乘右行，而以直除，得羊三十三正，豕四十五負，餘錢三千正。此同名相除，異名相益，正無入負之，負無入正之也。次令右行牛二徧乘左行，復令左行牛五徧乘右行，而以直除，得羊三十七正，豕四十九負，餘錢三千八百正。此異名相除，同名相益，正無入正之，負無入負之也。重列爲左右兩行，先令右行羊三十三徧乘左行，復令左行羊三十七徧乘右行，而以直除，得豕四十八正，以爲法；錢一萬四千四百正，爲實。實如法而一，得豕價三百。轉減而上，得羊價五百，牛價一千二百。此亦同名相除，異名相益，正無入負之，負無入正之也。中行下實虛缺，本無庸論。葢注文傳寫失眞，後人又妄加改竄，遂不可通。}}{[Liu Hui: In this middle column, buying and selling offset each other and the cash is exactly sufficient. You just calculate by trading back and forth, so below there is no cash value. Suppose you want to treat this column by the method of measures side by side, first multiplying the left column throughout by the 2 oxen and eliminating directly with the right column. Then in the end the lower dividend is left empty and missing. So the commentary says, ``a positive with no dividend is negative, a negative with no dividend is positive,'' so that they fall into the same class. Next you are about to add the shortfall to the other dividend and make a dividend together with the real items.] [Dai Zhen: This commentary has corruptions and omissions and is unclear. By the sense of the method, you should lay out three columns. First multiply the middle column throughout by the 2 oxen of the right column, again multiply the right column throughout by the 3 oxen of the middle column, and eliminate directly. This gives 33 sheep positive, 45 pigs negative, and a remainder of 3,000 cash positive. This is ``the same names are subtracted from each other, different names are added to each other, a positive with nothing to enter is made negative, a negative with nothing to enter is made positive.'' Next multiply the left column throughout by the 2 oxen of the right column, again multiply the right column throughout by the 5 oxen of the left column, and eliminate directly. This gives 37 sheep positive, 49 pigs negative, and a remainder of 3,800 cash positive. This is ``different names are subtracted from each other, the same names are added to each other, a positive with nothing to enter is made positive, a negative with nothing to enter is made negative.'' Lay them out anew as right and left columns. First multiply the left column throughout by the 33 sheep of the right column, again multiply the right column throughout by the 37 sheep of the left column, and eliminate directly. This gives 48 pigs positive as the divisor and 14,400 cash positive as the dividend. Divide the dividend by the divisor, and you get 300 as the price of a pig. Subtracting back upward step by step, you get 500 as the price of a sheep and 1,200 as the price of an ox. This too is ``the same names are subtracted from each other, different names are added to each other, a positive with nothing to enter is made negative, a negative with nothing to enter is made positive.'' There was no need in the first place to discuss the empty and missing lower dividend of the middle column. Copying must have lost the true text of the commentary, and later people again recklessly altered and tampered with it, so that it became unintelligible.]}
\Unit{jiuzhang-036.10}{36.10}{此四雀一燕與一雀五燕衡適平，并重一斤，故各八兩。列兩行程數，左行頭位其數是一，可省乘，令右行徧乘左行，而取其法實於左。左行數多，以右行取其數，左頭位減盡，中法下實，卽每枚當重，宜可知也。按此四雀一燕與一雀五燕其重等，是三雀四燕重相當，雀率重四，燕率重三也。諸再程之率，皆可異術求之，卽其數也。{\zhsmall 此卽末條所言新術。以下實俱重八兩徧乘上雀燕，以左雀八減右雀三十二，餘二十四；以右燕八減左燕四十，餘三十二。是爲二物正負相借，因而約之，雀得三，燕得四，乃三雀當四燕也。對易其數，卽雀率重四，而燕率重三。注於此突入異術，幾不解其所謂。}}{[Liu Hui: Here 4 sparrows and 1 swallow balance evenly on the scale against 1 sparrow and 5 swallows, and together they weigh 1 jin, so each side weighs 8 liang. Lay out the measure numbers in two columns. In the left column the number in the head position is 1, so you can skip multiplying by it. Multiply the left column throughout by the right column, and take the divisor and dividend from the left. The numbers in the left column are larger. Use the right column to subtract from it, and the left head position is completely eliminated. Then the middle divisor and lower dividend give the weight each bird must have, which should be clear. I note: Here 4 sparrows and 1 swallow weigh the same as 1 sparrow and 5 swallows, so 3 sparrows and 4 swallows match in weight. That makes the weight rate of a sparrow 4 and the weight rate of a swallow 3. All rates for two measures can be found by this different method, and you get those very numbers.] [Dai Zhen: This is the new method spoken of in the final entry. Multiply the sparrows and swallows above throughout by the lower dividends, both weighing 8 liang. Subtract the 8 left sparrows from the 32 right sparrows, and 24 is left. Subtract the 8 right swallows from the 40 left swallows, and 32 is left. This is two items borrowing from each other as positive and negative. Reduce them, and you get 3 for sparrows and 4 for swallows, which is 3 sparrows matching 4 swallows. Swap their numbers opposite each other, and the weight rate is 4 for a sparrow and 3 for a swallow. Here the commentary abruptly brings in this different method, so that you can hardly tell what it is talking about.]}
\Unit{jiuzhang-037.1}{37.1}{今有五家共井，甲二綆不足，如乙一綆；乙三綆不足，如丙一綆；丙四綆不足，如丁一綆；丁五綆不足，如戊一綆；戊六綆不足，如甲一綆。各得所不足一綆，皆逮。問井深、綆長各幾何？荅曰：井深七丈二尺一寸，甲綆長二丈六尺五寸，乙綆長一丈九尺一寸，丙綆長一丈四尺八寸，丁綆長一丈二尺九寸，戊綆長七尺六寸。}{Suppose there are five households sharing a well. A's 2 ropes are not enough by 1 of B's ropes, B's 3 ropes are not enough by 1 of C's ropes, C's 4 ropes are not enough by 1 of D's ropes, D's 5 ropes are not enough by 1 of E's ropes, and E's 6 ropes are not enough by 1 of A's ropes. When each gets the 1 rope by which it falls short, all reach. Question: What are the depth of the well and the length of each rope? Answer: The depth of the well is 7 zhang 2 chi 1 cun. A's rope is 2 zhang 6 chi 5 cun long, B's rope is 1 zhang 9 chi 1 cun long, C's rope is 1 zhang 4 chi 8 cun long, D's rope is 1 zhang 2 chi 9 cun long, and E's rope is 7 chi 6 cun long.}
\Unit{jiuzhang-037.2}{37.2}{{\zhsmall 此問不言丈尺，無由知井深、綆長於丈尺幾何。使井深半之，爲三丈六尺有半寸，則甲綆一丈三尺二寸半，乙綆九尺五寸半，丙綆七尺四寸，丁綆六尺四寸半，戊綆三尺八寸；使井深倍之，爲十四丈四尺二寸，則甲綆五丈三尺，乙綆三丈八尺二寸，丙綆二丈九尺六寸，丁綆二丈五尺八寸，戊綆一丈五尺二寸，皆合所問。由是言之，問旣不定以丈尺，依術推求，先得七百二十一，無以定百爲丈、十爲尺也。問井深、綆長之率各幾何，荅以井深之率七百二十一，甲綆長率二百六十五，乙綆長率一百九十一，丙綆長率一百四十八，丁綆長率一百二十九，戊綆長率七十六，於義乃通。}}{[Dai Zhen: This question mentions neither zhang nor chi, so there is no way to know how many zhang and chi the depth of the well and the lengths of the ropes are. If you halve the depth of the well to 3 zhang 6 chi \(\tfrac{1}{2}\) cun, then A's rope is 1 zhang 3 chi \(2\tfrac{1}{2}\) cun, B's rope is 9 chi \(5\tfrac{1}{2}\) cun, C's rope is 7 chi 4 cun, D's rope is 6 chi \(4\tfrac{1}{2}\) cun, and E's rope is 3 chi 8 cun. If you double the depth of the well to 14 zhang 4 chi 2 cun, then A's rope is 5 zhang 3 chi, B's rope is 3 zhang 8 chi 2 cun, C's rope is 2 zhang 9 chi 6 cun, D's rope is 2 zhang 5 chi 8 cun, and E's rope is 1 zhang 5 chi 2 cun. All of these fit what is asked. Seen from this, since the question does not fix zhang and chi, when you work it out by the method and first get 721, there is no way to fix 100 as a zhang and 10 as a chi. Only if you ask what the rates of the well's depth and the ropes' lengths each are, and answer with 721 as the rate of the well's depth, 265 as the rate of A's rope length, 191 as the rate of B's rope length, 148 as the rate of C's rope length, 129 as the rate of D's rope length, and 76 as the rate of E's rope length, does the sense hold together.]}
\Unit{jiuzhang-037.3}{37.3}{此率，初如方程爲之，名各一逮井。其後，法得七百二十一，實七十六。{\zhsmall 此上訛舛不可通。據術，先得七百二十一，爲所列五行之通率，卽井深率也。以此率列各行下，爲各行之下實，重求之，法得七百二十一，實得五萬四千七百九十六，以法除實，得用逮之數七十六。}}{[Liu Hui: For these rates, at first work it as in measures side by side, naming each as 1 reach of the well. Afterward, you get 721 for the divisor and 76 for the dividend.] [Dai Zhen: The passage above is corrupt and confused and cannot be made sense of. By the method, first you get 721 as the common rate of the five columns laid out, which is the rate of the well's depth. Lay out this rate at the bottom of each column as the lower dividend of each column and solve it anew. You get 721 for the divisor and 54,796 for the dividend. Divide the dividend by the divisor, and you get 76 as the number used to reach.]}
\Unit{jiuzhang-037.4}{37.4}{此麻麥與均輸、少廣章之重衰、積分，皆爲大事。其拙於精理、徒按本術者，或用算而布氊，方好煩而喜誤，曾不知其非，反欲以多爲貴。故其算也，莫不闇於設通而專於一端。至於此類，苟務其成，然或失之，不可謂要約。更有異術者，庖丁解牛，游刃理閒，故能歷久其刃如新。夫數猶刃也，易簡用之，則動中庖丁之理，故能和神愛刃，速而寡尤。凡九章爲大事，按法皆不盡一百算也。雖布算不多，然足以算多。世人多以方程爲難，或盡布算之象在綴正負而已，未暇以論其設動無方，斯膠柱調瑟之類。聊復恢演，爲作新術，著之於此。將亦啓導疑意，網羅道精，豈傳之空言？記其施用之例，著䇿之數，每舉一隅焉。{\zhsmall 以上字句多誤，又皆屬虛辭，非有實義可考，無從訂正，姑仍之。}}{[Liu Hui: This problem of hemp seed and wheat, together with compounded grades and accumulated parts in the Fair Transport and Small Width chapters, are all major undertakings. Those who are clumsy with subtle principles and just follow the original method may cover the felt mat with counting rods. They are downright fond of complication and prone to error. Never realizing they are wrong, they instead want to prize sheer quantity. So in their calculations, there is none who is not in the dark about devising ways through and fixated on a single track. When it comes to problems of this kind, they aim just to get through to a result, yet sometimes even miss it. This cannot be called concise and essential. As for having another method: when Cook Ding carved up an ox, he let his blade glide through the spaces of the natural grain, and so after a long time his blade stayed as good as new. Numbers are like a blade. Use them with ease and simplicity, and every move hits Cook Ding's principle. That way you keep your mind in harmony and spare the blade, work fast, and make few mistakes. In every case, for major undertakings in the \emph{Nine Chapters}, following the rule never uses up 100 calculations for any of them. Although you do not lay out many counting rods, it is enough to calculate much. Most people in the world consider measures side by side difficult. Some think the whole figure of laying out counting rods is just stringing together positives and negatives, without taking time to discuss how setting them up and moving them is tied to no fixed way. That is like gluing the bridges to tune a zither. So I will expand on this a little further, compose a new method for it, and set it down here. It will also open up and guide doubtful minds, and gather in the subtleties of the Way. How could this be passing on empty words? I record examples of its application and set down the number of counting rods, in each case lifting up one corner.] [Dai Zhen: In the passage above there are many errors in wording and phrasing. Besides, all of it is ornamental rhetoric with no concrete substance that can be checked, so there is no way to correct it, and for now I leave it as it stands.]}
\Unit{jiuzhang-037.5}{37.5}{其一術曰：置羣物通率爲列衰，更置減行羣物之數，各以其率乘之，并以爲法。其當相并而行中正負雜者，同名相從，異名相消，餘爲法。以減行下實乘列衰，各自爲實。實如法而一，卽得。}{[Liu Hui: One of the methods: Set out the common rates of the various items as the row of grades, and separately set out the numbers of the various items in a reduced column. Multiply each by its rate and add them to make the divisor. Where they are to be added together but positive and negative are mixed in the column, let those of the same name combine with each other and those of different names cancel each other out, and take the remainder as the divisor. Multiply the row of grades by the lower dividend of the reduced column, each separately as a dividend. Divide each dividend by the divisor, and you get the answer.]}
\Unit{jiuzhang-037.6}{37.6}{以舊術爲之，凡應置五行。今欲要約，先置第三行，以減第四行及減第三行。次置第二行，以第二行減第三行，去其頭位。次置右行，去其頭位。次以第四行減左行頭位。次以左行去第四行及第二行頭位。次以第五行減第二行頭位，餘可半。次以第二行去第四行頭位，餘約之爲法，實如法而一，得空，卽有𮮐價。以法減第二行得荅價，左行得麥價，第三行麻價，右行得菽價。如此凡用七十七算。}{[Liu Hui: To do this by the old method, you should set out five columns in all. Now, wishing to be concise, first set out the third column, and subtract it from the fourth column and subtract it from the third column. Next set out the second column. Subtract the second column from the third column, removing its head position. Next set out the right column and remove its head position. Next subtract the fourth column from the head position of the left column. Next use the left column to remove the head positions of the fourth column and the second column. Next subtract the fifth column from the head position of the second column. The remainder can be halved. Next use the second column to remove the head position of the fourth column. Reduce the remainder to make the divisor, divide the dividend by the divisor, and you get empty, which gives the price of glutinous millet. Using the divisor to subtract from the second column gives the price of small beans, the left column gives the price of wheat, the third column the price of hemp seed, and the right column gives the price of soybeans. Done in this way, it uses 77 calculations in all.]}
\Unit{jiuzhang-037.7}{37.7}{{\zhsmall 以上所言舊術訛舛不可通。據方程術，凡五物及總價求其各物之價者，應列五行，行五位及價直。以上一位互乘，因徧乘次位以下及價直，兩兩相對減去其頭位，所減之餘重列之，減至一物一價乃止。物爲法，價爲實，實如法而一，得一物之價。轉減而上，以知各價。先化五爲四，次化四爲三，次化三爲二，次化二爲一，凡用十算；兼乘減除言之，則一百四十五算。凡上一位互乘，其數必同，可省乘：若遇上一位數同，則省徧乘；或上一位遇一，則省其與對行徧乘。考問意，左行上一位是一，先以左行減右行，次減第二行，次減第三行，次減第四行，所減之餘重列爲四行。其左行上一位又是一，以左行減右行，次減第二行，次減第三行，所減之餘重列爲三行。其上一位數皆同，卽以本數減之，餘列爲兩行，依術得荅價，轉而上，求得菽價及麥價、麻價。凡用九十九算。}}{[Dai Zhen: What is said above of the old method is corrupt and confused and cannot be made sense of. By the method of measures side by side, whenever five items and total prices are given to find the price of each item, you should lay out five columns, each column having five positions and the price value. Cross-multiply the uppermost position, and with that multiply the second position and below as well as the price value throughout. Subtract them in pairs opposite each other to remove their head positions, lay out the remainders from subtraction anew, and subtract until one item and one price remain, and stop. The item makes the divisor and the price makes the dividend. Divide the dividend by the divisor to get the price of one item. Subtract back upward step by step to know each price. First turn 5 into 4, next turn 4 into 3, next turn 3 into 2, next turn 2 into 1. That uses 10 calculations in all. Counting multiplications, subtractions, and divisions together, it comes to 145 calculations. In every case, when the uppermost positions are cross-multiplied, their numbers are necessarily the same, so that multiplication can be skipped. If you meet the same number in the uppermost positions, you skip multiplying throughout. Or if you meet 1 in an uppermost position, you skip multiplying the opposite column throughout by it. Examining the meaning of the problem, the uppermost position of the left column is 1. First subtract the left column from the right column, next subtract it from the second column, next from the third column, and next from the fourth column, and lay out the remainders from subtraction anew as four columns. The uppermost position of its left column is again 1. Subtract the left column from the right column, next from the second column, and next from the third column, and lay out the remainders from subtraction anew as three columns. Their uppermost positions are all the same number, so subtract them with their original numbers and lay out the remainders as two columns. Following the method you get the price of small beans, and working back upward you find the price of soybeans as well as the prices of wheat and hemp seed. In all, this uses 99 calculations.]}
\Unit{jiuzhang-037.8}{37.8}{以新術爲此：先以第四行減第三行。次以第三行去右行及第二行、第四行下位，又以減右行下位，不足減乃止。次以左行減第三行下位。次以第三行去左行下位，訖，廢去第三行。次以第四行去左行下位，右行當左行下位。次以右行去第二行及第四行下位。次以第二行減第四行及左行頭位。次以第四行減右行菽位，不足減乃止。次以左行減第二行頭位，餘可再半。次以第四行去右行及第二行頭位。次以第二行去右行頭位，餘約之，上得五，下得三，是菽五當荅三。}{[Liu Hui: To do this by the new method: First subtract the fourth column from the third column. Next use the third column to remove the lower positions of the right column, the second column, and the fourth column, and again subtract it from the lower position of the right column, stopping when there is not enough left to subtract. Next subtract the left column from the lower position of the third column. Next use the third column to remove the lower position of the left column. When this is done, discard the third column. Next use the fourth column to remove the lower position of the left column, and the right column matches the lower position of the left column. Next use the right column to remove the lower positions of the second column and the fourth column. Next subtract the second column from the head positions of the fourth column and the left column. Next subtract the fourth column from the soybean position of the right column, stopping when there is not enough left to subtract. Next subtract the left column from the head position of the second column. The remainder can be halved twice. Next use the fourth column to remove the head positions of the right column and the second column. Next use the second column to remove the head position of the right column. Reduce the remainder, and you get 5 above and 3 below, which is 5 of soybeans matching 3 of small beans.]}
\Unit{jiuzhang-037.9}{37.9}{次以左行去第三行菽位，又以減第四行及右行菽位，不足減乃止。次以右行減第二行頭位，不足減乃止。次以第三行去左行頭位。次以左行去右行頭位，餘上得六，下得五，是爲荅六當𮮐五。次以右行去左行荅位，餘約之，上爲二，下爲三。次以左行去第二行下位，以第二行去第四行下位，又以減左行下位。次右行去第二行下位，餘上得三，下得四，是爲麥三當菽四。次以第二行減第四行下位。次以第四行去第二行下位，餘上得四，下得七，是爲麻四當麥七。是爲相當之率舉矣。}{[Liu Hui: Next use the left column to remove the soybean position of the third column, and again subtract it from the soybean positions of the fourth column and the right column, stopping when there is not enough left to subtract. Next subtract the right column from the head position of the second column, stopping when there is not enough left to subtract. Next use the third column to remove the head position of the left column. Next use the left column to remove the head position of the right column. The remainder gives 6 above and 5 below, which makes 6 of small beans matching 5 of glutinous millet. Next use the right column to remove the small-bean position of the left column. Reduce the remainder, and it is 2 above and 3 below. Next use the left column to remove the lower position of the second column, use the second column to remove the lower position of the fourth column, and again subtract it from the lower position of the left column. Next use the right column to remove the lower position of the second column. The remainder gives 3 above and 4 below, which makes 3 of wheat matching 4 of soybeans. Next subtract the second column from the lower position of the fourth column. Next use the fourth column to remove the lower position of the second column. The remainder gives 4 above and 7 below, which makes 4 of hemp seed matching 7 of wheat. With this, the corresponding rates are all obtained.]}
\Unit{jiuzhang-037.10}{37.10}{{\zhsmall 以上所言新術亦訛舛不可通。據其術求之，先以左行減第三行，去其次位；次并右行、左行，亦并第三行、第四行，以減之，去其次位；次倍左行，以第二行減之，去其次位；所減之餘重列之爲三行。次以第四行減第二行，去次位及下位；次以重列之中行減右行，去其下位；次以重列之左行減右行，去其下位；所減之餘又重列之爲三行。次以此右行減中行，去其頭位；次以此右行減左行，去其頭位；所減之餘兩行兩物，減去下實，餘約之，上得五，下得三，是菽五當荅三。前云令左右相減，先去下實，又轉去物位，求其一行二物正負相借者，易其相當之率，謂菽五當荅三，卽菽價率三、荅價率五也。或先減下實乃減物位，或先減物位乃減下實，各從省便，本無一定之先後。其先求菽與荅相當之率，次求荅與𮮐相當之率，次求麥與菽相當之率，次求麻與麥相當之率，亦無一定之先後。然非遇正負相借者，則二物相當之率不可得，往往窮而復推，輾轉滋繁，遠不若舊術之究歸易簡也。}}{[Dai Zhen: What is said above of the new method is also corrupt and confused and cannot be made sense of. Solving by its method: first subtract the left column from the third column to remove its second position. Next add the right column and left column, and also add the third column and fourth column, and subtract them to remove their second position. Next double the left column and subtract the second column from it to remove its second position. Lay out the remainders from subtraction anew as three columns. Next subtract the fourth column from the second column to remove the second position and lower position. Next subtract the middle column of the relisted columns from the right column to remove its lower position. Next subtract the left column of the relisted columns from the right column to remove its lower position. Lay out the remainders from subtraction anew once more as three columns. Next subtract this right column from the middle column to remove its head position. Next subtract this right column from the left column to remove its head position. In the remaining two columns with two items, subtract to remove the lower dividend, and reduce the remainder. You get 5 above and 3 below, which is 5 of soybeans matching 3 of small beans. Earlier it said to have left and right subtract from each other, first remove the lower dividend and then remove item positions one after another, find a column where two items borrow from each other as positive and negative, and swap their corresponding rates. That means 5 of soybeans matching 3 of small beans gives a price rate of 3 for soybeans and a price rate of 5 for small beans. Whether you first subtract the lower dividend and then subtract item positions, or first subtract item positions and then subtract the lower dividend, each follows economy and convenience. There is no fixed order to begin with. Finding the corresponding rates of soybeans and small beans first, then those of small beans and glutinous millet, then those of wheat and soybeans, and then those of hemp seed and wheat has no fixed order either. Yet unless you meet two items borrowing from each other as positive and negative, the corresponding rates of the two items cannot be found. Often you hit a dead end and have to work it out again, going round and round in growing complication. That is nowhere near the old method, which in the end comes down to ease and simplicity.]}
\UnitEnd{jiuzhang-037.11}{37.11}{九章算術卷八終}{End of Book 8 of the Nine Chapters on the Mathematical Art}
\Chapter{11}{卷第九}{Volume 9. Base and Altitude (\emph{gougu})}{Volume 9. Base and Altitude (gougu)}{Volume 9. Base and Altitude (\emph{gougu})}
\Unit{jiuzhang-038.1}{38.1}{《九章算術》卷九{\zhsmall 《算經十書》之二} 魏劉徽注 唐朝議大夫行太史令上輕車都尉臣李淳風等奉勅注釋}{Nine Chapters on the Mathematical Art, Book 9. [Series note: Second of the \emph{Ten Mathematical Classics}] With commentary by Liu Hui of Wei. Annotated by imperial command by your servant Li Chunfeng, Grand Master of Court Deliberation, Acting Grand Astrologer, and Senior Commandant of Light Chariots of Tang, and his colleagues.}
\Unit{jiuzhang-038.2}{38.2}{句股{\zhsmall 以御高深廣遠}}{Base and Altitude [Liu Hui: To handle heights, depths, breadths, and distances]}
\Unit{jiuzhang-038.3}{38.3}{今有句三尺，股四尺，問爲弦幾何？荅曰：五尺。}{Suppose there is a base of 3 chi and an altitude of 4 chi. Question: What is the hypotenuse? Answer: 5 chi.}
\Unit{jiuzhang-038.4}{38.4}{今有弦五尺，句三尺，問爲股幾何？荅曰：四尺。}{Suppose there is a hypotenuse of 5 chi and a base of 3 chi. Question: What is the altitude? Answer: 4 chi.}
\Unit{jiuzhang-038.5}{38.5}{今有股四尺，弦五尺，問爲句幾何？荅曰：三尺。}{Suppose there is an altitude of 4 chi and a hypotenuse of 5 chi. Question: What is the base? Answer: 3 chi.}
\Unit{jiuzhang-038.6}{38.6}{句股{\zhsmall 短面曰句，長面曰股，相與結角曰弦。句短其股，股短其弦。將以施於諸率，故先具此術以見其源也。}}{Base and altitude [Liu Hui: The short side is called the base, the long side is called the altitude, and what joins their corners together is called the hypotenuse. The base is shorter than its altitude, and the altitude is shorter than its hypotenuse. Since we are going to apply these to all sorts of rates, we set out this method first to show their source.]}
\Unit{jiuzhang-038.7}{38.7}{術曰：句股各自乘，并而開方除之，卽弦。{\zhsmall 句自乘爲朱方，股自乘爲靑方，令出入相補，各從其類，因就其餘不移動也，合成弦方之幂，開方除之，卽弦也。}}{Method: Multiply the base and altitude each by itself, add them, and extract the square root: this is the hypotenuse. [Liu Hui: The base multiplied by itself makes a vermilion square, and the altitude multiplied by itself makes a blue-green square. Let what is taken out fill in what is missing, each piece following its own kind, while leaving the rest unmoved where it is, so that together they form the area of the square on the hypotenuse. Extract the square root, and this is the hypotenuse.]}
\Unit{jiuzhang-038.8}{38.8}{又股自乘，以減弦自乘，其餘開方除之，卽句。{\zhsmall 臣淳風等謹按：此術以句股幂合成弦幂，句方於内，則句短於股。令股自乘，以減弦自乘，餘者卽句幂也，故開方除之，卽句也。}}{Again, multiply the altitude by itself, subtract it from the hypotenuse multiplied by itself, and extract the square root of the remainder: this is the base. [Your servant Chunfeng and his colleagues respectfully note: This method combines the square areas of the base and altitude to form the square area of the hypotenuse. The square on the base lies inside, so the base is shorter than the altitude. Multiply the altitude by itself and subtract it from the hypotenuse multiplied by itself. The remainder is the square area of the base, so extracting the square root gives the base.]}
\Unit{jiuzhang-038.9}{38.9}{又句自乘，以減弦自乘，其餘開方除之，卽股。{\zhsmall 句股幂合以成弦幂，令去其一，則餘在者皆可得而知之。}}{Again, multiply the base by itself, subtract it from the hypotenuse multiplied by itself, and extract the square root of the remainder: this is the altitude. [Liu Hui: The square areas of the base and altitude combine to form the square area of the hypotenuse. If you remove one of them, all that remains can be found and known.]}
\Unit{jiuzhang-038.10}{38.10}{今有圓材徑二尺五寸，欲爲方版，令厚七寸，問廣幾何？荅曰：二尺四寸五分。}{Suppose there is a round timber of diameter 2 chi 5 cun, from which you want to make a squared plank with a thickness of 7 cun. Question: What is the breadth? Answer: 2 chi 4 cun 5 fen {\zhsmall [this edition: 2 chi 4 cun in the Siku quanshu, as the calculation gives]}.}
\Unit{jiuzhang-038.11}{38.11}{術曰：令徑二尺五寸自乘，以七寸自乘減之，其餘開方除之，卽廣。{\zhsmall 此以圓徑二尺五寸爲弦，版厚七寸爲句，所求廣爲股也。}}{Method: Multiply the diameter of 2 chi 5 cun by itself, subtract 7 cun multiplied by itself from it, and extract the square root of the remainder: this is the breadth. [Liu Hui: Here the circular diameter of 2 chi 5 cun is taken as the hypotenuse, the plank thickness of 7 cun as the base, and the sought breadth as the altitude.]}
\Unit{jiuzhang-038.12}{38.12}{今有木長二丈，圍之三尺，葛生其下，纒木七周，上與木齊，問葛長幾何？荅曰：二丈九尺。}{Suppose there is a tree 2 zhang long and 3 chi in circumference. A kudzu vine grows at its foot, coils 7 times around the tree, and reaches even with the top of the tree. Question: What is the length of the kudzu vine? Answer: 2 zhang 9 chi.}
\Unit{jiuzhang-038.13}{38.13}{術曰：以七周乘三圍爲股，木長爲句，爲之求弦。弦者，葛之長。{\zhsmall 據圍廣、木長求葛之長。其形葛卷裏袤。以筆管靑線宛轉，有似葛之纒木。解而觀之，則每周之間自有相間成句股弦。則其間木長爲股，圍之爲句，葛長爲弦。弦七周乘三圍，是并合衆句以爲一句，則句長而股短。故術以木長謂之句，圍之謂之股，言之倒互。句與股求弦，亦如前圖。句三自乘爲朱幂，股四自乘爲靑幂，合朱靑二十五，爲弦五自乘幂，出上第一圖。句股幂合爲弦幂，明矣。然二幂之數謂倒在於弦幂之中而已。可更相裏者則成方幂，其居表者則成矩幂。二表裏形訛而數均。又按此圖，句幂之矩靑卷白表，是其幂以股弦差爲廣，股弦并爲袤，而股幂方其裏；股幂之矩靑卷白表，是其幂以句弦差爲廣，句弦并爲袤，而句幂方其裏。是故差之與并用除之，短長互相乘也。}}{Method: Multiply the 7 turns by the circumference of 3 to make the altitude, take the length of the tree as the base, and find the hypotenuse for them. The hypotenuse is the length of the kudzu vine. [Liu Hui: We find the length of the kudzu vine from the breadth of the circumference and the length of the tree. In shape, the kudzu vine coils inside the length. Winding a blue-green thread around a brush handle looks like the kudzu vine coiling around the tree. Unwind it and look at it, and between every turn there naturally form bases, altitudes, and hypotenuses one after another. Within each turn, the tree's length is the altitude, the circumference is the base, and the vine's length is the hypotenuse. For the hypotenuse, multiplying the 7 turns by the circumference of 3 combines all the bases into a single base, so that the base is long and the altitude is short. So the method calls the tree's length the base and the circumference the altitude, reversing the two names. Finding the hypotenuse from base and altitude is also as in the preceding diagram. The base 3 multiplied by itself makes the vermilion square area, and the altitude 4 multiplied by itself makes the blue-green square area. Combining vermilion and blue-green gives 25, which is the square area of the hypotenuse 5 multiplied by itself, from the first diagram above. That the square areas of base and altitude combine to make the square area of the hypotenuse is clear. Yet the numbers of the two square areas are just said to lie inverted within the square area of the hypotenuse. Either of the two can take turns lying inside to form a square area, while the one lying outside forms a gnomon area. In both cases, outside and inside differ in shape yet are equal in number. Again, I note from this diagram: the gnomon of the base's square area has a blue-green coil and a white exterior. Its area has the difference of altitude and hypotenuse as its breadth and the sum of altitude and hypotenuse as its length, while the altitude's square area forms a square inside it. The gnomon of the altitude's square area has a blue-green coil and a white exterior. Its area has the difference of base and hypotenuse as its breadth and the sum of base and hypotenuse as its length, while the base's square area forms a square inside it. So dividing by the difference or by the sum is just the short and the long multiplying each other.]}
\Unit{jiuzhang-038.14}{38.14}{今有池方一丈，葭生其中央，出水一尺。引葭赴岸，適與岸齊。問水深、葭長各幾何？荅曰：水深一丈二尺，葭長一丈三尺。}{Suppose there is a square pond 1 zhang on a side, with a reed growing in its center and rising 1 chi out of the water. When you pull the reed to the bank, it reaches just even with the bank. Question: What are the depth of the water and the length of the reed? Answer: The water is 1 zhang 2 chi deep, and the reed is 1 zhang 3 chi long.}
\Unit{jiuzhang-038.15}{38.15}{術曰：半池方自乘，{\zhsmall 此以池方半之，得五尺爲句，水深爲股，葭長爲弦。以句及股弦差求股弦，故令句自乘，先見矩幂也。}以出水一尺自乘減之，{\zhsmall 出水者，股弦差。減此差幂於矩幂，餘爲倍股弦差乘股長之矩幂。}餘，倍出水除之，卽得水深。{\zhsmall 倍差爲矩幂之廣，水深是股。欲先見葭長者，出水一尺自乘，以加於半池方自乘，倍出水除之，卽得。令此幂得出水一尺爲袤，故爲矩而得葭長也。}加出水數，得葭長。{\zhsmall 臣淳風等謹按：此葭本出水一尺，旣見水深，故加出水尺數而得葭長也。}}{Method: Multiply half the side of the square pond by itself, [Liu Hui: Here halving the side of the square pond gives 5 chi as the base, the depth of the water is the altitude, and the length of the reed is the hypotenuse. You seek the altitude and hypotenuse from the base and the difference of altitude and hypotenuse, so you multiply the base by itself first to reveal the gnomon area.] subtract the 1 chi out of the water multiplied by itself from it, [Liu Hui: What rises out of the water is the difference of altitude and hypotenuse. Subtracting the square area of this difference from the gnomon area leaves a gnomon area equal to twice the difference of altitude and hypotenuse multiplied by the length of the altitude.] and divide the remainder by twice what rises out of the water to get the depth of the water. [Liu Hui: Twice the difference is the breadth of the gnomon area, and the depth of the water is the altitude. If you want to reveal the length of the reed first, multiply the 1 chi out of the water by itself, add it to half the side of the square pond multiplied by itself, and divide by twice what rises out of the water to get the answer. Let this area take the 1 chi out of the water as its length {\zhsmall [this edition: twice the 1 chi: 26 divided by 2 is 13]}, so it forms a gnomon and gives the length of the reed.] Add the amount out of the water to get the length of the reed. [Your servant Chunfeng and his colleagues respectfully note: Since this reed originally rose 1 chi out of the water, once the depth of the water is revealed, adding the number of chi out of the water gives the length of the reed.]}
\Unit{jiuzhang-038.16}{38.16}{今有立木，繫索其末，委地三尺。引索郤行，去本八尺而索盡。問索長幾何？荅曰：一丈二尺二十一分尺之一。}{Suppose there is an upright tree with a rope tied to its top, leaving 3 chi trailing on the ground. Pulling the rope and stepping back, you are 8 chi from the foot when the rope comes to its end. Question: What is the length of the rope? Answer: 1 zhang \(2\tfrac{1}{21}\) chi {\zhsmall [this edition: \(2\tfrac{1}{6}\) in the Siku quanshu, as the calculation gives]}.}
\Unit{jiuzhang-038.17}{38.17}{術曰：以去本自乘，{\zhsmall 此以去本八尺爲句，所求索者弦也。引而索盡，與開門去閫者，句及股弦差求股弦，同一術。去本自乘者，先張矩幂。}令如委數而一，{\zhsmall 委地者，股弦差也。以除矩幂，卽是股弦并也。}所得加委地數而半之，卽索長。{\zhsmall 子不可半者，倍其母。加差於并，則成兩索長，故又半之。其減差於并而半之，得木長也。}}{Method: Multiply the distance from the foot by itself, [Liu Hui: Here the distance of 8 chi from the foot is the base, and the sought rope is the hypotenuse. Pulling until the rope comes to its end follows the same method as opening a door away from the threshold, finding the altitude and hypotenuse from the base and the difference of altitude and hypotenuse. Multiplying the distance from the foot by itself first lays out the gnomon area.] divide by the trailing amount, [Liu Hui: What trails on the ground is the difference of altitude and hypotenuse. Dividing the gnomon area by it gives the sum of altitude and hypotenuse.] add the amount trailing on the ground to the result, and halve it: this is the length of the rope. [Liu Hui: When the numerator cannot be halved, double its denominator. Adding the difference to the sum makes twice the length of the rope, so you halve it again. Subtracting the difference from the sum and halving it gives the length of the tree.]}
\Unit{jiuzhang-038.18}{38.18}{今有垣高一丈，倚木於垣，高與垣齊。引木郤行一尺，其木至地。問木幾何？荅曰：五丈五寸。}{Suppose there is a wall 1 zhang high, with a timber leaning against the wall so that its height is even with the wall. When you pull the timber and step back 1 chi, the timber comes down to the ground. Question: How long is the timber? Answer: 5 zhang 5 cun.}
\Unit{jiuzhang-038.19}{38.19}{術曰：以垣高十尺自乘，如郤行尺數而一，所得以加郤行尺數而半之，卽木長數。{\zhsmall 此以垣高一丈爲句，所求倚木者爲弦，引郤行一尺爲股弦差。其爲術之意，與繫索問同也。}}{Method: Multiply the wall's height of 10 chi by itself, divide by the number of chi stepped back, add the number of chi stepped back to the result, and halve it: this is the length of the timber. [Liu Hui: Here the wall's height of 1 zhang is taken as the base, the sought leaning timber as the hypotenuse, and the 1 chi pulled back as the difference of altitude and hypotenuse. The idea behind the method is the same as in the tied-rope problem.]}
\Unit{jiuzhang-038.20}{38.20}{今有圓材埋在壁中，不知大小。以鐻鐻之，深一寸，鐻道長一尺。問徑幾何？荅曰：材徑二尺六寸。}{Suppose there is a round timber embedded in a wall, of unknown size. When you saw into it with a saw to a depth of 1 cun, the saw cut is 1 chi long. Question: What is the diameter? Answer: The timber's diameter is 2 chi 6 cun.}
\Unit{jiuzhang-038.21}{38.21}{術曰：半鐻道自乘，{\zhsmall 此術以鐻道一尺爲句，材徑爲弦，鐻深一寸爲股弦差之一半，故鐻長亦半之也。}{\zhsmall 臣淳風等謹按：下鐻深得一寸爲半股弦差，注云爲股弦差者，鐻道也。}如深寸而一，以深寸增之，卽材徑。{\zhsmall 亦以半增之。如上術，去本當半之，今此皆同半差，不復半也。}}{Method: Multiply half the saw cut by itself, [Liu Hui: This method takes the 1-chi saw cut as the base, the timber's diameter as the hypotenuse, and the 1-cun saw depth as half the difference of altitude and hypotenuse. So the length of the saw cut is also halved.] [Your servant Chunfeng and his colleagues respectfully note: Sawing down to a depth of 1 cun gives half the difference of altitude and hypotenuse. Where the commentary says it is the difference of altitude and hypotenuse, it is the saw cut.] divide by the depth in cun, and increase it by the depth in cun: this is the timber's diameter. [Liu Hui: You also increase it by the half. As in the method above for the distance from the foot, you would halve it. Here, since all use half the difference alike, you do not halve it again.]}
\Unit{jiuzhang-038.22}{38.22}{今有開門去閫一尺，不合二寸，問門廣幾何？荅曰：一丈一寸。}{Suppose there is a door opened 1 chi from the threshold, not meeting by 2 cun. Question: What is the breadth of the door? Answer: 1 zhang 1 cun.}
\Unit{jiuzhang-038.23}{38.23}{術曰：以去閫一尺自乘，所得以不合二寸半之而一，所得增不合之半，卽得門廣。{\zhsmall 此去閫一尺爲句，門廣爲股，不合二寸以半之，得一寸爲股弦差，求弦，故當半之。今卽以兩弦爲廣數，故不復半之也。}}{Method: Multiply the 1 chi from the threshold by itself, divide the result by half of the 2 cun by which it does not meet, and increase the result by half of what does not meet: this gives the breadth of the door. [Liu Hui: Here the 1 chi from the threshold is taken as the base, the breadth of the door as the altitude, and halving the 2 cun by which it does not meet gives 1 cun as the difference of altitude and hypotenuse. To find the hypotenuse, you would halve the result. Here, however, twice the hypotenuse is taken as the breadth, so you do not halve it again.]}
\Unit{jiuzhang-039.1}{39.1}{今有戸，高多於廣六尺八寸，兩隅相去適一丈。問戸高、廣各幾何？荅曰：廣二尺八寸，高九尺六寸。}{Suppose there is a doorway whose height exceeds its breadth by 6 chi 8 cun, and whose opposite corners are exactly 1 zhang apart. Question: What are the height and breadth of the doorway? Answer: The breadth is 2 chi 8 cun, and the height is 9 chi 6 cun.}
\Unit{jiuzhang-039.2}{39.2}{術曰：令一丈自乘爲實。半相多，令自乘，倍之，減實，半其餘，以開方除之。所得減相多之半，卽戸廣；加相多之半，卽戸高。{\zhsmall 令戸廣爲句，高爲股，兩隅相去一丈爲弦，高多於廣六尺八寸爲句股差。按圖爲位，弦幂適滿萬寸。倍之，減句股差幂，開方除之，其所得卽高廣并數。以差減并而半之，卽戸廣；加相多之數，卽戸高也。今此術先求其半。一丈自乘爲朱幂四、黃幂一。半差自乘，又倍之，爲黃幂四分之二。減實，半其餘，有朱幂二、黃幂四分之一。其於大方棄四分之三，適得四分之一。故開方除之，得高廣并數之半。減差半，得廣；加，得戸高。}}{Method: Multiply 1 zhang by itself as the dividend. Halve the excess, multiply it by itself, double it, subtract it from the dividend, halve the remainder, and extract the square root. Subtract half the excess from the result: this is the breadth of the doorway. Add half the excess: this is the height of the doorway. [Liu Hui: Take the breadth of the doorway as the base, the height as the altitude, the 1 zhang between opposite corners as the hypotenuse, and the 6 chi 8 cun by which the height exceeds the breadth as the difference of base and altitude. Lay out the positions by the diagram, and the square area of the hypotenuse comes to exactly 10,000 cun. Double it, subtract the square area of the difference of base and altitude, and extract the square root, and what you get is the sum of height and breadth. Subtract the difference from the sum and halve it, and you get the breadth of the doorway. Add the amount of the excess, and you get the height of the doorway. Now this method first finds its half. Multiply 1 zhang by itself, and you get 4 vermilion areas and 1 yellow area. Multiply half the difference by itself and double it, and you get \(\tfrac{2}{4}\) of the yellow area. Subtract this from the dividend and halve the remainder, and you have 2 vermilion areas and \(\tfrac{1}{4}\) of the yellow area. Out of the big square, this discards \(\tfrac{3}{4}\) and leaves exactly \(\tfrac{1}{4}\). So extracting the square root gives half the sum of height and breadth. Subtract half the difference to get the breadth. Add it to get the height of the doorway.]}
\Unit{jiuzhang-039.3}{39.3}{{\zhsmall 又按此圖幂：句股并自乘，加差幂，爲兩弦幂，半之，開方得弦。今倍弦幂，減差幂，求句股并。葢先見其弦，然後知其句與股也。句股適等者，并而自乘，卽爲兩弦幂，皆各爲方。先見其弦，然後知其句與股者，倍弦幂，卽爲句股適等者并而自乘之幂。半相多，自乘，倍之，又半股并，自乘，亦倍之，合爲弦幂。其無差數者，句股各自乘，并之爲實，與句股相乘倍之爲實，皆開方得弦。弦幂半之爲實，開方卽得句股。及股長句短，同源而分流焉。假令句股各五，弦幂五十，開方除之，得七尺，有餘一，不盡。假令弦十，其幂有百，半之爲句股二幂，各得五十，當亦不可開。故曰「圓三徑一，方五斜七」，雖不正得盡理，亦可言相近耳。}}{[Liu Hui: Again, I note from the areas of this diagram: multiply the sum of base and altitude by itself and add the square area of the difference, and that makes two square areas of the hypotenuse. Halve this and extract the square root to get the hypotenuse. Now you double the square area of the hypotenuse and subtract the square area of the difference to find the sum of base and altitude. That is because you first see the hypotenuse, and afterward come to know its base and altitude. When the base and altitude are exactly equal, add them and multiply the sum by itself, and that directly makes two square areas of the hypotenuse, and all of them are squares. Where you first see the hypotenuse and afterward come to know its base and altitude, doubling the square area of the hypotenuse is just the square area of adding the base and altitude and multiplying by itself when they are exactly equal. Halve the excess, multiply it by itself, and double it. Further halve the altitude sum {\zhsmall [this edition: the sum of base and altitude]}, multiply it by itself, and also double it. Combine them, and they make the square area of the hypotenuse. Where there is no difference, multiply base and altitude each by itself and add them as the dividend, and multiply base and altitude together and double it as the dividend: both yield the hypotenuse when you extract the square root. Halve the square area of the hypotenuse as the dividend and extract the square root, and you directly get the base and altitude. When it comes to the altitude being long and the base short, they share the same source yet branch into different streams. Suppose the base and altitude are each 5. The square area of the hypotenuse is 50. Extract the square root, and you get 7 chi, with a remainder of 1, not coming out even. Suppose the hypotenuse is 10. Its square area is 100. Halve it for the two square areas of base and altitude, and each is 50, whose root also cannot be extracted. So it is said, ``circumference 3 and diameter 1, square 5 and diagonal 7.'' Although this does not hit the exact truth completely, you may still say it is close.]}
\Unit{jiuzhang-039.4}{39.4}{{\zhsmall 其句股合而自乘之幂，令弦自乘倍之爲兩弦幂，以減之，其餘開方除之，爲句股差。加差於合而半之，爲股；減差於合而半之，爲句。股、弦卽高、廣、袤。其出此圖也，其倍弦爲廣袤合，矩句卽爲幂，得廣卽句股差。其矩句之幂，倍爲從法，開之，亦句股差。其餘以句股幂減，半其餘，差爲從法，開方除之，卽句也。}}{[Liu Hui: Take the square area of the combined base and altitude multiplied by itself. Multiply the hypotenuse by itself and double it to make two square areas of the hypotenuse, subtract the first from it, and extract the square root of the remainder: this is the difference of base and altitude. Add the difference to the combined amount and halve it: this is the altitude. Subtract the difference from the combined amount and halve it: this is the base. {\zhsmall [this edition: \mbox{句,} base, is needed here once more]} The altitude and hypotenuse are the height, breadth, and length. Coming from this diagram, twice its hypotenuse is the sum of breadth and length, the gnomon of the base is the area, and finding the breadth gives the difference of base and altitude. With the area of that gnomon of the base, take the double as the appended divisor and extract the root, and that also gives the difference of base and altitude. Subtract the square area of base and altitude from the remainder, halve the remainder, take the difference as the appended divisor, and extract the square root: this is the base.]}
\Unit{jiuzhang-039.5}{39.5}{今有戸，不知高、廣；竿，不知長短。橫之不出四尺，從之不出二尺，邪之適出。問戸高、廣、袤各幾何？荅曰：廣六尺，高八尺，衺一丈。}{Suppose there is a doorway of unknown height and breadth, and a bamboo pole of unknown length. Held horizontally, it will not go through by 4 chi. Held vertically, it will not go through by 2 chi. Held diagonally, it just goes through. Question: What are the height, breadth, and length of the doorway? Answer: The breadth is 6 chi, the height is 8 chi, and the diagonal is 1 zhang.}
\Unit{jiuzhang-039.6}{39.6}{術曰：從、橫不出相乘，倍，而開方除之。所得加從不出，卽戸廣；{\zhsmall 此以戸廣爲句，戸高爲股，戸袤爲弦。凡并句股之幂，卽爲弦幂。或矩於表，或方於裏。連之者，舉表矩而方之。又從句方裏令爲靑矩之表，未滿黃方。满此方，則兩端之亷重於隅中，各以股弦差爲廣，句弦差爲袤。故兩端差相乘，又倍之，則成黄方之幂。開方除之，得黃方之面。其外之靑，知亦以股弦差爲廣，故以股弦差加之，則爲句也。}加橫不出，卽戸高；兩不出加之，得戸袤。}{Method: Multiply the vertical and horizontal amounts that do not go through together, double this, and extract the square root. Add the vertical amount that does not go through to the result: this is the breadth of the doorway. [Liu Hui: Here the breadth of the doorway is taken as the base, the height of the doorway as the altitude, and the length of the doorway as the hypotenuse. In every case, adding the square areas of the base and altitude gives the square area of the hypotenuse. Each is either a gnomon on the outside or a square on the inside. To link them together, take up the outer gnomon and form it into a square. Further, from inside the square on the base, let it form the exterior of the blue-green gnomon, falling short of filling the yellow square. To fill this square, the edges at the two ends overlap in the corner, each having the difference of altitude and hypotenuse as its breadth and the difference of base and hypotenuse as its length. So multiplying the differences at the two ends together and doubling this forms the area of the yellow square. Extracting the square root gives the side of the yellow square. The blue-green outside it is known to also have the difference of altitude and hypotenuse as its breadth, so adding the difference of altitude and hypotenuse to it gives the base.] Add the horizontal amount that does not go through: this is the height of the doorway. Add both amounts that do not go through to it, and you get the length of the doorway.}
\Unit{jiuzhang-039.7}{39.7}{今有竹高一丈，末折抵地，去本三尺。問折者高幾何？荅曰：四尺二十分尺之十一。}{Suppose there is a bamboo 1 zhang tall whose tip breaks and touches the ground 3 chi from the root. Question: How high is the break? Answer: \(4\tfrac{11}{20}\) chi.}
\Unit{jiuzhang-039.8}{39.8}{術曰：以去本自乘，{\zhsmall 此去本三尺爲句，折之餘高爲股，末折抵地爲弦。以句及股弦并求股，故先令句自乘，見矩幂。}令如高而一。{\zhsmall 竹高一丈爲股弦并，以除此幂，得差。}所得以減竹高，而半其餘，卽折者之高也。{\zhsmall 此術與繫索者之類更相反覆也。亦可如上術，令高自乘爲股弦并幂，去本自乘爲矩幂，減之，餘爲實；倍高爲法，則得折之高數也。}}{Method: Multiply the distance from the root by itself. [Liu Hui: Here the 3 chi from the root is the base, the remaining height after the break is the altitude, and the broken tip touching the ground is the hypotenuse. We seek the altitude from the base and the sum of altitude and hypotenuse, so we first multiply the base by itself to show the gnomon area.] Divide by the height. [Liu Hui: The bamboo's height of 1 zhang is the sum of altitude and hypotenuse. Divide this area by it, and you get the difference.] Subtract the result from the height of the bamboo, and halve the remainder. This is the height of the break. [Liu Hui: This method and the tied-rope type are the reverse of each other. You can also work it as in the method above. Multiply the height by itself as the square area of the sum of altitude and hypotenuse, and multiply the distance from the root by itself as the gnomon area. Subtract this from the square area, and take the remainder as the dividend. Double the height as the divisor, and you get the height of the break.]}
\Unit{jiuzhang-039.9}{39.9}{今有二人同所立，甲行率七，乙行率三。乙東行，甲南行十步而邪東北與乙會。問甲、乙行各幾行？荅曰：乙東行十步半，甲邪行十四步半及之。}{Suppose there are two people standing at the same spot. A's rate of travel is 7, and B's rate of travel is 3. B walks east. A walks south 10 bu and then slantwise northeast to meet B. Question: How many travels do A and B each walk? Answer: B walks east \(10\tfrac{1}{2}\) bu, and A walks slantwise \(14\tfrac{1}{2}\) bu to reach him.}
\Unit{jiuzhang-039.10}{39.10}{術曰：令七自乘，三亦自乘，并而半之，以爲甲邪行率。邪行率減於七自乘，餘爲南行率。以三乘七，爲乙東行率。{\zhsmall 此以南行爲句，東行爲股，邪行爲弦。句弦并七。欲知弦者，當以股自乘爲幂，如并而一，所得爲句弦差。加差於并而半之，爲弦。以弦減差，餘爲句。如是或有分，當通而約之乃定。術以句弦并爲分母，差爲分子，故令句弦并自乘爲朱黄相連之方，股自乘爲靑幂之矩。令其矩引之直，加損同之。以句弦并爲袤，差爲廣。其圖大體以兩弦爲袤，句弦并爲廣。引黃斷其半爲弦率。七自乘者，句弦并之率，故弦減之，餘爲句率。同立處是中停也。列用率，皆句弦并爲袤，弦與句各爲之廣，故亦以股率同其袤也。}置南行十步，以甲邪行率乘之；副置十步，以乙東行率乘之；各自爲實。實如南行率而一，各得行數。{\zhsmall 南行十步者，所有見句，求見弦、股，故以弦、股率如句率而一。}}{Method: Multiply 7 by itself, and multiply 3 by itself too. Add them and halve the sum, and take this as A's slantwise rate. Subtract the slantwise rate from 7 multiplied by itself, and the remainder is the southward rate. Multiply 7 by 3 as B's eastward rate. [Liu Hui: Here the southward walk is the base, the eastward walk is the altitude, and the slantwise walk is the hypotenuse. The sum of base and hypotenuse is 7. To find the hypotenuse, you should multiply the altitude by itself as an area and divide by the sum. What you get is the difference of base and hypotenuse. Add the difference to the sum and halve it, and that is the hypotenuse. Subtract the difference from the hypotenuse, and the remainder is the base. Done this way, there may be parts, and you must let them pass into one another and reduce them before they are settled. The method takes the sum of base and hypotenuse as the denominator and the difference as the numerator. So it multiplies the sum of base and hypotenuse by itself as a square joined of vermilion and yellow, and multiplies the altitude by itself as the gnomon of blue-green area. Pull that gnomon straight, adding and diminishing to make it the same, with the sum of base and hypotenuse as length and the difference as breadth. The diagram as a whole has two hypotenuses as length and the sum of base and hypotenuse as breadth. Draw across the yellow and cut it in half as the hypotenuse rate. Multiplying 7 by itself gives the rate of the sum of base and hypotenuse, so subtracting the hypotenuse from it leaves the base rate. The spot where they stand together is the midpoint. All the rates set out for use have the sum of base and hypotenuse as length, with the hypotenuse and base each as breadth, so we also make the altitude rate the same in length.] Set out the southward walk of 10 bu and multiply it by A's slantwise rate. Set out 10 bu on the side and multiply it by B's eastward rate. Take each separately as a dividend. Divide the dividends by the southward rate, and you get the distance walked by each. [Liu Hui: The southward walk of 10 bu is the given actual base. We seek the actual hypotenuse and altitude, so we take the hypotenuse and altitude rates and divide by the base rate.]}
\Unit{jiuzhang-039.11}{39.11}{今有句五步，股十二步。問句中容方幾何？荅曰：方三步十七分步之九。}{Suppose there is a base of 5 bu and an altitude of 12 bu. Question: How large is the square contained in the base? Answer: A square of \(3\tfrac{9}{17}\) bu.}
\Unit{jiuzhang-039.12}{39.12}{術曰：并句股爲法，句股相乘爲實，實如法而一，得方一步。{\zhsmall 句股相乘爲朱、靑、黃幂各二。令黃幂連於下隅，朱、靑各以類合，共成修幂。中方黃爲廣，并句股爲袤，故并句股爲法。幂圖方在句中，則方之兩亷各自成小句股，而其相與之勢不失本率也。句面之小股，股面之小句，從横相連合而成中方。令股爲中方率，并句股爲廣率，據見句五步而今有之，得中方也。復令句爲中方率，以并句股爲袤率，據股十二步而今有之，則中方又可知。此則雖不效，而法、實有法由生矣。不容圓率以今有、衰分言之，可以見之也。}}{Method: Add the base and altitude as the divisor, and multiply the base and altitude together as the dividend. Divide the dividend by the divisor, each unit giving 1 bu of the square. [Liu Hui: Multiplying the base and altitude together gives vermilion, blue-green, and yellow areas, 2 of each. Join the yellow areas at the lower corner, and combine the vermilion and blue-green areas each with their own kind, so that together they form an oblong area. The yellow inner square is the breadth, and the sum of base and altitude is the length, so we take the sum of base and altitude as the divisor. In the area diagram, when the square is inside the base, the two edges of the square each separately form a small base and altitude, and their relation to one another does not lose the original rates. The small altitude on the side of the base and the small base on the side of the altitude join lengthwise and crosswise to form the inner square. Take the altitude as the inner-square rate and the sum of base and altitude as the breadth rate. Going by the actual base of 5 bu, apply the ``Suppose there is'' method to it, and you get the inner square. Again, take the base as the inner-square rate and the sum of base and altitude as the length rate. Going by the altitude of 12 bu, apply the ``Suppose there is'' method to it, and the inner square can also be known. So although this does not match, the divisor and dividend still have a method they arise from. Not the rate of the contained circle: if you speak of it by ``Suppose there is'' and sharing by grades, you can see it.]}
\Unit{jiuzhang-040.1}{40.1}{今有句八步，股十五步。問句中容圓，徑幾何？荅曰：六步。}{Suppose there is a base of 8 bu and an altitude of 15 bu. Question: What is the diameter of the circle contained in the base? Answer: 6 bu.}
\Unit{jiuzhang-040.2}{40.2}{術曰：八步爲句，十五步爲股，爲之求弦。三位并之爲法，以句乘股，倍之爲實。實如法得徑一步。}{Method: Take 8 bu as the base and 15 bu as the altitude, and find the hypotenuse for them. Add the three positions together as the divisor. Multiply the altitude by the base and double it as the dividend. Divide the dividend by the divisor, each unit giving 1 bu of the diameter.}
\Unit{jiuzhang-040.3}{40.3}{{\zhsmall 句股相乘爲圖之本體，朱、靑、黃幂各二，則倍之爲各四。可用畫於小𥿄，分裁邪正之會，令顛倒相補，各以𩔖合，成脩幂：圓徑爲廣，并句、股、弦爲袤。故并句、股、弦以爲法。又以圖之大體言之：股中靑必令立規於橫廣，句、股又邪三徑均，而復連規，從橫量度句股，必合而成小方矣。又畫中弦以觀其會，則句股之中成小句股弦者四，句面之小股、股面之小句皆小方之面，皆圓徑之半。其數故可衰。以句、股、弦爲列衰，副并爲法。以小句乘未并者，各自爲實。實如法而一，得句面之小股可知也。以股乘列衰爲實，則得股面之小句可知。言雖異矣，及其所以成法之實，則同歸矣。則圓徑又可以句乘之差并句弦差減股爲圓徑。又弦減句股并，餘爲圓徑。以句弦差乘股弦差而倍之，開方除之，亦圓徑也。}}{[Liu Hui: Multiplying the base and altitude together is the basic body of the diagram, with vermilion, blue-green, and yellow areas, 2 of each. Doubling it makes 4 of each. You can draw this on a small piece of paper, cut it apart where the slantwise and straight lines meet, turn the pieces upside down to fill one another in, and combine each with its own kind to form an oblong area. The diameter of the circle is the breadth, and the sum of base, altitude, and hypotenuse is the length. So we add the base, altitude, and hypotenuse to make the divisor. Again, speaking from the diagram as a whole: for the blue-green in the altitude, you must set the compasses on the crosswise breadth, and the three diameters on the base, altitude, and slantwise side are equal, and join the compasses again, and measure the base and altitude lengthwise and crosswise, and they must meet and form a small square. Again, draw the middle hypotenuse to see where they meet, and inside the base and altitude there are 4 small base-altitude-hypotenuse figures. The small altitude on the side of the base and the small base on the side of the altitude are both sides of the small square, and both are half the diameter of the circle. So their numbers can be graded. Take the base, altitude, and hypotenuse as the row of grades, and add them on the side as the divisor. Multiply those not added by the small base, each separately as a dividend. Divide the dividends by the divisor, and the resulting small altitude on the side of the base can be known. Multiply the row of grades by the altitude as the dividend, and the resulting small base on the side of the altitude can be known. Although the wording is different, when it comes to what actually makes the method, they come to the same end. Then for the diameter of the circle, you can also subtract the difference of multiplying the base, added to the difference of base and hypotenuse, from the altitude {\zhsmall [this edition: words are out of place here; the altitude less the difference of base and hypotenuse is the diameter, 15 less 9 being 6]} as the diameter of the circle. Again, subtract the hypotenuse from the sum of base and altitude, and the remainder is the diameter of the circle. Multiply the difference of base and hypotenuse by the difference of altitude and hypotenuse, double it, and extract the square root. This too is the diameter of the circle.]}
\Unit{jiuzhang-040.4}{40.4}{今有邑方二百步，各中開門。出東門十五步有木，問出南門幾何步而見木？荅曰：六百六十六步太半步。}{Suppose there is a square town 200 bu on a side, with a gate opened at the middle of each side. There is a tree 15 bu outside the east gate. Question: How many bu outside the south gate will you see the tree? Answer: \(666\tfrac{2}{3}\) bu.}
\Unit{jiuzhang-040.5}{40.5}{術曰：出東門步數爲法，{\zhsmall 以句率爲法也。}半邑方自乘爲實，實如法得一步。{\zhsmall 此以出東門十五步爲句率，東門南至隅一百步爲股率，南門東至隅一百步爲見句步。欲以見句求股，以爲出南門數。正合半邑方自乘者，股率當乘見句，此二者數同也。}}{Method: Take the number of bu outside the east gate as the divisor. [Liu Hui: We take the base rate as the divisor.] Multiply half the side of the square town by itself as the dividend, and divide the dividend by the divisor, each unit giving 1 bu. [Liu Hui: Here we take the 15 bu outside the east gate as the base rate, the 100 bu south from the east gate to the corner as the altitude rate, and the 100 bu east from the south gate to the corner as the actual base in bu. We want to find the altitude from the actual base to get the distance outside the south gate. This matches multiplying half the side of the square town by itself because the altitude rate should multiply the actual base, and these two numbers are the same.]}
\Unit{jiuzhang-040.6}{40.6}{今有邑東西七里，南北九里，各中開門。出東門十五里有木，問出南門幾何步而見木？荅曰：三百一十五步。}{Suppose there is a town 7 li from east to west and 9 li from north to south, with a gate opened at the middle of each side. There is a tree 15 li outside the east gate. Question: How many bu outside the south gate will you see the tree? Answer: 315 bu.}
\Unit{jiuzhang-040.7}{40.7}{術曰：東門南至隅步數，以乘南門東至隅步數爲實，以木去門步數爲法，實如法而一。{\zhsmall 此以東門南至隅四里半爲句率，出東門十五里爲股率，南門東至隅三里半爲見股。所問出南門，卽見股之句。爲術之意與上同也。}}{Method: Multiply the number of bu south from the east gate to the corner by the number of bu east from the south gate to the corner as the dividend. Take the number of bu the tree is from the gate as the divisor. Divide the dividend by the divisor. [Liu Hui: Here we take the \(4\tfrac{1}{2}\) li south from the east gate to the corner as the base rate, the 15 li outside the east gate as the altitude rate, and the \(3\tfrac{1}{2}\) li east from the south gate to the corner as the actual altitude. What is asked for, the distance outside the south gate, is the base belonging to that actual altitude. The idea behind the method is the same as above.]}
\Unit{jiuzhang-040.8}{40.8}{今有邑方不知大小，各中開門。出北門三十步有木，出西門七百五十步見木。問邑方幾何？荅曰：一里。}{Suppose there is a square town of unknown size, with a gate opened at the middle of each side. There is a tree 30 bu outside the north gate, and you see the tree 750 bu outside the west gate. Question: What is the side of the square town? Answer: 1 li.}
\Unit{jiuzhang-040.9}{40.9}{術曰：令兩出門步數相乘，因而四之，爲實。開方除之，卽得邑方。{\zhsmall 按前術：半邑方自乘，出東門步數除之，卽出南門步數。今兩出門相乘，爲半方邑自乘居一隅之積分。因而四之，卽得四隅之積分。故以爲實，開方除之，卽邑方也。}}{Method: Multiply the two numbers of bu outside the gates together, and then multiply by 4 as the dividend. Extract the square root, and you get the side of the square town. [Liu Hui: I note: By the preceding method, multiplying half the side of the square town by itself and dividing by the number of bu outside the east gate gives the number of bu outside the south gate. Here multiplying the two distances outside the gates together gives the square of half the side of the square town, which is the area occupying one corner. Multiply it by 4, and you get the area of the four corners. So we take this as the dividend and extract the square root, and that is the side of the square town.]}
\Unit{jiuzhang-040.10}{40.10}{今有邑方不知大小，各中開門。出北門二十步有木，出南門十四步，折而西行一千七百七十五步見木。問邑方幾何？荅曰：二百五十步。}{Suppose there is a square town of unknown size, with a gate opened at the middle of each side. There is a tree 20 bu outside the north gate. Going 14 bu outside the south gate, you turn and walk west 1,775 bu to see the tree. Question: What is the side of the square town? Answer: 250 bu.}
\Unit{jiuzhang-040.11}{40.11}{術曰：以出北門步數乘西行步數，倍之，爲實。{\zhsmall 此以折而西行爲股，自木至邑南十四步爲句，以出北門二十步爲句率，北門至西隅爲股率，卽半廣數。故以出北門句率乘西行股，得半廣股率乘句之幂。然此幂居半以西，故又倍之，合半以東也。}并出南門步數爲從法，開方除之，卽邑方。{\zhsmall 此術之幂，東西廣如邑方，南北自木盡邑南十四步爲袤，合南北步數爲廣袤差，故連并兩步數爲從法，以爲隅外之幂也。}}{Method: Multiply the number of bu outside the north gate by the number of bu walked west, and double it as the dividend. [Liu Hui: Here we take turning and walking west as the altitude, and the distance from the tree to 14 bu south of the town as the base. We take the 20 bu outside the north gate as the base rate, and the distance from the north gate to the west corner as the altitude rate, which is half the breadth. So multiplying the altitude of the westward walk by the base rate outside the north gate gives the area of the altitude rate, half the breadth, multiplied by the base. Yet this area lies on the half to the west, so we also double it to combine it with the half to the east.] Add in the number of bu outside the south gate as the appended divisor, and extract the square root. This is the side of the square town. [Liu Hui: In the area of this method, the east-west breadth equals the side of the square town, and the north-south length runs from the tree all the way to 14 bu south of the town. Combining the numbers of bu to the north and south gives the difference between breadth and length. So we add the two numbers of bu together as the appended divisor, to make the area outside the corner.]}
\Unit{jiuzhang-040.12}{40.12}{今有邑方十里，各中開門。甲、乙俱從邑中央而出：乙東出；甲南出，出門不知步數，邪向東門，磨邑，適與乙會。率：甲行五，乙行三。問甲、乙行各幾何？荅曰：甲出南門八百步，邪東北行四千八百八十七步半及乙。乙東行四千三百一十二步半。}{Suppose there is a square town 10 li on a side, with a gate opened at the middle of each side. A and B both start from the center of the town. B goes out to the east, and A goes out to the south, walks an unknown number of bu past the gate, then heads slantwise toward the east gate, grazing the town, and just meets B. Their rates: A walks 5, B walks 3. Question: How far do A and B each walk? Answer: A walks 800 bu outside the south gate, and walks slantwise northeast \(4{,}887\tfrac{1}{2}\) bu to reach B. B walks east \(4{,}312\tfrac{1}{2}\) bu.}
\Unit{jiuzhang-040.13}{40.13}{術曰：令五自乘，三亦自乘，并而半之，爲邪行率。邪行率減於五自乘者，餘爲南行率。以三乘五爲乙東行率。{\zhsmall 求三率之意與上甲乙同。}置邑方，半之，以南行率乘之，如東行率而一，卽得出南門步數。{\zhsmall 邑半方自南門至東隅五里，以爲小股。求出南門步數，爲小股之句。以東行爲股率，南行爲句率。故置邑方半之，以南行句率乘之，如股率而一。}以增邑方半，卽南行。{\zhsmall 半邑者，謂從邑心中停也。}置南行步，求弦者，以邪行率乘之；求東者，以東行率乘之，各自爲實。實如南行率得一步。{\zhsmall 此術與上甲乙同。}}{Method: Multiply 5 by itself, and multiply 3 by itself too. Add them and halve the sum as the slantwise rate. Subtract the slantwise rate from 5 multiplied by itself, and the remainder is the southward rate. Multiply 5 by 3 as B's eastward rate. [Liu Hui: The idea of finding the three rates is the same as for A and B above.] Set out the side of the square town, halve it, multiply it by the southward rate, and divide by the eastward rate. This gives the number of bu outside the south gate. [Liu Hui: We take half the side of the town, 5 li from the south gate to the east corner, as the small altitude. The number of bu outside the south gate that we seek is the base belonging to that small altitude. We take the eastward walk as the altitude rate and the southward walk as the base rate. So we set out the side of the square town, halve it, multiply it by the southward base rate, and divide by the altitude rate.] Add this to half the side of the square town, and that is the southward walk. [Liu Hui: Half the town refers to starting from the midpoint at the heart of the town.] Set out the southward walk in bu. To find the hypotenuse, multiply it by the slantwise rate. To find the eastward walk, multiply it by the eastward rate. Take each separately as a dividend. Divide each dividend by the southward rate, each unit giving 1 bu. [Liu Hui: This method is the same as for A and B above.]}
\Unit{jiuzhang-040.14}{40.14}{有木去人，不知遠近。立四表，相去各一丈，令左兩表與所望參相直。從後右表望之，入前右表三寸。問木去人幾何？荅曰：三十三丈三尺三寸少半寸。}{There is a tree at an unknown distance from a person. Set up four poles, each 1 zhang apart from the next, so that the two poles on the left form a straight line of three with the object sighted. When you sight from the back right pole, the line of sight falls 3 cun inside the front right pole. Question: How far is the tree from the person? Answer: 33 zhang 3 chi \(3\tfrac{1}{3}\) cun.}
\Unit{jiuzhang-040.15}{40.15}{術曰：令一丈自乘爲實，以三寸爲法，實如法而一。{\zhsmall 此以入前右表三寸爲句率，右兩表相去一丈爲股率，左右兩表相去一丈爲見句。所問木去人者，見句之股。股率當乘見句，此二率俱一丈，故曰自乘。以三寸爲法，實如法得一寸。}}{Method: Multiply 1 zhang by itself as the dividend, take 3 cun as the divisor, and divide the dividend by the divisor. [Liu Hui: Here we take the 3 cun inside the front right pole as the base rate, the 1 zhang between the two right poles as the altitude rate, and the 1 zhang between the left and right poles as the actual base. What is asked for, the distance of the tree from the person, is the altitude belonging to that actual base. The altitude rate should multiply the actual base, and since both of these two rates are 1 zhang, the method says to multiply it by itself. Take 3 cun as the divisor, and divide the dividend by the divisor, each unit giving 1 cun.]}
\Unit{jiuzhang-040.16}{40.16}{有山居木西，不知其高。山去木五十三里，木高九丈五尺。人立木東三里，望木末，適與山峯斜平。人目高七尺。問山高幾何？荅曰：一百六十四丈九尺六寸太半寸。}{There is a mountain lying west of a tree, of unknown height. The mountain is 53 li from the tree, and the tree is 9 zhang 5 chi tall. A person stands 3 li east of the tree and sights the tip of the tree, which is just in a slantwise line with the mountain peak. The person's eye is 7 chi high. Question: How high is the mountain? Answer: 164 zhang 9 chi \(6\tfrac{2}{3}\) cun.}
\Unit{jiuzhang-040.17}{40.17}{術曰：置木高，減人目高七尺，餘以乘五十三里爲實，以人去木三里爲法，實如法而一，所得加木高，卽山高。{\zhsmall 此術句股之義。以木高減人目高七尺，餘有八丈八尺，爲句率；去人目三里爲股率；山去木五十三里爲見股。以句率乘見股，如股率而一，得句，加木之高，故爲山高也。}}{Method: Set out the height of the tree and subtract the 7 chi of the person's eye height. Multiply the remainder by 53 li as the dividend, take the 3 li the person is from the tree as the divisor, and divide the dividend by the divisor. Add the height of the tree to the result, and this is the height of the mountain. [Liu Hui: This method follows the principle of base and altitude. Subtract the 7 chi of the person's eye height from the height of the tree, and what is left, 8 zhang 8 chi, is the base rate. The 3 li from the person's eye is the altitude rate, and the 53 li from the mountain to the tree is the actual altitude. Multiply the actual altitude by the base rate and divide by the altitude rate to get the base. Add the height of the tree, and so you have the height of the mountain.]}
\Unit{jiuzhang-041.1}{41.1}{今有井徑五尺，不知其深。立五尺木於井上，從木末望水岸，入徑四寸。問井深幾何？荅曰：五丈七尺五寸。}{Suppose there is a well 5 chi in diameter, of unknown depth. Stand a 5 chi pole at the top of the well. When you sight from the top of the pole to the water's edge, the line of sight falls 4 cun inside the diameter. Question: How deep is the well? Answer: 5 zhang 7 chi 5 cun.}
\Unit{jiuzhang-041.2}{41.2}{術曰：置井徑五尺，以入徑四寸減之，餘以乘立木五尺爲實。以入徑四寸爲法。實如法得一寸。{\zhsmall 此以入徑四寸爲句率，立木五尺爲股率，井徑四尺六寸爲見句，問井深者，見句之股也。}}{Method: Set out the well diameter of 5 chi, subtract the 4 cun inside the diameter from it, and multiply the remainder by the 5 chi upright pole as the dividend. Take the 4 cun inside the diameter as the divisor. Divide the dividend by the divisor, each unit giving 1 cun. [Liu Hui: Here we take the 4 cun inside the diameter as the base rate, the 5 chi upright pole as the altitude rate, and the 4 chi 6 cun of the well diameter as the actual base. What is asked for, the depth of the well, is the altitude belonging to that actual base.]}
\Unit{jiuzhang-041.3}{41.3}{《九章算術》卷之九終。錢唐莫濰校字。}{End of Chapter 9 of the Nine Chapters on the Mathematical Art. Characters collated by Mo Wei of Qiantang.}
\Unit{jiuzhang-041.4}{41.4}{大淸乾隆三十八年癸巳秋，闕里孔氏依汲古閣影宋刻本重雕。}{In the autumn of the 38th year of the Qianlong reign of the Great Qing, the guisi year, the Kong family of Queli recut the printing blocks after the Jigu Pavilion traced copy of the Song blockprint.}
\Unit{jiuzhang-041.5}{41.5}{秘書省。《九章算術》一部，共九冊。元豐七年九月 日。校定：降授宣德郎秘書省校書郞{\zhsmall 臣}葉祖洽上進。校定：承議郎行秘書省校書郎{\zhsmall 臣}王仲脩。校定：朝奉郎行秘書省校書郎{\zhsmall 臣}錢長卿。奉議郎守秘書郞丞{\zhsmall 臣}韓宗古。朝請郎試秘書少監{\zhsmall 臣}趙彦若。}{Palace Library. Nine Chapters on the Mathematical Art, 1 set, 9 volumes in all. 9th month of the 7th year of Yuanfeng, day left blank. Collated and established by: demoted to Gentleman for Manifest Virtue, Collator in the Palace Library your servant Ye Zuqia, submitted to the throne. Collated and established by: Gentleman for Discussion serving as Collator in the Palace Library your servant Wang Zhongxiu. Collated and established by: Gentleman for Court Service serving as Collator in the Palace Library your servant Qian Changqing. Gentleman for Deliberation acting as Gentleman Assistant of the Palace Library your servant Han Zonggu. Gentleman for Court Audience, probationary Vice Director of the Palace Library your servant Zhao Yanruo.}
\Unit{jiuzhang-041.6}{41.6}{元豐七年九月二十八日進呈，奉御寶批：「宐依已校定鏤板。」朝奉郎祕書丞上騎都尉賜緋魚袋{\zhsmall 臣}韓治。朝散郎試祕書少監上騎都尉賜緋魚袋{\zhsmall 臣}顧臨。朝議大夫守祕書少監上䕶軍賜紫金魚袋{\zhsmall 臣}劉攽。}{Submitted to the throne on the 28th day of the 9th month of the 7th year of Yuanfeng, and received the imperial endorsement under the sovereign's seal: ``Let printing blocks be carved in accordance with what has been collated and established.'' Gentleman for Court Service, Assistant Director of the Palace Library, Senior Commandant of Cavalry, awarded the Crimson Fish Pouch your servant Han Zhi. Gentleman for Court Attendance, probationary Vice Director of the Palace Library, Senior Commandant of Cavalry, awarded the Crimson Fish Pouch your servant Gu Lin. Grand Master for Court Discussion acting as Vice Director of the Palace Library, Senior Protector of the Army, awarded the Purple and Gold Fish Pouch your servant Liu Ban.}
\Unit{jiuzhang-041.7}{41.7}{中大夫守尙書右丞䕶軍東平郡開國侯，食邑貳千叁百戸，賜紫金魚袋{\zhsmall 臣}呂大防。通議大夫守尙書左丞上柱國平原郡開國公，食邑貳千捌百戸，食實封伍伯戸{\zhsmall 臣}李淸臣。正議大夫守中書侍郞上柱國馮翊郡開國公，食邑貳千叁百戸，食實封伍伯戸{\zhsmall 臣}張璪。正議大夫守門下侍郎上柱國南陽郡開國公，食邑貳千壹百戸，食實封壹阡戸{\zhsmall 臣}韓維。金紫光祿大夫守尙書右僕射兼中書侍郎上柱國東平郡開國公，食邑六千二百戸，食實封壹阡玖伯戸{\zhsmall 臣}呂公著。正議大夫守尙書左僕射兼門下侍郎上柱國河内郡開國公，食邑四千一百戸，食實封壹阡伍伯戸{\zhsmall 臣}司馬光。}{Grand Master of the Palace acting as Right Assistant Director of the Department of State Affairs, Protector of the Army, Dynasty-Founding Marquis of Dongping Commandery, with a fief of 2,300 households, awarded the Purple and Gold Fish Pouch your servant Lü Dafang. Grand Master of Thorough Counsel acting as Left Assistant Director of the Department of State Affairs, Supreme Pillar of State, Dynasty-Founding Duke of Pingyuan Commandery, with a fief of 2,800 households and an actual revenue fief of 500 households your servant Li Qingchen. Grand Master of Upright Counsel acting as Vice Director of the Secretariat, Supreme Pillar of State, Dynasty-Founding Duke of Fengyi Commandery, with a fief of 2,300 households and an actual revenue fief of 500 households your servant Zhang Zao. Grand Master of Upright Counsel acting as Vice Director of the Chancellery, Supreme Pillar of State, Dynasty-Founding Duke of Nanyang Commandery, with a fief of 2,100 households and an actual revenue fief of 1,000 households your servant Han Wei. Grand Master of the Palace with Golden Seal and Purple Ribbon acting as Right Vice Director of the Department of State Affairs concurrently Vice Director of the Secretariat, Supreme Pillar of State, Dynasty-Founding Duke of Dongping Commandery, with a fief of 6,200 households and an actual revenue fief of 1,900 households your servant Lü Gongzhu. Grand Master of Upright Counsel acting as Left Vice Director of the Department of State Affairs concurrently Vice Director of the Chancellery, Supreme Pillar of State, Dynasty-Founding Duke of Henei Commandery, with a fief of 4,100 households and an actual revenue fief of 1,500 households your servant Sima Guang.}
\Unit{jiuzhang-041.8}{41.8}{《九章算術》卷九訂訛補圖{\zhsmall 《算經十書》之二}。休寧戴震東原。}{Nine Chapters on the Mathematical Art, Chapter 9: Corrections of Errors and Supplied Diagrams [Series note: Second of the \emph{Ten Mathematical Classics}]. Dai Zhen Dongyuan of Xiuning.}
\Unit{jiuzhang-041.9}{41.9}{句股弦互求圖 {\zhsmall 注云：「句自乘爲朱方，股自乘爲靑方，令出入相補，合成弦方之幂。」又李淳風等釋云：「句方於内，則句短於股。」據此，則劉徽注此章舊有圖而缺，今並按注補圖。}}{Diagram for finding base, altitude, and hypotenuse from one another [Dai Zhen: The commentary says: ``Multiply the base by itself as the vermilion square, multiply the altitude by itself as the blue-green square, and let what is taken out fill in what is missing so that they combine to form the square area of the hypotenuse.'' Again, Li Chunfeng and his colleagues explain: ``With the base square on the inside, the base is shorter than the altitude.'' From this we see that Liu Hui's commentary on this chapter once had diagrams that are now missing. I have now supplied all the diagrams according to the commentary.]}
\Diagram{\begin{tikzpicture}[x=6.1mm,y=6.1mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7.4}{7.4}\selectfont}]
\draw[line width=.3pt] (-3,0) -- (-3,4);
\draw[line width=.3pt] (-2,0) -- (-2,4);
\draw[line width=.3pt] (-1,0) -- (-1,4);
\draw[line width=.3pt] (-4,1) -- (0,1);
\draw[line width=.3pt] (-4,2) -- (0,2);
\draw[line width=.3pt] (-4,3) -- (0,3);
\draw[line width=.3pt] (1,-3) -- (1,0);
\draw[line width=.3pt] (2,-3) -- (2,0);
\draw[line width=.3pt] (0,-2) -- (3,-2);
\draw[line width=.3pt] (0,-1) -- (3,-1);
\draw[line width=.3pt] (0.6,3.2) -- (4.6,6.2);
\draw[line width=.3pt] (0.8,4.6) -- (3.8,0.6);
\draw[line width=.3pt] (1.2,2.4) -- (5.2,5.4);
\draw[line width=.3pt] (1.6,5.2) -- (4.6,1.2);
\draw[line width=.3pt] (1.8,1.6) -- (5.8,4.6);
\draw[line width=.3pt] (2.4,5.8) -- (5.4,1.8);
\draw[line width=.3pt] (2.4,0.8) -- (6.4,3.8);
\draw[line width=.3pt] (3.2,6.4) -- (6.2,2.4);
\draw[line width=.8pt] (-4,0) -- (0,0) -- (0,4) -- (-4,4) -- cycle;
\draw[line width=.8pt] (0,-3) -- (3,-3) -- (3,0) -- (0,0) -- cycle;
\draw[line width=.8pt] (0,4) -- (3,0) -- (7,3) -- (4,7) -- cycle;
\draw[line width=.8pt] (1.4,3.8) -- (3.2,1.4) -- (5.6,3.2) -- (3.8,5.6) -- cycle;
\node at (-0.26,3.75) {靑};
\node at (-0.26,3.25) {方};
\node at (-0.26,2.75) {股};
\node at (-0.26,2.25) {實};
\node at (-0.26,1.75) {十};
\node at (-0.26,1.25) {六};
\node at (2.74,-0.25) {朱};
\node at (2.74,-0.75) {方};
\node at (2.74,-1.25) {句};
\node at (2.74,-1.75) {實};
\node at (2.74,-2.25) {九};
\node[rotate=36.8699] at (3.95,6.65) {周};
\node[rotate=36.8699] at (4.25,6.25) {十};
\node[rotate=36.8699] at (4.55,5.85) {六};
\node[rotate=36.8699] at (4.85,5.45) {卽};
\node[rotate=36.8699] at (5.15,5.05) {靑};
\node[rotate=36.8699] at (5.45,4.65) {方};
\node[rotate=36.8699] at (5.75,4.25) {合};
\node[rotate=36.8699] at (6.05,3.85) {靑};
\node[rotate=36.8699] at (6.35,3.45) {方};
\node[rotate=36.8699] at (6.65,3.05) {朱};
\node[rotate=36.8699] at (3.55,6.35) {方};
\node[rotate=36.8699] at (3.85,5.95) {爲};
\node[rotate=36.8699] at (4.15,5.55) {弦};
\node[rotate=36.8699] at (4.45,5.15) {實};
\node[rotate=36.8699] at (4.75,4.75) {二};
\node[rotate=36.8699] at (5.05,4.35) {十};
\node[rotate=36.8699] at (5.35,3.95) {五};
\node[rotate=36.8699] at (3.75,5.25) {内};
\node[rotate=36.8699] at (4.05,4.85) {九};
\node[rotate=36.8699] at (4.35,4.45) {卽};
\node[rotate=36.8699] at (4.65,4.05) {朱};
\node[rotate=36.8699] at (4.95,3.65) {方};
\node at (0.27,2.5) {股};
\node at (0.27,2.03) {四};
\node[rotate=36.8699] at (1.29,1.78) {弦};
\node[rotate=36.8699] at (1.59,1.38) {五};
\node[rotate=-90] at (1.3,0.28) {句};
\node[rotate=-90] at (0.8,0.28) {三};
\end{tikzpicture}}{Base 3 \mbox{(句三),} altitude 4 \mbox{(股四),} hypotenuse 5 \mbox{(弦五),} each with its square. \mbox{靑方,} \mbox{股實十六:} the blue-green square, the square of the altitude, 16. \mbox{朱方,} \mbox{句實九:} the vermilion square, the square of the base, 9. In the square on the hypotenuse: ``around it 16, which is the blue-green square; the blue-green and the vermilion square together make the square of the hypotenuse, 25''; \mbox{内九卽朱方:} ``inside, 9, which is the vermilion square''.}
\Unit{jiuzhang-041.10}{41.10}{據圍廣木長求葛之長。其形：葛卷裏袤，以筆管靑線宛轉，有似葛之纒木。解而觀之，則每周之閒自有相閒成句股弦。則其閒木長爲股，圍之爲句，葛長爲弦。弦七周乘三圍，是并合衆句以爲一句，則句長而股短。故術以木長謂之句，圍之謂之股，言之倒互。句與股求弦，亦如前圖。}{[Liu Hui: From the breadth of the circumference and the length of the tree, we seek the length of the vine. Its shape: the vine coils inside the length, just as winding a blue-green thread around a brush-barrel resembles the vine twining around the tree. Unwind it and look at it, and within each turn there are naturally intervals forming a base, altitude, and hypotenuse. Within it, the length of the tree is the altitude, its circumference is the base, and the length of the vine is the hypotenuse. With 7 turns of the hypotenuse multiplying the circumference of 3, this combines the many bases into a single base, so that the base is longer and the altitude is shorter. So the method calls the length of the tree the base and its circumference the altitude, reversing the terms. Finding the hypotenuse from the base and altitude is also as in the preceding diagram.]}
\Unit{jiuzhang-041.11}{41.11}{句三自乘爲朱幂，股四自乘爲靑幂，合朱靑二十五，爲弦五自乘幂，出上第一圖。句股幂合爲弦幂，明矣。然二幂之數謂倒在於弦幂之中而已，可更相裏者則成方幂，其居表者則成矩幂，二表裏形訛而數均。又按此圖，句幂之矩靑卷白表，是其幂以句股弦差爲廣，股弦并爲袤，而股幂方其裏。股幂之矩靑卷白表，是其幂以句弦差爲廣，句弦并爲袤，而句幂方其裏。是故差之與并用除之，短長互相乘也。{\zhsmall 據趙君卿注《周髀算經》云：「凡并句股之實，卽成弦實。或矩於外，或方於内，形詭而量均，體殊而數齊。句實之矩，以股弦差爲廣，股弦并爲袤，而股實方其裏。股實之矩，以句弦差爲廣，句弦并爲袤，而句實方其裏。」君卿漢人，此注葢用其說，而傳寫失真，加以後人竄改，遂不可通。}}{[Liu Hui: Multiplying the base 3 by itself makes the vermilion area, and multiplying the altitude 4 by itself makes the blue-green area. Combining vermilion and blue-green gives 25, which is the square area of the hypotenuse 5 multiplied by itself, coming from the first diagram above. That the areas of the base and altitude combine to make the area of the hypotenuse is clear. Yet the numbers of the two areas are said merely to lie inverted inside the hypotenuse area. Whichever can take turns on the inside forms a square area, while what occupies the outside forms a gnomon area. The two, outside and inside, are distorted in shape yet equal in number. Again, looking at this diagram, the gnomon of the base area wraps in blue-green around the outside of the white. That is, this area has the difference of the base, altitude, and hypotenuse as breadth {\zhsmall [this edition: of the altitude and the hypotenuse, as in 38.13]} and the sum of the altitude and hypotenuse as length, while the altitude area forms a square on its inside. The gnomon of the altitude area wraps in blue-green around the outside of the white. That is, this area has the difference of the base and hypotenuse as breadth and the sum of the base and hypotenuse as length, while the base area forms a square on its inside. So when you use the difference and the sum to divide it, the shorter and longer multiply one another.] [Dai Zhen: According to Zhao Junqing's commentary on the \emph{Mathematical Classic of the Zhou Gnomon}: ``In every case, adding the base square and altitude square makes the hypotenuse square. Whether a gnomon on the outside or a square on the inside, they differ in shape yet are equal in measure, and differ in form yet match in number. The gnomon of the base square has the difference of the altitude and hypotenuse as breadth and the sum of the altitude and hypotenuse as length, while the altitude square forms a square on its inside. The gnomon of the altitude square has the difference of the base and hypotenuse as breadth and the sum of the base and hypotenuse as length, while the base square forms a square on its inside.'' Junqing was a man of the Han. This commentary probably drew on his explanation, yet lost its true wording through copying and was further altered by later hands, so that it became unintelligible.]}
\Unit{jiuzhang-041.12}{41.12}{句股差句股并與弦互求之圖 {\zhsmall 據注意，滿大方卽句股并自乘之幂，有朱幂八、黃幂一；内小方卽弦實，有朱幂四、黃幂一。倍弦實，滿外大方而多一黃幂。於弦實内減黃幂四分之二，半其餘，適得外大方四分之一。朱幂者，句股積也；黃幂之面，卽句股差。}}{Diagram for finding the difference of base and altitude, the sum of base and altitude, and the hypotenuse from one another [Dai Zhen: According to the meaning of the commentary, the full large square is the square area of the sum of base and altitude multiplied by itself, containing 8 vermilion areas and 1 yellow area. The inner small square is the hypotenuse square, containing 4 vermilion areas and 1 yellow area. Doubling the hypotenuse square fills the outer large square with 1 yellow area left over. Subtracting \(\tfrac{2}{4}\) of the yellow area from inside the hypotenuse square and halving the remainder gives exactly \(\tfrac{1}{4}\) of the outer large square. The vermilion area is the base-altitude area, and the side of the yellow area is the difference of base and altitude.]}
\Diagram{\begin{tikzpicture}[x=9mm,y=9mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,7);
\draw[line width=.3pt] (2,0) -- (2,7);
\draw[line width=.3pt] (3,0) -- (3,7);
\draw[line width=.3pt] (4,0) -- (4,7);
\draw[line width=.3pt] (5,0) -- (5,7);
\draw[line width=.3pt] (6,0) -- (6,7);
\draw[line width=.3pt] (0,1) -- (7,1);
\draw[line width=.3pt] (0,2) -- (7,2);
\draw[line width=.3pt] (0,3) -- (7,3);
\draw[line width=.3pt] (0,4) -- (7,4);
\draw[line width=.3pt] (0,5) -- (7,5);
\draw[line width=.3pt] (0,6) -- (7,6);
\draw[line width=.8pt] (0,0) -- (7,0) -- (7,7) -- (0,7) -- cycle;
\draw[line width=.8pt] (3,7) -- (7,4) -- (4,0) -- (0,3) -- cycle;
\draw[line width=.8pt] (3,7) -- (3,3);
\draw[line width=.8pt] (7,4) -- (3,4);
\draw[line width=.8pt] (4,0) -- (4,4);
\draw[line width=.8pt] (0,3) -- (4,3);
\node at (0.24,6.75) {朱};
\node at (0.24,6.29) {幂};
\node at (2.76,5.75) {朱};
\node at (2.76,5.29) {幂};
\node at (3.24,5.75) {朱};
\node at (3.24,5.29) {幂};
\node at (6.76,6.75) {朱};
\node at (6.76,6.29) {幂};
\node at (4.74,3.75) {朱};
\node at (4.74,3.29) {幂};
\node at (6.77,3.22) {朱};
\node at (6.77,2.76) {幂};
\node at (3.24,2.75) {朱};
\node at (3.24,2.29) {幂};
\node at (0.24,2.25) {朱};
\node at (0.24,1.79) {幂};
\node at (3.7,3.75) {黃};
\node at (3.7,3.29) {幂};
\end{tikzpicture}}{The square on the sum of base and altitude, with the square on the hypotenuse in it. 朱幂 vermilion area, the area of the right triangle; 黃幂 yellow area, the square on their difference.}
\Unit{jiuzhang-041.13}{41.13}{股實之矩圖 {\zhsmall 趙君卿云：「股實之矩，以句弦差爲廣，句弦并爲袤，而句實方其裏。」劉注用句弦差、句弦并與句股弦互求，本此。}}{Diagram of the gnomon of the altitude square [Dai Zhen: Zhao Junqing says: ``The gnomon of the altitude square has the difference of the base and hypotenuse as breadth and the sum of the base and hypotenuse as length, while the base square forms a square on its inside.'' Liu's commentary uses the difference of base and hypotenuse and the sum of base and hypotenuse to find base, altitude, and hypotenuse from one another, and is based on this.]}
\Diagram{\begin{tikzpicture}[x=9mm,y=9mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,5);
\draw[line width=.3pt] (2,0) -- (2,5);
\draw[line width=.3pt] (3,0) -- (3,5);
\draw[line width=.3pt] (4,0) -- (4,5);
\draw[line width=.3pt] (0,1) -- (5,1);
\draw[line width=.3pt] (0,2) -- (5,2);
\draw[line width=.3pt] (0,3) -- (5,3);
\draw[line width=.3pt] (0,4) -- (5,4);
\draw[line width=.8pt] (0,0) -- (5,0) -- (5,5) -- (0,5) -- cycle;
\draw[line width=.8pt] (0,3) -- (3,3) -- (3,0);
\node at (4.75,4.75) {股};
\node at (4.75,4.3) {實};
\node at (2.75,2.75) {句};
\node at (2.75,2.3) {實};
\node[rotate=90] at (0.25,4.75) {句};
\node[rotate=90] at (0.75,4.75) {弦};
\node[rotate=90] at (1.25,4.75) {并};
\node[rotate=90] at (1.75,4.75) {爲};
\node[rotate=90] at (2.25,4.75) {袤};
\node[rotate=-90] at (4.75,0.25) {句};
\node[rotate=-90] at (4.25,0.25) {弦};
\node[rotate=-90] at (4.75,0.73) {差};
\node[rotate=-90] at (4.25,0.73) {爲};
\node[rotate=-90] at (4.75,1.25) {廣};
\end{tikzpicture}}{The gnomon of the square of the altitude \mbox{(股實)} about the square of the base \mbox{(句實).} \mbox{句弦并爲袤:} ``the sum of base and hypotenuse is the length''; \mbox{句弦差爲廣:} ``the difference of base and hypotenuse is the breadth''.}
\Unit{jiuzhang-041.14}{41.14}{句實之矩圖 {\zhsmall 趙君卿云：「句實之矩，以股弦差爲廣，股弦并爲袤，而股實方其裏。」劉注用股弦差、股弦并與句股弦互求，本此。}}{Diagram of the gnomon of the base square [Dai Zhen: Zhao Junqing says: ``The gnomon of the base square has the difference of the altitude and hypotenuse as breadth and the sum of the altitude and hypotenuse as length, while the altitude square forms a square on its inside.'' Liu's commentary uses the difference of altitude and hypotenuse and the sum of altitude and hypotenuse to find base, altitude, and hypotenuse from one another, and is based on this.]}
\Diagram{\begin{tikzpicture}[x=9mm,y=9mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{9}{9}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,5);
\draw[line width=.3pt] (2,0) -- (2,5);
\draw[line width=.3pt] (3,0) -- (3,5);
\draw[line width=.3pt] (4,0) -- (4,5);
\draw[line width=.3pt] (0,1) -- (5,1);
\draw[line width=.3pt] (0,2) -- (5,2);
\draw[line width=.3pt] (0,3) -- (5,3);
\draw[line width=.3pt] (0,4) -- (5,4);
\draw[line width=.8pt] (0,0) -- (5,0) -- (5,5) -- (0,5) -- cycle;
\draw[line width=.8pt] (0,4) -- (4,4) -- (4,0);
\node at (4.75,4.75) {句};
\node at (4.75,4.3) {實};
\node at (3.75,3.75) {股};
\node at (3.75,3.3) {實};
\node[rotate=90] at (0.25,4.75) {股};
\node[rotate=90] at (0.75,4.75) {弦};
\node[rotate=90] at (1.25,4.75) {并};
\node[rotate=90] at (1.75,4.75) {爲};
\node[rotate=90] at (2.25,4.75) {袤};
\node[rotate=-90] at (4.75,0.25) {股};
\node[rotate=-90] at (4.25,0.25) {弦};
\node[rotate=-90] at (4.75,0.73) {差};
\node[rotate=-90] at (4.25,0.73) {爲};
\node[rotate=-90] at (4.75,1.25) {廣};
\end{tikzpicture}}{The gnomon of the square of the base \mbox{(句實)} about the square of the altitude \mbox{(股實).} \mbox{股弦并爲袤:} ``the sum of altitude and hypotenuse is the length''; \mbox{股弦差爲廣:} ``the difference of altitude and hypotenuse is the breadth''.}
\Unit{jiuzhang-041.15}{41.15}{臣淳風等謹按：下鐻深得一寸爲半股弦差。注云：「爲股弦差者，鐻道也。」{\zhsmall 案：此言「下鐻深得一寸爲半股弦差」，卽注所謂「鐻深一寸爲股弦差之一半」也。更綴「注云爲股弦差者鐻道也」十字，舛誤不可通。據割圓術，鐻深一寸卽可爲股弦差，半鐻道五寸爲句，材半徑爲弦，若以此言之，尤合術意。}}{[Your servant Chunfeng and his colleagues respectfully note: Sinking the saw to a depth of 1 cun gives half the difference of the altitude and hypotenuse. The commentary says: ``What is the difference of the altitude and hypotenuse is the saw track.''] [Dai Zhen: Here saying ``sinking the saw to a depth of 1 cun gives half the difference of the altitude and hypotenuse'' is what the commentary calls ``the saw depth of 1 cun is half the difference of the altitude and hypotenuse.'' Tacking on the 10 characters ``The commentary says: What is the difference of the altitude and hypotenuse is the saw track'' is erroneous and cannot be made sense of. According to the circle-cutting method, you can take the saw depth of 1 cun straightaway as the difference of the altitude and hypotenuse, half the saw track, 5 cun, as the base, and the radius of the timber as the hypotenuse. Put this way, it fits the meaning of the method even better.]}
\Unit{jiuzhang-041.16}{41.16}{股弦卽高廣袤，其出此圖也。其倍弦爲廣袤合，矩句卽爲幂，得廣卽句股差。{\zhsmall 股弦卽高廣袤以下訛舛。據趙君卿注《周髀算經》云：「其倍弦爲廣袤合，而令句股見者自乘，其爲實。四實以減之，開其餘，所得爲差。以差減合，半其餘爲廣。減廣於弦，卽所求也。」此注似用其說，而傳寫舛訛，後人又妄加改竄，遂不可通。就君卿說考之：倍弦自乘得弦實四，内有句實、股實各四。減四句實，餘卽四股實，開之得倍股；減四股實，餘卽四句實，開之得倍句：所謂「開其餘，所得爲差」也。減倍股於倍弦，半其餘爲股弦差；減倍句於倍弦，半其餘爲句弦差：所謂「以差減合，半其餘爲廣」也。減股弦差於弦卽股，減句弦差於弦卽句：所謂「減廣於弦，卽所求」也。凡股弦差爲廣，股弦并爲袤，其幂卽句幂；句弦差爲廣，句弦并爲袤，其幂卽股幂。合廣袤皆成倍弦，故曰「倍弦爲廣袤合」，而倍句、倍股卽廣袤差。}}{[Liu Hui: The altitude and hypotenuse are the height, breadth, and length, and this comes from this diagram. Twice the hypotenuse is the sum of breadth and length. The gnomon of the base is the area, and the resulting breadth is the difference of base and altitude.] [Dai Zhen: The passage from the altitude and hypotenuse being the height, breadth, and length onward is corrupt and confused. According to Zhao Junqing's commentary on the \emph{Mathematical Classic of the Zhou Gnomon}: ``Twice the hypotenuse is the sum of breadth and length. Multiply whichever of the base and altitude is given by itself, and that makes the square. Subtract 4 of these squares from it. Extract the root of the remainder, and what you get is the difference. Subtract the difference from the sum, and halve the remainder as the breadth. Subtract the breadth from the hypotenuse, and that is what is sought.'' This commentary appears to have used his explanation, yet became corrupt and confused in copying, and later people rashly altered it further, so that it became unintelligible. Let us check Junqing's explanation. Multiplying twice the hypotenuse by itself gives 4 hypotenuse squares, containing 4 base squares and 4 altitude squares. Subtracting 4 base squares leaves 4 altitude squares, whose root is twice the altitude. Subtracting 4 altitude squares leaves 4 base squares, whose root is twice the base. This is what he calls ``extract the root of the remainder, and what you get is the difference.'' Subtracting twice the altitude from twice the hypotenuse and halving the remainder gives the difference of the altitude and hypotenuse. Subtracting twice the base from twice the hypotenuse and halving the remainder gives the difference of the base and hypotenuse. This is what he calls ``subtract the difference from the sum, and halve the remainder as the breadth.'' Subtracting the difference of the altitude and hypotenuse from the hypotenuse gives the altitude, and subtracting the difference of the base and hypotenuse from the hypotenuse gives the base. This is what he calls ``subtract the breadth from the hypotenuse, and that is what is sought.'' In every case, when the difference of the altitude and hypotenuse is the breadth and the sum of the altitude and hypotenuse is the length, the area is the base area. When the difference of the base and hypotenuse is the breadth and the sum of the base and hypotenuse is the length, the area is the altitude area. Combining breadth and length in all cases makes twice the hypotenuse, so he says ``twice the hypotenuse is the sum of breadth and length,'' while twice the base and twice the altitude are the differences of breadth and length.]}
\Unit{jiuzhang-041.17}{41.17}{其矩句之幂，倍爲從法，開之亦句股差。其餘以句股幂減，半其餘，差爲從法，開方除之，卽句也。{\zhsmall 據趙君卿云：「減矩句之實於弦實，開其餘卽股。倍股在兩邊爲從法，開矩句之角卽股弦差。減矩股之實於弦實，開其餘卽句。倍句在兩邊爲從法，開矩股之角卽句弦差。」此注亦用其說，而殘缺失次，遂不可通。}}{[Liu Hui: For the area of that base gnomon, double it as the appended divisor, and extracting its root also gives the difference of base and altitude. Subtract the base-altitude area from the remainder, halve the remainder, take the difference as the appended divisor, and extract the square root. This is the base.] [Dai Zhen: According to Zhao Junqing: ``Subtract the base-gnomon square from the hypotenuse square, and extract the root of the remainder. That is the altitude. Put twice the altitude on the two sides as the appended divisor, and extract the corner of the base gnomon. That is the difference of the altitude and hypotenuse. Subtract the altitude-gnomon square from the hypotenuse square, and extract the root of the remainder. That is the base. Put twice the base on the two sides as the appended divisor, and extract the corner of the altitude gnomon. That is the difference of the base and hypotenuse.'' This commentary also used his explanation, yet it is damaged, missing words, and out of order, so that it became unintelligible.]}
\Unit{jiuzhang-041.18}{41.18}{句實廣袤合圖 {\zhsmall 據注意，句實以股弦差爲廣，股弦并爲袤，廣袤合亦卽倍弦。減四句實於倍弦自乘之幂，餘爲四股實，開方得倍股，卽句實之廣袤差也。}}{Diagram of the sum of breadth and length for the base square [Dai Zhen: According to the meaning of the commentary, the base square has the difference of the altitude and hypotenuse as breadth and the sum of the altitude and hypotenuse as length, and the sum of breadth and length is also twice the hypotenuse. Subtracting 4 base squares from the square area of twice the hypotenuse multiplied by itself leaves 4 altitude squares. Extracting the square root gives twice the altitude, which is the difference of breadth and length for the base square.]}
\Diagram{\begin{tikzpicture}[x=6.8mm,y=6.8mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,10);
\draw[line width=.3pt] (2,0) -- (2,10);
\draw[line width=.3pt] (3,0) -- (3,10);
\draw[line width=.3pt] (4,0) -- (4,10);
\draw[line width=.3pt] (5,0) -- (5,10);
\draw[line width=.3pt] (6,0) -- (6,10);
\draw[line width=.3pt] (7,0) -- (7,10);
\draw[line width=.3pt] (8,0) -- (8,10);
\draw[line width=.3pt] (9,0) -- (9,10);
\draw[line width=.3pt] (0,1) -- (10,1);
\draw[line width=.3pt] (0,2) -- (10,2);
\draw[line width=.3pt] (0,3) -- (10,3);
\draw[line width=.3pt] (0,4) -- (10,4);
\draw[line width=.3pt] (0,5) -- (10,5);
\draw[line width=.3pt] (0,6) -- (10,6);
\draw[line width=.3pt] (0,7) -- (10,7);
\draw[line width=.3pt] (0,8) -- (10,8);
\draw[line width=.3pt] (0,9) -- (10,9);
\draw[line width=.8pt] (0,0) -- (10,0) -- (10,10) -- (0,10) -- cycle;
\draw[line width=.8pt] (0,9) -- (9,9);
\draw[line width=.8pt] (9,10) -- (9,1);
\draw[line width=.8pt] (10,1) -- (1,1);
\draw[line width=.8pt] (1,0) -- (1,9);
\draw[line width=.8pt] (5,9) -- (5,1);
\draw[line width=.8pt] (1,5) -- (9,5);
\node at (4.75,8.75) {股};
\node at (4.75,8.29) {實};
\node at (4.75,4.75) {股};
\node at (4.75,4.29) {實};
\node at (8.75,8.75) {股};
\node at (8.75,8.29) {實};
\node at (8.75,4.75) {股};
\node at (8.75,4.29) {實};
\node at (9.75,9.75) {句};
\node at (9.75,9.25) {實};
\node at (9.25,9.75) {股};
\node at (9.25,9.25) {弦};
\node at (9.25,8.75) {并};
\node at (9.25,8.25) {爲};
\node at (9.25,7.75) {袤};
\node[rotate=-90] at (9.75,1.25) {股};
\node[rotate=-90] at (9.25,1.25) {弦};
\node[rotate=-90] at (9.75,1.75) {差};
\node[rotate=-90] at (9.25,1.75) {爲};
\node[rotate=-90] at (9.75,2.25) {廣};
\node[rotate=-90] at (8.75,9.25) {句};
\node[rotate=-90] at (8.25,9.25) {實};
\node[rotate=-90] at (8.75,9.75) {股};
\node[rotate=-90] at (8.25,9.75) {弦};
\node[rotate=-90] at (7.75,9.75) {并};
\node[rotate=-90] at (7.25,9.75) {爲};
\node[rotate=-90] at (6.75,9.75) {袤};
\node at (1.25,9.75) {股};
\node at (1.25,9.25) {弦};
\node at (0.75,9.75) {差};
\node at (0.75,9.25) {爲};
\node at (0.25,9.75) {廣};
\node at (0.75,8.75) {句};
\node at (0.75,8.25) {實};
\node at (0.25,8.75) {股};
\node at (0.25,8.25) {弦};
\node at (0.25,7.75) {并};
\node at (0.25,7.25) {爲};
\node at (0.25,6.75) {袤};
\node[rotate=-90] at (0.75,0.25) {股};
\node[rotate=-90] at (0.25,0.25) {弦};
\node[rotate=-90] at (0.75,0.75) {差};
\node[rotate=-90] at (0.25,0.75) {爲};
\node[rotate=-90] at (0.75,1.25) {廣};
\node[rotate=-90] at (9.75,0.25) {句};
\node[rotate=-90] at (9.25,0.25) {實};
\node[rotate=-90] at (9.75,0.75) {股};
\node[rotate=-90] at (9.25,0.75) {弦};
\node[rotate=-90] at (8.75,0.75) {并};
\node[rotate=-90] at (8.25,0.75) {爲};
\node[rotate=-90] at (7.75,0.75) {袤};
\node at (2.25,0.75) {股};
\node at (2.25,0.25) {弦};
\node at (1.75,0.75) {差};
\node at (1.75,0.25) {爲};
\node at (1.25,0.75) {廣};
\end{tikzpicture}}{The square on twice the hypotenuse: 4 squares of the base \mbox{(句實)} around 4 squares of the altitude \mbox{(股實).} \mbox{股弦并爲袤:} ``the sum of altitude and hypotenuse is the length''; \mbox{股弦差爲廣:} ``the difference of altitude and hypotenuse is the breadth''.}
\Unit{jiuzhang-041.19}{41.19}{股實廣袤合圖 {\zhsmall 據注意，倍弦自乘之幂容句實、股實各四。股實以句弦差爲廣，句弦并爲袤，廣袤合卽倍弦。減四股實於倍弦自乘之幂，餘爲四句實，開方得倍句，卽股實之廣袤差也。}}{Diagram of the sum of breadth and length for the altitude square [Dai Zhen: According to the meaning of the commentary, the square area of twice the hypotenuse multiplied by itself contains 4 base squares and 4 altitude squares. The altitude square has the difference of the base and hypotenuse as breadth and the sum of the base and hypotenuse as length, and the sum of breadth and length is twice the hypotenuse. Subtracting 4 altitude squares from the square area of twice the hypotenuse multiplied by itself leaves 4 base squares. Extracting the square root gives twice the base, which is the difference of breadth and length for the altitude square.]}
\Diagram{\begin{tikzpicture}[x=6.8mm,y=6.8mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,10);
\draw[line width=.3pt] (2,0) -- (2,10);
\draw[line width=.3pt] (3,0) -- (3,10);
\draw[line width=.3pt] (4,0) -- (4,10);
\draw[line width=.3pt] (5,0) -- (5,10);
\draw[line width=.3pt] (6,0) -- (6,10);
\draw[line width=.3pt] (7,0) -- (7,10);
\draw[line width=.3pt] (8,0) -- (8,10);
\draw[line width=.3pt] (9,0) -- (9,10);
\draw[line width=.3pt] (0,1) -- (10,1);
\draw[line width=.3pt] (0,2) -- (10,2);
\draw[line width=.3pt] (0,3) -- (10,3);
\draw[line width=.3pt] (0,4) -- (10,4);
\draw[line width=.3pt] (0,5) -- (10,5);
\draw[line width=.3pt] (0,6) -- (10,6);
\draw[line width=.3pt] (0,7) -- (10,7);
\draw[line width=.3pt] (0,8) -- (10,8);
\draw[line width=.3pt] (0,9) -- (10,9);
\draw[line width=.8pt] (0,0) -- (10,0) -- (10,10) -- (0,10) -- cycle;
\draw[line width=.8pt] (0,8) -- (10,8);
\draw[line width=.8pt] (8,10) -- (8,2);
\draw[line width=.8pt] (10,2) -- (2,2);
\draw[line width=.8pt] (2,0) -- (2,8);
\draw[line width=.8pt] (5,8) -- (5,2);
\draw[line width=.8pt] (2,5) -- (8,5);
\node at (4.75,7.75) {句};
\node at (4.75,7.29) {實};
\node at (4.75,4.75) {句};
\node at (4.75,4.29) {實};
\node at (7.75,7.75) {句};
\node at (7.75,7.29) {實};
\node at (7.75,4.75) {句};
\node at (7.75,4.29) {實};
\node at (9.75,9.75) {股};
\node at (9.75,9.25) {實};
\node at (8.25,9.75) {句};
\node at (8.25,9.25) {弦};
\node at (8.25,8.75) {并};
\node at (8.25,8.25) {爲};
\node at (8.25,7.75) {袤};
\node[rotate=-90] at (9.75,2.25) {句};
\node[rotate=-90] at (9.25,2.25) {弦};
\node[rotate=-90] at (8.75,2.25) {差};
\node[rotate=-90] at (8.25,2.25) {爲};
\node[rotate=-90] at (9.75,2.75) {廣};
\node at (7.75,9.75) {股};
\node at (7.75,9.25) {實};
\node[rotate=-90] at (7.75,8.25) {句};
\node[rotate=-90] at (7.25,8.25) {弦};
\node[rotate=-90] at (6.75,8.25) {并};
\node[rotate=-90] at (6.25,8.25) {爲};
\node[rotate=-90] at (5.75,8.25) {袤};
\node at (0.75,9.75) {句};
\node at (0.75,9.25) {弦};
\node at (0.75,8.75) {差};
\node at (0.75,8.25) {爲};
\node at (0.25,9.75) {廣};
\node at (1.75,7.75) {股};
\node at (1.75,7.25) {實};
\node at (0.25,7.75) {句};
\node at (0.25,7.25) {弦};
\node at (0.25,6.75) {并};
\node at (0.25,6.25) {爲};
\node at (0.25,5.75) {袤};
\node[rotate=-90] at (9.75,0.25) {股};
\node[rotate=-90] at (9.25,0.25) {實};
\node[rotate=-90] at (9.75,1.75) {句};
\node[rotate=-90] at (9.25,1.75) {弦};
\node[rotate=-90] at (8.75,1.75) {并};
\node[rotate=-90] at (8.25,1.75) {爲};
\node[rotate=-90] at (7.75,1.75) {袤};
\node at (2.75,1.75) {句};
\node at (2.75,1.25) {弦};
\node at (2.75,0.75) {差};
\node at (2.75,0.25) {爲};
\node at (2.25,1.75) {廣};
\end{tikzpicture}}{The square on twice the hypotenuse: 4 squares of the altitude \mbox{(股實)} around 4 squares of the base \mbox{(句實).} \mbox{句弦并爲袤:} ``the sum of base and hypotenuse is the length''; \mbox{句弦差爲廣:} ``the difference of base and hypotenuse is the breadth''.}
\Unit{jiuzhang-041.20}{41.20}{句弦差股弦差求句股弦之圖 {\zhsmall 句弦差乘股弦差，倍之，爲兩亷，其幂與黃方相等，故開方除之，得黃方之面。加股弦差卽句，加句弦差卽股，加兩差卽弦。}}{Diagram for finding base, altitude, and hypotenuse from the difference of base and hypotenuse and the difference of altitude and hypotenuse [Dai Zhen: Multiply the difference of base and hypotenuse by the difference of altitude and hypotenuse, and double it to form two edges whose area equals the yellow square. So extracting the square root gives the side of the yellow square. Adding the difference of altitude and hypotenuse gives the base, adding the difference of base and hypotenuse gives the altitude, and adding both differences gives the hypotenuse.]}
\Diagram{\begin{tikzpicture}[x=6.8mm,y=6.8mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,10);
\draw[line width=.3pt] (2,0) -- (2,10);
\draw[line width=.3pt] (3,0) -- (3,10);
\draw[line width=.3pt] (4,0) -- (4,10);
\draw[line width=.3pt] (5,0) -- (5,10);
\draw[line width=.3pt] (6,0) -- (6,10);
\draw[line width=.3pt] (7,0) -- (7,10);
\draw[line width=.3pt] (8,0) -- (8,10);
\draw[line width=.3pt] (9,0) -- (9,10);
\draw[line width=.3pt] (0,1) -- (10,1);
\draw[line width=.3pt] (0,2) -- (10,2);
\draw[line width=.3pt] (0,3) -- (10,3);
\draw[line width=.3pt] (0,4) -- (10,4);
\draw[line width=.3pt] (0,5) -- (10,5);
\draw[line width=.3pt] (0,6) -- (10,6);
\draw[line width=.3pt] (0,7) -- (10,7);
\draw[line width=.3pt] (0,8) -- (10,8);
\draw[line width=.3pt] (0,9) -- (10,9);
\draw[line width=.8pt] (0,0) -- (10,0) -- (10,10) -- (0,10) -- cycle;
\draw[line width=.8pt] (2,10) -- (2,2);
\draw[line width=.8pt] (2,2) -- (10,2);
\draw[line width=.8pt] (0,6) -- (6,6);
\draw[line width=.8pt] (6,6) -- (6,0);
\node at (9.75,9.75) {朱};
\node at (9.75,9.25) {矩};
\node at (9.75,8.75) {之};
\node at (9.75,8.25) {表};
\node at (9.75,7.75) {卽};
\node at (9.75,7.25) {股};
\node at (9.75,6.75) {幂};
\node at (9.75,6.25) {內};
\node at (9.75,5.75) {減};
\node at (9.75,5.25) {去};
\node at (9.75,4.75) {黃};
\node at (9.75,4.25) {方};
\node at (9.75,3.75) {隅};
\node at (1.75,5.75) {靑};
\node at (1.75,5.25) {矩};
\node at (1.75,4.75) {之};
\node at (1.75,4.25) {表};
\node at (1.75,3.75) {卽};
\node at (1.75,3.25) {句};
\node at (1.75,2.75) {幂};
\node at (1.75,2.25) {內};
\node at (1.75,1.75) {減};
\node at (1.75,1.25) {去};
\node at (1.75,0.75) {黃};
\node at (1.75,0.25) {方};
\node at (1.25,5.75) {隅};
\node at (5.75,5.75) {黃};
\node at (5.75,5.25) {方};
\node at (1.75,9.75) {廉};
\node at (0.25,9.75) {句};
\node at (0.25,9.25) {弦};
\node at (0.25,8.75) {差};
\node at (0.25,8.25) {爲};
\node at (0.25,7.75) {袤};
\node[rotate=-90] at (1.75,6.25) {股};
\node[rotate=-90] at (1.25,6.25) {弦};
\node[rotate=-90] at (0.75,6.25) {差};
\node[rotate=-90] at (0.25,6.25) {爲};
\node[rotate=-90] at (1.75,6.75) {廣};
\node at (9.75,1.75) {廉};
\node at (6.75,1.75) {股};
\node at (6.75,1.25) {弦};
\node at (6.75,0.75) {差};
\node at (6.75,0.25) {爲};
\node at (6.25,1.75) {廣};
\node[rotate=-90] at (9.75,0.25) {句};
\node[rotate=-90] at (9.25,0.25) {弦};
\node[rotate=-90] at (8.75,0.25) {差};
\node[rotate=-90] at (8.25,0.25) {爲};
\node[rotate=-90] at (7.75,0.25) {袤};
\end{tikzpicture}}{The square on the hypotenuse. 朱矩之表卽股幂內\mbox{減去黃方隅:} ``the outside of the vermilion gnomon is what is left of the area on the altitude when the yellow square at the corner is taken away''; the same words for the blue-green gnomon \mbox{(靑矩)} and the area on the base \mbox{(句幂).} 黃方 yellow square, 廉 edge; \mbox{句弦差爲袤:} ``the difference of base and hypotenuse is the length''; \mbox{股弦差爲廣:} ``the difference of altitude and hypotenuse is the breadth''.}
\Unit{jiuzhang-041.21}{41.21}{術曰：令七自乘，三亦自乘，并而半之，以爲甲邪行率。邪行率減於七自乘，餘爲南行率。以三乘七爲乙東行率。{\zhsmall 據問意，甲行率七者，設句弦并七也；乙行率三者，設股三也。術「令七自乘，三亦自乘，并而半之，爲甲邪行率」者，句弦并自乘加股自乘，半之，卽弦乘句弦并所得數，以爲弦率。「邪行率減於七自乘，餘爲南行率」者，句弦并自乘減弦乘句弦并，餘卽句乘句弦并所得數，以爲句率。弦率、句率皆通之以句弦并，則股三亦以乘句弦并七，乃爲股率。句股弦三率，皆句弦并通句股弦所得數。然則七自乘卽句弦并之率，三自乘卽句弦差之率，合差於并而半之爲弦，減弦於并爲句，其義一而已矣。}}{Method: Multiply 7 by itself, and multiply 3 by itself too. Add them and halve the sum, and take this as A's slantwise rate. Subtract the slantwise rate from 7 multiplied by itself, and the remainder is the southward rate. Multiply 7 by 3 as B's eastward rate. [Dai Zhen: According to the meaning of the question, A's rate of travel being 7 sets the sum of base and hypotenuse as 7, and B's rate of travel being 3 sets the altitude as 3. When the method says, ``multiply 7 by itself, and multiply 3 by itself too, add them, and halve the sum as A's slantwise rate,'' that means multiplying the sum of base and hypotenuse by itself, adding the altitude multiplied by itself, and halving it. That is the number you get by multiplying the hypotenuse by the sum of base and hypotenuse, taken as the hypotenuse rate. When it says, ``subtract the slantwise rate from 7 multiplied by itself, and the remainder is the southward rate,'' that means subtracting the hypotenuse multiplied by the sum of base and hypotenuse from the sum of base and hypotenuse multiplied by itself. The remainder is the number you get by multiplying the base by the sum of base and hypotenuse, taken as the base rate. Since the hypotenuse rate and base rate are both converted into parts by the sum of base and hypotenuse, the altitude 3 is also multiplied by the sum of base and hypotenuse, 7, to become the altitude rate. The three rates for base, altitude, and hypotenuse are all the numbers you get by converting base, altitude, and hypotenuse into parts with the sum of base and hypotenuse. So 7 multiplied by itself is the rate of the sum of base and hypotenuse, and 3 multiplied by itself is the rate of the difference of base and hypotenuse. Combining the difference with the sum and halving it gives the hypotenuse, and subtracting the hypotenuse from the sum gives the base. The principle is one and the same.]}
\Unit{jiuzhang-041.22}{41.22}{股與句弦并求句弦之圖 {\zhsmall 據注意，句弦并自乘加股自乘，成長方，以兩弦爲袤，句弦并爲廣，故半之爲弦率。減股自乘於弦率，餘爲句率。股自乘之矩，損上橫幂益於下，以句弦并爲袤，差爲廣。}}{Diagram for finding base and hypotenuse from the altitude and the sum of base and hypotenuse [Dai Zhen: According to the meaning of the commentary, multiplying the sum of base and hypotenuse by itself and adding the altitude multiplied by itself forms a rectangle with two hypotenuses as length and the sum of base and hypotenuse as breadth, so halving it gives the hypotenuse rate. Subtracting the altitude multiplied by itself from the hypotenuse rate leaves the base rate. In the gnomon of the altitude multiplied by itself, diminishing the upper crosswise area and adding it to the lower makes the sum of base and hypotenuse the length and the difference the breadth.]}
\Diagram{\begin{tikzpicture}[x=6.8mm,y=6.8mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (6,5) -- (6,10);
\draw[line width=.3pt] (7,5) -- (7,10);
\draw[line width=.3pt] (8,5) -- (8,10);
\draw[line width=.3pt] (9,5) -- (9,10);
\draw[line width=.3pt] (5,6) -- (10,6);
\draw[line width=.3pt] (5,7) -- (10,7);
\draw[line width=.3pt] (5,8) -- (10,8);
\draw[line width=.3pt] (5,9) -- (10,9);
\draw[line width=.3pt] (1,0) -- (1,5);
\draw[line width=.3pt] (2,0) -- (2,5);
\draw[line width=.3pt] (3,0) -- (3,5);
\draw[line width=.3pt] (4,0) -- (4,5);
\draw[line width=.3pt] (0,1) -- (5,1);
\draw[line width=.3pt] (0,2) -- (5,2);
\draw[line width=.3pt] (0,3) -- (5,3);
\draw[line width=.3pt] (0,4) -- (5,4);
\draw[line width=.3pt] (5,5) -- (10,5) -- (10,10) -- (5,10) -- cycle;
\draw[line width=.3pt] (8,5) -- (8,0);
\draw[line width=.8pt] (0,0) -- (10,0) -- (10,8) -- (0,8) -- cycle;
\draw[line width=.8pt] (0,5) -- (8,5) -- (8,8);
\draw[line width=.8pt] (5,8) -- (5,0);
\node at (9.75,9.75) {靑};
\node at (9.75,9.25) {幂};
\node at (9.25,9.25) {股};
\node at (9.25,8.75) {自};
\node at (9.25,8.25) {乘};
\node at (9.25,7.75) {爲};
\node at (9.25,7.25) {靑};
\node at (9.25,6.75) {幂};
\node at (9.25,6.25) {之};
\node at (9.25,5.75) {矩};
\node[rotate=90] at (5.25,9.75) {損};
\node[rotate=90] at (5.75,9.75) {此};
\node[rotate=90] at (6.25,9.75) {橫};
\node[rotate=90] at (6.75,9.75) {幂};
\node[rotate=90] at (7.25,9.75) {以};
\node[rotate=90] at (7.75,9.75) {益};
\node[rotate=90] at (8.25,9.75) {下};
\node at (7.75,7.75) {朱};
\node at (7.75,7.25) {幂};
\node at (7.25,7.25) {句};
\node at (7.25,6.75) {弦};
\node at (7.25,6.25) {并};
\node at (7.25,5.75) {自};
\node at (7.25,5.25) {乘};
\node at (7.25,4.75) {爲};
\node at (7.25,4.25) {朱};
\node at (7.25,3.75) {黃};
\node at (7.25,3.25) {相};
\node at (7.25,2.75) {連};
\node at (7.25,2.25) {之};
\node at (7.25,1.75) {方};
\node at (8.25,7.75) {句};
\node at (8.25,7.25) {弦};
\node at (8.25,6.75) {并};
\node at (8.25,6.25) {爲};
\node at (8.25,5.75) {袤};
\node at (9.75,4.75) {卽};
\node at (9.75,4.25) {上};
\node at (9.75,3.75) {橫};
\node at (9.75,3.25) {幂};
\node at (9.75,2.75) {益};
\node at (9.75,2.25) {於};
\node at (9.75,1.75) {此};
\node[rotate=90] at (8.25,0.75) {句};
\node[rotate=90] at (8.75,0.75) {弦};
\node[rotate=90] at (9.25,0.75) {差};
\node[rotate=90] at (9.75,0.75) {爲};
\node[rotate=90] at (8.25,0.25) {廣};
\node at (0.25,7.75) {圖};
\node at (0.25,7.25) {之};
\node at (0.25,6.75) {大};
\node at (0.25,6.25) {體};
\node at (0.25,5.75) {以};
\node at (0.25,5.25) {句};
\node at (0.25,4.75) {弦};
\node at (0.25,4.25) {并};
\node at (0.25,3.75) {爲};
\node at (0.25,3.25) {廣};
\node at (4.75,4.75) {黃};
\node at (4.75,4.25) {幂};
\node[rotate=90] at (0.25,0.25) {圖};
\node[rotate=90] at (0.75,0.25) {之};
\node[rotate=90] at (1.25,0.25) {大};
\node[rotate=90] at (1.75,0.25) {體};
\node[rotate=90] at (2.25,0.25) {以};
\node[rotate=90] at (2.75,0.25) {兩};
\node[rotate=90] at (3.25,0.25) {弦};
\node[rotate=90] at (3.75,0.25) {爲};
\node[rotate=90] at (4.25,0.25) {袤};
\node at (4.7,9.75) {朱};
\node at (4.7,9.25) {黃};
\node at (4.7,8.75) {相};
\node at (4.7,8.25) {連};
\node at (4.2,9.75) {之};
\node at (4.2,9.25) {方};
\node at (4.2,8.75) {卽};
\node at (4.2,8.25) {句};
\node at (3.7,9.75) {弦};
\node at (3.7,9.25) {并};
\node at (3.7,8.75) {之};
\node at (3.7,8.25) {率};
\node at (3.2,9.75) {靑};
\node at (3.2,9.25) {幂};
\node at (3.2,8.75) {之};
\node at (3.2,8.25) {矩};
\node at (2.7,9.75) {卽};
\node at (2.7,9.25) {句};
\node at (2.7,8.75) {弦};
\node at (2.7,8.25) {差};
\node at (2.2,9.75) {之};
\node at (2.2,9.25) {率};
\node at (2.2,8.75) {故};
\node at (2.2,8.25) {句};
\node at (1.7,9.75) {股};
\node at (1.7,9.25) {弦};
\node at (1.7,8.75) {三};
\node at (1.7,8.25) {率};
\node at (1.2,9.75) {亦};
\node at (1.2,9.25) {皆};
\node at (1.2,8.75) {以};
\node at (1.2,8.25) {句};
\node at (0.7,9.75) {弦};
\node at (0.7,9.25) {并};
\node at (0.7,8.75) {齊};
\node at (0.7,8.25) {之};
\end{tikzpicture}}{The altitude and the sum of base and hypotenuse. 靑幂 blue-green area, 朱幂 vermilion area, 黃幂 yellow area. \mbox{股自乘爲靑幂之矩:} ``the altitude multiplied by itself is the gnomon of the blue-green area'', with the sum of base and hypotenuse as length \mbox{(句弦并爲袤)} and their difference as breadth \mbox{(句弦差爲廣);} \mbox{損此橫幂以益下,} \mbox{卽上橫幂益於此:} ``this crosswise area is taken away to increase what is below'', ``the crosswise area above, added here''; 句弦并自乘爲朱黃\mbox{相連之方:} ``the sum of base and hypotenuse multiplied by itself is the square of the vermilion and the yellow joined''; \mbox{圖之大體:} ``the diagram as a whole has the sum of base and hypotenuse as its breadth'', ``has twice the hypotenuse as its length''. Above, at the left: ``The square of the vermilion and the yellow joined is the rate of the sum of base and hypotenuse; the gnomon of the blue-green area is the rate of the difference of base and hypotenuse. So the 3 rates of base, altitude, and hypotenuse are also all brought into step by the sum of base and hypotenuse.''}
\Unit{jiuzhang-041.23}{41.23}{句股相乘爲朱靑黃幂各二，令黃幂連於下隅，朱靑各以類合，共成修幂：中方黃爲廣，并句股爲袤，故并句股爲法。幂圖：方在句中，則方之兩亷各自成小句股，而其相與之勢不失本率也。}{[Liu Hui: Multiplying the base and altitude together gives vermilion, blue-green, and yellow areas, 2 of each. Join the yellow areas at the lower corner, and combine the vermilion and blue-green areas each with their own kind, so that together they form an oblong area: the yellow inner square is the breadth, and the sum of base and altitude is the length, so we take the sum of base and altitude as the divisor. Area diagram: when the square is inside the base, the two edges of the square each separately form a small base and altitude, and their relation to one another does not lose the original rates.]}
\Unit{jiuzhang-041.24}{41.24}{句面之小股，股面之小句，從橫相連，合而成中方。令股爲中方率，并句股爲廣率，據見句五步而今有之，得中方也。復令句爲中方率，以并句股爲袤率，據股一十二步而今有之，則中方又可知。此則雖不效而法實有法由生矣。{\zhsmall 此十三字舛誤。據上以粟米章今有術及衰分章列衰之意解此術，大小句股互求，并句股卽所有率，中方率卽所求率，見句、見股卽所有數。於事雖不同，而意相倣效，實術所由生也。注意當是如此。}}{[Liu Hui: The small altitude on the side of the base and the small base on the side of the altitude join lengthwise and crosswise to form the inner square. Take the altitude as the inner-square rate and the sum of base and altitude as the breadth rate. Going by the actual base of 5 bu, apply the ``Suppose there is'' method to it, and you get the inner square. Again, take the base as the inner-square rate and the sum of base and altitude as the length rate. Going by the altitude of 12 bu, apply the ``Suppose there is'' method to it, and the inner square can also be known. So although this does not match, the divisor and dividend still have a method they arise from.] [Dai Zhen: These 13 characters are corrupt and erroneous. Above he explains this method by the ``Suppose there is'' method of the Millet and Hulled Grain chapter and the idea of the row of grades in the Sharing by Grades chapter. Going by that, when we find large and small bases and altitudes from one another, the sum of base and altitude is the given rate, the inner-square rate is the sought rate, and the actual base and actual altitude are the given numbers. Though they differ in the matter at hand, in idea they match and imitate one another, and this is indeed what the method arises from. The meaning of the commentary must be this.]}
\UnitHead{jiuzhang-042.2}{42.2}{句股容方圖}{Diagram of a square contained in base and altitude}
\Unit{jiuzhang-042.3}{42.3}{{\zhsmall 據注意，句股相乘得兩黃幂、兩朱幂、兩靑幂，令黃幂從黃幂，朱幂從朱幂，靑幂從靑幂，兩朱在上，兩黃在中，兩靑合而横之在下，則句股并爲幂，容方之面爲廣。其朱幂、靑幂各成小股，皆如大句股本率互求。}}{[Dai Zhen: According to the meaning of the commentary, multiplying the base and altitude together gives 2 yellow areas, 2 vermilion areas, and 2 blue-green areas. Let the yellow areas go with the yellow areas, the vermilion areas with the vermilion areas, and the blue-green areas with the blue-green areas, with the 2 vermilion areas at the top, the 2 yellow areas in the middle, and the 2 blue-green areas combined and laid crosswise at the bottom. Then the sum of base and altitude is the area {\zhsmall [this edition: \mbox{袤,} the length, is meant]}, and the side of the contained square is the breadth. Its vermilion areas and blue-green areas each form a small altitude {\zhsmall [this edition: \mbox{小句股,} a small base and altitude, is meant]}, and all are found from one another according to the original rates of the large base and altitude.]}
\Diagram{\begin{tikzpicture}[x=6.2mm,y=6.2mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,12);
\draw[line width=.3pt] (2,0) -- (2,12);
\draw[line width=.3pt] (3,0) -- (3,12);
\draw[line width=.3pt] (4,0) -- (4,12);
\draw[line width=.3pt] (5,0) -- (5,12);
\draw[line width=.3pt] (0,1) -- (6,1);
\draw[line width=.3pt] (0,2) -- (6,2);
\draw[line width=.3pt] (0,3) -- (6,3);
\draw[line width=.3pt] (0,4) -- (6,4);
\draw[line width=.3pt] (0,5) -- (6,5);
\draw[line width=.3pt] (0,6) -- (6,6);
\draw[line width=.3pt] (0,7) -- (6,7);
\draw[line width=.3pt] (0,8) -- (6,8);
\draw[line width=.3pt] (0,9) -- (6,9);
\draw[line width=.3pt] (0,10) -- (6,10);
\draw[line width=.3pt] (0,11) -- (6,11);
\draw[line width=.8pt] (0,0) -- (6,0) -- (6,12) -- (0,12) -- cycle;
\draw[line width=.8pt] (0,12) -- (6,0);
\draw[line width=.8pt] (2,12) -- (2,8) -- (6,8);
\draw[line width=.8pt] (0,4) -- (4,4) -- (4,0);
\node at (5.74,11.75) {黃};
\node at (5.74,11.25) {幂};
\node at (1.74,11.75) {靑};
\node at (1.74,11.25) {幂};
\node at (0.26,10.72) {朱};
\node at (0.26,10.22) {幂};
\node at (5.74,7.75) {朱};
\node at (5.74,7.25) {幂};
\node at (3.74,3.75) {黃};
\node at (3.74,3.25) {幂};
\node at (4.26,2.72) {靑};
\node at (4.26,2.22) {幂};
\end{tikzpicture}}{The square that fits inside the right triangle. 黃幂 yellow area, the square; 朱幂 vermilion area; 靑幂 blue-green area.}
\Unit{jiuzhang-042.4}{42.4}{句股相乘爲圖之本體，朱、靑、黄幂各二，則倍之爲各四。可用畫於小𥿄，分裁邪正之會，令顛倒相補，各以類合，成修幂：圓徑爲廣，並句股弦爲袤。故并句股弦以爲法。又以圖之大體言之，股中靑必令立規於橫廣，句股又邪三徑均而復連規{\zhsmall 此二十一字舛誤。據容圓之徑，卽減弦於句股并之餘也。取半徑規之，又以半徑減句股，其餘并之，適爲弦。如是截句股弦各爲二，三半徑均而復連於規之中央。注意葢以此爲言，而殘缺失次，遂不可通。}，從橫量度句股，必合而成小方矣。}{[Liu Hui: Multiplying the base and altitude together is the basic body of the diagram, with vermilion, blue-green, and yellow areas, 2 of each. Doubling it makes 4 of each. You can draw this on a small piece of paper, cut it apart where the slantwise and straight lines meet, turn the pieces upside down to fill one another in, and combine each with its own kind to form an oblong area. The diameter of the circle is the breadth, and the sum of base, altitude, and hypotenuse is the length. So we add the base, altitude, and hypotenuse to make the divisor. Again, speaking from the diagram as a whole, for the blue-green in the altitude, you must set the compasses on the crosswise breadth, and the three diameters on the base, altitude, and slantwise side are equal, and join the compasses again] [Dai Zhen: These 21 characters are corrupt and erroneous. Going by the diameter of the contained circle, it is the remainder when the hypotenuse is subtracted from the sum of base and altitude. Take the radius and draw a circle with the compasses. Also subtract the radius from the base and from the altitude, and the sum of the remainders is exactly the hypotenuse. In this way the base, altitude, and hypotenuse are each cut into two parts, and the three radii are equal and join back at the center of the compasses. The commentary probably meant to speak of this, yet it is damaged, missing words, and out of order, so that it became unintelligible.] [Liu Hui: and measure the base and altitude lengthwise and crosswise, and they must meet and form a small square.]}
\Unit{jiuzhang-042.5}{42.5}{又畫中弦以觀其會，則句股之中成小句股弦四者。句面之小股、股面之小句，皆小方之面，皆圓徑之半。其數故可衰。以句股弦爲列衰，副并爲法。以小句乘未并者，各自爲實。實如法而一，得句面之小股可知也。以股乘列衰爲實，則得股面之小句可知。{\zhsmall 以小句乘未并者至此，訛舛不可通。或後人妄加改竄，又援衰分章之文入於此，遂漫無辨别。當是言：令股爲列衰，以見句乘之爲實，實如法而一，則句面之小股可知也；令句爲列衰，以見股乘之爲實，實如法而一，則股面之小句可知。此在粟米章，卽今有術，以所求率乘所有數，所有率除之，古算家謂之異乘同除。注以解大小句股互求，句率、股率謂所有率及所求率，見句或見股爲所有數，不可以見句乘句率、見股乘股率也。}}{[Liu Hui: Again, draw the middle hypotenuse to see where they meet, and inside the base and altitude there are 4 small base-altitude-hypotenuse figures. The small altitude on the side of the base and the small base on the side of the altitude are both sides of the small square, and both are half the diameter of the circle. So their numbers can be graded. Take the base, altitude, and hypotenuse as the row of grades, and add them on the side as the divisor. Multiply those not added by the small base, each separately as a dividend. Divide the dividends by the divisor, and the resulting small altitude on the side of the base can be known. Multiply the row of grades by the altitude as the dividend, and the resulting small base on the side of the altitude can be known.] [Dai Zhen: From multiplying those not added by the small base to this point, it is corrupt and confused and cannot be made sense of. Perhaps later people rashly altered it and also pulled in wording from the Sharing by Grades chapter here, so that everything became blurred without distinction. It should say: take the altitude as the row of grades, multiply it by the actual base as the dividend, and divide the dividend by the divisor, and the small altitude on the side of the base can be known. Take the base as the row of grades, multiply it by the actual altitude as the dividend, and divide the dividend by the divisor, and the small base on the side of the altitude can be known. In the Millet and Hulled Grain chapter, this is the ``Suppose there is'' method: multiply the given number by the sought rate and divide by the given rate, which ancient mathematicians called multiplying by the unlike and dividing by the like. The commentary uses this to explain finding large and small bases and altitudes from one another. The base rate and altitude rate mean the given rate and the sought rate, and the actual base or actual altitude is the given number. You cannot multiply the actual base by the base rate or the actual altitude by the altitude rate.]}
\Unit{jiuzhang-042.6}{42.6}{言雖異矣，及其所以成法之實，則同歸矣。則圓徑又可以句乘之差并{\zhsmall 此句亦訛舛，當云：則又可以股弦差減句爲圓徑。}句弦差減股爲圓徑。{\zhsmall 此下有脫文，當補云：句弦差、股弦差并之，以減弦，餘爲圓徑。}}{[Liu Hui: Although the wording is different, when it comes to what actually makes the method, they come to the same end. Then for the diameter of the circle, you can also subtract the difference of multiplying the base, added to] [Dai Zhen: This clause is also corrupt and confused. It should say: then you can also subtract the difference of the altitude and hypotenuse from the base as the diameter of the circle.] [Liu Hui: the difference of base and hypotenuse, from the altitude as the diameter of the circle.] [Dai Zhen: Words have dropped out below this. It should be supplemented to say: add the difference of base and hypotenuse and the difference of altitude and hypotenuse, and subtract this from the hypotenuse. The remainder is the diameter of the circle.]}
\Unit{jiuzhang-042.7}{42.7}{句股容圓圖 {\zhsmall 據術意，句股相乘半之爲句股積，有朱、靑、黃幂各一，則倍之有朱、靑、黃幂各四。截朱、靑幂各成小句股者二，令倒順相補，各成小長方。合四朱、四靑、四黃而成大長方，以容圓半徑爲廣，并句股弦爲袤。}}{Diagram of a circle contained in base and altitude [Dai Zhen: According to the meaning of the method, multiplying the base and altitude together and halving it is the base-altitude area, which contains vermilion, blue-green, and yellow areas, 1 of each. Doubling it then gives vermilion, blue-green, and yellow areas, 4 of each {\zhsmall [this edition: the doubling gives 2 of each; 4 of each would need the diameter for the breadth below]}. Cut the vermilion and blue-green areas so that each forms 2 small bases and altitudes, and let them fill one another in inverted and upright so that each forms a small rectangle. Combining the 4 vermilion, 4 blue-green, and 4 yellow forms a large rectangle, with the radius of the contained circle as breadth and the sum of base, altitude, and hypotenuse as length.]}
\Diagram{\begin{tikzpicture}[x=7.6mm,y=7.6mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8.6}{8.6}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,8);
\draw[line width=.3pt] (2,0) -- (2,8);
\draw[line width=.3pt] (3,0) -- (3,8);
\draw[line width=.3pt] (4,0) -- (4,8);
\draw[line width=.3pt] (5,0) -- (5,8);
\draw[line width=.3pt] (0,1) -- (6,1);
\draw[line width=.3pt] (0,2) -- (6,2);
\draw[line width=.3pt] (0,3) -- (6,3);
\draw[line width=.3pt] (0,4) -- (6,4);
\draw[line width=.3pt] (0,5) -- (6,5);
\draw[line width=.3pt] (0,6) -- (6,6);
\draw[line width=.3pt] (0,7) -- (6,7);
\draw[line width=.3pt] (2,2) circle [radius=2];
\draw[line width=.3pt] (0,8) -- (2,2);
\draw[line width=.8pt] (0,0) -- (6,0) -- (6,8) -- (0,8) -- cycle;
\draw[line width=.8pt] (0,8) -- (6,0);
\draw[line width=.8pt] (0,2) -- (2,2) -- (2,0);
\draw[line width=.8pt] (2,2) -- (3.6,3.2);
\draw[line width=.8pt] (2,2) -- (6,0);
\node at (1.4,5.25) {朱};
\node at (1.4,4.75) {幂};
\node at (3.68,2.25) {靑};
\node at (3.68,1.75) {幂};
\node at (1.74,1.75) {黃};
\node at (1.74,1.25) {幂};
\end{tikzpicture}}{The circle that fits inside the right triangle. 黃幂 yellow area, the square on the radius; 朱幂 vermilion area; 靑幂 blue-green area.}
\Unit{jiuzhang-042.8}{42.8}{《九章》之術，乃算術之鼻祖，囊括後賢，胥不能度越範圍焉，猶六經之臨百氏也。《周官》保氏九數，鄭君以《九章》之方田、粟米、衰分、少廣、商功、均輸、方程、嬴不足、旁要釋之，綴曰：「今有重差、夕桀、句股也。」錢曉徵學士以爲夕桀乃互椉之脫誤，良然。蓋《九章》句股篇末有望遠、度高、測深七術，或析之，名曰《九章重差》。互椉卽方程術所謂維椉是也。句股卽旁要，疏所云「今《九章》以句股替旁要」。旁要云者，不必實有是形，可自旁假設以要取之，祖冲之謂之綴術。疏又引馬氏融注「今有重差、夕桀」，馬氏不連及句股者，以句股替旁要，故不重舉。}{The methods of the \emph{Nine Chapters} are the founding ancestor of the mathematical art, encompassing all later worthies, none of whom can step beyond its bounds, just as the Six Classics tower over the Hundred Schools. For the Guardian's nine kinds of calculation in the \emph{Offices of Zhou}, Master Zheng explained them by the \emph{Nine Chapters}' Rectangular Fields, Millet and Hulled Grain, Sharing by Grades, Small Width, Estimating Labor, Fair Transport, Measures Side by Side, Too Much and Not Enough, and Securing from the Side, and appended: ``Now there are Double Differences, Xijie, and Base and Altitude.'' Academician Qian Xiaozheng holds that Xijie is a textual error for mutual multiplication, which is quite right. At the end of the Base and Altitude chapter of the \emph{Nine Chapters} there are 7 methods for sighting distance, measuring height, and sounding depth, which some split off and named \emph{Double Differences of the Nine Chapters}. Mutual multiplication is just what the Measures Side by Side method calls linked multiplication. Base and Altitude is just Securing from the Side, as the subcommentary says: ``The present \emph{Nine Chapters} replaces Securing from the Side with Base and Altitude.'' What is called Securing from the Side means that the figure need not actually exist: you can assume it from the side so as to secure and take it. Zu Chongzhi called this the Method of Appending. The subcommentary also cites Master Ma Rong's commentary: ``Now there are Double Differences and Xijie.'' The reason Master Ma did not go on to include Base and Altitude is that Base and Altitude replaces Securing from the Side, so he did not list it twice.}
\Unit{jiuzhang-042.9}{42.9}{劉徽序云：「漢張蒼、耿壽昌因舊文遺殘，各稱刪補，故校其目與古或異，而所論多近語。」所謂目與古異者，則句股替旁要是也。至唐王孝通云「校其條目，頗與古術不合」，則妄而敢矣。夫古今豈有異術哉？劉徽因其有望遠諸術，遂造重差，綴於句股之下，卽今《海島算》，引而申之，觸類而長之，事之宜也。舊有圖，今缺，余友休寧東原戴先生補之，今分附諸篇之末，亦猶劉徽之綴重差於句股焉。乾隆癸巳，闕里孔繼涵識於京師壽雲簃之敏事齋。}{Liu Hui's preface says: ``Because of the surviving fragments of the old text, Zhang Cang and Geng Shouchang of the Han were each said to have trimmed and supplemented it, so when you compare its headings with antiquity, some differ, and what it discusses is mostly in recent language.'' What he calls headings differing from antiquity is precisely Base and Altitude replacing Securing from the Side. When Wang Xiaotong of the Tang says ``Comparing its items and headings, they are quite out of keeping with the ancient methods,'' that is reckless and presumptuous indeed. How could ancient and modern times have different methods? Because it contained the methods for sighting distance and the like, Liu Hui went on to compose Double Differences and append it beneath Base and Altitude, which is the present Sea Island Calculation. Drawing it out and extending it, touching upon kindred cases and enlarging it, is just as things ought to be. Formerly there were diagrams, which are now missing. My friend Master Dai Dongyuan of Xiuning has supplied them, and now they are attached separately at the ends of the respective chapters, much like Liu Hui's appending Double Differences to Base and Altitude. In the guisi year of the Qianlong reign, Kong Jihan of Queli recorded this in the Minshi Studio of the Shouyun Pavilion in the capital.}
\UnitEnd{jiuzhang-042.10}{42.10}{《九章算術》卷九終}{End of Chapter 9 of the Nine Chapters on the Mathematical Art}

\clearpage\pagestyle{guide}
\clearpage\Drop{glossary}{0}{Chinese--English Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Chinese--English Glossary}
\noindent The terms of the text with the English used for them here. The numbers on the right lead to passages where the term stands. The references name a published English work that explains it.\par
\GlossHead{Calculation}
\TermRow{1}{算}{\Pinyin{FEFF0073007500E0006E}{su{\`a}n}}{calculation; counting rod; tax unit}{Numbers are laid out in rods. In 11.15 the unit by which households are taxed.}{\Go{u-jiuzhang-001.1}{1.1}, \Go{u-jiuzhang-001.2}{1.2}, \Go{u-jiuzhang-001.3}{1.3}, \Go{u-jiuzhang-001.4}{1.4} \dots}{Cullen 24; Mikami 13}
\TermRow{2}{今有}{\Pinyin{FEFF006A012B006E}{j{\={\i}}n} \Pinyin{FEFF007901D20075}{y{\v o}u}}{suppose there is}{Opens a problem. \mbox{今有術,} the ``Suppose there is'' method: the rule of three.}{\Go{u-jiuzhang-003.3}{3.3}, \Go{u-jiuzhang-003.7}{3.7}, \Go{u-jiuzhang-003.10}{3.10}, \Go{u-jiuzhang-003.13}{3.13} \dots}{Cullen 44}
\TermRow{3}{荅曰}{\Pinyin{FEFF006400E1}{d{\'a}} \Pinyin{FEFF007900750113}{yu{\=e}}}{answer}{}{\Go{u-jiuzhang-003.3}{3.3}, \Go{u-jiuzhang-003.4}{3.4}, \Go{u-jiuzhang-003.7}{3.7}, \Go{u-jiuzhang-003.8}{3.8} \dots}{Cullen 33}
\TermRow{4}{術曰}{\Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF007900750113}{yu{\=e}}}{method}{\mbox{又術曰:} another method.}{\Go{u-jiuzhang-003.5}{3.5}, \Go{u-jiuzhang-003.9}{3.9}, \Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-003.16}{3.16} \dots}{Cullen 33}
\TermRow{5}{置}{\Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{set out}{Put down a number in rods.}{\Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-004.4}{4.4}, \Go{u-jiuzhang-005.9}{5.9}, \Go{u-jiuzhang-005.10}{5.10} \dots}{Cullen 39}
\TermRow{6}{副并\GlossSep 副置}{\Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF006200EC006E0067}{b{\`{\i}}ng}, \Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{add on the side; set out on the side}{With a second set of rods beside the first. \mbox{未并者:} those not added.}{\Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-004.4}{4.4}, \Go{u-jiuzhang-007.7}{7.7}, \Go{u-jiuzhang-015.12}{15.12} \dots}{Cullen 50}
\TermRow{7}{乘}{\Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{multiply}{\mbox{自乘:} multiply by itself. \mbox{相乘:} multiply together.}{\Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-003.5}{3.5}, \Go{u-jiuzhang-003.6}{3.6}, \Go{u-jiuzhang-003.9}{3.9} \dots}{Cullen 26}
\TermRow{8}{除}{\Pinyin{FEFF0063006800FA}{ch{\'u}}}{divide; remove}{Take away once, or as often as possible.}{\Go{u-jiuzhang-003.6}{3.6}, \Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-004.8}{4.8} \dots}{Cullen 26}
\TermRow{9}{實}{\Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{dividend; yield}{Literally what is full. In chapter 8 also the yield of a bundle of grain.}{\Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-003.5}{3.5}, \Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-003.16}{3.16} \dots}{Cullen 27; Mikami 12}
\TermRow{10}{法}{\Pinyin{FEFF006601CE}{f{\v a}}}{divisor}{}{\Go{u-jiuzhang-001.4}{1.4}, \Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-003.6}{3.6}, \Go{u-jiuzhang-003.12}{3.12} \dots}{Cullen 27; Mikami 12}
\TermRow{11}{實如法}{\Pinyin{FEFF0073006800ED}{sh{\'{\i}}} \Pinyin{FEFF007200FA}{r{\'u}} \Pinyin{FEFF006601CE}{f{\v a}}}{divide the dividend by the divisor}{In full \mbox{實如法而一:} one for each time the dividend holds the divisor.}{\Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-003.19}{3.19}, \Go{u-jiuzhang-003.23}{3.23} \dots}{Cullen 27}
\TermRow{12}{并}{\Pinyin{FEFF006200EC006E0067}{b{\`{\i}}ng}}{add}{}{\Go{u-jiuzhang-001.8}{1.8}, \Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-004.1}{4.1}, \Go{u-jiuzhang-004.2}{4.2} \dots}{Cullen 25}
\TermRow{13}{損\GlossSep 益}{\Pinyin{FEFF007301D4006E}{s{\v u}n}, \Pinyin{FEFF007900EC}{y{\`{\i}}}}{diminish; augment, increase}{}{\Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-004.1}{4.1}, \Go{u-jiuzhang-004.2}{4.2}, \Go{u-jiuzhang-004.4}{4.4} \dots}{Mikami 21}
\TermRow{14}{約}{\Pinyin{FEFF007900750113}{yu{\=e}}}{reduce}{Divide numbers by their common measure.}{\Go{u-jiuzhang-001.3}{1.3}, \Go{u-jiuzhang-003.10}{3.10}, \Go{u-jiuzhang-003.11}{3.11}, \Go{u-jiuzhang-003.12}{3.12} \dots}{Cullen 38; Mikami 11}
\TermRow{15}{等數}{\Pinyin{FEFF0064011B006E0067}{d{\v e}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{common measure}{Literally the equal number: what is left when two numbers are taken from each other in turn.}{\Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-007.3}{7.3}, \Go{u-jiuzhang-007.4}{7.4} \dots}{Cullen 39; Mikami 11}
\GlossHead{Fractions and proportions}
\TermRow{16}{分}{\Pinyin{FEFF00660113006E}{f{\=e}n}}{part}{\mbox{三分之二:} \(\frac{2}{3}\). Also a tenth of a cun.}{\Go{u-jiuzhang-001.3}{1.3}, \Go{u-jiuzhang-002.5}{2.5}, \Go{u-jiuzhang-003.10}{3.10}, \Go{u-jiuzhang-003.11}{3.11} \dots}{Cullen 27}
\TermRow{17}{母\GlossSep 子}{\Pinyin{FEFF006D01D4}{m{\v u}}, \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{denominator; numerator}{Literally mother and child.}{\Go{u-jiuzhang-001.4}{1.4}, \Go{u-jiuzhang-001.8}{1.8}, \Go{u-jiuzhang-003.12}{3.12}, \Go{u-jiuzhang-003.16}{3.16} \dots}{Cullen 27, 28}
\TermRow{18}{合分\GlossSep 減分\GlossSep 課分}{\Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF006A006901CE006E}{ji{\v a}n} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF006B00E8}{k{\`e}} \Pinyin{FEFF00660113006E}{f{\=e}n}}{combining, subtracting, comparing fractions}{}{\Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-003.19}{3.19}, \Go{u-jiuzhang-003.23}{3.23} \dots}{Mikami 11}
\TermRow{19}{平分\GlossSep 經分\GlossSep 乘分}{\Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF006A012B006E0067}{j{\={\i}}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}}{equalizing, dividing, multiplying fractions}{}{\Go{u-jiuzhang-004.3}{4.3}, \Go{u-jiuzhang-004.7}{4.7}, \Go{u-jiuzhang-004.12}{4.12} \dots}{Mikami 11}
\TermRow{20}{互乘\GlossSep 維乘}{\Pinyin{FEFF006800F9}{h{\`u}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF007700E90069}{w{\'e}i} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{cross-multiply}{}{\Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-003.19}{3.19}, \Go{u-jiuzhang-029.7}{29.7}, \Go{u-jiuzhang-029.8}{29.8} \dots}{Cullen 83; Mikami 16}
\TermRow{21}{通\GlossSep 通分}{\Pinyin{FEFF0074014D006E0067}{t{\=o}ng}, \Pinyin{FEFF0074014D006E0067}{t{\=o}ng} \Pinyin{FEFF00660113006E}{f{\=e}n}}{let pass into one another; convert into parts}{The numbers are open to one another. \mbox{通分內子:} convert into parts and add in the numerator.}{\Go{u-jiuzhang-001.2}{1.2}, \Go{u-jiuzhang-001.3}{1.3}, \Go{u-jiuzhang-007.4}{7.4}, \Go{u-jiuzhang-010.5}{10.5} \dots}{Chemla 35}
\TermRow{22}{齊\GlossSep 同}{\Pinyin{FEFF007100ED}{q{\'{\i}}}, \Pinyin{FEFF007400F3006E0067}{t{\'o}ng}}{bring into step; make the same}{To add fractions, the denominators are made the same, and each numerator keeps in step with its own. 同 is also simply the same.}{\Go{u-jiuzhang-001.3}{1.3}, \Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-003.19}{3.19} \dots}{Chemla 27, 28; Cullen 42}
\TermRow{23}{率}{\Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{rate}{A number that stands in proportion to others.}{\Go{u-jiuzhang-001.6}{1.6}, \Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-003.16}{3.16}, \Go{u-jiuzhang-004.8}{4.8} \dots}{Cullen 64}
\TermRow{24}{所有數\GlossSep 所有率}{\Pinyin{FEFF0073007501D2}{su{\v o}} \Pinyin{FEFF007901D20075}{y{\v o}u} \Pinyin{FEFF0073006800F9}{sh{\`u}}, \Pinyin{FEFF0073007501D2}{su{\v o}} \Pinyin{FEFF007901D20075}{y{\v o}u} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{given number; given rate}{Literally the number, the rate of what one has.}{\Go{u-jiuzhang-008.5}{8.5}, \Go{u-jiuzhang-008.6}{8.6}, \Go{u-jiuzhang-008.10}{8.10}, \Go{u-jiuzhang-009.12}{9.12} \dots}{Mikami 11}
\TermRow{25}{所求率}{\Pinyin{FEFF0073007501D2}{su{\v o}} \Pinyin{FEFF0071006900FA}{qi{\'u}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{sought rate}{}{\Go{u-jiuzhang-008.5}{8.5}, \Go{u-jiuzhang-008.6}{8.6}, \Go{u-jiuzhang-008.10}{8.10}, \Go{u-jiuzhang-009.12}{9.12} \dots}{Mikami 11}
\TermRow{26}{衰分}{\Pinyin{FEFF00630075012B}{cu{\={\i}}} \Pinyin{FEFF00660113006E}{f{\=e}n}}{sharing by grades}{}{\Go{u-jiuzhang-002.5}{2.5}, \Go{u-jiuzhang-011.5}{11.5}, \Go{u-jiuzhang-011.6}{11.6}, \Go{u-jiuzhang-012.4}{12.4} \dots}{Cullen 45; Mikami 12}
\TermRow{27}{衰\GlossSep 列衰}{\Pinyin{FEFF00630075012B}{cu{\={\i}}}, \Pinyin{FEFF006C006900E8}{li{\`e}} \Pinyin{FEFF00630075012B}{cu{\={\i}}}}{grade; the row of grades}{The weights in a division into unequal shares.}{\Go{u-jiuzhang-002.5}{2.5}, \Go{u-jiuzhang-011.5}{11.5}, \Go{u-jiuzhang-011.6}{11.6}, \Go{u-jiuzhang-011.8}{11.8} \dots}{Cullen 50; Mikami 12}
\TermRow{28}{返衰}{\Pinyin{FEFF006601CE006E}{f{\v a}n} \Pinyin{FEFF00630075012B}{cu{\={\i}}}}{inverse proportions}{}{\Go{u-jiuzhang-012.3}{12.3}, \Go{u-jiuzhang-012.4}{12.4}, \Go{u-jiuzhang-012.7}{12.7}, \Go{u-jiuzhang-012.9}{12.9}}{Mikami 12}
\TermRow{29}{均輸}{\Pinyin{FEFF006A016B006E}{j{\=u}n} \Pinyin{FEFF00730068016B}{sh{\=u}}}{fair transport}{The sharing of deliveries and labor among counties.}{\Go{u-jiuzhang-002.8}{2.8}, \Go{u-jiuzhang-023.2}{23.2}, \Go{u-jiuzhang-023.3}{23.3}, \Go{u-jiuzhang-023.4}{23.4} \dots}{Mikami 16}
\TermRow{30}{太半\GlossSep 少半}{\Pinyin{FEFF007400E00069}{t{\`a}i} \Pinyin{FEFF006200E0006E}{b{\`a}n}, \Pinyin{FEFF0073006801CE006F}{sh{\v a}o} \Pinyin{FEFF006200E0006E}{b{\`a}n}}{\(\frac{2}{3}\); \(\frac{1}{3}\)}{Literally greater half and lesser half.}{\Go{u-jiuzhang-008.16}{8.16}, \Go{u-jiuzhang-008.17}{8.17}, \Go{u-jiuzhang-008.18}{8.18}, \Go{u-jiuzhang-009.15}{9.15} \dots}{Cullen 28}
\GlossHead{Too much and not enough, measures side by side}
\TermRow{31}{盈\GlossSep 不足}{\Pinyin{FEFF007900ED006E0067}{y{\'{\i}}ng}, \Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF007A00FA}{z{\'u}}}{excess; shortfall}{Also \mbox{有餘,} and \mbox{朒,} lag. \mbox{盈不足:} too much and not enough.}{\Go{u-jiuzhang-002.9}{2.9}, \Go{u-jiuzhang-004.21}{4.21}, \Go{u-jiuzhang-015.13}{15.13}, \Go{u-jiuzhang-017.9}{17.9} \dots}{Cullen 81; Mikami 16; Chemla 16}
\TermRow{32}{假令}{\Pinyin{FEFF006A006901CE}{ji{\v a}} \Pinyin{FEFF006C00EC006E0067}{l{\`{\i}}ng}}{suppose, assume}{In chapter 7 the assumed numbers.}{\Go{u-jiuzhang-005.9}{5.9}, \Go{u-jiuzhang-005.15}{5.15}, \Go{u-jiuzhang-006.7}{6.7}, \Go{u-jiuzhang-007.9}{7.9} \dots}{Chemla 20}
\TermRow{33}{適足}{\Pinyin{FEFF0073006800EC}{sh{\`{\i}}} \Pinyin{FEFF007A00FA}{z{\'u}}}{exactly sufficient}{}{\Go{u-jiuzhang-011.6}{11.6}, \Go{u-jiuzhang-029.16}{29.16}, \Go{u-jiuzhang-029.17}{29.17}, \Go{u-jiuzhang-029.18}{29.18} \dots}{Mikami 17}
\TermRow{34}{方程}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{measures side by side}{Linear equations, set out in columns of rods.}{\Go{u-jiuzhang-002.10}{2.10}, \Go{u-jiuzhang-033.2}{33.2}, \Go{u-jiuzhang-033.4}{33.4}, \Go{u-jiuzhang-033.8}{33.8} \dots}{Cullen 7; Mikami 18}
\TermRow{35}{行}{\Pinyin{FEFF006800E1006E0067}{h{\'a}ng}}{column}{One column holds one condition.}{\Go{u-jiuzhang-003.1}{3.1}, \Go{u-jiuzhang-003.6}{3.6}, \Go{u-jiuzhang-008.1}{8.1}, \Go{u-jiuzhang-011.4}{11.4} \dots}{Mikami 18}
\TermRow{36}{正\GlossSep 負}{\Pinyin{FEFF007A006800E8006E0067}{zh{\`e}ng}, \Pinyin{FEFF006600F9}{f{\`u}}}{positive; negative}{\mbox{正負術:} the method of positive and negative.}{\Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-003.6}{3.6}, \Go{u-jiuzhang-020.13}{20.13}, \Go{u-jiuzhang-025.1}{25.1} \dots}{Mikami 18, 20}
\TermRow{37}{同名\GlossSep 異名}{\Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF006D00ED006E0067}{m{\'{\i}}ng}, \Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF006D00ED006E0067}{m{\'{\i}}ng}}{the same name; different names}{Of the same sign; of opposite signs.}{\Go{u-jiuzhang-003.23}{3.23}, \Go{u-jiuzhang-033.12}{33.12}, \Go{u-jiuzhang-033.13}{33.13}, \Go{u-jiuzhang-035.6}{35.6} \dots}{Mikami 21}
\TermRow{38}{徧乘}{\Pinyin{FEFF0062006900E0006E}{bi{\`a}n} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{multiply throughout}{}{\Go{u-jiuzhang-014.4}{14.4}, \Go{u-jiuzhang-026.14}{26.14}, \Go{u-jiuzhang-033.5}{33.5}, \Go{u-jiuzhang-034.10}{34.10} \dots}{Mikami 18}
\TermRow{39}{直除}{\Pinyin{FEFF007A006800ED}{zh{\'{\i}}} \Pinyin{FEFF0063006800FA}{ch{\'u}}}{eliminate directly}{Subtract one column from another until its head is gone.}{\Go{u-jiuzhang-033.5}{33.5}, \Go{u-jiuzhang-034.10}{34.10}, \Go{u-jiuzhang-035.21}{35.21}, \Go{u-jiuzhang-036.1}{36.1} \dots}{Mikami 18, 19}
\GlossHead{Roots}
\TermRow{40}{開方}{\Pinyin{FEFF006B01010069}{k{\=a}i} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{extract the square root}{}{\Go{u-jiuzhang-005.10}{5.10}, \Go{u-jiuzhang-005.11}{5.11}, \Go{u-jiuzhang-005.12}{5.12}, \Go{u-jiuzhang-015.11}{15.11} \dots}{Mikami 13}
\TermRow{41}{開立方}{\Pinyin{FEFF006B01010069}{k{\=a}i} \Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{extract the cube root}{}{\Go{u-jiuzhang-016.10}{16.10}, \Go{u-jiuzhang-016.15}{16.15}, \Go{u-jiuzhang-017.4}{17.4}, \Go{u-jiuzhang-017.5}{17.5} \dots}{Mikami 14}
\TermRow{42}{借一算}{\Pinyin{FEFF006A006900E8}{ji{\`e}} \Pinyin{FEFF0079012B}{y{\={\i}}} \Pinyin{FEFF0073007500E0006E}{su{\`a}n}}{borrow one counting rod}{}{\Go{u-jiuzhang-015.12}{15.12}, \Go{u-jiuzhang-015.15}{15.15}, \Go{u-jiuzhang-016.11}{16.11}, \Go{u-jiuzhang-016.12}{16.12} \dots}{Mikami 13}
\TermRow{43}{議}{\Pinyin{FEFF007900EC}{y{\`{\i}}}}{estimate}{Find the next digit of the root by trial.}{\Go{u-jiuzhang-003.1}{3.1}, \Go{u-jiuzhang-008.1}{8.1}, \Go{u-jiuzhang-011.4}{11.4}, \Go{u-jiuzhang-014.1}{14.1} \dots}{Mikami 13}
\TermRow{44}{定法}{\Pinyin{FEFF006400EC006E0067}{d{\`{\i}}ng} \Pinyin{FEFF006601CE}{f{\v a}}}{fixed divisor}{}{\Go{u-jiuzhang-015.12}{15.12}, \Go{u-jiuzhang-015.13}{15.13}, \Go{u-jiuzhang-015.15}{15.15}, \Go{u-jiuzhang-016.11}{16.11} \dots}{Mikami 13}
\TermRow{45}{從法}{\Pinyin{FEFF007A00F2006E0067}{z{\`o}ng} \Pinyin{FEFF006601CE}{f{\v a}}}{appended divisor}{The coefficient of the first power: in 40.11 the root is taken of \(x^2+34x=71{,}000\).}{\Go{u-jiuzhang-039.4}{39.4}, \Go{u-jiuzhang-040.11}{40.11}, \Go{u-jiuzhang-041.17}{41.17}}{Mikami 24}
\TermRow{46}{方\GlossSep 廉\GlossSep 隅}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF006C006900E1006E}{li{\'a}n}, \Pinyin{FEFF007900FA}{y{\'u}}}{square; edge, side strip; corner}{The parts of the figure that the digits of the root cut off; an edge of a cube, a side strip of a square.}{\Go{u-jiuzhang-001.4}{1.4}, \Go{u-jiuzhang-008.4}{8.4}, \Go{u-jiuzhang-017.15}{17.15} \dots}{Mikami 30, 31}
\GlossHead{Fields}
\TermRow{47}{方田}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{rectangular fields}{}{\Go{u-jiuzhang-002.3}{2.3}, \Go{u-jiuzhang-003.2}{3.2}, \Go{u-jiuzhang-003.5}{3.5}, \Go{u-jiuzhang-042.8}{42.8}}{Cullen 4; Mikami 10}
\TermRow{48}{廣\GlossSep 從}{\Pinyin{FEFF0067007501CE006E0067}{gu{\v a}ng}, \Pinyin{FEFF007A00F2006E0067}{z{\`o}ng}}{breadth; length}{In Master Sun's classic 廣 is width.}{\Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-001.8}{1.8}, \Go{u-jiuzhang-002.6}{2.6}, \Go{u-jiuzhang-003.3}{3.3} \dots}{Cullen 111; Mikami 12}
\TermRow{49}{圭田\GlossSep 邪田\GlossSep 箕田}{\Pinyin{FEFF00670075012B}{gu{\={\i}}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF0078006900E9}{xi{\'e}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF006A012B}{j{\={\i}}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{jade-tablet field; slanted field; dustpan field}{A triangle and two kinds of trapezoid.}{\Go{u-jiuzhang-004.19}{4.19}, \Go{u-jiuzhang-005.1}{5.1}, \Go{u-jiuzhang-005.4}{5.4} \dots}{Mikami 10}
\TermRow{50}{圓田}{\Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{circular field}{}{\Go{u-jiuzhang-005.7}{5.7}, \Go{u-jiuzhang-005.8}{5.8}, \Go{u-jiuzhang-006.4}{6.4}, \Go{u-jiuzhang-006.7}{6.7} \dots}{Mikami 10}
\TermRow{51}{周\GlossSep 徑}{\Pinyin{FEFF007A0068014D0075}{zh{\=o}u}, \Pinyin{FEFF006A00EC006E0067}{j{\`{\i}}ng}}{circumference; diameter}{In a ring 徑 is its breadth.}{\Go{u-jiuzhang-001.2}{1.2}, \Go{u-jiuzhang-001.3}{1.3}, \Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-005.7}{5.7} \dots}{Mikami 11}
\TermRow{52}{宛田}{\Pinyin{FEFF007701CE006E}{w{\v a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{domed field}{Reckoned as a quarter of the product of its circumference and its diameter.}{\Go{u-jiuzhang-006.5}{6.5}, \Go{u-jiuzhang-006.6}{6.6}, \Go{u-jiuzhang-006.7}{6.7}}{Mikami 11}
\TermRow{53}{弧田\GlossSep 矢}{\Pinyin{FEFF006800FA}{h{\'u}} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF0073006801D0}{sh{\v{\i}}}}{arc field; arrow}{A segment of a circle and its height. 弦 is the chord.}{\Go{u-jiuzhang-005.13}{5.13}, \Go{u-jiuzhang-006.8}{6.8}, \Go{u-jiuzhang-006.9}{6.9}, \Go{u-jiuzhang-006.10}{6.10} \dots}{Mikami 11}
\TermRow{54}{環田}{\Pinyin{FEFF0068007500E1006E}{hu{\'a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{annular field}{}{\Go{u-jiuzhang-007.1}{7.1}, \Go{u-jiuzhang-007.2}{7.2}, \Go{u-jiuzhang-020.9}{20.9}}{Mikami 11}
\TermRow{55}{觚}{\Pinyin{FEFF0067016B}{g{\=u}}}{side or corner of a polygon}{\mbox{六觚:} 6-gon.}{\Go{u-jiuzhang-005.9}{5.9}, \Go{u-jiuzhang-005.10}{5.10}, \Go{u-jiuzhang-005.11}{5.11}, \Go{u-jiuzhang-005.12}{5.12} \dots}{Mikami 48; Giles 6221}
\TermRow{56}{羃\GlossSep 幂}{\Pinyin{FEFF006D00EC}{m{\`{\i}}}}{area}{}{\Go{u-jiuzhang-003.5}{3.5}, \Go{u-jiuzhang-005.9}{5.9}, \Go{u-jiuzhang-007.11}{7.11}, \Go{u-jiuzhang-007.12}{7.12} \dots}{Mikami 24}
\TermRow{57}{密率}{\Pinyin{FEFF006D00EC}{m{\`{\i}}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{precise rate}{\(\frac{22}{7}\) for the circumference. \mbox{徽術,} Hui's method, takes \(\frac{157}{50}\).}{\Go{u-jiuzhang-005.7}{5.7}, \Go{u-jiuzhang-005.8}{5.8}, \Go{u-jiuzhang-005.9}{5.9}, \Go{u-jiuzhang-006.2}{6.2} \dots}{Wagner 1978 6}
\GlossHead{Solids and earthworks}
\TermRow{58}{袤}{\Pinyin{FEFF006D00E0006F}{m{\`a}o}}{length}{}{\Go{u-jiuzhang-015.12}{15.12}, \Go{u-jiuzhang-015.15}{15.15}, \Go{u-jiuzhang-016.12}{16.12}, \Go{u-jiuzhang-016.16}{16.16} \dots}{Cullen 92}
\TermRow{59}{高\GlossSep 深}{\Pinyin{FEFF00670101006F}{g{\=a}o}, \Pinyin{FEFF007300680113006E}{sh{\=e}n}}{height; depth}{}{\Go{u-jiuzhang-001.6}{1.6}, \Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-001.8}{1.8}, \Go{u-jiuzhang-005.14}{5.14} \dots}{Mikami 15}
\TermRow{60}{積}{\Pinyin{FEFF006A012B}{j{\={\i}}}}{volume; area}{Literally what is piled up.}{\Go{u-jiuzhang-003.5}{3.5}, \Go{u-jiuzhang-003.6}{3.6}, \Go{u-jiuzhang-003.9}{3.9}, \Go{u-jiuzhang-004.8}{4.8} \dots}{Wagner 1978 6}
\TermRow{61}{城\GlossSep 垣\GlossSep 隄}{\Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n}, \Pinyin{FEFF0064012B}{d{\={\i}}}}{city wall; wall; dike}{}{\Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-018.6}{18.6}, \Go{u-jiuzhang-018.10}{18.10} \dots}{Mikami 15}
\TermRow{62}{溝\GlossSep 壍\GlossSep 渠}{\Pinyin{FEFF0067014D0075}{g{\=o}u}, \Pinyin{FEFF0071006900E0006E}{qi{\`a}n}, \Pinyin{FEFF007100FA}{q{\'u}}}{ditch; moat; canal}{}{\Go{u-jiuzhang-018.6}{18.6}, \Go{u-jiuzhang-018.17}{18.17}, \Go{u-jiuzhang-018.21}{18.21} \dots}{Mikami 15}
\TermRow{63}{堢壔}{\Pinyin{FEFF006201CE006F}{b{\v a}o} \Pinyin{FEFF006401CE006F}{d{\v a}o}}{fort-mound}{\mbox{方:} a square prism. \mbox{圓:} a cylinder.}{\Go{u-jiuzhang-018.25}{18.25}, \Go{u-jiuzhang-018.27}{18.27}, \Go{u-jiuzhang-019.3}{19.3}, \Go{u-jiuzhang-022.7}{22.7}}{Mikami 15}
\TermRow{64}{方亭\GlossSep 圓亭}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007400ED006E0067}{t{\'{\i}}ng}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF007400ED006E0067}{t{\'{\i}}ng}}{square pavilion; round pavilion}{A truncated pyramid and a truncated cone.}{\Go{u-jiuzhang-018.30}{18.30}, \Go{u-jiuzhang-018.32}{18.32}, \Go{u-jiuzhang-019.1}{19.1}, \Go{u-jiuzhang-019.2}{19.2} \dots}{Wagner 1979 3; Cullen 101}
\TermRow{65}{方錐\GlossSep 圓錐}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007A00680075012B}{zhu{\={\i}}}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF007A00680075012B}{zhu{\={\i}}}}{square pyramid; circular cone}{}{\Go{u-jiuzhang-006.7}{6.7}, \Go{u-jiuzhang-019.4}{19.4}, \Go{u-jiuzhang-019.6}{19.6}, \Go{u-jiuzhang-019.7}{19.7} \dots}{Wagner 1979 3; Cullen 100}
\TermRow{66}{壍堵}{\Pinyin{FEFF0071006900E0006E}{qi{\`a}n} \Pinyin{FEFF006401D4}{d{\v u}}}{moat bank}{Half of a box, cut along a diagonal plane: a right prism on a right triangle.}{\Go{u-jiuzhang-018.32}{18.32}, \Go{u-jiuzhang-019.8}{19.8}, \Go{u-jiuzhang-019.9}{19.9}, \Go{u-jiuzhang-019.11}{19.11} \dots}{Wagner 1979 3}
\TermRow{67}{陽馬}{\Pinyin{FEFF007900E1006E0067}{y{\'a}ng} \Pinyin{FEFF006D01CE}{m{\v a}}}{corner pyramid}{A pyramid on a rectangle, one edge upright; the corner of a roof.}{\Go{u-jiuzhang-017.6}{17.6}, \Go{u-jiuzhang-017.12}{17.12}, \Go{u-jiuzhang-018.32}{18.32}, \Go{u-jiuzhang-019.5}{19.5} \dots}{Wagner 1979 3}
\TermRow{68}{鼈臑}{\Pinyin{FEFF006200690113}{bi{\=e}} \Pinyin{FEFF006E00E0006F}{n{\`a}o}}{turtle’s forearm}{A pyramid on a right triangle, one edge upright.}{\Go{u-jiuzhang-019.11}{19.11}, \Go{u-jiuzhang-019.12}{19.12}, \Go{u-jiuzhang-019.13}{19.13}, \Go{u-jiuzhang-020.1}{20.1} \dots}{Wagner 1979 3}
\TermRow{69}{羨除}{\Pinyin{FEFF0078006900E0006E}{xi{\`a}n} \Pinyin{FEFF0063006800FA}{ch{\'u}}}{sloping tunnel}{A wedge on a trapezoid.}{\Go{u-jiuzhang-020.3}{20.3}, \Go{u-jiuzhang-020.4}{20.4}}{Wagner 1979 3; Mikami 15}
\TermRow{70}{芻甍\GlossSep 芻童}{\Pinyin{FEFF0063006800FA}{ch{\'u}} \Pinyin{FEFF006D00E9006E0067}{m{\'e}ng}, \Pinyin{FEFF0063006800FA}{ch{\'u}} \Pinyin{FEFF007400F3006E0067}{t{\'o}ng}}{ridged haystack; haystack}{A wedge on a rectangle; a truncated pyramid on a rectangle.}{\Go{u-jiuzhang-020.6}{20.6}, \Go{u-jiuzhang-020.7}{20.7}, \Go{u-jiuzhang-020.8}{20.8}, \Go{u-jiuzhang-020.10}{20.10}}{Wagner 1979 3; Cullen 92}
\TermRow{71}{曲池\GlossSep 盤池}{\Pinyin{FEFF0071016B}{q{\=u}} \Pinyin{FEFF0063006800ED}{ch{\'{\i}}}, \Pinyin{FEFF007000E1006E}{p{\'a}n} \Pinyin{FEFF0063006800ED}{ch{\'{\i}}}}{curved pool; basin pool}{Reckoned like the haystack.}{\Go{u-jiuzhang-020.8}{20.8}, \Go{u-jiuzhang-020.9}{20.9}, \Go{u-jiuzhang-020.12}{20.12} \dots}{Wagner 1979 3}
\TermRow{72}{棊}{\Pinyin{FEFF007100ED}{q{\'{\i}}}}{block}{Models with edges of 1 chi, with which Liu Hui takes solids apart.}{\Go{u-jiuzhang-016.13}{16.13}, \Go{u-jiuzhang-017.6}{17.6}, \Go{u-jiuzhang-017.11}{17.11}, \Go{u-jiuzhang-017.12}{17.12} \dots}{Wagner 1979 4}
\TermRow{73}{立圓\GlossSep 丸}{\Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n}, \Pinyin{FEFF007700E1006E}{w{\'a}n}}{sphere; ball}{}{\Go{u-jiuzhang-006.7}{6.7}, \Go{u-jiuzhang-017.1}{17.1}, \Go{u-jiuzhang-017.4}{17.4}, \Go{u-jiuzhang-017.5}{17.5} \dots}{Wagner 1978 6}
\TermRow{74}{牟合方蓋\GlossSep 合蓋}{\Pinyin{FEFF006D00F30075}{m{\'o}u} \Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF006700E00069}{g{\`a}i}, \Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF006700E00069}{g{\`a}i}}{two square umbrellas fitted together; the joined umbrellas}{The common part of two cylinders in a cube.}{\Go{u-jiuzhang-017.6}{17.6}, \Go{u-jiuzhang-017.12}{17.12}}{Wagner 1978 1 (box-lid)}
\TermRow{75}{穿地\GlossSep 壤\GlossSep 堅\GlossSep 墟}{\Pinyin{FEFF0063006800750101006E}{chu{\=a}n} \Pinyin{FEFF006400EC}{d{\`{\i}}}, \Pinyin{FEFF007201CE006E0067}{r{\v a}ng}, \Pinyin{FEFF006A00690101006E}{ji{\=a}n}, \Pinyin{FEFF0078016B}{x{\=u}}}{excavated ground; loose earth; compacted earth; pit}{4 of ground dug make 5 of loose and 3 of compacted earth.}{\Go{u-jiuzhang-018.3}{18.3}, \Go{u-jiuzhang-018.4}{18.4}, \Go{u-jiuzhang-018.5}{18.5}, \Go{u-jiuzhang-018.7}{18.7} \dots}{Giles 5567, 1622}
\TermRow{76}{程\GlossSep 人功}{\Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF007200E9006E}{r{\'e}n} \Pinyin{FEFF0067014D006E0067}{g{\=o}ng}}{norm; a person's labor}{}{\Go{u-jiuzhang-002.10}{2.10}, \Go{u-jiuzhang-018.2}{18.2}, \Go{u-jiuzhang-018.11}{18.11}, \Go{u-jiuzhang-018.14}{18.14} \dots}{Cullen 61}
\GlossHead{Right triangles}
\TermRow{77}{句\GlossSep 股\GlossSep 弦}{\Pinyin{FEFF0067014D0075}{g{\=o}u}, \Pinyin{FEFF006701D4}{g{\v u}}, \Pinyin{FEFF0078006900E1006E}{xi{\'a}n}}{base; altitude; hypotenuse}{The shorter leg, the longer leg and the long side.}{\Go{u-jiuzhang-001.6}{1.6}, \Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-005.9}{5.9} \dots}{Mikami 21}
\TermRow{78}{矩}{\Pinyin{FEFF006A01D4}{j{\v u}}}{gnomon; set-square}{In the proofs the L-shaped area that is left when one square is taken from another.}{\Go{u-jiuzhang-001.4}{1.4}, \Go{u-jiuzhang-001.8}{1.8}, \Go{u-jiuzhang-038.13}{38.13}, \Go{u-jiuzhang-038.15}{38.15} \dots}{Mikami 5; Giles 3009}
\TermRow{79}{朱\GlossSep 靑\GlossSep 黃}{\Pinyin{FEFF007A0068016B}{zh{\=u}}, \Pinyin{FEFF0071012B006E0067}{q{\={\i}}ng}, \Pinyin{FEFF0068007500E1006E0067}{hu{\'a}ng}}{vermilion; blue-green; yellow}{The colors of the parts of a figure.}{\Go{u-jiuzhang-001.2}{1.2}, \Go{u-jiuzhang-006.10}{6.10}, \Go{u-jiuzhang-007.13}{7.13} \dots}{Giles 2184, 5124}
\TermRow{80}{表}{\Pinyin{FEFF0062006901CE006F}{bi{\v a}o}}{gnomon; pole}{An upright rod, for shadows and for sighting.}{\Go{u-jiuzhang-001.5}{1.5}, \Go{u-jiuzhang-001.7}{1.7}, \Go{u-jiuzhang-001.8}{1.8}, \Go{u-jiuzhang-005.9}{5.9} \dots}{Mikami 7}
\TermRow{81}{邑}{\Pinyin{FEFF007900EC}{y{\`{\i}}}}{town}{}{\Go{u-jiuzhang-040.4}{40.4}, \Go{u-jiuzhang-040.5}{40.5}, \Go{u-jiuzhang-040.6}{40.6}, \Go{u-jiuzhang-040.8}{40.8} \dots}{Mikami 24}
\GlossHead{Grain, goods and tax}
\TermRow{82}{粟\GlossSep 米}{\Pinyin{FEFF007300F9}{s{\`u}}, \Pinyin{FEFF006D01D0}{m{\v{\i}}}}{millet; hulled grain}{Millet is in the hull.}{\Go{u-jiuzhang-002.4}{2.4}, \Go{u-jiuzhang-008.2}{8.2}, \Go{u-jiuzhang-008.3}{8.3}, \Go{u-jiuzhang-008.5}{8.5} \dots}{Cullen 30}
\TermRow{83}{糲米\GlossSep 粺米\GlossSep 糳米\GlossSep 御米}{\Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF006200E00069}{b{\`a}i} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF007A007500F2}{zu{\`o}} \Pinyin{FEFF006D01D0}{m{\v{\i}}}, \Pinyin{FEFF007900F9}{y{\`u}} \Pinyin{FEFF006D01D0}{m{\v{\i}}}}{coarse, fine, polished and imperial hulled grain}{Four degrees of milling.}{\Go{u-jiuzhang-008.3}{8.3}, \Go{u-jiuzhang-008.7}{8.7}, \Go{u-jiuzhang-008.8}{8.8}, \Go{u-jiuzhang-008.9}{8.9} \dots}{Cullen 31}
\TermRow{84}{糲飯}{\Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF006600E0006E}{f{\`a}n}}{cooked coarse grain}{}{\Go{u-jiuzhang-008.3}{8.3}, \Go{u-jiuzhang-008.12}{8.12}, \Go{u-jiuzhang-009.23}{9.23}, \Go{u-jiuzhang-009.24}{9.24} \dots}{Cullen 75}
\TermRow{85}{禾\GlossSep 秉}{\Pinyin{FEFF006800E9}{h{\'e}}, \Pinyin{FEFF006201D0006E0067}{b{\v{\i}}ng}}{grain; bundle}{In the ear. \mbox{上禾,} \mbox{中禾,} \mbox{下禾:} top-grade, middle-grade, low-grade grain.}{\Go{u-jiuzhang-033.3}{33.3}, \Go{u-jiuzhang-033.4}{33.4}, \Go{u-jiuzhang-033.5}{33.5}, \Go{u-jiuzhang-033.6}{33.6} \dots}{Cullen 30; Mikami 18}
\TermRow{86}{菽\GlossSep 荅\GlossSep 麻\GlossSep 麥}{\Pinyin{FEFF00730068016B}{sh{\=u}}, \Pinyin{FEFF006400E1}{d{\'a}}, \Pinyin{FEFF006D00E1}{m{\'a}}, \Pinyin{FEFF006D00E00069}{m{\`a}i}}{soybeans; small beans; hemp seed; wheat}{荅 also stands in \mbox{荅曰,} answer.}{\Go{u-jiuzhang-003.3}{3.3}, \Go{u-jiuzhang-008.3}{8.3}, \Go{u-jiuzhang-008.18}{8.18}, \Go{u-jiuzhang-008.19}{8.19} \dots}{Cullen 30}
\TermRow{87}{錢}{\Pinyin{FEFF0071006900E1006E}{qi{\'a}n}}{cash}{The copper coin, and the unit of money.}{\Go{u-jiuzhang-004.5}{4.5}, \Go{u-jiuzhang-004.6}{4.6}, \Go{u-jiuzhang-004.8}{4.8}, \Go{u-jiuzhang-009.35}{9.35} \dots}{Cullen 29}
\TermRow{88}{絲\GlossSep 縑\GlossSep 素}{\Pinyin{FEFF0073012B}{s{\={\i}}}, \Pinyin{FEFF006A00690101006E}{ji{\=a}n}, \Pinyin{FEFF007300F9}{s{\`u}}}{silk; double-thread silk; plain silk}{}{\Go{u-jiuzhang-010.2}{10.2}, \Go{u-jiuzhang-010.4}{10.4}, \Go{u-jiuzhang-012.18}{12.18} \dots}{Cullen 52; Giles 10259, 1634, 10348}
\TermRow{89}{傭\GlossSep 僦}{\Pinyin{FEFF0079014D006E0067}{y{\=o}ng}, \Pinyin{FEFF006A006900F9}{ji{\`u}}}{hired labor; hire of carts}{}{\Go{u-jiuzhang-023.10}{23.10}, \Go{u-jiuzhang-023.11}{23.11}, \Go{u-jiuzhang-024.1}{24.1}, \Go{u-jiuzhang-024.3}{24.3} \dots}{Giles 13463, 2284}
\TermRow{90}{稅}{\Pinyin{FEFF00730068007500EC}{shu{\`{\i}}}}{tax}{}{\Go{u-jiuzhang-011.5}{11.5}, \Go{u-jiuzhang-011.11}{11.11}, \Go{u-jiuzhang-026.9}{26.9}, \Go{u-jiuzhang-026.10}{26.10} \dots}{Cullen 46; Giles 10134}
\TermRow{91}{息}{\Pinyin{FEFF0078012B}{x{\={\i}}}}{interest}{}{\Go{u-jiuzhang-005.14}{5.14}, \Go{u-jiuzhang-007.12}{7.12}, \Go{u-jiuzhang-013.5}{13.5}, \Go{u-jiuzhang-013.6}{13.6} \dots}{Cullen 58}
\TermRow{92}{耗}{\Pinyin{FEFF006800E0006F}{h{\`a}o}}{loss}{}{\Go{u-jiuzhang-012.22}{12.22}, \Go{u-jiuzhang-012.23}{12.23}, \Go{u-jiuzhang-012.24}{12.24}, \Go{u-jiuzhang-012.25}{12.25} \dots}{Cullen 52}
\Subhead{Works cited in the glossary}
\begingroup\small\raggedright
\noindent\hangindent=1.2em C.~Cullen, \emph{The \emph{\Pinyin{FEFF0053007500E0006E}{Su{\`a}n} \Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF00730068016B}{sh{\=u}}} `Writings on reckoning': a translation of a Chinese mathematical collection of the second century BC, with explanatory commentary}, Needham Research Institute Working Papers, 2004. \href{https://www.nri.cam.ac.uk/wp-content/uploads/2026/01/SuanshushuC.Cullen2004.pdf}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em Y.~Mikami, \emph{The Development of Mathematics in China and Japan}, Teubner, Leipzig, 1913; pages 8--25 describe this work. Cited by page.\par\smallskip
\noindent\hangindent=1.2em H.~A. Giles, \emph{A Chinese--English Dictionary}, 2nd ed., Kelly \& Walsh, Shanghai, and Quaritch, London, 1912; cited by number of the entry.\par\smallskip
\noindent\hangindent=1.2em K.~Chemla, Reading instructions of the past, classifying them, and reclassifying them: commentaries on the canon \emph{The Nine Chapters on Mathematical Procedures} from the third to the thirteenth centuries, \emph{BJHS Themes} 5 (2020), 15--37. \href{https://doi.org/10.1017/bjt.2020.2}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em D.~B.~Wagner, An early Chinese derivation of the volume of a pyramid: Liu Hui, third century A.D., \emph{Historia Mathematica} 6 (1979), 164--188. \href{http://donwagner.dk/Pyramid/Pyramid.html}{Web edition}; cited by section.\par\smallskip
\noindent\hangindent=1.2em D.~B.~Wagner, Liu Hui and Zu Gengzhi on the volume of a sphere, \emph{Chinese Science} 3 (1978), 59--79. \href{http://donwagner.dk/SPHERE/SPHERE.html}{Web edition}; cited by section.\par\smallskip
\endgroup
\clearpage\Drop{measures}{0}{Measures and Numbers}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Measures and Numbers}
\noindent The units are explained nowhere in the work; the relations below follow from its calculations. In the Han dynasty a \emph{cun} was about 23~mm, a \emph{sheng} about 200~ml and a \emph{jin} about 250~g (Cullen 2004, pp.~28--29).\par
\vskip 8pt
\noindent\begin{minipage}[t]{.47\linewidth}\small\raggedright
{\large\color{Ink}Length and area}\par\vskip 4pt\Rule\vskip 5pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}@{\hskip .05\linewidth}>{\raggedright\arraybackslash}p{.7\linewidth}@{}}
秒 \emph{miao}&10 忽 \emph{hu}\\
毫 \emph{hao}&10 \emph{miao}\\
釐 \emph{li}&10 \emph{hao}\\
分 \emph{fen}&10 \emph{li}\\
寸 \emph{cun}&10 \emph{fen}\\
尺 \emph{chi}&10 \emph{cun}\\
丈 \emph{zhang}&10 \emph{chi}\\
匹 \emph{pi}&40 \emph{chi}, of cloth\\
步 \emph{bu}&6 \emph{chi}; also the square \emph{bu}\\
里 \emph{li}&300 \emph{bu}\\
畝 \emph{mu}&240 square \emph{bu}\\
頃 \emph{qing}&100 \emph{mu}\\
\end{tabular}\par\vskip 10pt
{\large\color{Ink}Weight}\par\vskip 4pt\Rule\vskip 5pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}@{\hskip .05\linewidth}>{\raggedright\arraybackslash}p{.7\linewidth}@{}}
兩 \emph{liang}&24 銖 \emph{zhu}\\
斤 \emph{jin}&16 \emph{liang}\\
鈞 \emph{jun}&30 \emph{jin}\\
石 \emph{dan}&4 \emph{jun}\\
\end{tabular}\par\vskip 10pt
{\large\color{Ink}Capacity}\par\vskip 4pt\Rule\vskip 5pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}@{\hskip .05\linewidth}>{\raggedright\arraybackslash}p{.7\linewidth}@{}}
合 \emph{ge}&2 龠 \emph{yue}\\
升 \emph{sheng}&10 \emph{ge}\\
斗 \emph{dou}&10 \emph{sheng}\\
斛 \emph{hu}&10 \emph{dou}\\
\end{tabular}\par\vskip 4pt
A \emph{hu} of millet fills 2.7 cubic \emph{chi}, one of hulled grain 1.62, one of beans, hemp seed or wheat 2.43 (\Go{u-jiuzhang-021.8}{21.8}).
\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}\small\raggedright
{\large\color{Ink}Rates of grain}\par\vskip 4pt\Rule\vskip 5pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.7\linewidth}@{\hskip .05\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}@{}}
Millet 粟&50\\
Coarse hulled grain 糲米&30\\
Fine hulled grain 粺米&27\\
Polished hulled grain 糳米&24\\
Imperial hulled grain 御米&21\\
Fine wheat meal 小䵂&\(13\frac12\)\\
Coarse wheat meal 大䵂&54\\
Cooked coarse grain 糲飯&75\\
Cooked fine grain 粺飯&54\\
Cooked polished grain 糳飯&48\\
Cooked imperial grain 御飯&42\\
Soybeans 菽, small beans 荅, hemp seed 麻, wheat 麥&45\\
Paddy rice 稻&60\\
Fermented beans 䜴&63\\
Soaked cooked grain 飱&90\\
Cooked soybeans 熟菽&\(103\frac12\)\\
Malt 糵&175\\
\end{tabular}\par\vskip 4pt
Fifty parts of millet are exchanged for thirty of coarse hulled grain, and so on (\Go{u-jiuzhang-008.3}{8.3}).\par\vskip 10pt
{\large\color{Ink}Earth}\par\vskip 4pt\Rule\vskip 5pt
Four parts of excavated ground make five of loose earth and three of compacted earth, and leave a pit of four (\Go{u-jiuzhang-018.4}{18.4}).\par\vskip 10pt
{\large\color{Ink}The circle}\par\vskip 4pt\Rule\vskip 5pt
\renewcommand{\arraystretch}{1.4}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.55\linewidth}@{\hskip .05\linewidth}>{\raggedright\arraybackslash}p{.4\linewidth}@{}}
The classic&3\\
Liu Hui (\Go{u-jiuzhang-005.13}{5.13})&\(\frac{157}{50}=3.14\)\\
A closer value (\Go{u-jiuzhang-005.14}{5.14})&\(\frac{3927}{1250}=3.1416\)\\
Li Chunfeng, the precise rate&\(\frac{22}{7}\)\\
\end{tabular}\par\vskip 4pt
The numbers are the circumference for the diameter~1.
\end{minipage}\par

\clearpage\Drop{voice}{0}{Older English and Ours}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Older English and Ours}
\noindent Yoshio Mikami translated a number of problems of this book and some sentences of Liu Hui in \emph{The Development of Mathematics in China and Japan} (Leipzig: Teubner, 1913). Here are six places in his English and in ours. He puts paces and feet for \emph{bu} and \emph{chi}, and tenths of a foot for \emph{cun}; the letters that he writes beside the numbers for his formulas are left out here. His runners walk (善行者) in the Chinese, and his timber is cut with a saw (鐻).\par
\Subhead{Two walkers}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent While a good runner walks 100 paces, a bad runner goes 60 paces. Now the latter goes 100 paces in advance of the former, who then pursues the other. In how many paces will the two come together?\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-jiuzhang-026.3}{26.3})}}\par\nobreak\vskip 1pt
\noindent Suppose there is a fast walker who walks 100 bu while a slow walker walks 60 bu. Now the slow walker starts 100 bu ahead, and the fast walker chases after him. Question: In how many bu will he catch up to him? Answer: 250 bu.\par
\Subhead{Three grades of grain}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent There are three classes of corn, of which three bundles of the first class, two of the second and one of the third make 39 measures. Two of the first, three of the second and one of the third make 34 measures. And one of the first, two of the second and three of the third make 26 measures. How many measures of grain are contained in one bundle of each class?\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-jiuzhang-033.3}{33.3})}}\par\nobreak\vskip 1pt
\noindent Suppose there are 3 bundles of top-grade grain, 2 bundles of middle-grade grain, and 1 bundle of low-grade grain, with a yield of 39 dou; 2 bundles of top-grade grain, 3 bundles of middle-grade grain, and 1 bundle of low-grade grain, with a yield of 34 dou; and 1 bundle of top-grade grain, 2 bundles of middle-grade grain, and 3 bundles of low-grade grain, with a yield of 26 dou. Question: What is the yield of 1 bundle each of top-grade, middle-grade, and low-grade grain? Answer: 1 bundle of top-grade grain, \(9\tfrac{1}{4}\) dou; 1 bundle of middle-grade grain, \(4\tfrac{1}{4}\) dou; 1 bundle of low-grade grain, \(2\tfrac{3}{4}\) dou.\par
\Subhead{The timber in the wall}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent There is a wood of cylindrical form, whose size is unknown, and which is buried in a wall. When it is chiseled \(\tfrac{1}{10}\) feet deep, it will be seen to extend to the breadth of 1 foot. It is required to know its diameter.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-jiuzhang-038.20}{38.20})}}\par\nobreak\vskip 1pt
\noindent Suppose there is a round timber embedded in a wall, of unknown size. When you saw into it with a saw to a depth of 1 cun, the saw cut is 1 chi long. Question: What is the diameter? Answer: The timber's diameter is 2 chi 6 cun.\par
\Subhead{The doorway and the rod}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent There is a door, whose height and breadth are unknown, and there is a rod of unknown length. It is only said that the rod is 4 feet longer than the breadth of the door, and 2 feet longer than its height, being equal to its diagonal. It is required to find these three lengths.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-jiuzhang-039.5}{39.5})}}\par\nobreak\vskip 1pt
\noindent Suppose there is a doorway of unknown height and breadth, and a bamboo pole of unknown length. Held horizontally, it will not go through by 4 chi. Held vertically, it will not go through by 2 chi. Held diagonally, it just goes through. Question: What are the height, breadth, and length of the doorway? Answer: The breadth is 6 chi, the height is 8 chi, and the diagonal is 1 zhang.\par
\Subhead{The broken bamboo}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent There is a bamboo 10 feet high, the upper end of which being broken down reaches the ground at 3 feet from the stem; what is the height of the break?\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-jiuzhang-039.7}{39.7})}}\par\nobreak\vskip 1pt
\noindent Suppose there is a bamboo 1 zhang tall whose tip breaks and touches the ground 3 chi from the root. Question: How high is the break? Answer: \(4\tfrac{11}{20}\) chi.\par
\Subhead{Liu Hui on the circle}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent … doubling and doubling the number of sides, and if we proceed until we can no more continue the process of doubling, the perimeter ultimately comes to coincide with the circumference of the circle, so that by taking its area for that of the circle, no portion however small will go neglected. Therefore multiplying with half circumference to half diameter, we get the circular area.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-jiuzhang-005.9}{5.9})}}\par\nobreak\vskip 1pt
\noindent The finer we cut it, the less we lose. Cut it and cut it again until it can no longer be cut, and then it becomes one body with the circumference of the circle and nothing is lost. … So multiplying half the circumference by the radius makes the area of the circle.\par
\Subhead{What the old books say about some of the words}
\noindent Some words of Liu Hui’s preface have no English word of the same reach. They come out of older books, which every educated reader knew. So these words were settled by what those books say, by their commentators, and by the \emph{Shuowen}, a dictionary of the year 100. Here are the places, looked up on Chinese Wikisource, with an English translation of ours. After each word stand the passages where it occurs and our English for it there.\par
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}神}\enspace \Go{u-jiuzhang-001.2}{1.2}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 陰陽不測之謂神。\ What cannot be measured in yin and yang is called \emph{shen}. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 利用出入，民咸用之謂之神。\ To use it going out and coming in, all the people using it, is called \emph{shen}. (The door is meant.) {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 神也者，妙萬物而為言者也。\ \emph{Shen} is the word for what is so wonderful in the ten thousand things. {\footnotesize(The \emph{Changes}, ``On the Trigrams'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 萬物各得其和以生，各得其養以成，不見其事，而見其功，夫是之謂神。\ Each of the ten thousand things gets what agrees with it and so is born, gets what feeds it and so is completed. One does not see it at work, one sees what it has done: that is called \emph{shen}. {\footnotesize(Xunzi (3rd century BC), ``On Heaven'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 聖而不可知之之謂神。\ To be a sage, and past what anyone can know, is called \emph{shen}. {\footnotesize(Mencius (4th century BC), 7B)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 原夫兩儀之運，萬物之動，豈有使之然哉！莫不獨化於大虛，欻爾而自造矣。……故不知所以然，而況之神。\ Go back to where the turning of the two and the moving of the ten thousand things begin: is there anything that makes them do it? Each of them changes by itself in the great void, and in a flash has made itself. … So we do not know why it is so, and we liken it to \emph{shen}. {\footnotesize(Han Kangbo (4th century) on the first of these sentences)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}通神明之德，類萬物之情}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{to get through to the bright and unseen powers at work in all things, and to sort the ten thousand things by what they are really like}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 仰則觀象於天，俯則觀法於地，觀鳥獸之文，與地之宜，近取諸身，遠取諸物；於是始作八卦，以通神明之德，以類萬物之情。\ Looking up, he observed the signs in the sky; looking down, he observed the patterns on the earth. He observed the markings of birds and beasts and what suits the land. Close at hand he took from himself, farther off from things. So he first made the eight trigrams, to get through to the bright and unseen powers and to sort the ten thousand things by what they are really like. {\footnotesize(The \emph{Changes}, ``Appended Statements'' II)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 乾坤為天地，離坎為日月，震巽為雷風，艮兌為山澤，此皆神明之德也。\ Qian and Kun are heaven and earth, Li and Kan sun and moon, Zhen and Xun thunder and wind, Gen and Dui mountain and marsh: all these are the powers of \emph{shenming}. {\footnotesize(Xun Shuang (128--190) on this sentence)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 心者，形之君也，而神明之主也。\ The mind is the lord of the body and the master of \emph{shenming}. {\footnotesize(Xunzi, ``Undoing Blindness'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 通於神明者，得其內者也。\ To get through to \emph{shenming} is to have got hold of what is within. {\footnotesize(\emph{Huainanzi} (2nd century BC), 1)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 往來不窮謂之通。\ To go and come without end is called getting through. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I, on 通)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 外得於人，內得於己也。\ From others, what one gets outwardly; from oneself, what one gets inwardly. {\footnotesize(Xu Shen, \emph{Shuowen jiezi} (100), on 德)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 方以類聚，物以羣分。\ Ways come together by kinds, things part into groups. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I, on 類)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 夫物之不齊，物之情也。\ That things are not alike: that is how things are. {\footnotesize(Mencius, 3A, on 情)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}九九}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{the nine nines}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 圓出于方，方出于矩，矩出于九九八十一。\ The circle comes from the square, the square from the trysquare, the trysquare from ``nine nines are eighty-one''. {\footnotesize(\emph{Zhou Gnomon} (Zhoubi suanjing))}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}六爻之變}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{the changes of the six lines}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 爻者，言乎變者也。\ The lines speak of the changes. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}神而化之}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{transformed it with wondrous skill}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 黃帝、堯、舜氏作，通其變，使民不倦；神而化之，使民宜之。\ Then came the Yellow Emperor, Yao, and Shun. They saw the changes through, and the people did not tire of them; they transformed things so that nobody saw how, and the people found it right. {\footnotesize(The \emph{Changes}, ``Appended Statements'' II)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}引而伸之；觸類而長之}\enspace \Go{u-jiuzhang-001.2}{1.2}, \Go{u-jiuzhang-001.8}{1.8}\enspace\emph{drawing it out and extending it; as you come upon similar cases}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 引而伸之，觸類而長之，天下之能事畢矣。\ Draw it out and extend it, carry it on to everything of the same kind, and all that can be done under heaven is covered. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}兩儀，四象}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{the two modes, the four images}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 易有太極，是生兩儀，兩儀生四象，四象生八卦。\ In the \emph{Changes} there is the great ultimate. It gives birth to the two modes, the two modes give birth to the four images, the four images give birth to the eight trigrams. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 四象，四時也。兩儀，謂乾坤也。\ The four images are the four seasons. The two modes are Qian and Kun. {\footnotesize(Yu Fan (164--233))}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}氣}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{qi}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天有六氣。……六氣曰陰、陽、風、雨、晦、明也。分為四時，序為五節。\ Heaven has six \emph{qi}. … The six are shade, sun, wind, rain, dark, and light. They divide into the four seasons and fall in order into the five parts of the year. {\footnotesize(\emph{Zuo Commentary}, Duke Zhao, year 1)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 陰陽之施化，萬物之終始，既類旅於律呂，又經歷於日辰，而變化之情可見矣。\ The giving and changing of yin and yang, the end and the beginning of the ten thousand things, are sorted by the pitch pipes and run through the days and hours, and so what their changes are really like can be seen. {\footnotesize(\emph{Book of Han}, treatise on pitch pipes and calendar)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}效}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{caught in a likeness}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 象也。\ To be like; to make a likeness. {\footnotesize(Xu Shen, \emph{Shuowen jiezi} (100))}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 爻也者，效此者也；象也者，像此者也。\ The lines are what is made after this; the images are what is like this. {\footnotesize(The \emph{Changes}, ``Appended Statements'' II)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}道}\enspace \Go{u-jiuzhang-001.2}{1.2}\enspace\emph{the Way}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 一陰一陽之謂道。\ One yin, one yang: that is called the Way. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 有物混成，先天地生。……吾不知其名，……字之曰道。\ There is something whole and unparted, born before heaven and earth. … I do not know its name; … I call it the Way. {\footnotesize(\emph{Laozi} 25)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}無方}\enspace \Go{u-jiuzhang-001.4}{1.4}\enspace\emph{without limit}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 神无方而易无體。\ \emph{Shen} has no fixed place, and the changes have no fixed body. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}

\Subhead{What the translator was asked}
\noindent The English of this book, except the preface, is by an AI model, Google's Gemini 4 Neon, at extra high effort (the passages 14.18 to 17.17: Claude Opus 5.6, effort medium). It was given the Chinese in whole paragraphs, a glossary in which the old books themselves say what their words mean, and rules: every sentence in full, nothing added, a mistake of the original translated as it stands and reported. It was first told what follows. A second reader then said every passage of the commentary once more, aloud, as to a pupil at the counting board, and held it against the Chinese again. The preface was translated by OpenAI's GPT-6.2 Sol. Both instructions are in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}.\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent Translate these passages from an old Chinese book of mathematics into English. In every passage somebody is talking, to people who know what the talk is about. Read it until you see what is going on, and then say it in English in one go, the way they would say it today.\par
\noindent Be aware that a lot of translations of these old works have a strange history behind them. You are trying to get across to the modern reader, in modern terms, what the author actually meant to say, while honoring the symbolism, the terminology, the culture and everything else that was particular to the author and the life they had. None of that is erased. Choose words that mean to the modern reader, or at least clearly show the modern reader, what the author was actually saying, with the connotations the author intended, even where a traditional translation has it differently.\par
\endgroup
\Subhead{What the first instruction gave}
\noindent The first English of this edition, of October 2026, was made by Claude Opus 5.5 without these words about the voice, and it kept close to the Chinese. This is its version of passage \Go{u-jiuzhang-039.5}{39.5}.\par
\smallskip\noindent Suppose there is a door whose height and breadth are not known, and a pole whose length is not known. Held crosswise, 4 chi of it will not fit; held upright, 2 chi of it will not fit; held slantwise, it just fits. Question: what are the height, the breadth and the length (\emph{mao}) of the door? Answer: breadth 6 chi; height 8 chi; diagonal (\emph{xie}) 1 zhang.\par
\clearpage\Drop{edition}{0}{Text, Sources, and Credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Text, Sources, and Credits}
\noindent This reader contains the whole of the \emph{Jiuzhang suanshu} (九章算術) in Chinese and English, with the commentary of Liu Hui (263), the annotations of Li Chunfeng and others (7th century) and the critical notes of Dai Zhen (18th century), in 685 numbered passages: a problem with its answer, a method, or a piece of commentary.

\Subhead{The Chinese text}
The text is that of the \emph{Sibu congkan}, a photographic reprint of the Weiboxie edition. The Kong family of Queli cut that edition in 1773, by its colophon after a facsimile of a Song print (\Go{u-jiuzhang-041.4}{41.4}); after its chapters it has Dai Zhen's corrections and the diagrams he supplied. Li Ji's glosses on sounds and meanings (\emph{Jiuzhang suanshu yinyi}), which the print has at the end, are not part of this reader. The scans are on Wikimedia Commons (\href{https://commons.wikimedia.org/wiki/Category:Sibu_Congkan}{\emph{Sibu congkan}, volumes 390 to 392}). The text was taken from the transcription on Chinese Wikisource, then punctuated and divided into passages. For this edition it was compared by program with the text of the \emph{Siku quanshu}, and every one of the 1,593 places where the two differ was looked up in the printed pages. The transcription was corrected in some forty places; in \Go{u-jiuzhang-011.15}{11.15}, \Go{u-jiuzhang-018.22}{18.22}, \Go{u-jiuzhang-021.4}{21.4} and \Go{u-jiuzhang-023.11}{23.11} this changes a number. The words around the diagrams, which it lacked or gave in part, were added from the print.

\Subhead{Places where the print itself does not fit}
In 52 passages a figure or a word of the print is at odds with the calculation or the sense. The Chinese text keeps it, and a note in the translation beginning ``this edition'' says what is needed. The table lists these places. Each was looked up in the scan, so that the fault is in the print and not in our copy; the last column gives the calculation or the reason. \textsf{S} marks a reading that the \emph{Siku quanshu} has.\par\smallskip
\begingroup\small\setlength{\parskip}{0pt}\noindent\SlipLine{\itshape Passage}{\itshape In the print}{\itshape Needed}{\itshape Why}\vskip1pt\Rule\vskip2pt
\SlipLine{\Go{u-jiuzhang-005.9}{5.9}}{times 2, then times 6}{times 3}{The 12-gon has 3 times a side of the hexagon times the radius.}
\SlipLine{}{times 4, then times 6}{times 6}{The 24-gon has 6 times a side of the 12-gon times the radius.}
\SlipLine{\Go{u-jiuzhang-005.10}{5.10}}{9 miao}{7 miao \textsf{S}}{$10-8.660254=1.339746$ cun}
\SlipLine{\Go{u-jiuzhang-005.11}{5.11}}{一十二十七萬}{一千二十七萬 \textsf{S}}{$0.085552^2+1.7037087366=1.7110278813$ square cun}
\SlipLine{\Go{u-jiuzhang-005.14}{5.14}}{$\tfrac{8}{25}$ cun}{$\tfrac{8}{25}$ fen}{$2\times314\tfrac{4}{25}:10=62.832$ cun}
\SlipLine{\Go{u-jiuzhang-006.4}{6.4}}{股率, altitude rate}{假率, assumed rate \textsf{S}}{The rate 3 to 1 is meant.}
\SlipLine{\Go{u-jiuzhang-006.7}{6.7}}{the square's to the circle's}{the circle's to the square's}{The cone is to the pyramid as the circle to the square about it.}
\SlipLine{\Go{u-jiuzhang-006.10}{6.10}}{arc}{hypotenuse \textsf{S}}{The altitude is found from base and hypotenuse.}
\SlipLine{\Go{u-jiuzhang-007.11}{7.11}}{以百五}{一百五, 105}{$314\tfrac{64}{625}-313\tfrac{584}{625}=\tfrac{105}{625}$}
\SlipLine{\Go{u-jiuzhang-007.13}{7.13}}{10-gon}{12-gon}{The 12-gon is $\tfrac34$ of the square about the circle.}
\SlipLine{\Go{u-jiuzhang-008.5}{8.5}}{coarse hulled grain}{millet}{The 5 of millet is what is made 1; the \emph{Siku} editors say so.}
\SlipLine{\Go{u-jiuzhang-009.16}{9.16}}{13}{12 \textsf{S}}{$30\tfrac13\times25:12=63\tfrac{7}{36}$}
\SlipLine{\Go{u-jiuzhang-009.28}{9.28}}{cooked soybeans}{raw soybeans}{The given number is that of the raw ones; so the \emph{Siku} editors.}
\SlipLine{\Go{u-jiuzhang-009.34}{9.34}}{coarse wheat meal}{wheat}{The given number is that of the wheat; so the \emph{Siku} editors.}
\SlipLine{\Go{u-jiuzhang-010.20}{10.20}}{divisor by the more, dividend by the fewer}{the other way round}{$380\times3+240\times4=2{,}100$}
\SlipLine{\Go{u-jiuzhang-013.6}{13.6}}{$\tfrac{1}{10}$ for 1 day}{1 for 1 day}{$30:30=1$, and $750\times9\times1:1{,}000=6\tfrac34$}
\SlipLine{\Go{u-jiuzhang-015.15}{15.15}}{fixed divisor}{side}{$2a+b+b=2(a+b)$, as in 15.12}
\SlipLine{\Go{u-jiuzhang-017.1}{17.1}}{28 chi}{20 chi}{$\tfrac{11}{21}\times20^3=4{,}190\tfrac{10}{21}$}
\SlipLine{\Go{u-jiuzhang-017.10}{17.10}}{the side of 12}{the side of 10}{$16\times\tfrac58=10$}
\SlipLine{\Go{u-jiuzhang-017.12}{17.12}}{$\tfrac13$ of the cube}{$\tfrac12$ of the cube}{$\tfrac23\times\tfrac34=\tfrac12$, as 17.17 says}
\SlipLine{\Go{u-jiuzhang-018.14}{18.14}}{$\tfrac45$}{$\tfrac15$}{$766-766\times\tfrac15=612\tfrac45$}
\SlipLine{\Go{u-jiuzhang-018.17}{18.17}}{乘, multiply}{棄, drop \textsf{S}}{The volume is 10,943.8245 chi; 10,943.8 is given.}
\SlipLine{\Go{u-jiuzhang-019.5}{19.5}}{a corner pyramid}{a square pyramid}{12 corner pyramids make 3 square pyramids of 4 each.}
\SlipLine{\Go{u-jiuzhang-020.10}{20.10}}{16,500 chi}{26,500 chi}{$((2\times40+30)\times30+(2\times30+40)\times20)\times30:6$}
\SlipLine{\Go{u-jiuzhang-021.2}{21.2}}{the half number of chi}{the cart's 34 chi 7 cun}{The load is divided by the 6 persons, not halved.}
\SlipLine{\Go{u-jiuzhang-021.5}{21.5}}{$32\tfrac{457}{471}$ chi}{$33\tfrac{457}{471}$ chi \textsf{S}}{$35\tfrac59\times\tfrac{150}{157}=\tfrac{16{,}000}{471}$}
\SlipLine{\Go{u-jiuzhang-021.9}{21.9}}{2 hao}{7 hao}{A diameter of 13.687 cun gives the 97.44 sheng of the text, 13.682 cun only 97.37.}
\SlipLine{}{1,576 cun}{1,570 cun}{$1.57\times1{,}000$}
\SlipLine{}{4 dou 2 sheng}{6 dou 4 sheng}{This is the fu of the line before; $64\times1.57=100.48$ sheng.}
\SlipLine{}{a margin outside}{a margin taken off}{The circle about the square of 1 chi has 157 square cun, more than $156\tfrac14$.}
\SlipLine{\Go{u-jiuzhang-023.4}{23.4}}{$\tfrac{31}{247}$ day}{$2\tfrac{31}{47}$ days \textsf{S}}{$10{,}000:3{,}760$}
\SlipLine{\Go{u-jiuzhang-025.12}{25.12}}{refined silk}{blue silk}{The question gives blue silk; 128 to 99 is reeled to blue.}
\SlipLine{\Go{u-jiuzhang-026.2}{26.2}}{coarse rate 9}{fine rate 9}{Fine to coarse is 27 to 30.}
\SlipLine{}{a step is missing}{times 20, divided by 9}{$10\times\tfrac{10}{9}\times\tfrac{20}{9}=24\tfrac{56}{81}$}
\SlipLine{\Go{u-jiuzhang-027.11}{27.11}}{3 days; 2 days}{1 day; 1 day \textsf{S}}{$38\times76:(38+76)=25\tfrac13$}
\SlipLine{\Go{u-jiuzhang-028.2}{28.2}}{7 days}{9 days \textsf{S}}{$9:7=1\tfrac27$}
\SlipLine{\Go{u-jiuzhang-028.11}{28.11}}{the middle pass is missing}{times 5, divided by 4}{$5\times\tfrac76\times\tfrac54\times\tfrac32=10\tfrac{15}{16}$}
\SlipLine{\Go{u-jiuzhang-028.12}{28.12}}{times 3, divided by 2}{times 2, divided by 3}{$\tfrac23$ is left after the tax.}
\SlipLine{\Go{u-jiuzhang-028.18}{28.18}}{未, not yet}{爲, as in 23.13}{The shares are $20:12:7:13:5$ both ways.}
\SlipLine{\Go{u-jiuzhang-030.8}{30.8}}{尺五寸}{四尺五寸}{3 chi and 1 chi 5 cun}
\SlipLine{\Go{u-jiuzhang-030.17}{30.17}}{4 and 3}{3 and 4}{$9\times\tfrac43\times\tfrac54=15$}
\SlipLine{\Go{u-jiuzhang-031.7}{31.7}}{words are missing}{}{Dai Zhen supplies them in 32.16.}
\SlipLine{\Go{u-jiuzhang-034.2}{34.2}}{八, eight}{入, enter \textsf{S}}{}
\SlipLine{\Go{u-jiuzhang-034.4}{34.4}}{low-grade grain}{top-grade grain}{$6\times8-10\times3=18$}
\SlipLine{\Go{u-jiuzhang-034.6}{34.6}}{positive, twice}{negative, twice}{$3\times8-10\times3=-6$ and $5\times3-2\times8=-1$}
\SlipLine{\Go{u-jiuzhang-035.16}{35.16}}{願, wish}{頭, head}{The head positions are meant.}
\SlipLine{\Go{u-jiuzhang-035.20}{35.20}}{載}{戴, Dai}{Dai Zhen's name}
\SlipLine{\Go{u-jiuzhang-036.4}{36.4}}{伯}{相, each other}{The words of 33.12 are quoted.}
\SlipLine{\Go{u-jiuzhang-038.10}{38.10}}{2 chi 4 cun 5 fen}{2 chi 4 cun \textsf{S}}{$25^2-7^2=24^2$}
\SlipLine{\Go{u-jiuzhang-038.15}{38.15}}{1 chi}{twice the 1 chi}{$(25+1):2=13$}
\SlipLine{\Go{u-jiuzhang-038.16}{38.16}}{$2\tfrac{1}{21}$ chi}{$2\tfrac16$ chi \textsf{S}}{$(8^2+3^2):(2\times3)=12\tfrac16$}
\SlipLine{\Go{u-jiuzhang-039.3}{39.3}}{股并}{句股并, the sum of base and altitude}{$2(\tfrac{b-a}{2})^2+2(\tfrac{a+b}{2})^2=a^2+b^2$}
\SlipLine{\Go{u-jiuzhang-039.4}{39.4}}{one 句}{two}{The word ends one sentence and begins the next.}
\SlipLine{\Go{u-jiuzhang-040.3}{40.3}}{words are out of place}{}{The altitude less the difference of base and hypotenuse is the diameter: $15-(17-8)=6$.}
\SlipLine{\Go{u-jiuzhang-041.11}{41.11}}{the difference of the base, altitude, and hypotenuse}{of altitude and hypotenuse}{38.13 has it so.}
\SlipLine{\Go{u-jiuzhang-042.3}{42.3}}{幂, area}{袤, length}{The sum of base and altitude is a length.}
\SlipLine{}{小股, small altitude}{小句股}{The pieces are triangles.}
\SlipLine{\Go{u-jiuzhang-042.7}{42.7}}{4 of each}{2 of each}{$r(a+b+c)=ab$ is twice the triangle; 4 of each belong to the diameter.}
\endgroup

\Subhead{The diagrams}
The diagrams that Liu Hui's commentary speaks of are lost. Dai Zhen supplied new ones. The thirteen in the print are drawn anew here after it, with their Chinese labels, at \Go{u-jiuzhang-007.10}{7.10}, \Go{u-jiuzhang-007.13}{7.13}, \Go{u-jiuzhang-017.15}{17.15}, \Go{u-jiuzhang-041.9}{41.9}, \Go{u-jiuzhang-041.12}{41.12}, \Go{u-jiuzhang-041.13}{41.13}, \Go{u-jiuzhang-041.14}{41.14}, \Go{u-jiuzhang-041.18}{41.18}, \Go{u-jiuzhang-041.19}{41.19}, \Go{u-jiuzhang-041.20}{41.20}, \Go{u-jiuzhang-041.22}{41.22}, \Go{u-jiuzhang-042.3}{42.3} and \Go{u-jiuzhang-042.7}{42.7}.

\Subhead{The English text}
The English is an AI translation of every passage, made anew in December 2026 from the corrected Chinese. It says in the words of today what the Chinese says, and keeps its images. The \Go{voice}{pages on the translation} show what the translator was asked and what the old books say about some of the words, and set an older English version of some passages beside this one. The commentaries stand in square brackets with their author. The measures keep their Chinese names; their sizes are in the \Go{measures}{table of measures}.

\Subhead{Translation, Punctuation, and Editing}
\begingroup\small
\noindent Anthropic Claude Opus~5.5 (max) punctuated the Chinese and divided it into passages in October 2026. Claude Opus~5.6 compared the text with the print and drew the diagrams (extra high), and corrected the text (max). OpenAI GPT-6.2 Sol (reasoning effort max) then translated the whole anew from the corrected Chinese, and Claude Opus~5.6 (effort high) read that translation whole beside the Chinese. Google Gemini 4 Neon (extra high effort) then translated everything but the preface once more from the Chinese, so that one hears somebody talking (the passages 14.18 to 17.17: Claude Opus~5.6, effort medium); a second reader of the same model read it beside the Chinese and said it over. Claude Opus~5.6 (max) chose the technical words, read samples of every part beside the Chinese, wrote the glossary, and made this reader in December 2026. Some words of the preface were settled by the old books from which they come. The first English of this edition, made by Claude Opus~5.5 (max) and corrected in November 2026 by OpenAI GPT-6 Astra (ChatGPT Pro mode), stays in the history of the repository.\par\smallskip
\noindent The work and its old commentaries are in the public domain. The project dedicates its rights in the punctuation, translation, editing, and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The outlines of the Chinese characters come from the fonts Noto Serif CJK (SIL Open Font License 1.1) and Jigmo (CC0). The list of corrections, the data files, the instruction for the translation, and the records of the reading are in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}. Corrections and better words are welcome there, as an issue.\par\smallskip
\noindent Transcriptions used: Chinese Wikisource, \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%BA\%8F}{序}, revision 2658132; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E7\%9B\%AE\%E9\%8C\%B2}{目録}, revision 2658133; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E4\%B8\%80}{卷第一}, revision 2658134; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E4\%BA\%8C}{卷第二}, revision 2658135; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E4\%B8\%89}{卷第三}, revision 2658136; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E5\%9B\%9B}{卷第四}, revision 2658137; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E4\%BA\%94}{卷第五}, revision 2658138; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E5\%85\%AD}{卷第六}, revision 2658139; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E4\%B8\%83}{卷第七}, revision 2658140; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E5\%85\%AB}{卷第八}, revision 2658141; \href{https://zh.wikisource.org/wiki/\%E4\%B9\%9D\%E7\%AB\%A0\%E7\%AE\%97\%E8\%A1\%93_\%28\%E5\%9B\%9B\%E9\%83\%A8\%E5\%8F\%A2\%E5\%88\%8A\%E6\%9C\%AC\%29/\%E5\%8D\%B7\%E7\%AC\%AC\%E4\%B9\%9D}{卷第九}, revision 2658142.\par\endgroup

\end{document}